\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-> eufb10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The upper ramification filtration of nonlinear Witt towers}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{problem}[lemma]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Fpbar}{\overline{\mathbb F}_p}

\newcommand{\Phibar}{\bar\Phi}
\newcommand{\Phit}{\tilde\Phi}
\newcommand{\Phibt}{\check\Phi}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Nott}{Nott}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\rp}{rp}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\lead}{lead}
\newcommand{\Schw}{\mathcal S}
\newcommand{\wpAS}{\wp}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}

\newcommand{\NhatW}{\widehat{\mathrm N}}
\newcommand{\AdW}{\operatorname{Ad}}
\newcommand{\adW}{\operatorname{ad}}
\newcommand{\valW}{\operatorname{val}}
\newcommand{\WFp}{W(\overline{\mathbb F}_p)}
\newcommand{\fu}{\mathfrak u}
\newcommand{\Ssig}{S^\sigma}
\newcommand{\sS}{\mathsf S}
\title[The upper ramification filtration of nonlinear Witt towers]{The upper ramification filtration of nonlinear Witt towers}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 29, 2026}

\begin{document}

\begin{abstract}
Let $p$ be an odd prime and $\Phi$ a polynomial with Teichm\"uller coefficients.
The Witt vector equation $g=[X]+\Phi(\sigma g)$ defines a non-Galois tower over
$\mathbb F_q(y)$, whose inertia group at $y=0$ acts through a closed subgroup of
the Nottingham group over $\mathbb Z_p$. We determine its upper ramification
filtration on jets of every weight $w$. At every weight it is determined by
finitely many monodromy groups of constant Frobenius equations. Through weight
$p$ the logarithms of the upper groups are sums of Frobenius columns of Witt
residues, which specializes Abrashkin's nilpotent Artin--Schreier theory. Above
weight $p$ the logarithm of an upper group need not be closed under addition, but
above $wDp^{c'}$, with an explicit defect $c'$, it is the column span of one
canonical residue series. Below weight $p$ every jump is given in data of $\Phi$,
by a recursion over cyclic pairs and by Newton data of a Schwarzian. We apply this
to composites of branches and normal closures.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The results}\label{intro:sec:results}

Let $p$ be an odd prime and $q=p^f$. For a finite set $S\subset\Z_{\ge0}$ and
$a_j\in\Fq^\times$ put $\Phi(T)=\sum_{j\in S}[a_j]T^j\in W(\Fq)[T]$ and
$X=y-\Phibar(y^p)$, where $\Phibar=\sum_ja_jT^j$. Over an algebraic closure of
$\Fq(y)$ the Witt vectors $g$ with zeroth coordinate $y$ and
\begin{equation}\label{intro:eq:tower}
 g=[X]+\Phi(\sigma g)
\end{equation}
define a tower of function fields of degree $p^{N-1}$ at length $N$, which is
not Galois for $\deg\Phi\ge2$. These towers were first considered as
characteristic-$p$ models of a composition equation. The companion paper
\cite{W1} determines their ramification and the lengths at which their branches
stop being Galois, and \cite{W2} determines their Galois groups. This paper
determines the upper ramification filtration at $y=0$.

At $y=0$ we assume the hypotheses of \cite[Theorem~3.3]{W1}: $0,1\notin S$, and
the least exponent $\tau=\min S$ satisfies $p\nmid\tau$ and
$\tau\not\equiv1\bmod p$. Put $c=\gcd(p-1,\tau-1)$, $d=(p-1)/c$ and
$D=(p\tau-1)/c$, and let $K=\Fpbar((u))$ with $u^d=y$. By \cite[Theorem~1.1]{W2}
the inertia group at $y=0$ acts on the solutions through a closed subgroup
$\Gamma$ of the Nottingham group $\Nott(\Zp)=z+z^2\Zp[[z]]$, contained in the group
$P_\kappa$ of series whose normalized Schwarzian derivative vanishes modulo
$p^\kappa$, where $p^\kappa$ is the content of $T^2\Schw(\Phit)$
(Section~\ref{fil:sec:tower}). For $w\ge1$ let $G_w(v)$ be the image of the upper
ramification group $\Gamma_K^v$ in the group of jets $z+\sum_{W\le w}b_Wz^{W+1}$
over $\Zp$, and let $K_w(n)$ be the jets with all $b_W\in p^n\Zp$. Let
$\ell_W=z^{W+1}\partial_z$, $\fu_w=\bigoplus_{W\le w}\Zp\ell_W$, $H=wD$, and for
$v>0$ put $a_W(v)=\#\{a\ge0:\ WDp^a<v\}$ and
$\Lambda_w(v)=\bigoplus_{W\le w}p^{a_W(v)}\Zp\ell_W$. We write $\log$ for the
inverse of the time-one flow of vector fields, so that $I_w(v)=\log G_w(v)$ is a
subset of $\fu_w\otimes\Q_p$. The jumps $u_{W,a}$ of the generators at depth $a$
are defined in Definition~\ref{fil:def:jumps}. We work in case (Z) of
Section~\ref{fil:sec:situations}, the branch at $y=0$ over $K$, with the Cohen
ring $\WFp((t))$, $t=[u_X]$ with $u_X^d=X$, $\sigma t=t^p$, and $R=\WFp$.

The first theorem treats the weights through $p$. There the jets carry the Lie
lattice $\mathfrak p^{(w)}=\bigoplus_{W\le w}p^{e_W}\Zp\ell_W$ of the Schwarzian
congruence (Section~\ref{fil:sec:jets}), and the logarithm is integral on it
(Lemma~\ref{fil:lem:explog}). Let $e_0$ be the special form of the logarithmic
differential of the Lang torsor (Section~\ref{fil:sec:datum}), let
$F_\gamma\in\mathfrak p^{(w)}\otimes R$, $\gamma\in\Z[1/p]$, be its Witt residues
\eqref{fil:eq:Fgamma}, let $\mathcal E_w(v)$ be the finite set of indices
$\gamma\in[1,H]$ of Section~\ref{fil:sec:column} with $\gamma\ge v$ or $\gamma>H/p$,
and put $m_\gamma(v)=\min\{j\ge0:\ p^j\gamma\ge v\}$.

\begin{theorem}[the column formula through weight $p$]\label{fil:thm:column}
Assume case \textup{(Z)} and $2\le w\le p$. No hypothesis on the image, the
vertices or the ties is needed. For $v>0$ and for $v=0^+$,
\begin{equation}\label{fil:eq:0.11}
 I_w(v)\otimes R=\sum_{\gamma\in\mathcal E_w(v)}\ \sum_{i=0}^{w-1}
 R\,p^{m_\gamma(v)}\sigma^iF_\gamma .
\end{equation}
So an index $\gamma\ge v$ enters with its own residue, and scaled residues
$p^m\sigma^iF_\gamma$ with $m\ge1$ occur only for $H/p<\gamma<v$. In particular
$I_w(pv)=pI_w(v)$ for $v>H/p$.
\end{theorem}

The right side of~\eqref{fil:eq:0.11} is a sum of columns, with no Lie closure.
The orders and the jumps follow by linear algebra (Corollary~\ref{fil:cor:0.12}).
The theorem is Abrashkin's description of the ramification filtration in
nilpotent class less than $p$ \cite{Abrashkin1998,Abrashkin2024}, specialized to
the tower. The new inputs are the integrality of the logarithm at weight $p$,
where the class is $p-1$, and the computation of the residues.

The second theorem treats the weights above $p$, where the class is at least $p$
and Abrashkin's theory is not available. Let $Z$ be a chart through weight $w$
and $\Theta=\delta_t(Z)$ its logarithmic $t$-derivative, a series of vector fields
$\Theta=\sum_\gamma t^{-\gamma}\Theta_\gamma$ (Section~\ref{fil:sec:residue}).
For $v>0$ let $\Ssig(v)$ be the smallest $\Zp$-submodule $S$ of $\fu_w$ with
$\Theta_\gamma\in S\otimes R$ for all $\gamma\ge v$, and let $c'$ be the least
$c\ge0$ with $p^c\fu_w\subseteq\Ssig(H)$. Let $\xi_K(\psi_\tau)$ be the numbers of
Section~\ref{fil:sec:xi}, put $A_w=\lceil\log_pw\rceil$, and let $C_w$ be the
constant~\eqref{fil:eq:Cw}.

\begin{theorem}[above weight $p$]\label{fil:thm:high}
Assume case \textup{(Z)} and $w\ge2$.
\begin{enumerate}
\item[(a)] \emph{The bottom.} If $w\ge p+1$, $0<v\le D$ and $\varepsilon=0$, then
$\log G_w(v)$ is not closed under addition. So no $\Zp$-module $I$ of vector
fields has $\exp I=G_w(v)$. The obstruction is the first denominator
$x_{p+1}\equiv-x_1^{p-1}x_2/p\bmod\Zp$ of the logarithm \eqref{fil:eq:firstden}.
\item[(b)] \emph{Integral logarithms.} For every $v>0$ every $g\in G_w(v)$ has
$b_W(g)\in p^{a_W(v)}\Zp$ for $W\le w$. If $v>wD/p$, every element of $G_w(v)$
has its logarithm in $\Lambda_w(v)$, and $\log G_w(v)$ is closed under
multiplication by $\Zp$. If $w\ge p+1$, $v\le D$ and $\varepsilon=0$, some element
of $G_w(v)$ has a nonintegral logarithm.
\item[(c)] \emph{The deep range.} One has $c'=\Delta_w-\Delta_{w-1}$, where
$\Delta_k$ is the least valuation of the $k$-rowed minors of the matrix of the
columns $\sigma^i\Theta_\gamma$, $\gamma\ge H$, and $A_w\le c'\le C_w$. For
$v>Hp^{c'}$, with $Hp^{j-1}<v\le Hp^j$,
\[
 \log G_w(v)=\Ssig(v)=p^j\Ssig(v/p^j),
\]
a $\Zp$-lattice inside $\Lambda_w(v)$, and $\log G_w(pv)=p\log G_w(v)$. If
$\xi_q(\psi_\tau)$ is a unit for $q=2$ and for the weights $q=p^b+1,p^b+2\le w$
with $1\le b\le A_w-1$, then $c'\le A_w+1$. If $\varepsilon=0$, all
$\xi_j(\psi_\tau)$, $j\le w$, are units and $w\le p^{A_w}-(p^{A_w}-1)/(p-1)$, then
$c'=A_w$. If $w=p^{A_w}$ and $\xi_w(\psi_\tau)$ is a unit, then $c'\ge A_w+1$.
\end{enumerate}
\end{theorem}

For $w\le p$ part (c) is contained in Theorem~\ref{fil:thm:column}. The exact value
of $c'$ by a linear condition modulo $p$ is Proposition~\ref{fil:prop:cexact}, with
an example where $c'=A_w+1$. Example~\ref{fil:ex:nonadditive} shows that additivity
of the logarithm is not a formal property of closed subgroups of
$\exp\Lambda_w(v)$.

The third theorem holds at every weight. Let $P=\psi_L$ be the datum of the Lang
torsor, a jet over the Cohen ring (Section~\ref{fil:sec:0}), and for a rational
slope $r>0$ let $P_r$ be the result of the substitution $u\mapsto u(1+Tu^r)$ inside
Teichm\"uller brackets, over the residue field enlarged by an indeterminate $T$.
The constant factor $B_r$ of the twisted factorization
$P_r=A_r\circ B_r^{\le0}\circ(\sigma A_r)^{-1}$ of~\eqref{fil:eq:A.i} defines a constant
Frobenius equation $C=B_r\circ\sigma C$, and its monodromy is the residual image
$J_r$ (Section~\ref{fil:sec:statements}). Let $\Gamma^v_{\le w,m}$ be the image of
$\Gamma_K^v$ in the jets through weight $w$ modulo $p^m$, and let
$\mathcal R_m\subseteq p^{1-wm}\Z\cap[1,Hp^{m-1}]$ be the finite set of slopes at
which $B_r$ modulo $p^m$ involves $T$.

\begin{theorem}[finite determination]\label{fil:thm:findet}
Assume case \textup{(Z)} and fix $w\ge2$.
\begin{enumerate}
\item[(i)] For every rational $r>0$ the factorization~\eqref{fil:eq:A.i} exists and
is unique. Through weight $w$ its constant factor $B_r$ depends only on the terms
of weight $j$ and exponent at most $(w-j)D$ of $P_r$, and $B_r\equiv B_0\bmod p^m$
for $r>Hp^{m-1}$.
\item[(ii)] $J_r\subseteq\Gamma^r_{\le w,m}$ and
$\Gamma^r_{\le w,m}=J_r\Gamma^{r+}_{\le w,m}$. The jumps of $\Gamma_{\le w,m}$ lie in
$\mathcal R_m$, and $\Gamma^v_{\le w,m}$ is generated by the $J_r$, $r\in\mathcal R_m$,
$r\ge v$. Further $K_w(j+C_w)\subseteq G_w(v)\subseteq K_w(j)$ for
$Hp^{j-1}<v\le Hp^j$.
\item[(iii)] Let $c\ge c'$ be an integer, for instance $c=C_w$, and $m=2c+1$. Then
$K_w(m)\subseteq G_w(v)$ for every $0<v\le Hp^{c+1}$, so $G_w(v)$ is the full
preimage of $\Gamma^v_{\le w,m}$ there. For $Hp^c<x\le Hp^{c+1}$ and $i\ge0$,
$G_w(p^ix)=\{g^{p^i}:\ g\in G_w(x)\}$. Hence the filtration through weight $w$, its
orders at every precision and all its jumps are determined by the finitely many
groups $J_r$, $r\in\mathcal R_m$, $r\le Hp^{c+1}$. The jumps of the filtration
in $(0,Hp^{c+1})$ are the jumps of $\Gamma_{\le w,m}$ there. The number $Hp^{c+1}$
is a jump if and only if $G_w(Hp^{c+1})\ne G_w(Hp^c+)^p$. For
$r\in(Hp^c,Hp^{c+1}]$ and $i\ge1$, $p^ir$ is a jump if and only if $r$ is, and
every jump above $Hp^{c+1}$ is of this form.
\item[(iv)] The datum $P$, hence everything in (i)--(iii), is computed from the
unit root $U$ of \cite[Section~3.3]{W1} by the formula of
Proposition~\ref{fil:prop:unitroot}, and a finite rectangle of digits of $U$
determines $\Phi$.
\item[(v)] For $w=1$, parts (i), (ii) and (iv) hold as stated, and
$G_1(v)=\{b_1\in p^{a_1(v)}\Zp\}$. So $K_1(1)\subseteq G_1(v)$ for $v\le Dp$, and
$G_1(pv)=\{g^p:\ g\in G_1(v)\}$ for $v>D$.
\end{enumerate}
\end{theorem}

The fourth theorem computes every jump below weight $p$ in data of $\Phi$. Below
$p$ the jets form the Campbell--Hausdorff group of the Lie algebra
$\mathfrak p_\kappa=\bigoplus_{W<p}\Zp g_W$, $g_W=p^{e_W}\ell_W$
(Section~\ref{fil:sec:lie}). Its weight-one and weight-two characters are the
Artin--Schreier--Witt classes of $\cB=f_1L$ and $\cA=f_2L^2/p^\kappa$, where $f_1,f_2$
are the coefficients~\eqref{fil:eq:psi}. For $a\ge0$ a recursion trivializes the
Lang torsor one weight at a time modulo $p^{a+1}$
(Definition~\ref{fil:def:recursion}). At level $W$ it produces a defect
$X^{(a)}_W\in W_{a+1}(\Fpbar)((t))$, by ring operations, $\sigma^{\pm1}$ and the
operator $\sS=(\sigma-1)^{-1}$ taken coefficientwise on the reduced parts, and it
stops at the level $w(a)$ where $X^{(a)}_W$ is not a multiple of $\cB$ modulo
$(\sigma-1)$; put $w(-1)=p$. Let $A_W$ be the least depth at which a weight
$2\le j<W$ appears, and $s_W\in\{0,1\}$ the shift of Section~\ref{fil:sec:lie}, with
$s_W=1$ only for $\kappa\ge1$, $p\ge5$ and $W=p-1$. Let $\cond_{a+1}$ be the Witt
vector conductor~\eqref{fil:eq:0.24}.

\Needspace{14\baselineskip}
\begin{theorem}[every jump below weight $p$]\label{fil:thm:cyclic}
Assume case \textup{(Z)}, with any $\kappa\ge0$. No hypothesis on $\varepsilon$ or on
the image is made. Let $2\le W\le p-1$ and $a\ge0$.
\begin{enumerate}
\item $w(a)$ is the least weight appearing at some depth $a'\le a$. The class of
$X^{(a)}_W$ modulo $(\sigma-1)W_{a+1}(\Fpbar)((t))+(\Z/p^{a+1})\cB$ does not depend
on the choices.
\item If $W\le w(a)$, then
$u_{W,a}=\min_{\lambda\in\Z/p^{a+1}}\cond_{a+1}\bigl(X^{(a)}_W+\lambda\cB\bigr)$. It
is $-\infty$, that is, $g_W$ has no jump at depth $a$, for $W<w(a)$, and positive
for $W=w(a)$.
\item If $s_W=0$ and $w(a)<W\le w(a-1)$, then $u_{W,a}\ge D$,
$u_{W,a}\in p^{-(a+1)W}\Z$, and $|u_{W,a}-\mathsf t^N|\le(W-1)D/(p^N(p-1))$ for every
$N$, where $\mathsf t^N$ is read from the explicit datum
$e''=\sigma(\hat h)\circ e'\circ\hat h^{-1}$ of Section~\ref{fil:sec:window}.
\item If $s_W=0$ and $W>w(a-1)$, then $u_{W,a}=p^{a-A_W}u_{W,A_W}$, and $(W,A_W)$
falls under part~3.
\item \emph{Closed form at depth $0$ for $\kappa=0$.} Let $\kappa=0$ and
$W_0=w(0)$. Then $u^\circ_W\le\max(D,U_W)$ for $W>W_0$, where $U_W$ is the maximum
over compositions of Definition~\ref{fil:def:compositions}. If $U_W>D$ and
$\Lambda_W\ne0$, then $W\ge W_0$ and
\[
 u^\circ_W=U_W=\max_{2\le|\mathsf k|\le W}\Bigl(\mathsf k_0D-d\,\mathsf n(\mathsf k_0)+\sum_{j\ge1}p^{-j}\bigl(\mathsf k_jD-d\,\mathsf o(K_j,\mathsf k_j)\bigr)\Bigr).
\]
Without a hypothesis on ties, $u^\circ_W$ is decided at one level $N$ with
$p^N\ge Dp^p$ by the exactness test of Definition~\ref{fil:def:exact}.
\end{enumerate}
\end{theorem}

For $s_W=0$ every pair $(W,a)$ falls under exactly one of parts 2, 3 and 4. The
pairs $(p-1,a)$ with $s_{p-1}=1$ and $w(a)\le p-2$ are treated by
Theorem~\ref{fil:thm:A.4e}, in the same explicit datum. The orders
$\mathsf n(K)$ and $\mathsf o(K,k)$ in part~5 are orders in $y$ of explicit
series~\eqref{fil:eq:ay} attached to the pushforward of vector fields by
$\psi$ modulo $p$, and $E(\mathsf k)$ is the top exponent of the term of a
composition $\mathsf k$ in the series $\Theta_N$ modulo $p$.

The body contains further results stated in terms of the data of $\Phi$: the jumps
of the chains of subfields and the first layer, at critical places as well
(Theorem~\ref{fil:thm:B}). The scaling $u_{W,a+1}=pu_{W,a}$ above an explicit
threshold for every weight (Corollary~\ref{fil:cor:scaling}). The Newton bound
$u_{W,a}\le u^\dagger_{W,a}$ by the Newton data of the Schwarzian, with equality
under a nondegeneracy condition, for every $\kappa$ (Theorem~\ref{fil:thm:A.4}). The
weight two at every depth (Theorem~\ref{fil:thm:wt2}); closed forms at depth zero
for $\kappa\ge1$ (Theorem~\ref{fil:thm:A.4d}); monomials
(Corollary~\ref{fil:thm:C.1}). The first exceptional weight, where nonintegral
jumps appear (Theorem~\ref{fil:thm:C.2}), and the ramification of composites of
branches and of normal closures (Theorem~\ref{fil:thm:E}).

\subsection{Earlier work}\label{intro:sec:earlier}

For a $p$-adic Lie extension of a local field, Sen compared the ramification and
Lie filtrations up to a bounded shift \cite{Sen1969,Sen1972}. In characteristic
$p$, Wintenberger, Laubie and Saine, and Keating studied automorphism groups of
$k((t))$ and their ramification \cite{Wintenberger2004,LaubieSaine1997,LaubieSaine1998,Keating1992}.
Upper ramification sequences of small nonabelian extensions are computed in
\cite{Elder2023,ObusPries2010}. The Nottingham group itself is surveyed in
\cite{Camina2000}; see also \cite{Jennings1954,Fesenko1999,Klopsch2000,Lagemann2013}.
For extensions of nilpotent class less than $p$, Abrashkin's nilpotent
Artin--Schreier theory gives the upper ramification filtration explicitly
\cite{Abrashkin1998,Abrashkin2014,Abrashkin2015,Abrashkin2024}: the ideal of the
upper group at $v$ is generated by finitely many explicit elements
$\mathcal F_{\gamma,-N}$, and so the filtration modulo $p^M$ is determined by finite
data. The restriction to class less than $p$ is essential there, as noted in
\cite{GundlachSeguin2025}. Imai reaches class $p$ for special groups
\cite{Imai2025}, and twisted Artin--Schreier theory treats metacyclic extensions
\cite{Seguin2026}. For cyclic extensions the upper jumps are given by the
conductor of Witt vectors \cite{Brylinski1983,Kato1989,Thomas2005}, with a maximum
formula over the digits \cite{ElderKeating2025}. Newton polygons along abelian
towers of curves \cite{KramerMillerUpton} use ramification only through the
invariants of the abelian tower.

Lazard's correspondence between saturable pro-$p$ groups and $\Zp$-Lie lattices
\cite{Lazard1965}, in the form for uniform groups \cite{DDMS}, gives logarithms on
the groups $K_w(n)$. Theorem~\ref{fil:thm:high}(a) shows that above weight $p$ the
upper ramification groups of the tower are in general not of the form $\exp$ of a
lattice, while above $wD/p$ every element has an integral logarithm and the
logarithm is closed under $\Zp$-multiples (Theorem~\ref{fil:thm:high}(b)). To our
knowledge this, and the exact statement of Sen type in Theorem~\ref{fil:thm:high}(c)
beyond class $p-1$, are new. Theorem~\ref{fil:thm:findet} gives finite determination
at every weight, in terms of the monodromy of finitely many constant Frobenius
equations. For class less than $p$ the finiteness itself is a consequence of
Abrashkin's description. Below weight $p$ the jumps lie in the framework of
\cite{Abrashkin1998}, but a formula for them in the data of the tower was not
available. Theorem~\ref{fil:thm:cyclic} gives one. In the cyclic case its part~2 is
the conductor formula for Witt vectors.

The paper \cite{W1} treats the ramification of the tower at every place and
states that the upper filtration at $y=0$ is treated here. The paper \cite{W2}
determines the image $\Gamma$, by charts, the crossed homomorphism $s$, the classes
and the criteria used in Section~\ref{fil:sec:situations}.

\subsection{What is needed beyond the existing methods}\label{intro:sec:needed}

Three things are needed. First, Abrashkin's theory requires class less than $p$,
and the jets of weight $p$ have class $p-1$ only after one shows that the
logarithm is integral on the lattice of the Schwarzian congruence. Above weight
$p$ the logarithm has denominators, and a replacement for the whole theory is
needed. Second, the upper groups must be compared with something computable at
every weight, without a Lie algebra in which the ideals live. Third, below weight
$p$ the general theory produces the ideals as smallest $\sigma$-stable ideals
generated by infinite families of elements, and the jumps must be extracted in
finitely many explicit steps from $\Phi$, also when the image is not the full group
and the ideals are not coordinate ideals.

\subsection{The new ideas}\label{intro:sec:ideas}

\begin{enumerate}
\item \emph{A perturbation of the uniformizer.} Replacing $u$ by $u(1+Tu^r)$ inside
Teichm\"uller brackets over $\Fpbar(T)$, and factoring the perturbed datum by a
twisted factorization, identifies each upper group modulo the next with the
monodromy of a constant Frobenius equation (Section~\ref{sec:comparison}). This
works at every weight.
\item \emph{A canonical residue series.} The logarithmic $t$-derivative $\Theta$ of
a chart is a series of vector fields over the Cohen ring of $K^{\rm sep}$ whose
Galois translates are pull-backs. Its Frobenius columns describe every upper group
to first order at every level, and above $wDp^{c'}$ exactly
(Section~\ref{sec:high}).
\item \emph{First-order additivity on congruence subgroups.} On $K_w(n)$ the
logarithm is additive modulo $p^{2n}$, and a closed subgroup that fills $K_w(n)$
modulo $K_w(n+1)$ is all of $K_w(n)$. Together with (2) this replaces the Lie
algebra above weight $p$.
\item \emph{Cyclic pairs.} Below weight $p$ the Lang torsor is trivialized one
weight at a time by twisting with an Artin--Schreier--Witt root of the weight-one
class. As long as no lower weight appears the twisted torsor has cyclic monodromy,
and the obstruction to continuing is one Witt vector, read modulo $(\sigma-1)$ and
$\cB$ (Section~\ref{sec:cyclic}).
\item \emph{A reduced datum and one operator.} Above the first weight that appears,
the partial trivialization is an explicit gauge. It turns the datum into a reduced
datum on a lattice where the adjoint action of a single element does the work of
the whole Lie algebra, and the window above $D$ becomes a finite computation.
\item \emph{Compositions.} For $\kappa=0$ the reduction of $\Theta_N$ modulo $p$ is a
sum over compositions, and a Horner-type inequality shows that the top exponent is
attained by compositions without gaps (Section~\ref{sec:kzero}).
\end{enumerate}

\subsection{Organization and notation}\label{intro:sec:org}

Section~\ref{sec:setting} fixes the setting and recalls what is used from
\cite{W1,W2}. Section~\ref{sec:chains} treats the chains of subfields and the first
layer. Section~\ref{sec:comparison} proves parts (i), (ii) and (iv) of
Theorem~\ref{fil:thm:findet}. Section~\ref{sec:high} proves Theorem~\ref{fil:thm:high}
and part (iii) of Theorem~\ref{fil:thm:findet}. Section~\ref{sec:column} specializes
Abrashkin's theory and proves Theorem~\ref{fil:thm:column}.
Section~\ref{sec:newton} gives the Newton bound and the weight two.
Section~\ref{sec:cyclic} proves parts 1--4 of Theorem~\ref{fil:thm:cyclic}.
Sections~\ref{sec:kpos} and~\ref{sec:kzero} treat $\kappa\ge1$ and $\kappa=0$, the
latter with the proof of part~5. Section~\ref{sec:exceptional} treats the first
exceptional weight and the critical places, Section~\ref{sec:composites} the
composites of branches, and Section~\ref{sec:open} lists open questions.

Two letters differ from \cite{W1,W2}: the least exponent of $\Phi$ is $\tau$, and
$t$ is the Teichm\"uller parameter of a Cohen ring. We write $\wpAS(x)=x^p-x$ and
$\rp$ for the reduced pole of \cite[Definition~2.9]{W1}.
\section{The setting}\label{sec:setting}

This section fixes the notation. It recalls, with references and without
proofs, what we use from the companion papers \cite{W1,W2}: the tower, its
branch at $y=0$, the Lang trivialization, the charts and the group $\Gamma$.
It then introduces the objects of this paper: jets of every weight, the
groups $G_w(v)$ of the filtration and their jumps, the Lie algebra below
weight $p$, and the two local situations in which the filtration is studied.

\subsection{The tower and what is used from the companion papers}\label{fil:sec:tower}

Let $p$ be an odd prime and $q=p^f$. For a finite set $S\subset\Z_{\ge0}$ and
$a_j\in\Fq^\times$ put
\[
 \Phi(T)=\sum_{j\in S}[a_j]\,T^j\in W(\Fq)[T],\qquad \Phibar(T)=\sum_{j\in S}a_jT^j,\qquad X=y-\Phibar(y^p),
\]
and $\Phit=\Phi^{\sigma^{-1}}$, obtained by applying $\sigma^{-1}$ to the
coefficients. Let $\Phibt\in\Fq[T]$ be the reduction of $\Phit$ modulo $p$. Here
$W$ denotes the Witt vectors, $[\cdot]$ the Teichm\"uller
lift and $\sigma$ the Frobenius. The tower is defined by the Witt vectors $g$
with zeroth coordinate $y$ and $g=[X]+\Phi(\sigma g)$ over an algebraic
closure of $\Fq(y)$. We write $\wpAS(x)=x^p-x$.

Throughout, $p$ is odd and the hypotheses of
\cite[Theorems~3.1 and~3.3]{W1} hold. In particular $0,1\notin S$, and the
least exponent $\tau=\min S$ satisfies $p\nmid\tau$ and $\tau\not\equiv1\bmod
p$. Two letters change meaning with respect to \cite{W1,W2}, because both
meanings would otherwise meet in the same proofs. The least exponent of $\Phi$,
written $t$ there, is written $\tau$ here. The letter $t$ denotes the
Teichm\"uller parameter of a Cohen ring, defined below, as in Abrashkin's
papers. With $c=\gcd(p-1,\tau-1)$ put $d=(p-1)/c$ and $D=(p\tau-1)/c$
\cite[Section~2.2]{W1}. Then $p\nmid dD$, $\gcd(d,D)=1$, $d\mid p-1$ and
$D\equiv d\bmod p$. Let $F=\Fpbar((y))$ and $K=\Fpbar((u))$ with $u^d=y$, a
tame extension of degree $d$.

The tower has an unramified branch $g_*$ at $y=0$, the \emph{formal branch},
and every other branch departs from it \cite[Theorem~3.3]{W1}. We use the
parameter $L=[\lambda]A/g_*$ of \cite[Section~3.3]{W1}. In the Cohen ring
below, $L=l\,t^{-D}(1+O(t))$ with $l$ a unit, and its zeroth coordinate
$L_0=\alpha u^{-D}(1+O(u))$ has pole exactly $D$. Put
\begin{equation}\label{fil:eq:psi}
 \psi(w)=\frac{\Phit(g_*(1+w))-\Phit(g_*)}{g_*\Phit'(g_*)}=w+\sum_{k\ge2}\gamma_kw^k,\qquad
 \frac w{\psi(w)}=1-\sum_{j\ge1}f_jw^j ,
\end{equation}
so that $f_1=\gamma_2$ and $f_2=\gamma_3-\gamma_2^2$ \cite[Section~4.1 and
Lemma~4.1]{W1}. At $y=0$ one has $\psi(0)=\psi_\tau$, where
$\psi_\tau(w)=((1+w)^\tau-1)/\tau$, since $\gamma_k(0)=\binom\tau k/\tau$
\cite[(3.2)]{W1}.

The Schwarzian invariants are those of \cite[Definition~2.10 and
Lemma~2.11]{W1}. The normalized Schwarzian derivative is
$\Schw(h)=\frac16\bigl(h'''/h'-\frac32(h''/h')^2\bigr)$. It satisfies the
cocycle rule $\Schw(f\circ g)=(\Schw f\circ g)g'^2+\Schw g$ and vanishes on
M\"obius maps. Put $F_2=T^2\Schw(\Phit)=\sum_kF_{2,k}T^k$,
$\kappa=\min_kv_p(F_{2,k})$, $\varepsilon=v_p((\tau^2-1)/12)$,
$\bar Q=F_2/p^\kappa\bmod p$, $k_0=\ord\bar Q$, $\varpi=\bar Q_{k_0}$ the
leading coefficient, and $k_i=\min\{k:\ v_p(F_{2,k})\le i\}$ for $i\ge\kappa$.
So $k_\kappa=k_0\ge k_{\kappa+1}\ge\dots\ge k_\varepsilon=0$ and
$\kappa\le\varepsilon$ \cite[Lemma~2.11(3)]{W1}. Further
$f_2\in p^\kappa W(\Fpbar[[y]])$ exactly, and $\bar Q(y)$ is the zeroth
coordinate of $f_2/p^\kappa$ \cite[Lemma~4.1]{W1}. Put $\kappa'=\kappa+v_p(6)$,
$e_1=0$ and $e_W=\max\bigl(0,\kappa'-v_p((W-1)W(W+1))\bigr)$ for $W\ge2$.

From \cite{W2} we use the following. The group $\Nott(A)=z+z^2A[[z]]$ is
filtered by $\Nott_{(k)}(A)=z+z^{k+1}A[[z]]$, and $b_k(h)$ denotes the
coefficient of $z^{k+1}$ in $h$. Put
$P_\kappa=\{h\in\Nott(\Zp):\ \Schw(h)\equiv0\bmod p^\kappa\}$. For a perfect
field $k$, $H_C(W(k))$ is the group of $h\in\Nott(W(k))$ with
$\Schw(h)\in p^\kappa W(k)[[z]]$, for the usual ring $C$. Its graded pieces are
$p^{e_K}W(k)$, and for $\kappa\ge1$ each of its elements is congruent to the
M\"obius map $z/(1-b_1z)$ modulo $(p,z^{p^{\kappa'}})$
\cite[Section~3.2 and Lemma~3.2]{W2}. The Lang trivialization of the
departure equation is \cite[Lemma~4.1 and Section~4.1]{W2}, and the charts are
\cite[Proposition~4.3]{W2}. Let $\Gamma\subseteq\Nott(\Zp)$ be the image of the
inertia group at $y=0$ acting on the solutions in a normalized chart at
$g_*$. Then $\Gamma\subseteq P_\kappa$, with equality if and only if the
classes of \cite[Definition~2.3]{W2} satisfy the criterion (I) of
\cite[Definition~2.4]{W2} \cite[Theorem~1.1]{W2}. The crossed homomorphism
$s$ of \cite[Lemma~3.4 and Section~3.5]{W2}, the homomorphisms of
$P_\kappa$ to $\Fp$ \cite[Proposition~3.7]{W2}, the Artin--Schreier
characters \cite[Lemma~5.1]{W2} and the criterion
\cite[Theorem~5.2]{W2} enter the proof of Lemma~\ref{fil:lem:Iprime}.

\subsection{The Lang trivialization}\label{fil:sec:0}

Put $R=L/u$ for the reciprocal coordinate of a solution, as in
\cite[Section~4.1]{W2}, and
\[
 G(R)=R-\sum_{j\ge1}f_jL^jR^{1-j}=\frac{L}{\psi(L/R)} .
\]
Let $\Lambda=R+h_0+h_1R^{-1}+\cdots$ be a Lang trivialization,
$\Lambda^{\sigma^{-1}}\circ G=\Lambda$ \cite[Lemma~4.1]{W2}. Put
$H_k=\sigma^{-1}h_k$ and $\Lambda'=\Lambda^{\sigma^{-1}}=R+\sum_kH_kR^{-k}$.
Then $\sigma\Lambda'=\Lambda'\circ G$, that is,
\begin{equation}\label{fil:eq:0.1}
\begin{gathered}
 \sigma H_k-H_k=\Sigma_k,\\
 \Sigma_k=-f_{k+1}L^{k+1}+\sum_{1\le i<k}q_{k,i}\,H_i\,L^{k-i},\\
 q_{k,i}=[w^{k-i}]\Bigl(1-\sum_jf_jw^j\Bigr)^{-i}.
\end{gathered}
\end{equation}
The coordinate $H_{K-1}$ has \emph{weight} $K$. It is, up to sign and lower
terms, the coefficient of $z^{K+1}$ of the element of $\Nott$ in the chart
$z=1/n$. Its Witt digit of index $a$ has \emph{depth} $a$.

\subsection{The numbers \texorpdfstring{$\xi_K$}{xi\_K}}\label{fil:sec:xi}
For a power series $\psi(w)=w+\gamma_2w^2+\cdots$ define
$\xi_K=\xi_K(\psi)$ by
\begin{equation}\label{fil:eq:0.2}
 \sum_{K\ge1}\xi_K\,X^{K+1}=w\psi'(w)-\psi(w),\qquad X=\psi(w).
\end{equation}
Equivalently $\sum_K\xi_KX^{K+1}\partial_X=\psi_*(w\partial_w)-X\partial_X$.
This is the logarithmic derivative, in the scaling parameter $L$, of the
cocycle $G=\delta_L^{-1}\psi\delta_L$, where $\delta_L$ is multiplication by
$L$. One has $\xi_1=f_1$, $\xi_2=2f_2$ and $\xi_3=3f_3-2f_1f_2$. For
$\tau\in\Zp^\times$ put $\theta=1-1/\tau\in\Zp$. Then
\begin{equation}\label{fil:eq:0.3}
 \sum_K\xi_K(\psi_\tau)X^{K+1}=1+(\tau-1)X-(1+\tau X)^{\theta},\qquad
 \xi_K(\psi_\tau)=-\binom{\theta}{K+1}\tau^{K+1}.
\end{equation}
Write $\theta=\sum_i\theta_ip^i$ with digits $\theta_i\in\{0,\dots,p-1\}$.
By Lucas' theorem $\bar\xi_K\ne0$ in $\Fp$ if and only if
$\binom{\theta_i}{j_i}\ne0$ for all base-$p$ digits $j_i$ of $K+1$. So for
$1\le K\le p-2$ one has $\bar\xi_K\ne0$ if and only if $K<\theta_0$, and
$\bar\xi_{p-1}\ne0$ if and only if $\theta_1\ne0$. If
$\binom{\theta}{j}\not\equiv0$ for all $j$, then every digit of $\theta$ is
$p-1$, so $\theta=-1$ and $\tau=\tfrac12$. Hence for every integer
$\tau\ge2$ infinitely many $\bar\xi_K(\psi_\tau)$ vanish. Since
$\tau\not\equiv0,1\bmod p$, one has $\theta_0\in\{2,\dots,p-1\}$, so
$\bar\xi_1(\psi_\tau)=(\tau-1)/2\ne0$. Further
$\xi_2(\psi_\tau)=(1-\tau^2)/6$, so $v_p(\xi_2(\psi_\tau))=\varepsilon$.

\subsection{Jets and the filtration}\label{fil:sec:jets}

Fix an integer $w\ge1$ and put $H=wD$. A \emph{jet} is a tangent substitution
$z+\sum_{j=1}^wb_jz^{j+1}$ modulo $z^{w+2}$. The coefficient $b_j$ has
\emph{weight} $j$, and products of jets are compositions. Let $G_{w,m}$ be the
group of jets with coefficients in $\Z/p^m$, and for $j\ge0$ let $K_w(j)$ be
the group of jets $h$ over $\Zp$ with $h-z\in p^j\Zp[z]/(z^{w+2})$.

The parameter $L$ and the coefficients $\gamma_k$ of $\psi$ lie in the Cohen
ring $O(K)=\WFp((t))$, $t=[u_X]$, $\sigma t=t^p$, where $u_X$ is the
uniformizer of $K$ with $u_X^d=X$ (Section~\ref{fil:sec:datum}). Put $P=\psi_L=z+\sum_{j=2}^nL^{j-1}\gamma_jz^j$,
where $n=\max S$ and $\psi_L(x)=\psi(Lx)/L$. The Hasse derivatives
$D^{(j)}\Phit$ vanish for $j>n$, so $P$ is a polynomial of degree $n$ in $z$,
and its coefficient $L^{j-1}\gamma_j$ has pole at most $(j-1)D$ in $t$. A
\emph{chart} is a jet $Z$ over $W(K^{\rm sep})/p^m$ with $Z=P\circ\sigma Z$.
For $g\in\Gamma_K=\Gal(K^{\rm sep}/K)$ one has $g(Z)=Z\circ\rho(g)$ with
$\rho(g)\in G_{w,m}$. This defines a homomorphism $\rho$, and its image is the
image of $\Gamma$ in the jets through weight $w$ modulo $p^m$, up to
conjugation by a constant jet (Section~\ref{fil:sec:datum}). Another chart is
$Z\circ h$ with $h$ constant, and it conjugates the image by $h$. Put
$\Gamma_{\le w,m}=\rho(\Gamma_K)$ and $\Gamma^v_{\le w,m}=\rho(\Gamma_K^v)$, and
let
\[
 G_w(v)=\varprojlim_m\Gamma^v_{\le w,m}\qquad(v>0),
\]
a closed group of jets over $\Zp$. Upper numbering passes to quotients, so
$G_w(v)$ is the image of $G_{w'}(v)$ under truncation for $w'\ge w$. The
upper jumps of $\Gamma$ are measured in the valuation of $K$. Over $F$ one
divides the positive jumps by $d$ and adds the tame jump $0$.

\emph{Vector fields.} Put $\ell_W=z^{W+1}\partial_z$ and
$\fu_w=\bigoplus_{W\le w}\Zp\ell_W$, the vector fields modulo $z^{w+2}$. We
use the bracket of the group of jets,
$[\ell_i,\ell_j]=(i-j)\ell_{i+j}$, with the sign convention fixed by
Lemma~\ref{fil:lem:explog}(a). For a vector field $X$ with coefficients in
$\Q_p$, $\exp(X)(z)=\sum_{n\ge0}X^n(z)/n!$ is a jet over $\Q_p$, and every jet
over $\Q_p$ is $\exp(X)$ for a unique $X$. Write
\[
 \log h=\sum_{W\le w}x_W(h)\,\ell_W .
\]
Then $x_W$ is a polynomial over $\Q$ in $b_1,\dots,b_W$, and
$x_W=b_W+(\text{a polynomial in }b_1,\dots,b_{W-1})$. For $v>0$ put
\[
 a_W(v)=\#\{a\ge0:\ WDp^a<v\},\qquad
 \Lambda_w(v)=\bigoplus_{W\le w}p^{a_W(v)}\Zp\,\ell_W .
\]
The number $a_W(v)$ is nonincreasing in $W$. For $2\le w\le p$ put
$g_W=p^{e_W}\ell_W$ for $W\le w$, with $e_W$ given by the formula above, and
$\mathfrak p^{(w)}=\bigoplus_{W=1}^w\Zp g_W$.

\begin{lemma}[exponential and logarithm of jets]\label{fil:lem:explog}
\leavevmode
\begin{enumerate}
\item[(a)] Let $2\le w\le p$. Then $\mathfrak p^{(w)}$ is a Lie ring of
nilpotency class at most $w-1$. For $v\in\mathfrak p^{(w)}$ the jet $\exp(v)$
has coefficients in $\Zp$, and $\log$ is given on the image by polynomials
with coefficients in $\Zp$. For $u,v\in\mathfrak p^{(w)}$ the
Campbell--Hausdorff series $\mathrm{CH}(u,v)$ lies in $\mathfrak p^{(w)}$, and
$\exp(\mathrm{CH}(u,v))=\exp(v)\circ\exp(u)$. So $\exp\mathfrak p^{(w)}$ is a
group of jets, anti-isomorphic to the Campbell--Hausdorff group
$G(\mathfrak p^{(w)})$. For $M\ge1$, $\exp(p^M\mathfrak p^{(w)})$ is a normal
subgroup, and the quotient is $G(\mathfrak p^{(w)}/p^M\mathfrak p^{(w)})$ up to
the same anti-isomorphism.
\item[(b)] Let $w\ge1$ and let $n_1\ge n_2\ge\dots\ge n_w\ge0$ be integers with
$n_W\ge1$ whenever $pW\le w$. Then $\exp$ is a bijection from
$\bigoplus_{W\le w}p^{n_W}\Zp\ell_W$ onto the set of jets $h$ over $\Zp$ with
$b_W(h)\in p^{n_W}\Zp$ for all $W\le w$. In particular, if $v>wD/p$, then
$\exp$ is a bijection from $\Lambda_w(v)$ onto the jets with
$b_W\in p^{a_W(v)}\Zp$ for all $W$.
\item[(c)] Let $w\ge p+1$ and let $h$ be a jet over $\Zp$. Then $x_W(h)\in\Zp$
for $W\le p$, and
\begin{equation}\label{fil:eq:firstden}
 x_{p+1}(h)\equiv-\frac{x_1(h)^{p-1}x_2(h)}p\pmod{\Zp} .
\end{equation}
\end{enumerate}
\end{lemma}

So part (a) concerns the lattice $\mathfrak p^{(w)}$ of the Schwarzian
congruence through weight $p$, and part (b) the lattices
$\bigoplus p^{n_W}\Zp\ell_W$ of every weight.

\begin{proof}
(a) The coefficient of $z^{W+1}$ in $v=\sum_Wc_Wz^{W+1}\partial_z$ contributes
$(W+1)W(W-1)c_Wz^{W-2}$ to $v'''$. Since
$e_W=\max\bigl(0,\kappa'-v_p((W-1)W(W+1))\bigr)$, the lattice
$\mathfrak p^{(w)}$ is the set of $v$ with $\frac16v'''\equiv0\bmod p^\kappa$,
modulo $z^{w+2}$. The identity $([u,v])'''=uv''''-u''''v+2(u'v'''-u'''v')$
shows that this set is closed under the bracket. A commutator of length $k$
in which every entry has weight $1$ is zero for $k\ge2$, since
$[\ell_1,\ell_1]=0$. So a nonzero commutator of length $k\ge2$ has weight at
least $k+1$, and the class is at most $w-1$.

Write $v=\sum_{W\le w}c_W\ell_W$ with $c_W\in\Zp$. The derivation $v$
preserves $\Zp[z]$ and raises degrees, so $v^n(z)$ has coefficients in $\Zp$
and vanishes modulo $z^{w+2}$ for $n\ge w+1$. For $n\le w-1$, or $n=w<p$, the
factor $1/n!$ is a unit. Let $n=w=p$. A term of $v^p(z)$ in degree $p+1$
arises only from $(c_1z^2\partial_z)^p$, and $(z^2\partial_z)^kz=k!\,z^{k+1}$.
So $v^p(z)/p!\equiv c_1^pz^{p+1}\bmod z^{p+2}$. The coefficient of $z^{W+1}$
in $\exp(v)(z)$ is $c_W$ plus a polynomial with $\Zp$ coefficients in the
$c_j$, $j<W$. This triangular system is solved by polynomials with $\Zp$
coefficients.

The derivations $v$ act as nilpotent derivations of
$\Q_p[z]/(z^{w+2})$, and $\exp(v)$ is the algebra automorphism
$f\mapsto f\circ\exp(v)(z)$. So $\exp(u)\exp(v)=\exp(\mathrm{CH}(u,v))$ as
operators, and applied to $z$ this gives
$\exp(v)(z)\circ\exp(u)(z)=\exp(\mathrm{CH}(u,v))(z)$. The series
$\mathrm{CH}(u,v)$ is a sum of homogeneous components of degree at most
$w-1\le p-1$, and these have coefficients in $\Z_{(p)}$
\cite{Lazard1954}. As $\mathfrak p^{(w)}$ is a Lie ring,
$\mathrm{CH}(u,v)\in\mathfrak p^{(w)}$. For the last assertion, if
$y\in p^M\mathfrak p^{(w)}$ and $v\in\mathfrak p^{(w)}$, then
$\mathrm{CH}(v,y)-v-y$ and $\mathrm{CH}(\mathrm{CH}(-v,y),v)-y$ are
$\Z_{(p)}$-combinations of commutators containing $y$, hence lie in
$p^M\mathfrak p^{(w)}$.

(b) Let $X=\sum_Wx_Wp^{n_W}\ell_W$ with $x_W\in\Zp$. Call a basis element
\emph{shallow} if $n_W=0$. Then $pW>w$. A product of $n$ basis elements of
total weight $W'\le w$ therefore contains at most $p-1$ shallow factors, and its
coefficient has valuation at least $\max(0,n-p+1)$. For $n\ge p$ this is at
least $v_p(n!)$, since $v_p(n!)\le(n-1)/(p-1)$. So $\exp(X)$ is integral. If
$n_{W'}\ge1$, every factor of a product of weight $W'$ has weight at most $W'$,
hence exponent at least $n_{W'}$, and the valuation is at least
$nn_{W'}\ge n_{W'}+v_p(n!)$. So
\[
 b_{W'}(\exp X)=p^{n_{W'}}x_{W'}+p^{n_{W'}}\cdot(\text{a polynomial over }\Zp
 \text{ in the }x_W,\ W<W').
\]
This triangular system is solved uniquely for the
$x_W$. The second assertion is the case $n_W=a_W(v)$: for $pW\le w$ one has
$WD\le wD/p<v$, so $a_W(v)\ge1$.

(c) The coefficient of $z^{W+1}$ in $\exp(X)(z)=\sum_nX^n(z)/n!$,
$X=\sum_Wx_W\ell_W$, is $x_W$ plus the contributions of $n\ge2$, which
involve only $x_1,\dots,x_{W-1}$. For $W\le p$ the terms with $n<p$ have
$p$-integral coefficients, and the only term with $n=p$ is
$\ell_1^pz/p!=x_1^pz^{p+1}$. By induction on $W$ the $x_W$, $W\le p$, are
integral. For $W=p+1$ the terms with $n<p$ are integral, the term $n=p+1$ is
$x_1^{p+1}$, and the term $n=p$ is $x_1^{p-1}x_2/p!$ times
$\sum_{a+b=p-1}[z^{p+2}]\ell_1^a\ell_2\ell_1^bz$. Here $\ell_1^bz=b!\,z^{b+1}$,
$\ell_2z^{b+1}=(b+1)z^{b+3}$ and
$\ell_1^az^{b+3}=\frac{(p+1)!}{(b+2)!}z^{p+2}$. So the summand is
$(p+1)!/(b+2)$, and the term $n=p$ is
$x_1^{p-1}x_2(p+1)\sum_{m=2}^{p+1}\frac1m\equiv x_1^{p-1}x_2/p\bmod\Zp$, since
only $m=p$ is not integral. Hence
$b_{p+1}\equiv x_{p+1}+x_1^{p-1}x_2/p\bmod\Zp$, which
is~\eqref{fil:eq:firstden}.
\end{proof}

For $w\ge2$ let $I_w(v)=\log G_w(v)$, a subset of $\fu_w\otimes\Q_p$. For
$w\le p$ it is a Lie subring of $\mathfrak p^{(w)}$
(Theorem~\ref{fil:thm:column}), and for $v>wD/p$
it is a subset of $\Lambda_w(v)$ (Theorem~\ref{fil:thm:high}(b)). Write
$I_w(0^+)$ for the logarithm of the image of $\Gamma_K$. Put $g_W=\ell_W$ for
$W\ge p+1$, and let $\mathfrak l_W$ be $\mathfrak p^{(W)}$ for $W\le p$ and
$\fu_W$ for $W\ge p+1$.

\begin{definition}[jumps]\label{fil:def:jumps}
For $W\ge1$ and $a\ge0$ let $u_{W,a}$ be the largest $v$ such that
\[
 p^ag_W\in I_W(v)+p^{a+1}\mathfrak l_W ,
\]
that is, such that $G_W(v)$ contains a jet $h$ with
$\log h\equiv p^ag_W\bmod p^{a+1}\mathfrak l_W$. For $W\le p$ every $v>0$ is
allowed. For $W\ge p+1$ only $v>WD/p$ is allowed, and we write
$u_{W,a}\le WD/p$ if no such $v$ exists. If no $v$ is allowed, $g_W$ has
\emph{no jump at depth $a$}. Put $u^\circ_W=u_{W,0}$.
\end{definition}

For $W=1$ one has $u_{1,a}=Dp^a$ (Theorem~\ref{fil:thm:A.4}). For
$W\le p-1$ the condition can be read at any period $p^M$ with $M>a$, in the
Lie algebra of Section~\ref{fil:sec:lie}: $u_{W,a}$ is the largest $v$ with
$p^ag_W\in I(v)+\mathfrak p_{\kappa,\ge W+1}+p^{a+1}\mathfrak p_\kappa$, since
$\log$ is a polynomial over $\Z_{(p)}$ there and commutes with reduction. The
weight $W$ \emph{appears at depth $a$} if $g_W$ has a jump at depth $a$.

We also use the constants
\begin{equation}\label{fil:eq:Cw}
 A_w=\lceil\log_pw\rceil,\qquad
 C_w=wA_w+\sum_{i=2}^w\bigl(\varepsilon+v_p((i-2)!)\bigr) .
\end{equation}

\subsection{The Lie algebra below weight \texorpdfstring{$p$}{p}}\label{fil:sec:lie}
Let $\mathcal J=\Nott(\Zp)/\Nott_{(p)}$ be the group of jets
$z\mapsto z+\sum_{W=1}^{p-1}b_Wz^{W+1}$ modulo $z^{p+1}$ under composition.
Let $\cL=\bigoplus_{W=1}^{p-1}\Zp\ell_W$, with $[\ell_i,\ell_j]=(i-j)\ell_{i+j}$,
read as $0$ if $i+j\ge p$. The algebra $\cL$ is graded by the weight, and its
nilpotent class is $p-2$. The time-one flow $\exp(v)(z)=\sum_{n\le
p-1}v^n(z)/n!$ is a polynomial bijection $\cL\to\mathcal J$, since the
denominators are prime to $p$. It identifies $\mathcal J$ with the
Campbell--Hausdorff group $G(\cL)$, and $\AdW(g)$ is the pushforward $g_*$ of
vector fields. The $p^M$-th powers in $\mathcal J$ form $\exp(p^M\cL)$. So
$\mathcal J(\Z/p^M):=\mathcal J/\exp(p^M\cL)=G(\cL/p^M)$ has exponent $p^M$.
Put $\cL_{\ge W}=\bigoplus_{W'\ge W}\Zp\ell_{W'}$.

For $W\le p-1$ one has $e_W=\kappa$ for $2\le W\le p-2$,
$e_{p-1}=\max(0,\kappa-1)$ if $p\ge5$, and $e_2=\kappa$ if $p=3$. Put
\[
 \mathfrak p_\kappa=\bigoplus_{W=1}^{p-1}p^{e_W}\Zp\,\ell_W\subseteq\cL,\qquad
 g_W=p^{e_W}\ell_W,\qquad
 \mathfrak p_{\kappa,\ge W}=\bigoplus_{W'\ge W}\Zp g_{W'} .
\]
So $\mathfrak p_0=\cL$, and $\mathfrak p_\kappa=\mathfrak p^{(p-1)}$. When $\kappa$
is fixed we also write $\mathfrak p=\mathfrak p_\kappa$,
$\mathfrak p_{\ge W}=\mathfrak p_{\kappa,\ge W}$ and
$\mathfrak p_M=\mathfrak p/p^M\mathfrak p$. Its structure constants are
\begin{equation}\label{fil:eq:0.0}
 [g_i,g_j]=(i-j)\,p^{\,e_i+e_j-e_{i+j}}\,g_{i+j}\quad(i+j\le p-1),\qquad 0\quad(i+j\ge p),
\end{equation}
with $e_i+e_j-e_{i+j}\ge0$, because $e$ is nonincreasing on
$\{2,\dots,p-1\}$ and $e_1=0$. The \emph{shift} is
\[
 s_W=e_{W-1}-e_W\quad(3\le W\le p-1),\qquad s_2=0 .
\]
Then $s_W\in\{0,1\}$, and $s_W=1$ exactly when $\kappa\ge1$, $p\ge5$ and
$W=p-1$. In that case $[g_1,g_{p-2}]=(3-p)\,p\,g_{p-1}$, and in all other cases
$[g_1,g_{W-1}]=(2-W)g_W$ with $2-W$ a unit. For $M\ge1$ and $2\le V\le p$ put
\[
 \mathfrak q_{V,M}=\mathfrak p_\kappa\big/\bigl(\mathfrak p_{\kappa,\ge V}+p^M\mathfrak p_\kappa\bigr),
\]
a Lie algebra free over $\Z/p^M$ on $g_1,\dots,g_{V-1}$, of class less than $p$.

\begin{lemma}\label{fil:lem:0.1}
For a $p$-torsion-free ring $A=W(k)$, $k$ perfect, the image of $H_C(A)$ in the
jets modulo $z^{p+1}$ is $\exp(\mathfrak p_\kappa\otimes A)$. In particular the
image of $P_\kappa$ in $\mathcal J$ is $\exp\mathfrak p_\kappa$, with graded
pieces $p^{e_W}\Zp$.
\end{lemma}

\begin{proof}
For $W\le p-1$ the element $\exp(c\ell_W)$ is the jet of
$f=z(1-Wcz^W)^{-1/W}$. Here $f^W=m\circ z^W$ with $m$ a M\"obius map. By
the cocycle rule
\begin{gather*}
 6\Schw(f)=\frac{1-W^2}{2}\Bigl(z^{-2}-(f'/f)^2\Bigr)
 =(W^2-1)\Bigl(\frac{\delta}{z}+\frac12\delta^2\Bigr),\\
 \delta=\frac{Wcz^{W-1}}{1-Wcz^W}.
\end{gather*}
For $c\in p^{e_W}A$ this is $\equiv0\bmod p^{\kappa'}$. So $\exp(cg_W)$ lies
in the image of $H_C(A)$. The image of $H_C(A)$ is a group with graded pieces
$p^{e_W}A$ \cite[Lemma~3.2]{W2}. Hence it is the set of ordered products
$\prod_W\exp(c_Wg_W)$. This set is contained in the group
$\exp(\mathfrak p_\kappa\otimes A)$ by the Campbell--Hausdorff formula in
class less than $p$. The latter group has the same graded pieces, so the two
are equal.
\end{proof}

So $\mathcal J_\kappa(\Z/p^M):=G(\mathfrak p_\kappa/p^M\mathfrak p_\kappa)$ is a
quotient of $P_\kappa$ of class less than $p$ and exponent $p^M$. This is the
quotient that carries the filtration below weight $p$.

\emph{Label coordinates.} For a jet $h$ write
$1/h(z)-1/z=\sum_{k=0}^{p-2}c_k(h)z^k$. So $h$ acts on $R=1/z$ by
$R\mapsto R+\sum_kc_kR^{-k}$, and $c_k=-b_{k+1}+(\text{a polynomial in the }b_j,\
j\le k)$. In the coordinate $R$ one has $\ell_W=-R^{1-W}\partial_R$, the flow
$\exp(s\ell_1)$ is the translation $R\mapsto R-s$, and
$\exp(cg_W)\equiv R-c\,p^{e_W}R^{1-W}$ modulo terms of weight at least $W+1$.

\begin{lemma}[label coordinates]\label{fil:lem:0.2}
Let $\mathcal C$ be a $p$-torsion-free $\Zp$-algebra, and let the Lie subring
$\mathfrak a=\bigoplus_{W=1}^{p-1}p^{m_W}\Zp\ell_W\subseteq\cL$ have
$m_W$ nonincreasing on $\{2,\dots,p-1\}$.
\begin{enumerate}
\item[(a)] $\exp(\mathfrak a\otimes\mathcal C)=\{h:\ c_k(h)\in p^{m_{k+1}}\mathcal C,\
0\le k\le p-2\}$.
\item[(b)] If $\mathfrak a$ is an ideal of a Lie subring $\mathfrak b$ of the same
kind and $h_1,h_2\in\exp(\mathfrak b\otimes\mathcal C)$, then
$h_1\in\exp(\mathfrak a\otimes\mathcal C)\circ h_2$ if and only if
$c_k(h_1)-c_k(h_2)\in p^{m_{k+1}}\mathcal C$ for all $k$.
\end{enumerate}
\end{lemma}

Hence the group $G(\mathfrak q_{V,M}\otimes\mathcal C)$ is the group of jets
$h=R+\sum_{1\le j<V}p^{e_j}x_jR^{1-j}$ with $x_j\in\mathcal C/p^M$, composed by
the usual formulas, which are well defined on these classes. Truncation, which
drops the $x_j$ with $j\ge V'$, is the quotient map to
$G(\mathfrak q_{V',M}\otimes\mathcal C)$. We call the $x_j$ the \emph{scaled
coordinates}. The element $g_W$ is central modulo $\mathfrak p_{\kappa,\ge W+1}$.

\begin{proof}
Let $B_{\mathfrak a}$ be the right side of (a). For two jets $h_1$ and $h_2$,
$(h_1\circ h_2)(R)=h_2(R)+\sum_kc_k(h_1)h_2(R)^{-k}$, and
$h_2(R)^{-k}=R^{-k}(1+\sum_jc_j(h_2)R^{-j-1})^{-k}$, whose coefficient of
$R^{-m}$, $m\ge k$, is an integral polynomial $\pi_{k,m}$ in the $c_j(h_2)$,
with $\pi_{k,k}=1$. So
\begin{equation}\label{fil:eq:0.a}
 c_m(h_1\circ h_2)=c_m(h_2)+c_m(h_1)+\sum_{1\le k<m}c_k(h_1)\,\pi_{k,m} .
\end{equation}
As $m_{k+1}\ge m_{m+1}$ for $1\le k<m$, $B_{\mathfrak a}$ is closed under
composition. If $v=\sum_Wy_Wp^{m_W}\ell_W$ with $y_W\in\mathcal C$, then
$v=-\sum_Wy_Wp^{m_W}R^{1-W}\partial_R$, and the coefficient of $R^{-k}$ in
$v^n(R)$ is a $\Z$-linear combination of products
$\prod_{i\le n}y_{W_i}p^{m_{W_i}}$ with $\sum_iW_i=k+1$. For $n\ge2$ some
$W_i\ge2$, since $(y_1\partial_R)^2R=0$, and $2\le W_i\le k+1$ gives
$m_{W_i}\ge m_{k+1}$. For $n=1$ the coefficient is $-y_{k+1}p^{m_{k+1}}$. As
$n\le p-1$, $1/n!$ is a unit. So $\exp(v)\in B_{\mathfrak a}$. Conversely let
$h\in B_{\mathfrak a}$. Put $h_1=h\circ(R-c_0(h))$, so that $c_0(h_1)=0$, and
inductively $h_j=h_{j-1}\circ\exp(y_jp^{m_j}\ell_j)$ with
$y_j=c_{j-1}(h_{j-1})/p^{m_j}\in\mathcal C$. By~\eqref{fil:eq:0.a} the coordinates
$c_k$, $k<j-1$, do not change and $c_{j-1}(h_j)=0$. At the end $h_{p-1}=R$, so
$h$ is an ordered product of elements $\exp(yp^{m_j}\ell_j)$, hence lies in
$\exp(\mathfrak a\otimes\mathcal C)$ by the Campbell--Hausdorff formula in class
less than $p$.

(b) Write $h_1=n\circ h_2$. By~\eqref{fil:eq:0.a},
$c_m(h_1)-c_m(h_2)=c_m(n)+\sum_{1\le k<m}c_k(n)\pi_{k,m}(c(h_2))$. Induction on
$m$ shows that $c_m(n)\in p^{m_{m+1}}\mathcal C$ for all $m$ if and only if
$c_m(h_1)-c_m(h_2)\in p^{m_{m+1}}\mathcal C$ for all $m$. By (a) the first
condition means $n\in\exp(\mathfrak a\otimes\mathcal C)$.
\end{proof}

The consequences stated before the proof follow from (b) with
$\mathfrak a=\mathfrak p_{\kappa,\ge V}+p^M\mathfrak p_\kappa$ and
$\mathfrak b=\mathfrak p_\kappa$, for which $m_W=e_W+M$ for $W<V$ and $m_W=e_W$
for $W\ge V$.

\subsection{Level operators and the series \texorpdfstring{$\Theta_N$}{Theta\_N}}\label{fil:sec:level}
For $\tau\in\Zp^\times$, $K\ge1$ and $k\ge0$ define
$a(K,k)=a_\tau(K,k)\in\Zp$ by
\begin{equation}\label{fil:eq:0.5}
\begin{gathered}
 (\psi_\tau)_*\bigl(X^{K+1}\partial_X\bigr)
 =\sum_{k\ge0}a(K,k)\,Y^{K+k+1}\partial_Y,\\
 a(K,k)=[Y^{K+k+1}]\,(1+\tau Y)^{\theta}\bigl((1+\tau Y)^{1/\tau}-1\bigr)^{K+1}.
\end{gathered}
\end{equation}
So $a(K,0)=1$ and $a(K,1)=\frac12(1-K)(\tau-1)$. For a finite sequence
$\mathsf k=(\mathsf k_0,\mathsf k_1,\dots,\mathsf k_n)$ of integers with
$\mathsf k_0\ge1$ and $\mathsf k_j\ge0$ put $|\mathsf k|=\sum_j\mathsf k_j$,
$\valW(\mathsf k)=\sum_j\mathsf k_jp^{-j}$ and
\[
 c_{\mathsf k}=\xi_{\mathsf k_0}(\psi_\tau)\,a(\mathsf k_0,\mathsf k_1)\,
 a(\mathsf k_0+\mathsf k_1,\mathsf k_2)\cdots
 a(\mathsf k_0+\dots+\mathsf k_{n-1},\mathsf k_n)\in\Zp .
\]

Let $O_M=W_M(\Fpbar)((t))$ with $\sigma t=t^p$. In the situation (Z) below,
$t=[u_X]$ is the Teichm\"uller lift of the uniformizer $u_X$ of $K$ with
$u_X^d=X$. In the
situation (C) below, $M=1$ and $O_1=K$. Put $\partial=-t\,d/dt$. For
$g\in G(\cL\otimes O_M)$ let $\delta(g)=g^{-1}\partial g\in\cL\otimes O_M$ be
the logarithmic derivative. For a jet $g$ this is the vector field
$(\partial g/g')\partial_z$. For the datum $e'=G^{-1}$ and $N\ge1$ put
\begin{equation}\label{fil:eq:0.6}
\begin{gathered}
 \Theta_N=\AdW(f_N^{-1})\sum_{m=0}^{M-1}
 \AdW\bigl((\sigma^{m-1}e'\circ\cdots\circ e')^{-1}\bigr)\,p^m\sigma^m(\delta e'),\\
 f_N=\sigma^{-1}e'\circ\cdots\circ\sigma^{-N}e' .
\end{gathered}
\end{equation}
Equivalently
$\Theta_N=(\sigma^{-N}G)_*\cdots(\sigma^{-1}G)_*\sum_mG_*\cdots
(\sigma^{m-1}G)_*\,p^m\sigma^m\bigl(-(\partial G)\circ G^{-1}\bigr)$. This is
a series in $t^{-1/p^N}$ with coefficients
$\Theta_{N,\gamma}\in\cL\otimes W_M(\Fpbar)$. One has
$-(\partial G)\circ G^{-1}=-\sum_W\omega_W\ell_W$, with leading terms
$-\xi_W(\psi)L^W\,\partial L/L$ by~\eqref{fil:eq:0.2}.

\subsection{The two local situations}\label{fil:sec:situations}
\begin{itemize}
\item[(Z)] The place $y=0$. Here $K=\Fpbar((u))$ with $u^d=y$,
$O=\Fpbar[[y]]$, $D=D(\tau)$, and $x=L_0$ has pole exactly $D$ in $K$
\cite[Section~3.3]{W1}. The $f_j$ lie in $W(O)$, and $\psi(0)=\psi_\tau$.
\item[(C)] A critical place $y_0$ of multiplicity $\mu\le p-2$, for $\Phi$ such
that at every critical place $X(y_0)\ne0$ and $\mu\le p-2$
\cite[Section~5]{W1}. Here $K=F(\lambda)$, $O=\Fpbar[[\pi]]$,
$\pi=y-y_0$, $\tau=\mu+1$, $D=d\rho=d+ph_0$ with the constants of
\cite[Section~5.1]{W1}, and $x=y_0L_0/\pi=y_0\lambda/(y\pi)$ has pole
exactly $D$ in $K$.
\end{itemize}
In both cases $p\nmid D$. Valuations and jumps are measured in $K$-units.
Write $\Gamma_K=\Gal(\bar K/K)$.

In case (Z) put
\begin{equation}\label{fil:eq:AB}
 \cB=f_1L,\qquad \cA=\frac{f_2L^2}{p^\kappa}=\frac{L^2F_2(g_*)}{p^\kappa}\in O(K) .
\end{equation}
The second equality holds because $f_2=g_*^2\Schw(\Phit)(g_*)=F_2(g_*)$
\cite[Lemma~4.1]{W1}. The elements $\cB$ and $\cA$ reduce to the classes
$a=\bar f_1L_0$ and $w_0=L_0^2\bar Q(y)$ of \cite[Definition~2.3]{W2}. On jets
$h=x+h_2x^2+h_3x^3+\cdots$ the maps $\chi_1(h)=h_2$ and
\[
 \chi_2(h)=\frac{h_3-h_2^2}{p^\kappa}=\frac{\Schw(h)(0)}{p^\kappa}
\]
are additive modulo weight $3$, since the coefficient of $x^3$ in $g\circ h$ is
$g_3+h_3+2g_2h_2$, and they are the coordinates of $g_1,g_2$:
$\chi_1(\exp(ag_1+bg_2))=a$ and $\chi_2(\exp(ag_1+bg_2))=b$, as $e_2=\kappa$
for every odd $p$. The identity $\Schw(h)(0)=h_3-h_2^2$ is
\cite[(3.2)]{W2} at $K=2$. For the datum $e'=G^{-1}$ of
Section~\ref{fil:sec:datum}, $G=\psi_L$ gives $\chi_1(e')=-f_1L=-\cB$ and
$\chi_2(e')=-\Schw(G)(0)/p^\kappa=-L^2g_*^2\Schw(\Phit)(g_*)/p^\kappa=-\cA$,
for every odd $p$. Further $\cB\in P_D$, and the coefficient of $t^{-D}$ in
$\cB$ is $f_1(0)\,l=\frac{\tau-1}2l$, a unit.

The hypothesis on the image used below is:
\begin{itemize}
\item[(I$'$)] the classes $a$, $w_0$ and, if $\kappa\ge1$ and $p\ge5$,
$c_1=w_{p-3}$ of \cite[Definition~2.3]{W2} are $\Fp$-linearly independent in
$K/\wpAS K$.
\end{itemize}

\begin{lemma}\label{fil:lem:Iprime}
In case \textup{(Z)}, \textup{(I$'$)} holds if and only if the image of
$\Gamma_K$ in $\mathcal J$ is $\exp\mathfrak p_\kappa$. Criterion
\textup{(I)} implies \textup{(I$'$)}, and so do \textup{(H0)},
\textup{(H$^*$)} of \cite[Proposition~5.4]{W2} and every case
$\kappa=\varepsilon\ge1$. If $\kappa=\varepsilon\ge1$, then
$v_p(\xi_W(\psi_\tau))=e_W$ for $1\le W\le p-1$.
\end{lemma}

\begin{proof}
The image is a closed subgroup of the pro-$p$ group $\exp\mathfrak p_\kappa$
(Section~\ref{fil:sec:datum}), which is a quotient of $P_\kappa$
(Lemma~\ref{fil:lem:0.1}). So it is everything if and only if no nonzero
homomorphism $\exp\mathfrak p_\kappa\to\Fp$ vanishes on it. By
\cite[Proposition~3.7]{W2} the homomorphisms of $P_\kappa$ to $\Fp$ are
the combinations of $\chi_1$, $\chi_{n^3}$ (for $p\ge5$) and the
$\chi_{\mathsf n^m}=\lambda_{\mathsf n^m}\circ s$. On
$P_\kappa\cap\Nott_{(p)}$ the map $s$ takes all values in
$z^{p-2}\mathcal Q$ \cite[Section~3.5]{W2}. There $\lambda_{n^3}(f)=f_0$
and $\lambda_{\mathsf n}(f)=f_{p-3}$ vanish. A combination
$\sum_m\beta_m\lambda_{\mathsf n^m}$, whose top index $pm-3$ carries the
coefficient $\beta_m$, vanishes there only if $\beta_m=0$ for $m\ge2$. So the
homomorphisms of $\exp\mathfrak p_\kappa$ are spanned by $\chi_1$,
$\chi_{n^3}$, $\chi_{\mathsf n}$. Their classes are $a$, $w_0$ and
$c_1=w_{p-3}$ (\cite[Lemma~5.1]{W2} and
\cite[Theorem~5.2]{W2}). For $p=3$ they are $\chi_1,\chi_{\mathsf n}$
with $a$ and $c_1=w_0$. For $\kappa=0$ they are $\chi_1$ and $\chi_{n^3}$,
respectively $\chi_{\mathsf n}$, with $a$ and $w_0$. This proves the
equivalence. Criterion (I) contains (I$'$). By
\cite[Proposition~5.4]{W2}, (H0) and (H$^*$) imply (I), and (H$^*$)
contains every case $\kappa=\varepsilon\ge1$.

Let $\kappa=\varepsilon\ge1$. Then $\tau\equiv-1$, $v_p(\tau+1)=\kappa'$ and
$\theta-2=-(\tau+1)/\tau$. In
$\binom{\theta}{W+1}=\theta(\theta-1)\cdots(\theta-W)/(W+1)!$ the only
nonunit factor of the numerator is $\theta-2$, since
$\theta-i\equiv2-i$. The factorial $(W+1)!$ is a unit for $W\le p-2$ and has
valuation $1$ for $W=p-1$. For $p=3$ and $W=2$ this gives
$v_3\binom{\theta}{3}=\kappa'-1=\kappa$. In all cases
$v_p(\xi_W(\psi_\tau))=e_W$ by~\eqref{fil:eq:0.3}.
\end{proof}
\section{Chains and the first layer}\label{sec:chains}

This section treats the chain of Artin--Schreier steps defined by the
coordinates of the Lang trivialization, one weight and one digit at a time.
Each step is central, and its jump is read off from the differential of its
Artin--Schreier source. The leading term of that differential is the number
$\xi_K(\psi_\tau)$ of~\eqref{fil:eq:0.2}. This gives the jumps of all steps
below weight $p$ at every depth, and the first layer through weight $p+1$, at
$y=0$ and at critical places together. The weight $p+1$ lies beyond the range
of Abrashkin's theory.

Fix $k\ge1$. At depth $0$ put $K_j=K(H_{0,0},\dots,H_{j-1,0})$ for $j\le k$,
where $H_{i,0}$ is the zeroth Witt coordinate of $H_i$. In case (Z), at all
depths, order the pairs $(K',a)$ with $1\le K'\le k$ and $a\ge0$
lexicographically by $(a,K')$. Let $\tilde E_{(K',a)}$ be the field
generated over $K$ by the digits $H_{i-1,a'}$ with $(a',i)<(a,K')$. Each step
is Galois over $K$ and central of degree $1$ or $p$
(Section~\ref{fil:sec:chains}). The field $K_j$ is the fixed field of the
kernel of the action of $\Gamma_K$ on the jets through weight $j$ modulo
$p$, that is, of the reduction modulo $p$ of the jet representation
(Section~\ref{fil:sec:chains}). The \emph{jump} $j_{K',a}$ of a nontrivial
step $\tilde E(H_{K'-1,a})/\tilde E$ is the largest $v$ such that
$\Gal(\tilde E(H_{K'-1,a})/K)^v$ contains
$\Gal(\tilde E(H_{K'-1,a})/\tilde E)$. Put $j_K=j_{K,0}$.

\Needspace{8\baselineskip}

\begin{theorem}[chain jumps and the first layer]\label{fil:thm:B}
Let $(K',a)$ be a pair of one of the following two kinds: in case
\textup{(Z)}, $1\le K'\le p-1$ and $a\ge0$. In case \textup{(Z)} or
\textup{(C)}, $a=0$ and $K'\le p+1$, with $\bar\xi_j(\psi_\tau)\ne0$ for all
$j<K'$ when $K'\ge p$. Consider the step of the chain at $(K',a)$.
\begin{enumerate}
\item If the step is nontrivial, then $j_{K',a}\le K'Dp^a$.
\item If $\bar\xi_{K'}(\psi_\tau)\ne0$, that is
$\binom{1-1/\tau}{K'+1}\not\equiv0\bmod p$, the step is nontrivial and
$j_{K',a}=K'Dp^a$.
\item If $\bar\xi_{K'}(\psi_\tau)=0$, the step is trivial or $j_{K',a}<K'Dp^a$.
\end{enumerate}
This holds for every $\kappa$ under the hypotheses of \cite[Theorem~3.3]{W1}
alone. Hence, if $\bar\xi_j(\psi_\tau)\ne0$ for all $j\le k$ with $k\le p+1$,
then $\Gal(K_k/K)\cong\Nott(\Fp)/\Nott_{(k+1)}(\Fp)$, and its upper
ramification groups are the images of the $\Nott_{(\lceil v/D\rceil)}(\Fp)$.
\end{theorem}

\subsection{Differentials of a Lang trivialization}\label{fil:sec:1}

The first layer and the chain statements are proved by computing the
differential of each Artin--Schreier source. This subsection gives the
differential of the Lang trivialization and three facts on central steps.

Let $E$ be a separable algebraic extension of $K$, so that
$\Omega_E=E\,du$. For $a\ge0$ let $\partial_a:W(E)\to\Omega_E$,
$\partial_aT=\sum_{i\le a}T_i^{p^{a-i}-1}dT_i$, be the ghost differential of
\cite[Lemma~2.6 and Section~3.6]{W1}. It is additive and
satisfies $\partial_a(ST)=S_0^{p^a}\partial_aT+T_0^{p^a}\partial_aS$,
$\partial_a\circ\sigma=0$ and $\partial_a(pT)=0$. So $\partial_a$ is a
derivation of $W(E)$ into $\Omega_E$, regarded as a $W(E)$-module through
$T\mapsto T_0^{p^a}$, and it kills $\sigma W(E)$. Extend it coefficientwise
to formal series in $R^{-1}$.

\begin{lemma}\label{fil:lem:1.1}
Let $G\in\NhatW(W(E))$ and $\Lambda'=R+\sum_{k\ge0}H_kR^{-k}$ with
$H_k\in W(E)$ and $\sigma\Lambda'=\Lambda'\circ G$. Write
$\partial_aG\circ G^{-1}=-\sum_{j\ge1}\omega_jS^{1-j}$. Then
\begin{equation}\label{fil:eq:1.1}
\begin{gathered}
 \partial_a\Lambda'=-\Lambda'_S\cdot\bigl(\partial_aG\circ G^{-1}\bigr),\\
 \partial_aH_k=\omega_{k+1}-\sum_{i+j=k,\ i,j\ge1}i\,H_{i,0}^{\,p^a}\,\omega_j .
\end{gathered}
\end{equation}
For $G=R-\sum_jf_jL^jR^{1-j}$,
\begin{equation}\label{fil:eq:1.2}
 \omega_j=\bigl(\xi_j(\psi)_0\,L_0^{\,j-1}\bigr)^{p^a}\,\partial_aL
 +\sum_{i\le j}\bigl(c_{j,i}L^j\bigr)_0^{p^a}\,\partial_af_i,
\end{equation}
with $\xi_j$ as in~\eqref{fil:eq:0.2} and $c_{j,i}$ polynomials in the $f$'s.
\end{lemma}

\begin{proof}
Apply $\partial_a$ to $\sigma\Lambda'=\Lambda'\circ G$. The left side is
killed, and the chain rule for a derivation gives
$0=(\partial_a\Lambda')\circ G+(\Lambda'_R\circ G)\,\partial_aG$. Composing
with $G^{-1}$ gives the first identity. Here
$\Lambda'_S=1-\sum_{i\ge1}iH_iS^{-i-1}$, and the coefficient of $S^{-k}$ in
$(1-\sum_iiH_iS^{-i-1})(\sum_j\omega_jS^{1-j})$ is the right side
of~\eqref{fil:eq:1.1}, the product rule turning $H_i$ into $H_{i,0}^{p^a}$.
For~\eqref{fil:eq:1.2},
\[
 \partial_aG=-\sum_j\Bigl(\bigl(jf_jL^{j-1}\bigr)_0^{p^a}\partial_aL
 +\bigl(L^j\bigr)_0^{p^a}\partial_af_j\Bigr)R^{1-j}.
\]
With $w=L/R$ and $S=G(R)=L/\psi(w)$ one has
$\sum_jjf_jL^{j-1}R^{1-j}=-\partial_LG=(w\psi'(w)-\psi(w))/\psi(w)^2
=\sum_K\xi_K(L/S)^{K-1}$ by~\eqref{fil:eq:0.2}.
\end{proof}

\begin{lemma}[reduced pole]\label{fil:lem:1.2}
Let $E'=k((\pi))$ with $k$ perfect, and let $A\in E'$ have raw pole at most
$P$. Let $n_0$ be the largest pole order of a term of $A$ with exponent prime
to $p$, with $n_0=0$ if there is none. So $dA/d\pi$ has pole $n_0+1$ if
$n_0>0$ and is regular otherwise. Then the reduced pole $b(A)$ satisfies
$b(A)\le\max(n_0,P/p)$. If $n_0>P/p$, then $b(A)=n_0$.
\end{lemma}

\begin{proof}
Replacing each term $c\pi^{-pn}$ with $pn>n_0$ by $c^{1/p}\pi^{-n}$ changes
$A$ by an element of $\wp(E')$. It leaves an element of pole at most
$\max(n_0,P/p)$. The last assertion is \cite[Lemma~2.8]{W1}.
\end{proof}

\begin{lemma}[central steps]\label{fil:lem:1.3}
Let $E/K$ be a finite Galois totally ramified $p$-extension, $E'=E(z)$ with
$z^p-z=A\in E$, such that $E'/K$ is Galois and $Z=\Gal(E'/E)$ has order
$p$. Let $b$ be the break of $E'/E$, the reduced pole of $A$ in $E$. Then
the largest $v$ with $Z\subseteq\Gal(E'/K)^v$ is $\varphi_{E/K}(b)$. If
$w\ge u_{\max}(E/K)$, the largest upper jump of $E/K$, then
$\psi_{E/K}(w)=e_Ew-(\mathfrak d_{E/K}-e_E+1)$, where $\mathfrak d$ is the
different exponent. For all $w\ge0$,
$\psi_{E/K}(w)\ge e_Ew-(\mathfrak d_{E/K}-e_E+1)$. If a differential of $E$
has the form $\beta\,du$ with $v_K(\beta)=-(w+1)$, the valuation of $K$
extended to $E$, then its pole with respect to $d\pi_E$ is
$e_Ew-(\mathfrak d_{E/K}-e_E+1)+1$.
\end{lemma}

\begin{proof}
For the lower numbering of $G=\Gal(E'/K)$ one has $Z\cap G_i=Z_i$. So
$Z\subseteq G_i$ if and only if $i\le b$, and $Z\subseteq G^v$ if and only if
$\psi_{E'/K}(v)\le b$, that is,
$v\le\varphi_{E/K}(\varphi_{E'/E}(b))=\varphi_{E/K}(b)$. Next
$\psi_{E/K}(w)=\int_0^w(G^0:G^s)\,ds$, and
$\mathfrak d_{E/K}=e_E-1+\int_0^\infty(e_E-(G^0:G^s))\,ds$, the different
written as the integral of $|G_x|-1$ in upper numbering. This gives the
formula for $w\ge u_{\max}$. The function $\psi$ is convex with slopes at
most $e_E$, so it lies above its last affine piece. Finally
$v_E(du/d\pi_E)=\mathfrak d_{E/K}$.
\end{proof}

\begin{lemma}[chains of central steps]\label{fil:lem:1.4}
Let $Q$ be a finite $p$-group with an upper filtration compatible with
quotients. Let $1=Q_0\subset Q_1\subset\dots\subset Q_n=Q$ be normal
subgroups with $Q_i/Q_{i-1}$ central of order $p$ in $Q/Q_{i-1}$, and let
$j_i$ be the largest $v$ with $Q_i/Q_{i-1}\subseteq(Q/Q_{i-1})^v$.
\begin{enumerate}
\item[(a)] If $v>j_i$ then $Q^v\cap Q_i\subseteq Q_{i-1}$, and if $v\le j_i$
then $Q_i=(Q^v\cap Q_i)Q_{i-1}$. Hence $|Q^v|=p^{\#\{i:\ j_i\ge v\}}$, and
the upper jumps of $Q$ are the $j_i$.
\item[(b)] If $j_1>j_2>\dots>j_n$, then $Q^v=Q_i$ for $j_{i+1}<v\le j_i$,
with $j_{n+1}=-\infty$ and $j_0=\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $v>j_i$, then $(Q^v\cap Q_i)Q_{i-1}/Q_{i-1}\subseteq
(Q/Q_{i-1})^v\cap Q_i/Q_{i-1}=1$. If $v\le j_i$, then
$Q_i\subseteq Q^vQ_{i-1}$. An equality $g=hq$ with $h\in Q^v$,
$q\in Q_{i-1}$ and $g\in Q_i$ forces $h\in Q_i$. So
$|Q^v\cap Q_i|/|Q^v\cap Q_{i-1}|$ is $1$ or $p$ accordingly. (b) For $i'>i$
one has $j_{i'}<v$. So $Q^v=Q^v\cap Q_n\subseteq Q_{n-1}$, and inductively
$Q^v\subseteq Q_i$. Since $|Q^v|=p^i=|Q_i|$, equality holds.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The chains}\label{fil:sec:chains}

\subsubsection*{Depth zero}
Reduce $\gamma\Lambda=\eta_\gamma\circ\Lambda$ modulo $p$. Then
$\Lambda\bmod p$ solves the Lang equation of $G\bmod p\in\NhatW(K)$. In case
(C) this uses that $L\equiv[\lambda]/g_*\bmod p$ is fixed by $\Gamma_K$
(\cite[Section~5.12]{W1}). So $\gamma\mapsto\bar\eta_\gamma\in\NhatW(\Fp)$ is
a homomorphism of $\Gamma_K$, and $\gamma h_{k,0}=h_{k,0}+c_k(\bar\eta_\gamma)
+(\text{terms in the }c_j,\ j<k)$. The field $K_j$ is the fixed field of the
preimage of $\{\eta\equiv R\bmod R^{-j}\}$. So $K_j/K$ is Galois and
$K_j/K_{j-1}$ is central of degree $1$ or $p$. In zeroth coordinates
\eqref{fil:eq:0.1} reads
\begin{equation}\label{fil:eq:2.1}
 H_{k,0}^p-H_{k,0}=\Sigma_{k,0}=-\tilde f_{k+1}x^{k+1}
 +\sum_{1\le i<k}\tilde q_{k,i}H_{i,0}x^{k-i},\qquad \tilde f_j,\tilde q_{k,i}\in O .
\end{equation}
In case (Z), $\tilde f_j=f_{j,0}$. In case (C), $f_{j,0}L_0^j=\tilde f_jx^j$
with $\tilde f_j=(\pi/y_0)^jf_{j,0}$. Indeed $f_{j,0}$ is isobaric of weight
$j$ in the $\bar\gamma_i=y^{i-1}D^{(i)}\tilde\Phi/\tilde\Phi'$, which have
weight $i-1$. Further $(\pi/y_0)^{i-1}\bar\gamma_i\in O$ with value
$\binom{\mu+1}{i}/(\mu+1)$ at $\pi=0$, since $D^{(i)}\tilde\Phi$ has order
exactly $\mu+1-i$ with leading coefficient proportional to $\binom{\mu+1}{i}$
for $i\le\mu+1$, and order at least $0$ otherwise
(\cite[Section~5.4]{W1}). So \eqref{fil:eq:2.1} is the system of the
series $\tilde\psi(w)=\sum_i(\pi/y_0)^{i-1}\bar\gamma_iw^i\in O[[w]]$ with
scaling parameter $x$, and $\tilde\psi(0)=\psi_{\mu+1}$. In case (Z),
$\psi(0)=\psi_\tau$. In both cases $x\in K$ has pole exactly $D$ and
$p\nmid D$. So $dx=\beta\,du$ with $v_K(\beta)=-(D+1)$, and $dc$ is regular
for $c\in O$.

\subsubsection*{All depths, case (Z)}
Here $G\in\NhatW(W(K))$, $\Gamma_K\to\NhatW(\Zp)$, and
\[
 \gamma h_k=h_k+c_k(\eta_\gamma)+\sum_{j<k}c_j(\eta_\gamma)(\cdots).
\]
The subgroups
\[
\begin{aligned}
 \tilde S_{(K',a)}&=\{\eta:\ c_{i-1}\in p^{a+1}\Zp\ (i<K'),\
 c_{i-1}\in p^a\Zp\ (K'\le i\le k)\}\\
 &\supset\tilde S'_{(K',a)}=\tilde S_{(K'+1,a)},
\end{aligned}
\]
with $\tilde S_{(k+1,a)}=\tilde S_{(1,a+1)}$, are normal in $\NhatW(\Zp)$.
Indeed the coefficient $c_{K-1}$ of a product or of a conjugate is the sum of
the $c_{K-1}$ of the factors and of terms each containing a factor $c_{i-1}$,
$i<K$, of one of them, and the required depth is nonincreasing in the
weight. Their fixed fields are the $\tilde E_{(K',a)}$. The quotient
$\tilde S/\tilde S'$ is central in the quotient by $\tilde S'$ and has order
at most $p$. The same remark shows that the sets~\eqref{fil:eq:0.4} are normal
subgroups and do not depend on the choice of weighted-homogeneous
coordinates, $c_{K-1}$ or $b_K$.

\subsubsection*{Pole bounds}
Normalize by $v_K$. Say that a Witt vector has \emph{pole bound} $c$ if its
coordinate of index $a$ has pole at most $cp^a$ for every $a$. In case (Z),
$L$ has pole bound $D$ and $f_j,q_{k,i}\in W(O)$ have pole bound $0$. By
induction on $k$, $\Sigma_k$ has pole bound $(k+1)D$ and $H_k$ has pole bound
$(k+1)D/p$. Indeed, suppose $H_k$ has pole bound $c/p$ through the coordinate
$a-1$, where $c=(k+1)D$. The coordinate $a$ of
$(\sigma H_k-H_k)-(\sigma H_{k,<a}-H_{k,<a})$ is $H_{k,a}^p-H_{k,a}$, and
\begin{equation}\label{fil:eq:2.2}
 H_{k,a}^p-H_{k,a}=B_{k,a}:=\text{coordinate }a\text{ of }
 \Sigma_k-(\sigma H_{k,<a}-H_{k,<a})
\end{equation}
has pole at most $cp^a$. So $H_{k,a}$ has pole at most $cp^{a-1}$. One has
$B_{k,a}\in\tilde E_{(k+1,a)}$. The depth-zero statement, that $H_{k,0}$ has
pole at most $(k+1)D/p$ and $\Sigma_{k,0}$ has pole at most $(k+1)D$, holds in
case (C) as well, by~\eqref{fil:eq:2.1}.

\subsubsection*{The differential of the source}
The next lemma computes the differential of an Artin--Schreier source and
identifies its leading term.

\begin{lemma}\label{fil:lem:2.4}
In the situation of~\eqref{fil:eq:2.2} in case \textup{(Z)}, or at depth
$a=0$ in case \textup{(C)}, put $K'=k+1$. Then
\[
 dB_{k,a}=-\bar\xi_{K'}(\psi_\tau)^{p^a}\bigl(x^{K'-1}\bigr)^{p^a}\partial_aL
 +(\text{terms }\beta\,du\text{ with }v_K(\beta)>-(K'Dp^a+1)),
\]
and $\partial_aL=\beta_a\,du$ with $v_K(\beta_a)=-(Dp^a+1)$ exactly. At depth
$0$ in case \textup{(C)} read $\partial_0L=dx$. Hence $dB_{k,a}=\beta\,du$
with $v_K(\beta)=-(K'Dp^a+1)$ if $\bar\xi_{K'}\ne0$, and
$v_K(\beta)>-(K'Dp^a+1)$ if $\bar\xi_{K'}=0$.
\end{lemma}

\begin{proof}
By~\eqref{fil:eq:2.2}, $dB_{k,a}=d(H_{k,a}^p-H_{k,a})=-dH_{k,a}$, and
$dH_{k,a}=\partial_aH_k-\sum_{i<a}H_{k,i}^{p^{a-i}-1}dH_{k,i}$. By induction
on $a$, $dH_{k,i}$ has pole at most $K'Dp^i+1$. So the subtracted term of
index $i$ has pole at most
\[
 \frac{K'D}{p}(p^a-p^i)+K'Dp^i+1\le K'Dp^{a-1}\Bigl(2-\frac1p\Bigr)+1<K'Dp^a+1 .
\]
By Lemma~\ref{fil:lem:1.1},
$\partial_aH_k=\omega_{K'}-\sum_{i+j=k}iH_{i,0}^{p^a}\omega_j$.
In~\eqref{fil:eq:1.2},
$\partial_aL=U_0^{p^a}C^{p^a-1}dC+C^{p^a}\partial_aU$ has pole exactly
$Dp^a+1$ (\cite[Section~3.6]{W1}, using $p\nmid D$). The differentials
$\partial_af_i$ are regular, and $L_0^j$ has pole $jD$. So $\omega_j$ has pole
at most $jDp^a+1$, and
$\omega_{K'}\equiv(\xi_{K'}(\psi)_0)^{p^a}x^{(K'-1)p^a}\partial_aL$ modulo
terms of pole at most $K'Dp^a$. The function $\xi_{K'}(\psi)_0\in O$ has value
$\bar\xi_{K'}(\psi_\tau)$ at the closed point, and its nonconstant part lowers
the pole by at least $dp^a$. Finally $H_{i,0}^{p^a}\omega_j$, with $i+j=k$ and
$i\ge1$, has pole at most
$\bigl(\frac{i+1}p+K'-1-i\bigr)Dp^a+1<K'Dp^a+1$, because $j=K'-1-i$ and
$\frac{i+1}p<i+1$. In case (C) at depth $0$ the same computation applies
to~\eqref{fil:eq:2.1} with $\tilde\psi$ and $x$ in place of $\psi$ and $L$,
using Lemma~\ref{fil:lem:1.1} over $E$ itself with $\partial_0=d$ and $\sigma$
the $p$-th power map.
\end{proof}

\subsection{Proof of Theorem~\ref{fil:thm:B}}\label{fil:sec:B}

Let $(K',a)$ be a pair in case (Z), $\tilde E=\tilde E_{(K',a)}$,
$e=[\tilde E:K]$ and $B=B_{K'-1,a}\in\tilde E$. We argue by induction along
the chain. The induction hypothesis is part~(1) of Theorem~\ref{fil:thm:B} for all
earlier steps. By Lemma~\ref{fil:lem:1.4}(a) the upper jumps of $\tilde E/K$
are the jumps of the earlier nontrivial steps. So
\[
 u_{\max}(\tilde E/K)\le\max\bigl((K'-1)Dp^a,\ (p-1)Dp^{a-1}\bigr)\le K'Dp^a ,
\]
and $u_{\max}\le(K'-1)Dp^a$ if $K'\ge2$. Put $w_0=K'Dp^a$.

\emph{Raw pole against $\psi$.} The raw pole of $B$ in $\tilde E$ is at most
$e\,w_0$ (Section~\ref{fil:sec:chains}). If $K'\ge2$, then
$\psi_{\tilde E/K}(w_0)\ge e(w_0-u_{\max})\ge eDp^a>e\,w_0/p$, because $K'<p$.
If $K'=1$, then
$\psi(w_0)\ge\psi(u_{\max})+e\bigl(Dp^a-(p-1)Dp^{a-1}\bigr)>eDp^{a-1}=e\,w_0/p$.
For $\tilde E=K$ one has $\psi(w_0)=w_0$. So in all cases
\begin{equation}\label{fil:eq:3.1}
 \psi_{\tilde E/K}(w_0)>\tfrac1p\,(\text{raw pole of }B\text{ in }\tilde E).
\end{equation}

\emph{Differential.} By Lemma~\ref{fil:lem:2.4}, $dB=\beta\,du$ with
$v_K(\beta)=-(w_d+1)$, where $w_d\le w_0$, and $w_d=w_0$ if and only if
$\bar\xi_{K'}\ne0$. By Lemma~\ref{fil:lem:1.3} the pole of $dB/d\pi_{\tilde E}$
is $n_0+1$ with $n_0=e\,w_d-(\mathfrak d-e+1)\le\psi_{\tilde E/K}(w_d)$, with
equality when $w_d=w_0$, since $w_0\ge u_{\max}$.

\emph{Conclusion.} Let $b$ be the reduced pole of $B$. By
Lemma~\ref{fil:lem:1.2} and~\eqref{fil:eq:3.1},
\[
 b\le\max(n_0,\text{raw}/p)\le\psi(w_0).
\] By
Lemma~\ref{fil:lem:1.3}, $j_{K',a}=\varphi_{\tilde E/K}(b)\le w_0$. This is
part~(1). If $\bar\xi_{K'}\ne0$, then
$n_0=\psi(w_0)>\text{raw}/p$, so $b=\psi(w_0)$ by \cite[Lemma~2.8]{W1}. The
step is ramified of degree $p$, and $j_{K',a}=w_0$. This is part (2). If
$\bar\xi_{K'}=0$, then $n_0\le\psi(w_d)<\psi(w_0)$ and
$\text{raw}/p<\psi(w_0)$. So $b<\psi(w_0)$ and $j_{K',a}<w_0$. This is part
(3).

\emph{The group statement for $\kappa=0$.} Let $\kappa=0$ and
$k=M'-1\le p-1$. Then $\bar\xi_K\ne0$ for $K\le k$, and every step of the
chain has degree $p$ with jump $j_{K',a}=K'Dp^a$. So the image of $\Gamma_K$
in $\NhatW(\Zp)/(R^{-k})\cong\Nott(\Zp)/\Nott_{(M')}$ is everything: it is a
closed subgroup all of whose finite quotients
$\NhatW/\tilde S_{(1,A)}$ are full. Along the chain
$\tilde S_{(1,0)}\supset\tilde S_{(2,0)}\supset\dots\supset\tilde S_{(k,0)}
\supset\tilde S_{(1,1)}\supset\cdots$ the jumps increase strictly, since
$K'Dp^a<(K'+1)Dp^a$ and $kDp^a<Dp^{a+1}$. Fix $A$ and put
$Q=\NhatW(\Zp)/(R^{-k},\tilde S_{(1,A)})$. By Lemma~\ref{fil:lem:1.4}(b),
$Q^v$ is the image of $\tilde S_{(K'_0,a_0)}$, where $(K'_0,a_0)$ is the first
pair with $K'_0Dp^{a_0}\ge v$. This subgroup is
$\{c_{i-1}\in p^{a_0+1}\ (i<K'_0),\ c_{i-1}\in p^{a_0}\ (i\ge K'_0)\}$. And
$a_i(v)=\#\{a:\ iDp^a<v\}$ equals $a_0+1$ for $i<K'_0$ and $a_0$ for
$K'_0\le i\le k$. Passing to the limit over $A$, the groups being closed, and
to the coordinates $b_K$ (Section~\ref{fil:sec:chains}) gives
\eqref{fil:eq:0.4} for $\kappa=0$, under the hypotheses of
\cite[Theorem~3.3]{W1} alone. This proves Theorem~\ref{fil:thm:B} for the
pairs of the first kind, and the case $\kappa=0$ of
Theorem~\ref{fil:thm:A.4}(b). Section~\ref{fil:sec:A4}
gives a second proof, valid for every $\kappa$.

\emph{Pairs of the second kind.} For $K\le p-1$ this is the argument above at
$a=0$ with the chain $K_j$. It is valid in case (C) by
Section~\ref{fil:sec:chains} and Lemma~\ref{fil:lem:2.4}, with
$e=[K_{K-1}:K]$, $u_{\max}\le(K-1)D$ and $\psi(KD)\ge eD>eKD/p$. If
$\bar\xi_j\ne0$ for $j<K$, then $j_j=jD$, $e=p^{K-1}$ and
$\psi_{K_{K-1}/K}(KD)=D(1+p+\dots+p^{K-1})$. Then~\eqref{fil:eq:3.1} reads
$1+p+\dots+p^{K-1}>Kp^{K-2}$, which holds for $K\le p+1$. The rest of the
argument is unchanged. The group statement follows from
Lemma~\ref{fil:lem:1.4}(b), since the jumps $jD$, $j\le k$, are strictly
increasing and the image has order $p^k$.
\qed
\section{Every weight: the comparison}\label{sec:comparison}

This section proves parts (i), (ii) and (iv) of Theorem~\ref{fil:thm:findet}.
They hold at every weight and need no hypothesis on the image. The method is a
direct comparison. The residue field of the base is enlarged by an
indeterminate $T$, the uniformizer is perturbed to $u(1+Tu^r)$, and the Galois
action on the perturbed chart is read off from Herbrand's function. It lands
in the upper group at $r$ and fills it modulo the next upper group. The
residual action is the monodromy of a constant Frobenius equation, determined
by the constant factor of a twisted factorization of the datum.

\subsection{Hahn rings and the twisted factorization}\label{fil:sec:statements}

Fix $w\ge1$ and $m\ge1$, and put $H=wD$.
For a perfect field $\Omega'\supseteq\Fpbar$ let $\mathcal H(\Omega')$ be the
ring of formal sums $\sum_{q\in\Q}c_qt^q$ with $c_q\in W(\Omega')$ such that
for every $n$ the set $\{q:\ c_q\notin p^nW(\Omega')\}$ is well ordered, with
$\sigma(\sum c_qt^q)=\sum\sigma(c_q)t^{pq}$. Let $T$ be an indeterminate, let
$\Omega$ be an algebraic closure of $\Fpbar(T)$, and put
$\Omega_0=\Fpbar(T)^{\rm perf}$. For a rational slope $r>0$ let $P_r$ be the
result of the substitution $u\mapsto u(1+Tu^r)$ inside Teichm\"uller
brackets, that is, $t\mapsto t\,[1+Tu^r]$, in the coefficients of $P$. Its
coefficients lie in $\mathcal H(\Omega_0)$. Consider the twisted
factorization
\begin{equation}\label{fil:eq:A.i}
\begin{gathered}
 P_r=A_r\circ B_r^{\le0}\circ(\sigma A_r)^{-1},\\
 A_r-z\ \text{strictly positive in }t,\qquad
 B_r^{\le0}-z\ \text{nonpositive in }t,
\end{gathered}
\end{equation}
of jets through weight $w$ over $\mathcal H(\Omega_0)$. Here $\sigma$ acts on
$t$, on $T$ and on the coefficients. Let $B_r$ be the constant term of
$B_r^{\le0}$ in $t$, a jet over $W(\Omega_0)$.

Fix a place of $\Omega$ over $T=0$. At $T=0$ the factorization does not
depend on $r$ (Theorem~\ref{fil:thm:findet}(i)). Let $C_0=B_0\circ\sigma C_0$ be
one solution over $\WFp$, where $B_0=B_r|_{T=0}$. For a slope $r$ choose
$C_r=B_r\circ\sigma C_r$ over $W(\Omega)$ with digits regular at the place
and specializing to $C_0$. The \emph{residual image} at $r$ is
\[
 J_r=\{C_r^{-1}\circ\varsigma(C_r):\ \varsigma\in\Gal(\Omega/\Omega_0)\}\subseteq G_{w,m}.
\]
It is trivial if $B_r$ does not involve $T$. A change of $C_r$ conjugates
$J_r$, so $J_r$ is well defined up to conjugation.

Let $\mathcal R_m$ be the set of $r\in p^{1-wm}\Z\cap[1,Hp^{m-1}]$ such that
$B_r$ modulo $p^m$ involves $T$. It is finite.

\subsection{The comparison}\label{fil:sec:all}

\emph{Rings.} The ring $\mathcal H(\Omega')$ of Section~\ref{fil:sec:statements}
is $p$-adically complete and $p$-torsion free, and $\mathcal H(\Omega')/p$ is
the Hahn field $\Omega'((u^{\Q}))$, which is perfect. Hence
$\mathcal H(\Omega')=W(\Omega'((u^{\Q})))$, $\sigma$ is the Witt Frobenius and
$t^q=[u^q]$. The Hahn field carries the valuation $v$ with $v(u)=1$. For
$\Omega'$ algebraically closed it is algebraically closed, since its value
group is divisible and it is maximally complete
\cite{Kaplansky1942}. So it contains a separable closure of
$\Omega'((u))$, and we fix $K^{\rm sep}\subset\Fpbar((u^{\Q}))$.

\emph{Existence and uniqueness of~\eqref{fil:eq:A.i}.} In the top weight $j$,
the weight-$j$ coefficient of $A\circ B^{\le0}\circ(\sigma A)^{-1}$ is
$a_j+\beta_j-\sigma a_j$ plus a polynomial in the coefficients of lower
weight. So, given the lower weights, the weight-$j$ equation reads
$a_j-\sigma a_j+\beta_j=E_j$ with $E_j$ known. Its solutions with $a_j$
strictly positive and $\beta_j$ nonpositive are $\beta_j=\pi_{\le0}E_j$ and
$a_j=\sum_{i\ge0}\sigma^i\pi_+E_j$, where $\pi_{\le0}$ and $\pi_+$ are the
projections onto the nonpositive and the strictly positive exponents. The sum
converges, because $\sigma^i$ multiplies positive exponents by $p^i$ and at
each precision the support of $\pi_+E_j$ is well ordered with positive
minimum. It is the only solution, because a nonzero strictly positive $a$
with $a=\sigma a$ would have a lowest exponent $q=pq$. This works over $W$ of
every perfect ring containing $\Fpbar[T^{1/p^\infty}]$. By uniqueness the
factorization commutes with every coefficient ring homomorphism commuting
with $\sigma$.

\emph{Pole budget.} (i) At weight $j$ every coefficient of $P$, $P_r$,
$A_r^{\pm1}$, $(\sigma A_r)^{\pm1}$ and $B_r^{\le0}$ has exponents at least
$-jD$. For $P$ this is the pole bound $jD$ of its coefficient of weight $j$.
The perturbation only adds nonnegative exponents, $A_r$ is positive, and
weights and exponents add under composition and inversion. (ii) So a term of
weight $j$ and exponent larger than $(w-j)D$ never contributes to a
coefficient of exponent at most $0$ and weight at most $w$ of a product, and
forward Frobenius only raises positive exponents. Thus the constants $B_r$
through weight $w$ depend only on the terms of weight $j$ and exponent at
most $(w-j)D$ of $P_r$. (iii) Modulo $p^m$,
$[1+Tu^r]=(1+[T^{1/p^{m-1}}]t^{r/p^{m-1}})^{p^{m-1}}$, since two lifts of
$(1+Tu^r)^{1/p^{m-1}}$ congruent modulo $p$ have $p^{m-1}$-st powers congruent
modulo $p^m$. Hence for every $a\in\Z$
\begin{equation}\label{fil:eq:2.3a}
\begin{gathered}
 [1+Tu^r]^a-1\equiv\sum_{\mathsf k\ge1}\binom{p^{m-1}a}{\mathsf k}[T]^{\mathsf k/p^{m-1}}t^{\mathsf k r/p^{m-1}}\pmod{p^m},\\
 v_p\binom{p^{m-1}a}{\mathsf k}\ge m-1-v_p(\mathsf k).
\end{gathered}
\end{equation}
So $P_r-P$ has exponents at least $-jD+r/p^{m-1}$ at weight $j$. By induction
through the construction of~\eqref{fil:eq:A.i}, since every term of a
difference contains a factor from a difference, so do $A_r-A_0$ and
$B^{\le0}_r-B^{\le0}_0$. In particular $B_r\equiv B_0\bmod p^m$ through weight
$w$ if $r>Hp^{m-1}$. Every digit of $B_r$ is a polynomial in $T^{1/p^N}$ for
some $N$. The jet $B_0=B_r|_{T=0}$ does not depend on $r$, since
$P_r|_{T=0}=P$. This proves Theorem~\ref{fil:thm:findet}(i).

\begin{lemma}[comparison]\label{fil:lem:2.5A}
For every $m\ge1$ and rational $r>0$, one has $J_r\subseteq\Gamma^r_{\le w,m}$ and
\mbox{$\Gamma^r_{\le w,m}=J_r\,\Gamma^{r+}_{\le w,m}$}.
\end{lemma}

\begin{proof}
Fix $r$ and $m$. Let $\mathfrak q$ be the chosen place of $\Omega$ over $T=0$,
with valuation ring $\mathcal O_{\mathfrak q}$ and residue field $\Fpbar$. An
element is \emph{regular} if its coefficients lie in
$W(\mathcal O_{\mathfrak q})$. Specialization, the coefficientwise reduction at
$\mathfrak q$, is a ring homomorphism on regular elements of $\mathcal H(\Omega)$
commuting with $\sigma$, and it does not decrease $v$.

\emph{Step 1: a perturbed chart.} The equation $C=B_r\circ\sigma C$ for
constant jets is, weight by weight and digit by digit, a triangular system of
equations $x^p-x=c$ with $c$ a polynomial in $T^{1/p^N}$ and earlier digits.
The roots of $x^p-x=c$, $c\in\mathcal O_{\mathfrak q}$, lie in
$\mathcal O_{\mathfrak q}$ and reduce bijectively onto those of the reduced
equation. So $C=C_r$ exists, regular and specializing to $C_0$. Put
$R=C^{-1}\circ B_r^{\le0}\circ\sigma C$. Its constant term is
$C^{-1}\circ B_r\circ\sigma C=z$, so $R-z$ has only strictly negative
exponents. Write $r=r'/N'$. At precision $p^m$ all exponents lie in the
discrete group $\frac1{N'p^{m-1}}\Z$ by~\eqref{fil:eq:2.3a}, so positive
exponents exceed $H$ after boundedly many Frobenius shifts, and the
factorization modulo $p^m$ through weight $w$ is a finite computation. The
exponents of $R-z$ lie in the finite set
$\mathcal E=[-H,0)\cap\frac1{N'p^{m-1}}\Z$. Put
$W_N=\sigma^{-1}(R^{-1})\circ\cdots\circ\sigma^{-N}(R^{-1})$. The set
$S=\bigcup_{i\ge1}p^{-i}\mathcal E$ is well ordered, since only finitely many
of its elements lie below any $-\epsilon<0$, and each element of $S$ is
$e/p^i$ for finitely many pairs $(e,i)$. By Neumann's lemma
\cite{Neumann1949} the sums of at most $w$ elements of $S$ form a well
ordered set in which every element has finitely many representations. A
coefficient of weight at most $w$ and exponent $q$ of $W_{N+1}-W_N$ is a sum
of products of at most $w$ coefficients, one of them from
$\sigma^{-N-1}(R^{-1})-z$. So it vanishes for $N$ large. Hence
$W=\lim W_N$ exists coefficientwise, is regular, and $W=R\circ\sigma W$. The
jet $Z'=A_r\circ C\circ W$ satisfies
\[
 P_r\circ\sigma Z'=A_r\circ B^{\le0}_r\circ\sigma C\circ\sigma W=A_r\circ C\circ R\circ\sigma W=Z'.
\]
Specialization gives $Z:=A_0\circ C_0\circ W_0$ with $Z=P\circ\sigma Z$, the
same for all $r$. We use this $Z$ as the chart. Any other chart is
$Z\circ h$ with $h$ constant, which conjugates all images by $h$.

\emph{Step 2: the isomorphism.} Put $u'=u(1+Tu^r)$,
$K'=\Omega_0((u'))\subset\Omega((u^{\Q}))$ and $K_{\Omega_0}=\Omega_0((u))$. The
substitution $u\mapsto u'$ is an isomorphism of valued fields
$\iota_0:K_{\Omega_0}\to K'$ with $\iota_0([u])=[u']=t[1+Tu^r]$. It carries the
chart equation $Z=P\circ\sigma Z$ over $W(K)$ to $Z=P_r\circ\sigma Z$ over
$W(K')$. The chart equations are triangular Artin--Schreier equations in the
digits, so the digits of $Z$, resp.\ $Z'$, are separable algebraic over $K$,
resp.\ $K'$. Let $L=K(\text{digits of }Z)$, $G=\Gal(L/K)$, and
$\rho:G\to G_{w,m}$ with $g(Z)=Z\circ\rho(g)$, so $\rho(G)=\Gamma_{\le w,m}$. Let
$L'=K'(\text{digits of }Z')$ and $G'=\Gal(L'/K')$. Let $\mathcal A$ be the
finite \'etale $K$-algebra presented by the chart equations in variables $X$
(the digits), and $\epsilon$ the primitive idempotent with $\epsilon(Z)=1$, so
that $X\mapsto Z$ gives $\epsilon\mathcal A\cong L$. The element
$\iota_0(\epsilon)(Z')\in\{0,1\}$ is regular and specializes to
$\epsilon(Z)=1$, so it equals $1$. Since $L\otimes_KK_{\Omega_0}$ is a field,
an Eisenstein polynomial over $K$ staying Eisenstein over $K_{\Omega_0}$, the
assignment $X\mapsto Z'$ defines an isomorphism
$\iota:L_{\Omega_0}:=L\otimes_KK_{\Omega_0}\to L'$ extending $\iota_0$, with
$\iota(Z)=Z'$. It preserves $v$, by uniqueness of the extension of
valuations, and $g\mapsto g'=\iota g\iota^{-1}$ is an isomorphism $G\to G'$
with $g'(Z')=Z'\circ\rho(g)$.

\emph{Step 3: the closest root.} Let $s_0$ be a uniformizer of $L=\Fpbar((s_0))$,
$e=[L:K]$, $u=f(s_0)$ with $f\in\Fpbar[[S]]$, and $s'=\iota(s_0)$, so
$f(s')=u'$. Writing $s_0$ as a polynomial in the digits of $Z$ with
coefficients in $K$ and applying $\iota$ shows that $s'$ is regular and
specializes to $s_0$. By Weierstrass preparation $f(S)-u=F(S)\varepsilon(S)$
with $F=\prod_{g\in G}(S-gs_0)$ and $\varepsilon\in O_K[[S]]^\times$,
$\varepsilon\equiv\varepsilon_0\in\Fpbar^\times$ modulo $(u,S)$. Evaluating at
$s'$,
\begin{equation}\label{fil:eq:2.3b}
 \varepsilon(s')\prod_{g\in G}(s'-gs_0)=u'-u=Tu^{1+r}.
\end{equation}
Let $b=v(s'-s_0)$, finite since $T\ne0$. If $v(s'-gs_0)>b$ for some $g$, then
$v(s_0-gs_0)=b$. But $s_0-gs_0$ is the specialization of $s'-gs_0$, since
$gs_0$ has coefficients in $\Fpbar$, so $v(s_0-gs_0)\ge v(s'-gs_0)>b$, a
contradiction. So $b=\max_gv(s'-gs_0)$, and $v(s'-gs_0)=\min(b,v(s_0-gs_0))$
for every $g$. Taking valuations in~\eqref{fil:eq:2.3b} gives
$\sum_g\min(b,v(gs_0-s_0))=1+r$. With $i_G(g)=e\,v(gs_0-s_0)$ this reads
$\frac1e\sum_g\min(i_G(g),eb)-1=r$. The left side is $\varphi_{L/K}(eb-1)$
\cite[Ch.~IV, \S3]{Serre1979}. So $eb=1+\psi_{L/K}(r)>1$, and
\[
 G^r=G_{\psi(r)}=\{g:\ v(gs_0-s_0)\ge b\},\qquad G^{r+}=\{g:\ v(gs_0-s_0)>b\}.
\]

\emph{Step 4: the residual equation.} For $x\in L_{\Omega_0}=\Omega_0((s_0))$,
$v(\iota(x)-x)\ge v(x)+b-\frac1e>v(x)$. Indeed expand $x=\sum c_is_0^i$ and use
$s'/s_0=1+O(u^{b-1/e})$. Likewise $v(g(x)-x)>v(x)$ for $g\in G^r$. So the
coefficient of $u^b$ is preserved by $\iota$ and by $G^r$ on elements of
valuation at least $b$. Let $\theta(g)=[u^b](gs_0-s_0)$ for $g\in G^r$. From
$(gh)s_0-s_0=g(hs_0-s_0)+(gs_0-s_0)$, $\theta:G^r\to\Fpbar$ is a homomorphism
with kernel $G^{r+}$. Let $V=\theta(G^r)$, an $\Fp$-subspace with
$|V|=[G^r:G^{r+}]$. Put $Y=[u^b](s'-s_0)\in\Omega$. Compare the coefficients of
$u^{1+r}$ in~\eqref{fil:eq:2.3b}. For $g\in G^r$ the factor $s'-gs_0$ has
leading term $(Y-\theta(g))u^b$. For $g\notin G^r$ its leading term is that of
$s_0-gs_0$, with coefficient $\lambda_g\in\Fpbar^\times$. Hence
\[
 T=c_0\prod_{a\in V}(Y-a)^{|G^{r+}|},\qquad c_0=\varepsilon_0\prod_{g\notin G^r}\lambda_g\in\Fpbar^\times .
\]
The polynomial $\mathsf P(Y)=\prod_{a\in V}(Y-a)$ is additive and separable,
and $\mathsf P(Y)=\tau_1:=(T/c_0)^{1/|G^{r+}|}\in\Omega_0$. The polynomial
$\mathsf P(Y)-\tau_1$ is irreducible over $\Fpbar(\tau_1)$, being of degree one
in $\tau_1$, and separable. So it is irreducible over the purely inseparable
extension $\Omega_0=\Fpbar(\tau_1)^{\rm perf}$, and $\Gal(\Omega/\Omega_0)$
permutes its roots $Y+V$ transitively.

\emph{Step 5: residual automorphisms.} Let $\varsigma\in\Gal(\Omega/\Omega_0)$
act on the coefficients of $\mathcal H(\Omega)$. It commutes with $\sigma$,
preserves $v$, fixes $\mathcal H(\Fpbar)$, hence $L$ and $s_0$, and fixes $K'$.
So it maps the Galois extension $L'$ of $K'$ onto itself, and
$\varsigma|_{L'}=g'_\varsigma\in G'$. From $C=B_r\circ\sigma C$ and
$\varsigma(B_r)=B_r$, the jet $h_\varsigma:=C^{-1}\circ\varsigma(C)$ is constant
with $\sigma h_\varsigma=h_\varsigma$, that is, $h_\varsigma\in G_{w,m}$, and
$\varsigma\mapsto h_\varsigma$ is a homomorphism with image $J_r$. Then
$\varsigma(R)=h_\varsigma^{-1}\circ R\circ h_\varsigma$,
$\varsigma(W)=h_\varsigma^{-1}\circ W\circ h_\varsigma$ and
$\varsigma(Z')=Z'\circ h_\varsigma$. Also
$\varsigma(Z')=g'_\varsigma(Z')=Z'\circ\rho(g_\varsigma)$. So
$h_\varsigma=\rho(g_\varsigma)$ and $J_r=\rho(\{g_\varsigma\})$. Now
$v(g'_\varsigma s'-s_0)=v(\varsigma(s'-s_0))=b$, so
$v(g_\varsigma s_0-s_0)=v(g'_\varsigma s'-s')\ge b$, that is, $g_\varsigma\in G^r$.
By Step 4, $\varsigma(Y)=[u^b](g'_\varsigma s'-s')+Y=\theta(g_\varsigma)+Y$. As
$\varsigma(Y)$ runs through $Y+V$, $\theta(g_\varsigma)$ runs through $V$. Hence
$J_r\subseteq\rho(G^r)=\Gamma^r_{\le w,m}$ and
$J_r\Gamma^{r+}_{\le w,m}=\Gamma^r_{\le w,m}$.
\end{proof}

\begin{corollary}\label{fil:cor:2.5B}
Every upper jump of $\Gamma_{\le w,m}$ lies in $\mathcal R_m$, and for $v>0$
the group $\Gamma^v_{\le w,m}$ is generated by the $J_r$ with
$r\in\mathcal R_m$ and $r\ge v$. Further $G_w(v)\subseteq K_w(j)$ for
$v>Hp^{j-1}$.
\end{corollary}

\begin{proof}
If $B_r$ does not involve $T$, then $C_r=C_0$ and $J_r=1$, so $r$ is not a
jump. By~(iii) of the pole budget this holds for $r>Hp^{m-1}$. Upper jumps of a
Galois $p$-extension of degree dividing $p^{wm}$ are values
$\varphi(x)=\sum_{i=1}^x|G_i|/|G|$ at integers $x$ with $G_x\ne1$. So they lie
in $p^{1-wm}\Z$, and they are at least $1$ since $G_0=G_1$. There are
finitely many jumps. At the largest jump $r_n$, $\Gamma^{r_n+}_{\le w,m}=1$, so
$\Gamma^{r_n}_{\le w,m}=J_{r_n}$, and descending induction over the jumps with
Lemma~\ref{fil:lem:2.5A} shows that $\Gamma^v_{\le w,m}$ is generated by the
$J_r$ with $r\ge v$ a jump. A jump $r$ has $J_r\ne1$, so $B_r$ involves $T$
and $r\in\mathcal R_m$. Every $J_r$ with $r\ge v$ lies in $\Gamma^v_{\le w,m}$. Finally, for $r>Hp^{j-1}$, $B_r\equiv B_0\bmod p^j$, so
$\Gamma^r_{\le w,j}=\Gamma^{r+}_{\le w,j}$ for all such $r$, and
$\Gamma^v_{\le w,j}=1$ for $v>Hp^{j-1}$. That is, $G_w(v)\subseteq K_w(j)$.
\end{proof}

\begin{lemma}[uniform depth bound]\label{fil:lem:2.5C}
For $j\ge1$ and $Hp^{j-1}<v\le Hp^j$, $K_w(j+C_w)\subseteq G_w(v)\subseteq K_w(j)$.
\end{lemma}

\begin{proof}
The right inclusion is Corollary~\ref{fil:cor:2.5B}. For the left one we use
three facts.

(1) \emph{Powers.} If $h\in K_w(j)$, $j\ge1$, and $\lambda\in\Zp$, then
$h^\lambda\in K_w(j+v_p(\lambda))$. Indeed the substitution operator
$F\mapsto F\circ h$ on $\Zp[z]/(z^{w+2})$ is $1+N$ with
$N(F)=\sum_{k\ge1}(h-z)^kD^{(k)}F\equiv0\bmod p^j$. So $h^\lambda$ acts by
$\sum_k\binom\lambda kN^k$, and
$v_p\binom\lambda k+jk\ge v_p(\lambda)-v_p(k)+jk\ge v_p(\lambda)+j$ for $k\ge1$.

(2) \emph{Commutators.} If $g=z+cz^{s+1}+O(z^{s+2})$ and $h=z+uz^2+O(z^3)$,
then $[g,h]=z\pm(s-1)cu\,z^{s+2}+O(z^{s+3})$. Indeed the operators of $g$ and
$h$ are $1+X$ and $1+Y$ with $X\equiv cz^{s+1}\partial_z$ and
$Y\equiv uz^2\partial_z$ modulo operators raising the degree by at least $s+1$,
resp.\ $2$. Every term of the group commutator of $1+X$ and $1+Y$ contains $X$
and $Y$, the term of degree one in each is $\pm[X,Y]$, and
$[z^{s+1}\partial_z,z^2\partial_z]=(1-s)z^{s+2}\partial_z$.

(3) \emph{The abelian quotient.} On the $2$-jet quotient, which is abelian,
use the logarithmic coordinates $x_1,x_2$ on $\ell_1,\ell_2$, so that
$b_1=x_1$ and $b_2=x_2+x_1^2$. The special datum of
Lemma~\ref{fil:lem:4.4} projects to
$\sum_at^{-a}(D^{(1)}_a\ell_1+D^{(2)}_a\ell_2)$ with
$D^{(2)}_{2D}=-\frac12\xi_2(\psi_\tau)l^2$, of valuation $\varepsilon$,
$D^{(1)}_D=-\frac{\tau-1}2l$, a unit, and $D^{(1)}_{2D}=0$. Indeed the
$\ell_2$-coordinate of $\log\psi_L$ is $(\gamma_3-\gamma_2^2)L^2$, whose
coefficient of $t^{-2D}$ is $(\gamma_3(0)-\gamma_2(0)^2)l^2=\frac12\xi_2(\psi_\tau)l^2$.
The $\ell_1$-coordinate is $\gamma_2L$, with pole $D$. The reductions of
Lemma~\ref{fil:lem:4.4} do not change the coefficients at the prime-to-$p$
exponents $D$ and $2D$ in weights $1$ and $2$: on $2$-jets the group is
abelian, so the weight-one gauge does not touch weight $2$, and a gauge $b$
has integral exponents, so $\sigma(b)$ has no exponent $D$ or $2D$ coming from
$b$, which would need the exponent $D/p$ or $2D/p$. By
Theorem~\ref{fil:thm:4.1} for the abelian algebra $(\Z/p^M)^2$, a character
$\lambda_1x_1+\lambda_2x_2$ modulo $p^M$ kills the image of $G_w(v)$ if and
only if $\lambda\bigl(p^n\sigma^i(aD_a)\bigr)\equiv0$ for all $i$ and all
$ap^n\ge v$ with $p\nmid a$. Since $v\le wDp^j\le Dp^{j+A_w}$, the exponents
$Dp^{j+A_w}$ and $2Dp^{j+A_w}$ are at least $v$. So such a character has
$v_p(\lambda_2)\ge M-j-A_w-\varepsilon$, and if $\lambda_2=0$ also
$v_p(\lambda_1)\ge M-j-A_w$. By duality of finite abelian groups the image of
$G_w(v)$ modulo $p^M$ contains $(0,p^{j+A_w+\varepsilon})$, and its
$x_1$-projection contains $p^{j+A_w}$. By compactness, letting $M\to\infty$,
there are $g_1,g_2\in G_w(v)$ with $b_1(g_1)=p^{j+A_w}$, $b_1(g_2)=0$ and
$b_2(g_2)=p^{j+A_w+\varepsilon}$.

The full image contains an element $h$ with $b_1(h)$ a unit, since the
weight-one character has a unit coefficient at the exponent $D$, prime to $p$.
The group $G_w(v)$ is normal in the full image. Put $g_{s+1}=[g_s,h]$ for
$2\le s<w$. By (2), $g_s\in G_w(v)$ has $b_i(g_s)=0$ for $i<s$ and
$v_p(b_s(g_s))=\alpha_s:=j+A_w+A^*_s$, where $A^*_1=0$ and
$A^*_s=\varepsilon+v_p((s-2)!)$ for $s\ge2$. Let $x\in K_w(j+C_w)$ and
$c_s=C_w-\sum_{s'\le s}(A_w+A^*_{s'})$, so $c_0=C_w$, $c_w=0$ and
$c_{s-1}-c_s=A_w+A^*_s$. Inductively let $x_{s-1}\in K_w(j+c_{s-1})$ have
$b_i=0$ for $i<s$, starting with $x_0=x$. Then
$\lambda=b_s(x_{s-1})/b_s(g_s)\in p^{j+c_{s-1}-\alpha_s}\Zp$. The element
$g_s^\lambda\in G_w(v)$ has $b_i=0$ for $i<s$ and $b_s=b_s(x_{s-1})$, since on
jets starting in weight $s$ the coordinate $b_s$ is additive. Also
$g_s^\lambda\in K_w(j+v_p(\lambda))\subseteq K_w(j+c_s)$ by (1), as
$j+c_{s-1}-\alpha_s=c_s$. So $x_s=x_{s-1}\circ(g_s^\lambda)^{-1}\in K_w(j+c_s)$
has $b_i=0$ for $i\le s$. Finally $x_w=z$, so $x\in G_w(v)$.
\end{proof}

\subsection{The unit root determines the datum}\label{fil:sec:unitroot}

The datum $P$ is computed from one Laurent element, the unit root
$U=[\lambda]A$ of \cite[Section~3.3]{W1}, so that $L=U/g_*$. In the Cohen ring,
$U=t^{-(D-d)}U^\circ$ with $U^\circ$ a unit of $\WFp[[s]]$, $s=t^d=[X]$. Indeed
$U=c_1\sigma U$ with $c_1=\Phi'(\sigma g_*)\in s^{p(\tau-1)}W(\Fq)[[s^p]]^\times$,
and $(p-1)(D-d)=dp(\tau-1)$, so
$U^\circ=(c_1s^{-p(\tau-1)})\,\sigma(U^\circ)$, and $U^\circ$ is a convergent
product of Frobenius translates of a unit series in $s$, times a constant.
Let $\theta_t=t\,d/dt$.

\begin{proposition}\label{fil:prop:unitroot}
Put $\rho=\sum_{i\ge0}p^i\sigma^i(dt^d/U)$ and $R_1=\sigma^{-1}(U)/U$. Then
\[
 L^{j-1}\gamma_j=\frac{U^{j-1}}{j!\,R_1}\bigl((U\rho)^{-1}\theta_t\bigr)^{j-1}R_1\qquad(2\le j\le n),
\]
the right side being divisible by $j!$ before the division. Let $n=\max S$
and $l=\lfloor\log_pn\rfloor$. The rectangle
\[
 \mathcal U=\bigl([s^i]\,U^\circ\bmod p^{1+2l}\bigr)_{0\le i\le pn}
\]
determines $\Phi$, and hence $P$ and everything in parts (i)--(iii) of
Theorem~\ref{fil:thm:findet}.
\end{proposition}

\begin{proof}
From $U=c_1\sigma U$, $\sigma^{-1}U=\sigma^{-1}(c_1)U$, so
$R_1=\sigma^{-1}(c_1)=\Phit'(g_*)$. Differentiating
$g_*=[X]+\Phi(\sigma g_*)$, with $[X]=t^d$ and $\theta_t\sigma=p\sigma\theta_t$,
gives $\theta_tg_*=dt^d+c_1p\sigma(\theta_tg_*)$. Divided by $U=c_1\sigma U$
this reads $\theta_tg_*/U=dt^d/U+p\sigma(\theta_tg_*/U)$, whose only solution in
the $p$-adically complete ring is $\rho$. So $U\rho=\theta_tg_*$, and
$(U\rho)^{-1}\theta_t$ is the derivative with respect to $g_*$. Hence
$\bigl((U\rho)^{-1}\theta_t\bigr)^{j-1}R_1=\Phit^{(j)}(g_*)=j!\,D^{(j)}\Phit(g_*)$,
and
$\frac{U^{j-1}}{j!R_1}\cdot j!D^{(j)}\Phit(g_*)=U^{j-1}D^{(j)}\Phit(g_*)/\Phit'(g_*)
=(U/g_*)^{j-1}\gamma_j$ by~\eqref{fil:eq:psi}.

For the rectangle, note first that the unit solutions of $U=c_1\sigma U$ form
one $\Zp^\times$-orbit, and $R_1$ and $U\rho$ do not change when $U$ is
multiplied by an element of $\Zp^\times$. Since $(D-d)(1-\frac1p)=d(\tau-1)$,
$R_1=s^{\tau-1}\sigma^{-1}(U^\circ)/U^\circ$, which needs the coefficients of
$U^\circ$ through degree $p(n-1)$ to be known through degree $n-1$ in $s$. The
term $i$ of $U\rho=t^{d-D}U^\circ\sum_ip^i\sigma^i(dt^D/U^\circ)$ has
$s$-degree at least $1+(1+p+\dots+p^{i-1})(p\tau-1)\ge i$, and $\theta_tg_*=U\rho$ through degree $n$ needs $U^\circ$ through
degree $n$. Since $\theta_ts^i=di\,s^i$ and $g_*$ has no constant term, $g_*$ is
obtained from $\theta_tg_*$ by dividing the coefficient of $s^i$ by $di$, which
costs at most $l$ digits for $i\le n$. Revert $g_*=s+\cdots$ to express $s$ as a
series in $g_*$, and substitute in $R_1$. This gives $\Phit'$ through degree
$n-1$, and dividing its coefficient of degree $j-1$ by $j$ costs at most $l$
further digits. So $\mathcal U$ gives the coefficients of $\Phit$ modulo $p$.
They are Teichm\"uller lifts, so they are determined by their residues, and
$\Phi=\Phit^{\sigma}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:findet}\textup{(i)}, \textup{(ii)}, \textup{(iv)}]
Part (i) is proved after~\eqref{fil:eq:2.3a}. Part (ii) is
Lemma~\ref{fil:lem:2.5A}, Corollary~\ref{fil:cor:2.5B} and
Lemma~\ref{fil:lem:2.5C}. Part (iv) is Proposition~\ref{fil:prop:unitroot}.
\end{proof}
\section{Above weight \texorpdfstring{$p$}{p}}\label{sec:high}

This section proves Theorem~\ref{fil:thm:high} and part (iii) of
Theorem~\ref{fil:thm:findet}. Throughout, case (Z) holds, $w\ge2$, $H=wD$,
$\fu_w=\bigoplus_{W\le w}\Zp\ell_W$ and $R=\WFp$. Above weight $p$ the jet
groups have class at least $p$, and Abrashkin's theory is not available. Two
facts replace it. The first is elementary: on the congruence subgroups
$K_w(n)$ the logarithm is additive to first order, and a closed subgroup that
fills $K_w(n)$ modulo $K_w(n+1)$ is all of $K_w(n)$. The second is a
canonical residue series, the logarithmic $t$-derivative of the chart, whose
Frobenius columns describe every upper group to first order at every level.

\subsection{The congruence subgroups}\label{fil:sec:Kn}

The groups $K_w(n)$, $n\ge1$, are uniform pro-$p$ groups in the sense of
\cite{DDMS}, and Lazard's correspondence \cite{Lazard1965} gives their
logarithms. We need only the following facts, which we prove directly.

\begin{lemma}\label{fil:lem:Kn}
Let $n\ge1$.
\begin{enumerate}
\item[(a)] $\exp$ and $\log$ are inverse bijections between $p^n\fu_w$ and
$K_w(n)$. For every $X\in\fu_w$ one has $\exp(p^nX)\equiv z+p^nX(z)\bmod p^{2n}$, and for
$h,h'\in K_w(n)$ the displacements add modulo $p^{2n}$:
$h\circ h'-z\equiv(h-z)+(h'-z)\bmod p^{2n}$.
\item[(b)] If $N\subseteq K_w(n)$ is a closed subgroup with
$NK_w(n+1)=K_w(n)$, then $N=K_w(n)$.
\item[(c)] Let $M\ge1$ and let $G$ be a closed subgroup with
$K_w(M)\subseteq G\subseteq K_w(1)$ such that $\log G$ is a $\Zp$-module.
Then $[G:K_w(M)]=[\log G:p^M\fu_w]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $h\in K_w(n)$ the substitution operator $S_h:F\mapsto F\circ h$ on
$\Zp[z]/(z^{w+2})$ is $1+N_h$ with $N_h\equiv0\bmod p^n$. The series
$\log S_h=\sum_{k\ge1}(-1)^{k+1}N_h^k/k$ converges, its terms have valuation
at least $nk-v_p(k)\ge n$, and it is a derivation, that is, a vector field in
$p^n\fu_w$. Conversely, for a derivation $D$ with coefficients in $p^n\Zp$ the
terms of $\exp D=\sum_kD^k/k!$ have valuation at least $nk-v_p(k!)\ge n$. So
$\exp$ and $\log$ are inverse bijections between $p^n\fu_w$ and $K_w(n)$. The
term $k$ of $\exp(p^nX)(z)$ has valuation at least $nk-v_p(k!)$, which is at
least $2n$ for $k\ge2$: for $k<p$ this is $nk\ge2n$, and for $k\ge p$ it
follows from $v_p(k!)\le(k-1)/(p-1)$ and $(k-2)(p-1)\ge k-1$. Finally
$(z+X)\circ(z+Y)=z+X+Y+(X(z+Y)-X(z))$, and the last term is divisible by
$p^{2n}$ when $X,Y\equiv0\bmod p^n$.

(b) We show $NK_w(n+k)=K_w(n)$ for all $k\ge1$ by induction. Let
$h\in K_w(n+k)$, $h\equiv z+p^{n+k}Y\bmod p^{n+k+1}$. Choose $g\in N$ with
$g\equiv z+p^nY\bmod p^{n+1}$. Then $S_g=1+N_g$ with
$N_g\equiv p^nY\partial_z\bmod p^{n+1}$, and
$S_g^{p^k}=1+\sum_{i\ge1}\binom{p^k}iN_g^i$. The term $i=1$ is
$\equiv p^{n+k}Y\partial_z\bmod p^{n+k+1}$. For $i\ge2$ its valuation is at
least $k-v_p(i)+in\ge n+k+1$, since $(i-1)n\ge1+v_p(i)$ for $i\ge2$ and $p$
odd. So $g^{p^k}\in N$ and $g^{p^k}\equiv h\bmod p^{n+k+1}$, and
$h\in NK_w(n+k+1)$. As $N$ is closed, $N=K_w(n)$.

(c) For $1\le n<M$ let $\gr_nG$ be the image of $G\cap K_w(n)$ in
$K_w(n)/K_w(n+1)\cong\fu_w/p\fu_w$, $h\mapsto(h-z)/p^n\bmod p$, and
$\gr_n\log G$ the image of $\log G\cap p^n\fu_w$ under $X\mapsto X/p^n\bmod p$.
By (a), $\log(G\cap K_w(n))=\log G\cap p^n\fu_w$, and $\log h\equiv h-z\bmod
p^{n+1}$ for $h\in K_w(n)$. So the two graded pieces agree, and
$[G:K_w(M)]=\prod_{n<M}|\gr_nG|=\prod_{n<M}|\gr_n\log G|=[\log G:p^M\fu_w]$.
\end{proof}

\subsection{Integral logarithms}\label{fil:sec:intlog}

\begin{proof}[Proof of Theorem~\ref{fil:thm:high}\textup{(b)}]
Let $W\le w$ and $j=a_W(v)$. If $j\ge1$, then $v>WDp^{j-1}$, so
$G_W(v)\subseteq K_W(j)$ by Theorem~\ref{fil:thm:findet}(ii) at weight $W$.
As $G_W(v)$ is the truncation of $G_w(v)$, every $g\in G_w(v)$ has
$b_W(g)\in p^{a_W(v)}\Zp$. If $v>wD/p$, Lemma~\ref{fil:lem:explog}(b) shows that
every such $g$ is $\exp X$ with $X\in\Lambda_w(v)$. For $\lambda\in\Zp$,
$g^\lambda\in G_w(v)$ and $\log g^\lambda=\lambda\log g$, since
$\exp(\lambda X)=\exp(X)^\lambda$ for $\lambda\in\Z$ and both sides are
continuous in $\lambda$. Finally let $w\ge p+1$, $v\le D$ and $\varepsilon=0$.
The proof of part (a) below gives $g''\in G_w(v)$ with
$(x_1,x_2)(g'')\equiv(1,1)\bmod p$, and by
Lemma~\ref{fil:lem:explog}(c), $x_{p+1}(g'')\equiv-1/p\bmod\Zp$. So $\log g''$
is not integral.
\end{proof}

\subsection{The bottom of the filtration}\label{fil:sec:bottom}

\begin{proof}[Proof of Theorem~\ref{fil:thm:high}\textup{(a)}]
Let $w\ge p+1$, $0<v\le D$ and $\varepsilon=0$. Then
$\bar\xi_1(\psi_\tau)\ne0$ and $\bar\xi_2(\psi_\tau)\ne0$
(Section~\ref{fil:sec:xi}). By Theorem~\ref{fil:thm:B} with $k=2$,
$\Gal(K_2/K)$ is the full group of $2$-jets over $\Fp$, and its upper group at
$v$ is the image of $\Nott_{(\lceil v/D\rceil)}(\Fp)=\Nott(\Fp)$. The field
$K_2$ is the fixed field of the reduction modulo $p$ of the jet
representation through weight $2$, and upper numbering passes to quotients.
So the reduction of $G_w(v)$ modulo $p$ and modulo weight $3$ is the full
group of $2$-jets over $\Fp$. This group is abelian, with additive
coordinates $x_1=b_1$ and $x_2=b_2-b_1^2$. Choose $g,g'\in G_w(v)$ with
$(b_1,b_2)\equiv(1,1)$ and $(0,1)\bmod p$. Then $(x_1,x_2)$ is $(1,0)$ and
$(0,1)\bmod p$, and by~\eqref{fil:eq:firstden} $x_{p+1}(g)$ and $x_{p+1}(g')$
are integral. If $\log g+\log g'=\log g''$ with $g''\in G_w(v)$, then $g''$ is a
jet over $\Zp$ with $(x_1,x_2)\equiv(1,1)\bmod p$ and $x_{p+1}(g'')\in\Zp$,
contradicting~\eqref{fil:eq:firstden}. Logarithms commute with truncation,
so the case $w>p+1$ follows from $w=p+1$. The jet $g''=gg'$ is the element used
in the proof of part (b).
\end{proof}

The obstruction is the term of Lie degree $p$ in the exponential: a $p$-th
root of a product of $p$ factors is needed. Adding brackets to a set of
generators does not remove it, because the property that fails is additivity.
Through weight $p$ the exponential is integral on $\mathfrak p^{(p)}$
(Lemma~\ref{fil:lem:explog}(a)), and~\eqref{fil:eq:firstden} is its first
denominator. So the weight $p$ in Theorem~\ref{fil:thm:column} is sharp.

\subsection{The residue series}\label{fil:sec:residue}

Let $\theta_t$ be the unique extension of $t\,d/dt$ to the Cohen ring of
$K^{\rm sep}$. It exists and is unique because the extension is \'etale modulo
$p$. It is integral, commutes with $\Gamma_K$, and satisfies
$\theta_t\sigma=p\sigma\theta_t$. We realize the Cohen ring of $K^{\rm sep}$
inside the Hahn ring $\mathcal H(\Fpbar)$ of Section~\ref{fil:sec:statements},
and for an element $f$ we write $f_\gamma$ for its coefficient of
$t^{-\gamma}$. For a jet $F$ whose coefficients lie in a ring carrying
$\theta_t$ put $\delta_t(F)=(\theta_tF)/F'$, a vector field. Then
$\delta_t(F\circ G)=G^*(\delta_tF)+\delta_t(G)$, where $G^*X=(X\circ G)/G'$.

Let $Z=P\circ\sigma Z$ be a chart through weight $w$ at full precision and
$\rho(g)=Z^{-1}\circ g(Z)$. Put
\[
 \Theta=\delta_t(Z),\qquad \eta=(\sigma Z)^*(\delta_tP).
\]

\begin{proposition}\label{fil:prop:theta}
\leavevmode
\begin{enumerate}
\item $\Theta$ has coefficients in the Cohen ring of $K^{\rm sep}$.
\item $g(\Theta)=\rho(g)^*\Theta$ for every $g\in\Gamma_K$.
\item $\Theta-p\sigma(\Theta)=\eta$, and $\Theta=\sum_{m\ge0}p^m\sigma^m(\eta)$ is
the only $p$-adically convergent solution.
\item The weight-$W$ component of $\eta$ has no exponent of $t$ below $-WD$.
Hence $\Theta_\gamma=\sum_{m\ge0}p^m\sigma^m(\eta_{\gamma/p^m})$, the weight-$W$
component of $\Theta_\gamma$ is divisible by $p^{a_W(\gamma)}$, and
$\Theta_{p\gamma}=p\sigma(\Theta_\gamma)$ for every $\gamma>H/p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $\theta_t$ is integral and $Z'$ is a unit jet. (2) $g$ commutes with
$\theta_t$ and $\rho(g)$ has coefficients in $\Zp$, so
$\theta_t(gZ)=\theta_t(Z\circ\rho(g))=(\theta_tZ)\circ\rho(g)$, and
$(gZ)'=(Z'\circ\rho(g))\rho(g)'$. (3) Apply the chain rule to $Z=P\circ\sigma Z$:
$\theta_tZ=(\theta_tP)\circ\sigma Z+(P'\circ\sigma Z)\,p\sigma(\theta_tZ)$ and
$Z'=(P'\circ\sigma Z)(\sigma Z)'$. Divide. The operator $1-p\sigma$ is
invertible on $p$-adically complete modules. (4) The weight-$W$ coefficient of
$P$ has exponents at least $-WD$. Solving $Z=P\circ\sigma Z$ weight by weight,
the weight-$W$ coefficient of $Z$ has exponents at least $-WD/p$, so that of
$\sigma Z$ has exponents at least $-WD$. Weights and exponents add under
composition, pull-back and division by a unit jet, and $\theta_t$ preserves
supports. The three consequences follow by comparing coefficients of
$t^{-\gamma}$ in (3): a term $p^m\sigma^m\eta_{\gamma/p^m}$ of weight $W$ is
nonzero only if $\gamma/p^m\le WD$, that is, $m\ge a_W(\gamma)$, and
$\eta_{p\gamma}=0$ in every weight once $p\gamma>H$.
\end{proof}

\begin{definition}\label{fil:def:Ssig}
For $v>0$ let $\Ssig(v)$ be the smallest $\Zp$-submodule $S$ of $\fu_w$ with
$\Theta_\gamma\in S\otimes R$ for all $\gamma\ge v$. Equivalently, $\Ssig(v)$ is
the $\Zp$-descent of the $R$-span of the $\sigma^i\Theta_\gamma$, $i\in\Z$,
$\gamma\ge v$.
\end{definition}

The two descriptions agree because a $\sigma^{\pm1}$-stable $R$-submodule $V$
of $\fu_w\otimes R$, or of its reduction modulo $p^N$, satisfies
$V=V^{\sigma=1}\otimes R$. So a $\Zp$-linear form on $\fu_w$ vanishes on
$\Ssig(v)$ if and only if its $R$-linear extension vanishes on every
$\Theta_\gamma$, $\gamma\ge v$.

\begin{lemma}\label{fil:lem:Ssig}
$\Ssig(v)\subseteq\Lambda_w(v)$, and $\Ssig(pv)=p\Ssig(v)$ for $v>H/p$.
\end{lemma}

\begin{proof}
Proposition~\ref{fil:prop:theta}(4): the weight-$W$ component of $\Theta_\gamma$
is divisible by $p^{a_W(\gamma)}$, $a_W$ is nondecreasing in its argument, and
$\gamma\mapsto p\gamma$ is a bijection of $[v,\infty)$ onto $[pv,\infty)$.
\end{proof}

\subsection{First order at every level}\label{fil:sec:firstorder}

We use the Artin--Schreier--Witt criterion in the following form. Let $q_0$
run through distinct positive integers prime to $p$, and let
$b_{q_0}\in R/p^N$. Then $\sum_{q_0}[T^{q_0}]b_{q_0}$ lies in
$(1-\sigma)W_N(\Omega_0)$ only if all $b_{q_0}=0$. Modulo $p$ this is the pole
at infinity: if $x^p-x=f$ with $x\in\Omega_0$ and $f$ a polynomial in $T$ with
exponents prime to $p$, then $x$ is a polynomial in some $T^{1/p^n}$, and its
largest exponent $e_0>0$ gives the exponent $pe_0$ of $f$, so $e_0\notin\Z$. The term $T^{e_0}$ of $x$ must then be cancelled in $x^p-x$ by a term
$T^{e_0/p}$ of $x$, and so on, which is impossible. Hence $f=0$. In general,
divide by the least power of $p$ occurring in the $b_{q_0}$ and reduce modulo
$p$, using that the $\sigma$-fixed elements of $W_N(\Omega_0)$ are
$\Z/p^N$.

\begin{proposition}\label{fil:prop:firstorder}
Let $j\ge1$ and $Hp^{j-1}<v\le Hp^j$. Then $G_w(v)\subseteq K_w(j)$, and the image
of $G_w(v)$ in $K_w(j)/K_w(2j)=p^j\fu_w/p^{2j}\fu_w$ is $\Ssig(v)$ modulo $p^{2j}$.
\end{proposition}

\begin{proof}
The inclusion is Theorem~\ref{fil:thm:findet}(ii). The identification of the
quotient is Lemma~\ref{fil:lem:Kn}(a). Fix a rational $r\ge v$, and let
$j'\ge j$ be its level, $Hp^{j'-1}<r\le Hp^{j'}$. Let $\iota$ be the
perturbation $t\mapsto tE$, $E=[1+Tu^r]$, of Section~\ref{fil:sec:all}. It
commutes with $\sigma$. By Step~2 of the proof of Lemma~\ref{fil:lem:2.5A},
$\iota(Z)$ is the perturbed chart $Z'$, and by Step~5, for
$\varsigma\in\Gal(\Omega/\Omega_0)$ the constant jet
$h_\varsigma=\rho(g_\varsigma)$ satisfies $\varsigma(Z')=Z'\circ h_\varsigma$, and
these $h_\varsigma$ form $J_r$. Since $\varsigma$ fixes $Z$, the jet
$Y=Z^{-1}\circ\iota(Z)$ satisfies $\varsigma(Y)=Y\circ h_\varsigma$, so
$h_\varsigma=Y^{-1}\circ\varsigma(Y)$. From $Z=P\circ\sigma Z$,
\[
 Y=Q\circ\sigma Y,\qquad Q=(\sigma Z)^{-1}\circ\bigl(P^{-1}\circ\iota(P)\bigr)\circ\sigma Z .
\]
Grade a term of weight $W$ and exponent $e$ by $x=WD+e$. Every term of $P$,
$\iota(P)$, $\sigma Z$ and their inverses has $x\ge0$, and $x$ is additive under
composition. So the jets all of whose terms have $x>H$ form a normal subgroup.
Its terms have positive exponent in every weight $W\le w$, so
$\sigma$-torsors in it are trivial by forward summation, and it meets the
constant jets trivially. We work modulo this subgroup and modulo $p^{2j'}$.

By~\eqref{fil:eq:2.3a} at precision $p^{2j'}$,
$l=\log E\equiv\sum_q\pm[T^q]t^{qr}/q\bmod p^{2j'}$, the sum over positive
$q\in p^{1-2j'}\Z$. A term with $qr>H$ only produces terms with $x>H$, so
only $qr\le H$ matters. Then $q\le H/r<p^{1-j'}$, so $v_p(1/q)\ge j'$, and
$l\equiv0\bmod p^{j'}$ in the relevant range. Since $\iota$ multiplies $t$ by
$\exp(l)$, $\iota(P)=\sum_kl^k\theta_t^k(P)/k!$, and $v_p(l^k/k!)\ge2j'$ for
$k\ge2$. Hence $P^{-1}\circ\iota(P)\equiv\exp(l\,\delta_t(P))$ and
$Q\equiv\exp(l\eta)$ modulo $p^{2j'}$, with $l\eta\equiv0\bmod p^{j'}$. By
Lemma~\ref{fil:lem:Kn}(a), modulo $K_w(2j')$ the torsor is additive:
$Y\equiv z+y$ with $y-\sigma y=l\eta$.

In the Hahn ring over $\Omega_0$ every term $ct^e$ with $e\ne0$ is a
$(\sigma-1)$-coboundary: $ct^e=(1-\sigma)\sum_{n\ge0}\sigma^n(ct^e)$ for $e>0$
and $ct^e=(\sigma-1)\sum_{n\ge1}\sigma^{-n}(ct^e)$ for $e<0$. For constants,
$\sigma^{-k}(c)-c$ is a coboundary. The terms of exponent $0$ of $l\eta$ are
$\pm q^{-1}[T^q]\eta_{qr}$. Write $q=q_0p^{-k}$ with $q_0$ prime to $p$ and
$k\ge0$. Then $q^{-1}[T^q]\eta_{qr}=q_0^{-1}p^k\sigma^{-k}\bigl([T^{q_0}]\sigma^k(\eta_{q_0rp^{-k}})\bigr)$
is cohomologous to $q_0^{-1}p^k[T^{q_0}]\sigma^k(\eta_{q_0rp^{-k}})$. Summing
over $k$ and using Proposition~\ref{fil:prop:theta}(4), $l\eta$ is cohomologous
to
\[
 c_r=\sum_{q_0\ge1,\ p\nmid q_0}\pm\frac{[T^{q_0}]}{q_0}\,\Theta_{q_0r}\pmod{p^{2j'}} .
\]
The monodromy of $y-\sigma y=c_r$ is the subgroup of $\fu_w\otimes\Z/p^{2j'}$
cut out by the $\Zp$-linear forms $\lambda$ for which $\lambda(c_r)$ is a
coboundary. By the Artin--Schreier--Witt criterion, these are the $\lambda$
with $\lambda(\Theta_{q_0r})=0$ for all $q_0$. So the image of $J_r$ modulo
$K_w(2j')$ is the $\Zp$-descent of the $R$-span of the $\sigma^i\Theta_{q_0r}$,
modulo $p^{2j'}$.

By Corollary~\ref{fil:cor:2.5B} at precision $p^{2j}$, the image of $G_w(v)$
modulo $K_w(2j)$ is generated by the images of the $J_r$, $r\ge v$. Their sum
is the descent of the span of the $\sigma^i\Theta_\gamma$, $\gamma\ge v$, since
every $\gamma\ge v$ is $q_0r$ with $q_0=1$, $r=\gamma$. This is $\Ssig(v)$ modulo
$p^{2j}$.
\end{proof}

\subsection{The defect of the column lattice}\label{fil:sec:defect}

Let $c'$ be the least $c\ge0$ with $p^c\fu_w\subseteq\Ssig(H)$. Put
$A=A_w=\lceil\log_pw\rceil$. For $v>0$ write $\Lambda(v)=\Lambda_w(v)$ and let
$\bar\ell_W$ be the class of $p^{a_W(v)}\ell_W$ in
$\Lambda(v)/p\Lambda(v)=\bigoplus_W\Fp\bar\ell_W$. Let $\eta^{(W)}_\beta$ be the
coefficient of $t^{-\beta}$ in the weight-$W$ component of $\eta$.

\begin{lemma}[top coefficients]\label{fil:lem:top}
For $1\le W\le w$, $\eta^{(W)}_{WD}=-D\,\xi_W(\psi_\tau)\,l^W$. Hence for $a\ge0$
the weight-$W$ component of $\Theta_{WDp^a}$ is congruent to
$p^a\sigma^a(-D\xi_W(\psi_\tau)l^W)$ modulo $p^{a+1}$.
\end{lemma}

\begin{proof}
Consider jets $F=z+\sum_Wf_Wz^{W+1}$ over the Hahn ring whose weight-$W$
coefficient has exponents at least $-WD$, and put
$\mathrm{top}(F)=z+\sum_W(f_W)_{WD}z^{W+1}$. A product of terms of weights $W_i$
and exponents $e_i\ge-W_iD$ has exponent $-(\sum W_i)D$ only if every
$e_i=-W_iD$. So these jets form a group, and $\mathrm{top}$ is a homomorphism to
the jets over $R$. The same holds for vector fields under pull-back and
division by $F'$. Since $L=l\,t^{-D}(1+O(t))$ and $\gamma_j(0)=\binom\tau j/\tau$,
$\mathrm{top}(P)=P_0:=l^{-1}\psi_\tau(lz)$. The coefficient of weight $W$ of $Z$
has exponents at least $-WD/p>-WD$, so $\mathrm{top}(Z)=z$, and
$\mathrm{top}(\sigma Z)=P_0^{-1}$ from $Z=P\circ\sigma Z$. The operator $\theta_t$
multiplies the coefficient of $t^{-WD}$ by $-WD$, so
$\mathrm{top}(\theta_tP)=-D(zP_0'(z)-P_0(z))$. With $x=P_0^{-1}(y)$,
$(P_0'\circ P_0^{-1})(P_0^{-1})'=1$ gives
$\mathrm{top}(\eta)(y)=-D(xP_0'(x)-P_0(x))$. With $\omega=lx$ and
$X=ly=\psi_\tau(\omega)$ this is
$-Dl^{-1}(\omega\psi_\tau'(\omega)-\psi_\tau(\omega))=-D\sum_K\xi_Kl^Ky^{K+1}$
by~\eqref{fil:eq:0.2}. The second statement follows from
Proposition~\ref{fil:prop:theta}(4), since the weight-$W$ component of
$\eta_{WDp^{a-m}}$ vanishes for $m<a$.
\end{proof}

\begin{lemma}[reduction modulo $p\Lambda$]\label{fil:lem:redcol}
Let $v>0$, $\gamma\ge v$ and $a_W=a_W(v)$. Then
\[
 \Theta_\gamma\equiv\sum_W\sigma^{a_W}\bigl(\eta^{(W)}_{\gamma/p^{a_W}}\bigr)\,p^{a_W}\ell_W\pmod{p\Lambda(v)\otimes R},
\]
and the $W$-th term vanishes unless $\gamma\le WDp^{a_W}$. At
$\gamma=WDp^{a_W}$ the $W$-th coefficient is $\sigma^{a_W}(-D\xi_W l^W)$.
\end{lemma}

\begin{proof}
The weight-$W$ component of $\Theta_\gamma$ is
$\sum_mp^m\sigma^m(\eta^{(W)}_{\gamma/p^m})$. A term is nonzero only if
$WDp^m\ge\gamma\ge v$, so $m\ge a_W$, and modulo $p^{a_W+1}$ only $m=a_W$
remains. The last statement is Lemma~\ref{fil:lem:top}.
\end{proof}

\begin{lemma}[stability]\label{fil:lem:Ad}
Let $\Gamma_w=G_w(0^+)$ be the image of $\Gamma_K$. For every $v>H/p$ the
lattices $\Ssig(v)$, $\Lambda(v)$ and $p\Lambda(v)$ are stable under
$\AdW(h)$, the push-forward of vector fields, for every $h\in\Gamma_w$.
\end{lemma}

\begin{proof}
For a jet $h$ over $\Zp$, $\AdW(h)\ell_s-\ell_s$ is a $\Zp$-combination of the
$\ell_{s'}$, $s'>s$, and $a_W(v)$ is nonincreasing in $W$. So $\Lambda(v)$ is
stable. For $\Ssig(v)$ let $Hp^{j_0-1}<v\le Hp^{j_0}$, $j_0\ge0$, $k\ge1$ and
$j=j_0+k$. By Proposition~\ref{fil:prop:firstorder} and
Lemma~\ref{fil:lem:Ssig}, the image of $G_w(p^kv)$ in $K_w(j)/K_w(2j)$ is
$p^k\Ssig(v)$ modulo $p^{2j}$. Conjugation by a jet $h$ over $\Zp$ acts on this
quotient by $\AdW(h)$, by Lemma~\ref{fil:lem:Kn}(a), and $G_w(p^kv)$ is normal
in $\Gamma_w$. So $\Ssig(v)+p^{2j_0+k}\fu_w$ is $\AdW(\Gamma_w)$-stable for every
$k\ge1$, and so is the intersection $\Ssig(v)$.
\end{proof}

\begin{lemma}[the action modulo $p$]\label{fil:lem:modp}
Let $v>0$ and $M=\Lambda(v)/p\Lambda(v)$. Call a \emph{block} a maximal interval
of weights on which $a_W(v)$ is constant, and its least element its
\emph{bottom}.
\begin{enumerate}
\item[(a)] For every jet $h$ over $\Zp$, $(\AdW(h)-1)\bar\ell_s$ is a combination
of the $\bar\ell_{s'}$ with $s'>s$ in the block of $s$, and the coefficient of
$\bar\ell_{s+1}$ is $(1-s)b_1(h)$ when $s+1$ is in the block of $s$.
\item[(b)] If $h=z+bz^{i+1}$, the coefficient of $\bar\ell_{s+i}$ is $(i-s)b$ when
$s+i$ is in the block of $s$.
\item[(c)] Let $T(v)$ be the set of the bottoms $W_0$, together with $W_0+1$ for
each bottom $W_0\equiv1\bmod p$ such that $W_0+1$ lies in the block of $W_0$.
Let $I_JM$ be the span of the $(\AdW(h)-1)m$, $h$ a jet over $\Zp$, $m\in M$.
Then an $\Fp$-linear form on $M$ vanishes on $I_JM$ if and only if it vanishes
on the $\bar\ell_s$ with $s\notin T(v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $h=z+b_1z^2+\cdots$ and $X=z^{s+1}\partial_z$, the push-forward is
$h'(x)x^{s+1}$ at $x=h^{-1}(y)$, which is
$y^{s+1}+(1-s)b_1y^{s+2}+O(y^{s+3})$. For $h=z+bz^{i+1}$ it is
$y^{s+1}+(i-s)by^{s+i+1}+O(y^{s+2i+1})$. In the basis $p^{a_W}\ell_W$ the
coefficient of $\ell_{s'}$ is multiplied by $p^{a_s-a_{s'}}$, which is divisible
by $p$ unless $s'$ is in the block of $s$. This gives (a) and (b). For (c), by
(a) no element of $I_JM$ has a component on a bottom, nor on $W_0+1$ when
$W_0\equiv1\bmod p$. Conversely let $s'$ lie in a block with bottom $W_0$,
$s'\notin T(v)$. If $s'=W_0+1$, then $p\nmid1-W_0$, and (b) with $s=W_0$, $i=1$
gives a vector with a unit coefficient on $\bar\ell_{s'}$ and other components on
$\bar\ell_{s''}$, $s''>s'$ in the block. If $s'\ge W_0+2$, use (b) with
$(s,i)=(W_0,s'-W_0)$ or $(W_0+1,s'-W_0-1)$. The factors $s'-2W_0$ and
$s'-2W_0-2$ differ by $2$, so one is a unit. Descending induction on $s'$
inside the block gives the claim.
\end{proof}

If $\varepsilon=0$, then (I) holds \cite[Proposition~5.4]{W2}, so
$\Gamma=P_\kappa=P_0=\Nott(\Zp)$ by \cite[Theorem~1.1]{W2}, since $\kappa\le\varepsilon$.
Hence $\Gamma_w$ is the group of all jets over $\Zp$ through weight $w$.

\begin{proposition}[criterion]\label{fil:prop:criterion}
Assume $\varepsilon=0$ and let $v>H/p$. Then $\Ssig(v)=\Lambda(v)$ if and only if
there is no nonzero family $(\lambda_q)_{q\in T(v)}$ in $\Fp$ with
\[
 \sum_{q\in T(v)}\lambda_q\,\sigma^{a_q(v)}\bigl(\eta^{(q)}_{\gamma/p^{a_q(v)}}\bmod p\bigr)=0\qquad\text{for all }\gamma\ge v .
\]
In particular $\Ssig(v)=\Lambda(v)$ if $(v,T(v))$ is \emph{admissible}:
$\xi_q(\psi_\tau)$ is a unit for every $q\in T(v)$, and the numbers
$qp^{a_q(v)}$, $q\in T(v)$, are pairwise distinct.
\end{proposition}

\begin{proof}
Let $\bar S$ be the image of $\Ssig(v)$ in $M$. By Lemma~\ref{fil:lem:Ad} it is a
module over the group of all jets. The jets act on $M$ by unipotent operators,
so if $\bar S+I_JM=M$, then $M/\bar S=I_J(M/\bar S)$, hence $M=\bar S$, hence
$\Ssig(v)=\Lambda(v)$ by Nakayama's lemma. So $\Ssig(v)=\Lambda(v)$ if and only if
no nonzero linear form on $M$ vanishes on $\bar S$ and on $I_JM$. By
Lemma~\ref{fil:lem:modp}(c), the descent remark after
Definition~\ref{fil:def:Ssig} and Lemma~\ref{fil:lem:redcol}, these forms are
the families of the statement. Assume admissibility and let $\lambda$ be such a
family. Order $T(v)$ by $\gamma_q=qDp^{a_q(v)}$, decreasingly. At
$\gamma=\gamma_q$ the terms with $\gamma_{q'}<\gamma_q$ vanish
(Lemma~\ref{fil:lem:redcol}), the term $q$ has the unit coefficient
$\sigma^{a_q}(-D\xi_ql^q)$, and by induction $\lambda_{q'}=0$ for
$\gamma_{q'}>\gamma_q$. So $\lambda_q=0$.
\end{proof}

\begin{lemma}[generation]\label{fil:lem:gen}
If $\varepsilon=0$, then $\fu_w=\Zp[\Gamma_w]\ell_1+\Zp[\Gamma_w]\ell_2$. Hence for
every $\AdW(\Gamma_w)$-stable lattice $S\subseteq\fu_w$ the exponent of $\fu_w/S$
is $p^{\max(m_1,m_2)}$, where $m_i$ is the least $c$ with $p^c\ell_i\in S$.
\end{lemma}

\begin{proof}
For $s\ge3$, by Lemma~\ref{fil:lem:modp}(b) over $\Zp$,
$(\AdW(z+z^s)-1)\ell_1=(s-2)\ell_s+(\text{higher weights})$ and
$(\AdW(z+z^{s-1})-1)\ell_2=(s-4)\ell_s+(\text{higher weights})$. The factors
differ by $2$, so one is a unit. Descending induction on $s$ from $w$ shows
that the module contains every $\ell_s$, $s\ge3$.
\end{proof}

\begin{proposition}\label{fil:prop:defect}
\leavevmode
\begin{enumerate}
\item $c'\ge A_w$. In particular $c'\ge1$ for $w\ge2$.
\item Let $\Delta_k$ be the least valuation of the $k$-rowed minors of the
matrix whose columns are the vectors $\sigma^i\Theta_\gamma$, $i\in\Z$,
$\gamma\ge H$, in the coordinates $\ell_1,\dots,\ell_w$. Then
$c'=\Delta_w-\Delta_{w-1}$, and $A_w\le c'\le C_w$. The same matrix is obtained
from the columns $\sigma^i\Theta_H$ and $p\sigma^i\Theta_\gamma$, $H/p<\gamma<H$.
\item Let $B_w$ be the set of the weights $q\le w$ among $2$ and $p^b+1$,
$p^b+2$ for $1\le b\le A_w-1$. If $\xi_q(\psi_\tau)$ is a unit for every $q\in B_w$,
then $\Lambda((p^A+1)D)\subseteq\Ssig(H)$, hence $p\Lambda(H)\subseteq\Ssig(H)$ and
$c'\le A_w+1$.
\item Assume $\varepsilon=0$. If $(yD,T(yD))$ is admissible for some integer $y$
with $w\le y\le p^A$, then $c'=A_w$. In particular, if $\xi_j(\psi_\tau)$ is a
unit for all $j\le w$ and $w\le p^A-(p^A-1)/(p-1)$, then $c'=A_w$.
\item If $w=p^A$ and $\xi_w(\psi_\tau)$ is a unit, then $c'\ge A_w+1$.
\end{enumerate}
\end{proposition}

By Lucas' theorem $\xi_K(\psi_\tau)$ is a unit if and only if every base-$p$
digit of $K+1$ is at most the corresponding digit of $\theta=1-1/\tau$. So the
hypothesis of (3) reads: for $p\ge5$, $\theta_0\ge3$ and $\theta_b\ge1$ for
$1\le b\le A-1$. For $p=3$, $\theta_1\ge1$, $\theta_b\ge1$ for $2\le b\le A-1$, and
$\theta_1=2$ if $w\ge5$. It contains $\varepsilon=0$.

\begin{proof}
(1) $\Ssig(H)\subseteq\Lambda(H)$, whose weight-one part is
$p^{a_1(H)}\Zp\ell_1$ with $a_1(H)=\#\{a:\ p^a<w\}=A_w$.

(2) $\Ssig(H)\otimes R$ is the $R$-span of the columns, a lattice in
$\fu_w\otimes R$. If its invariant factors are $p^{d_1},\dots,p^{d_w}$,
$d_1\le\dots\le d_w$, then $\Delta_k=d_1+\dots+d_k$, and the exponent of
$\fu_w/\Ssig(H)$ is $p^{d_w}$ by faithful flatness. So
$c'=\Delta_w-\Delta_{w-1}$. For the bound $c'\le C_w$: by
Lemma~\ref{fil:lem:2.5C}, $K_w(j+C_w)\subseteq G_w(Hp^j)$, and by
Proposition~\ref{fil:prop:firstorder} and Lemma~\ref{fil:lem:Ssig} the image of
$G_w(Hp^j)$ in $K_w(j)/K_w(2j)$ is $p^j\Ssig(H)$ modulo $p^{2j}$. For $j>C_w$ this
gives $p^{C_w}\fu_w\subseteq\Ssig(H)+p^j\fu_w$ for all $j$, hence
$p^{C_w}\fu_w\subseteq\Ssig(H)$. For the last sentence write $\gamma>H$ as
$p^k\gamma_0$ with $k\ge1$ and $H/p<\gamma_0\le H$. Then
$\sigma^i\Theta_\gamma=p^k\sigma^{i+k}\Theta_{\gamma_0}$.

(3) Put $y=p^A+1$ and $v=yD$. Then $H<v\le pH$, because $p^{A-1}<w\le p^A$.
One has $a_1(v)=A+1$ and $a_W(v)=A-b$ for $p^b<W\le p^{b+1}$, $0\le b\le A-1$.
The blocks are $\{1\}$ and the intervals $(p^b,p^{b+1}]$ intersected with
$[1,w]$. The bottoms are $1$, $2$ and $p^b+1$, $1\le b\le A-1$. The bottoms
congruent to $1$ modulo $p$ whose successor lies in the same block are the
$p^b+1$, $b\ge1$. So $T(v)=\{1\}\cup B_w$. The numbers $qp^{a_q(v)}$ are
$p^{A+1}$, $2p^A$, $p^A+p^{A-b}$ and $p^A+2p^{A-b}$, $1\le b\le A-1$, pairwise
distinct since $p$ is odd. As $\xi_1(\psi_\tau)$ is a unit in case (Z) and
$\xi_2(\psi_\tau)$ is a unit by hypothesis, $\varepsilon=0$ and $(v,T(v))$ is
admissible, so $\Ssig(v)=\Lambda(v)$ by Proposition~\ref{fil:prop:criterion}. Now
$\Ssig(H)\supseteq\Ssig(v)$ since $v\ge H$, and
$\Lambda(v)\supseteq\Lambda(pH)=p\Lambda(H)$ since $v\le pH$. As $a_W(v)\le A+1$
for all $W$, $p^{A+1}\fu_w\subseteq\Lambda(v)$, so $c'\le A+1$.

(4) Let $w\le y\le p^A$ and $v=yD\in[H,p^AD]$ with $(v,T(v))$ admissible. Then
$\Ssig(H)\supseteq\Ssig(v)=\Lambda(v)$, and $a_W(v)\le a_1(v)=\lceil\log_py\rceil\le
A$, so $p^A\fu_w\subseteq\Ssig(H)$ and $c'=A$ by (1). For the special case put
$n=p^A-(p^A-1)/(p-1)=(p-2)(p+\dots+p^{A-1})+(p-1)$, $y=n+1$, and assume
$w\le n$. Then $p^{A-1}<w<y\le p^A$. For $a\ge1$ the block of the weights with
$a_W(v)=a$ is $[y/p^a,y/p^{a-1})$, with bottom $W_a=\lfloor n/p^a\rfloor+1$, for
$1\le a\le A$ ($W_A=1$), as far as $W_a\le w$. The digits of $n$ at the
positions $1,\dots,A-1$ are $p-2$, so $W_a\equiv-1\bmod p$ for $1\le a\le A-1$:
no such bottom is $0$ or $1$ modulo $p$. The bottom $1$ has its successor $2$ in
its block exactly when that block contains $2$. So $T(v)$ consists of $1$, of
$2$, and of the $W_a\le w$, $1\le a\le A-1$. The numbers
$x_a=p^aW_a=n-(n\bmod p^a)+p^a$ satisfy
$x_{a+1}-x_a=(p-1-d_a)p^a=p^a>0$ for the digit $d_a=p-2$, $x_A=p^A$, and
$2p^A$ exceeds them all. So $(v,T(v))$ is admissible
when every $\xi_j(\psi_\tau)$ with $j\le w$ is a unit.

(5) Let $w=p^A$, $A\ge1$, and suppose $p^A\ell_1\in\Ssig(H)$. Then
$p^A\ell_1=\sum_ir_i\sigma^i\Theta_H+s$ with $r_i\in R$ and $s$ an
$R$-combination of the $\sigma^i\Theta_\gamma$, $\gamma>H$. For $\gamma>H$,
$\sigma^i\Theta_\gamma=p\sigma^{i+1}\Theta_{\gamma/p}$ with $\gamma/p>H/p$. This is
divisible by $p$, and its weight-one component by $p^{1+a_1(\gamma/p)}$, where
$a_1(\gamma/p)\ge\#\{a:\ Dp^a\le H/p\}=A$. The weight-$w$ component of
$\Theta_H$ is $-D\xi_wl^w$ modulo $p$, and its weight-one component is
$p^A\sigma^A(-D\xi_1l)$ modulo $p^{A+1}$ (Lemma~\ref{fil:lem:top}). Reduce
modulo $p$, using $l^{p^A}\equiv\sigma^A(l)\bmod p$. Weight $w$ gives
$\sum_ir_i\sigma^{i+A}(l)\equiv0$, because $D\xi_w$ is a unit. Weight one,
divided by $p^A$, gives $1\equiv-D\xi_1\sum_ir_i\sigma^{i+A}(l)\equiv0$, a
contradiction. So $c'\ge A+1$.
\end{proof}

\begin{proposition}[the exact value of $c'$]\label{fil:prop:cexact}
Assume the hypothesis of Proposition~\textup{\ref{fil:prop:defect}(3)}. Then
$c'=A_w+\delta$ with $\delta\in\{0,1\}$, and $\delta=0$ if and only if
$\bar\ell_1$, and also $\bar\ell_2$ when $w>2p^{A-1}$, lie in the smallest
$\Fp$-subspace $N$ of $\Lambda(H)/p\Lambda(H)$ such that $N\otimes\Fpbar$
contains the reduced columns
\[
 c_\gamma=\sum_{W\le w}\sigma^{a_W(H)}\bigl(\eta^{(W)}_{\gamma/p^{a_W(H)}}\bmod p\bigr)\bar\ell_W,\qquad H\le\gamma<pH .
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{fil:prop:defect}(3), $p\Lambda(H)\subseteq\Ssig(H)$ and $c'$ is
$A$ or $A+1$. The hypothesis contains $\varepsilon=0$, so by
Lemmas~\ref{fil:lem:Ad} and~\ref{fil:lem:gen}, $c'=A$ if and only if $p^A\ell_1$
and $p^A\ell_2$ lie in $\Ssig(H)$. Now $p^A\ell_1$ represents $\bar\ell_1$
because $a_1(H)=A$, and $p^A\ell_2$ represents $\bar\ell_2$ if $a_2(H)=A$, that
is, $w>2p^{A-1}$, and lies in $p\Lambda(H)$ otherwise. Since $\Ssig(H)$ contains
$p\Lambda(H)$, the condition is that these classes lie in the image of
$\Ssig(H)$ in $\Lambda(H)/p\Lambda(H)$. By the descent remark this image is $N$,
and by Lemma~\ref{fil:lem:redcol} the reduced column of $\Theta_\gamma$ is
$c_\gamma$, which vanishes for $\gamma\ge pH$.
\end{proof}

\begin{example}\label{fil:ex:cprime}
Let $p=3$ and $\tau=2$, for instance $\Phi=[a_2]T^2$, and $w=4$. Here
$\theta=\frac12$, and $\xi_1=\frac12$, $\xi_2=-\frac12$, $\xi_4=-\frac78$ are
$3$-adic units, and $A_4=2$. Take $y=4$, $v=H=4D$: $a_W(H)=(2,1,1,0)$, the
blocks are $\{1\}$, $\{2,3\}$, $\{4\}$, $T(H)=\{1,2,4\}$, and the numbers
$qp^{a_q}$ are $9,6,4$. So $(H,T(H))$ is admissible, and
\[
 \Ssig(4D)=\Lambda_4(4D)=9\Z_3\ell_1+3\Z_3\ell_2+3\Z_3\ell_3+\Z_3\ell_4,\qquad c'=2 .
\]
By Theorem~\ref{fil:thm:high}(c), $\log G_4(v)=\Ssig(v)$ for every $v>36D$.
\end{example}

The proof of Proposition~\ref{fil:prop:defect}(3) gives more than the defect:
at every $v=p^jv_0>Hp^{c'}$ with $(v_0,T(v_0))$ admissible,
$\log G_w(v)=p^j\Lambda_w(v_0)=\Lambda_w(v)$, that is,
$G_w(v)=\{b_W\in p^{a_W(v)}\Zp\}$. Admissibility fails just below a value
$qDp^a$ shared by two elements of $T(v_0)$, for instance $q$ and $pq$. This is
why $c'=A_w+1$ at $w=p^{A_w}$.

\subsection{The deep range}\label{fil:sec:deep}

\begin{proof}[Proof of Theorem~\ref{fil:thm:high}\textup{(c)}]
The statements on $c'$ are Proposition~\ref{fil:prop:defect}. Let $j>c'$ and
$Hp^{j-1}<v\le Hp^j$. By Lemma~\ref{fil:lem:Ssig},
$\Ssig(v)=p^j\Ssig(v/p^j)\supseteq p^j\Ssig(H)\supseteq p^{j+c'}\fu_w$. By
Proposition~\ref{fil:prop:firstorder}, $K_w(j+c')\subseteq G_w(v)K_w(2j)$. Put
$N=G_w(v)\cap K_w(j+c')$. Then $NK_w(2j)=K_w(j+c')$, and $2j\ge j+c'+1$, so
$NK_w(j+c'+1)=K_w(j+c')$, and $N=K_w(j+c')$ by Lemma~\ref{fil:lem:Kn}(b). So
$K_w(2j)\subseteq G_w(v)$, and $G_w(v)$ is the full preimage in $K_w(j)$ of the
image of $\exp\Ssig(v)$ modulo $K_w(2j)$. By Lemma~\ref{fil:lem:Kn}(a) the
logarithm is additive on $K_w(j)$ modulo $p^{2j}$, so
$\log G_w(v)=\Ssig(v)+p^{2j}\fu_w=\Ssig(v)$. This is a lattice contained in
$\Lambda_w(v)$, and $\log G_w(pv)=p\log G_w(v)$ by Lemma~\ref{fil:lem:Ssig}.
\end{proof}

The argument needs only $p^{2j-1}\fu_w\subseteq\Ssig(v)$. With
$v_0=v/p^j\in(H/p,H]$ and $c(v_0)$ the defect of $\Ssig(v_0)$, this is
$j\ge c(v_0)+1$, and $c'-1\le c(v_0)\le c'$ because
$\Ssig(v_0)\supseteq\Ssig(H)\supseteq\Ssig(pv_0)=p\Ssig(v_0)$. If
$\log G_w(v)=\Ssig(v)$ holds at some $v=v_0p^j$, then $K_w(2j)\subseteq G_w(v)$ is
equivalent to $j\ge c(v_0)$. So the method cannot reach below $Hp^{c'-1}$.

The range $H/p<v\le Hp^{c'}$ has an equivalent form.

\Needspace{10\baselineskip}
\begin{proposition}\label{fil:prop:pthpower}
The following are equivalent.
\begin{enumerate}
\item $\log G_w(v)=\Ssig(v)$ for every $v>H/p$.
\item $G_w(pv)=\{g^p:\ g\in G_w(v)\}$ for every $v\in(H/p,Hp^{c'}]$.
\end{enumerate}
If they hold, then $\log G_w(pv)=p\log G_w(v)$ for every $v>H/p$.
\end{proposition}

\begin{proof}
If (1) holds, then $G_w(pv)=\exp(p\Ssig(v))=\{\exp(X)^p:\ X\in\Ssig(v)\}=G_w(v)^p$
by Lemma~\ref{fil:lem:Ssig}. Conversely, $\log(g^p)=p\log g$, so (2) and the
deep range give $\log G_w(p^kv)=p^k\log G_w(v)$ for all $k\ge0$. For $k$ large
the left side is $p^k\Ssig(v)$, and $\fu_w\otimes\Q_p$ is torsion free, so
$\log G_w(v)=\Ssig(v)$. The last statement is Lemma~\ref{fil:lem:Ssig}.
\end{proof}

Additivity of $\log G_w(v)$ is not a formal property of closed subgroups of
$\exp\Lambda_w(v)$, as the next example shows.

\begin{example}\label{fil:ex:nonadditive}
Let $p=3$, $w=4$ and $4D/3<v\le2D$, so that
$\Lambda_4(v)=3\Z_3\ell_1+\Z_3\ell_2+\Z_3\ell_3+\Z_3\ell_4$. The closed subgroup
$G$ generated by $a=\exp(3\ell_1)$ and $b=\exp(\ell_2)$ consists of jets with
$b_W\in p^{a_W(v)}\Z_3$, and $\log G$ is not closed under addition.
\end{example}

\begin{proof}
Here $[\ell_1,\ell_2]=-\ell_3$, $[\ell_1,\ell_3]=-2\ell_4$, and all brackets of
weight at least $5$ vanish. By the Campbell--Hausdorff formula through degree
$3$, $\log(a^\alpha b^\beta)=3\alpha\ell_1+\beta\ell_2\pm\frac{3\alpha\beta}2\ell_3
+\frac{3\alpha^2\beta}2\ell_4$. The sign of the $\ell_3$-term depends on the order
convention, and the $\ell_4$-term does not. Further $\log(a,b)\equiv\pm3\ell_3\bmod
9\ell_4$, and the third term of the lower central series is
$\exp(9\Z_3\ell_4)$, which is central. Hence
$G=\{a^\alpha b^\beta(a,b)^\gamma\exp(9\delta\ell_4)\}$. The elements of $\log G$
with vanishing $\ell_3$-coefficient are $3\alpha\ell_1+\beta\ell_2+c\ell_4$ with
$c\equiv3\alpha^2\beta/2\bmod9$, since multiplying by $(a,b)^\gamma$ changes the
$\ell_4$-coefficient by a multiple of $9$. So $3\ell_1$ and $\ell_2$ lie in
$\log G$, but $3\ell_1+\ell_2+c\ell_4$ lies in $\log G$ only for $c\equiv3/2\bmod9$,
and $c=0$ does not qualify.
\end{proof}

If $G$ is normalized by an element $\exp(\ell_1+\cdots)$, as $G_4(v)$ is
whenever the weight-one jump at $D$ is present, then the commutators with
that element put $\ell_3$ and a unit multiple of $\ell_4$ into $\log G$, and
additivity is restored in this example. So normality of $G_w(v)$ in
$\Gamma_w$ is an input that any proof of additivity in the remaining range must
use.

\subsection{Finite determination}\label{fil:sec:findet}

\begin{proof}[Proof of Theorem~\ref{fil:thm:findet}\textup{(iii)}, \textup{(v)}]
Let $w\ge2$, $c\ge c'$ and $m=2c+1$. For $Hp^c<v\le Hp^{c+1}$ put $j=c+1>c'$.
By Theorem~\ref{fil:thm:high}(c) and Lemma~\ref{fil:lem:Ssig},
$\log G_w(v)=\Ssig(v)=p^j\Ssig(v/p^j)\supseteq p^j\Ssig(H)\supseteq p^{c+1+c'}\fu_w
\supseteq p^m\fu_w$, so $K_w(m)\subseteq G_w(v)$ by Lemma~\ref{fil:lem:Kn}(a).
Smaller $v$ follow since the filtration decreases. As $K_w(m)$ is the kernel of
reduction modulo $p^m$, $G_w(v)$ is the full preimage of $\Gamma^v_{\le w,m}$
for $v\le Hp^{c+1}$. For $x>Hp^c\ge Hp^{c'}$, Theorem~\ref{fil:thm:high}(c)
gives $\log G_w(px)=p\log G_w(x)$, and $\exp(pX)=\exp(X)^p$, so
$G_w(px)=\{g^p:\ g\in G_w(x)\}$, and by induction
$G_w(p^ix)=\{g^{p^i}:\ g\in G_w(x)\}$.

Consequently, for $v<Hp^{c+1}$ the groups $G_w(v)$ and $G_w(v+)$ are the full
preimages of $\Gamma^v_{\le w,m}$ and $\Gamma^{v+}_{\le w,m}$, so the jumps of the
filtration in $(0,Hp^{c+1})$ are the jumps of $\Gamma_{\le w,m}$ there, and these
lie in $\mathcal R_m$ by Corollary~\ref{fil:cor:2.5B}. By the scaling identity,
$G_w(Hp^{c+1}+)=G_w(Hp^c+)^p$, so $Hp^{c+1}$ is a jump if and only if
$G_w(Hp^{c+1})\ne G_w(Hp^c+)^p$, both groups being determined by
$\Gamma^{Hp^{c+1}}_{\le w,m}$ and $\Gamma^{Hp^c+}_{\le w,m}$. For
$r\in(Hp^c,Hp^{c+1}]$ and $i\ge1$, $p^ir$ is a jump if and only if $r$ is. The
orders follow from Lemma~\ref{fil:lem:Kn}(c): for $v\le Hp^{c+1}$ and $M\ge m$,
$\log_p|\Gamma^v_{\le w,M}|=\log_p|\Gamma^v_{\le w,m}|+w(M-m)$, and for
$Hp^c<x\le Hp^{c+1}$ and $M\ge i+m$,
$\log_p|\Gamma^{p^ix}_{\le w,M}|=[p^i\log G_w(x):p^M\fu_w]=\log_p|\Gamma^x_{\le w,M-i}|$,
where indices are written additively in $\log_p$. Everything is therefore
determined by $\Gamma_{\le w,m}$ on $(0,Hp^{c+1}]$, hence by the groups $J_r$,
$r\in\mathcal R_m$, $r\le Hp^{c+1}$ (Corollary~\ref{fil:cor:2.5B}).

For $w=1$ the jets are $z+b_1z^2$, $G_1(v)=\{b_1\in p^{a_1(v)}\Zp\}$ with
$a_1(v)=\#\{a\ge0:\ Dp^a<v\}$, by $u_{1,a}=Dp^a$ (Theorem~\ref{fil:thm:A.4}).
So $K_1(1)\subseteq G_1(v)$ for $v\le Dp$ and $G_1(pv)=G_1(v)^p$ for $v>D$. This
is part (v).
\end{proof}
\section{Through weight \texorpdfstring{$p$}{p}: the column formula}\label{sec:column}

Through weight $p$ the jet groups have class less than $p$, and Abrashkin's
nilpotent Artin--Schreier theory describes the upper filtration of a
nilpotent Artin--Schreier torsor once it is put in special form. This section
recalls the theorem, writes its ideal generators as the coefficients of one
generating series, puts the datum of the tower in special form with its pole
bounds, and proves Theorem~\ref{fil:thm:column}. It ends with the ideals
generated by transported differentials and with the scaling of the jumps at
every weight.

\subsection{Nilpotent Artin--Schreier theory and the datum}\label{fil:sec:datum}

Below weight $p$ the image of $\Gamma_K$ in $\mathcal J(\Z/p^M)$ is the
Galois group of a nilpotent Artin--Schreier torsor of class less than $p$.

\subsubsection*{The theorem used}
Let $K_0=k_0((t_0))$ with $k_0$ finite, $O_M(K_0)=W_M(k_0)((t))$, $t=[t_0]$,
$\sigma t=t^p$. Let $\mathfrak l$ be a finite Lie $\Z/p^M$-algebra of
nilpotent class less than $p$, and $G(\mathfrak l)$ its Campbell--Hausdorff
group. For $e\in G(\mathfrak l\otimes O_M(K_0))$ there is
$f\in G(\mathfrak l\otimes O_M(K_0^{\rm sep}))$ with $\sigma f=e\circ f$, and
$\pi_f(e):\gamma\mapsto f^{-1}\circ\gamma(f)$ is a homomorphism
$\Gamma_{K_0}\to G(\mathfrak l)$. Call $e$ \emph{special} if
$e=\exp\bigl(\sum_{a\in\Z^0(p)}t^{-a}D_{a0}\bigr)$, where
$\Z^0(p)=\{a>0:\ p\nmid a\}\cup\{0\}$, $D_{a0}\in\mathfrak l\otimes W_M(k_0)$,
and $D_{00}\in\alpha_0\mathfrak l$ for a fixed $\alpha_0\in W_M(k_0)$ of trace
$1$. Put $D_{an}=\sigma^nD_{a0}$. Let $\mathfrak g\subseteq\mathfrak l$ be the
smallest subalgebra with $D_{a0}\in\mathfrak g\otimes W_M(k_0)$ for all $a$,
and choose $f$ in the group of $\mathfrak g$.

\begin{theorem}[Abrashkin]\label{fil:thm:4.1}
The image of $\pi_f(e)$ is $G(\mathfrak g)$. For $v>0$ the image of
$\Gamma_{K_0}^v$ is $G(\mathfrak g^{(v)})$, where $\mathfrak g^{(v)}$ is the
smallest ideal of $\mathfrak g$ such that $\mathfrak g^{(v)}\otimes W_M(k_0)$
contains all
\begin{equation}\label{fil:eq:4.1}
 \mathcal F^0_{\gamma,-N}=\sum p^{n_1}a_1\,\eta(n_1,\dots,n_s)\,
 [\cdots[D_{a_1n_1},D_{a_2n_2}],\dots,D_{a_sn_s}],\qquad\gamma\ge v,
\end{equation}
the sum over $s\ge1$, $a_i\in\Z^0(p)$ and $n_1\ge0$,
$n_1\ge n_2\ge\dots\ge n_s\ge-N$ with $\sum_ia_ip^{n_i}=\gamma$, where
$\eta=1/\prod(\text{sizes of the maximal blocks of equal }n_i)!$, and
$N\ge N^*(v)$ for a number $N^*(v)$.
\end{theorem}

This is \cite[Theorem~1.2]{Abrashkin2014} for $M=1$ and
\cite[Section~1.7]{Abrashkin2015} for general $M$; see also
\cite[Theorem~4.6]{Abrashkin2024} and \cite[Theorem~3.21]{GundlachSeguin2025}.
There it is stated for the universal algebra, free of class less than $p$ on
the $D_{an}$. The form above is its image under the classifying map, since
the image of the ideal generated by a set is the ideal generated by the
image. We apply it with $\mathfrak l=\cL/p^M$, of class $p-2$, or with a Lie
subalgebra of it. By descent, $\mathfrak g^{(v)}\otimes W_M(\Fpbar)$ is the
smallest $\sigma$-stable ideal of $\mathfrak g\otimes W_M(\Fpbar)$ containing
the elements~\eqref{fil:eq:4.1}.

\subsubsection*{A generating series}
For $e\in G(\mathfrak l\otimes O_M)$, with coefficients in $W_M(\Fpbar)$ and
exponents in $\Z[1/p]$, put
\begin{gather*}
 \mathfrak F_N(e)=\AdW\bigl(f_N(e)^{-1}\bigr)\,\delta\bigl(E_{M-1}(e)\bigr),\\
 f_N(e)=\sigma^{-1}e\circ\cdots\circ\sigma^{-N}e,\qquad
 E_m(e)=\sigma^me\circ\sigma^{m-1}e\circ\cdots\circ e .
\end{gather*}
Since $\delta(g\circ h)=\AdW(h^{-1})\delta(g)+\delta(h)$ and
$\delta(\sigma^me)=p^m\sigma^m(\delta e)$, because $\partial\sigma=p\,\sigma\partial$,
\[
 \mathfrak F_N(e)=\sum_{m\ge0}\AdW\bigl((\sigma^{m-1}e\circ\cdots\circ\sigma^{-N}e)^{-1}\bigr)\,p^m\sigma^m(\delta e),
\]
where the terms with $m\ge M$ vanish. For $e=e'$ this is~\eqref{fil:eq:0.6}.

\begin{lemma}\label{fil:lem:4.2}
If $e$ is special, then $\mathfrak F_N(e)=\sum_\gamma t^{-\gamma}\mathcal F^0_{\gamma,-N}$.
\end{lemma}

\begin{proof}
Write $e=\exp(E)$ with $E=\sum_at^{-a}D_{a0}$, so that
$\sigma^nE=\sum_at^{-ap^n}D_{an}$. Then
$\delta(e)=\sum_{j\ge0}\frac1{(j+1)!}[\cdots[\partial E,E],\dots,E]$ with $j$
brackets, and $\partial E=\sum_aa\,t^{-a}D_{a0}$. This is the part
of~\eqref{fil:eq:4.1} with all $n_i=n_1$, the factor $a_1$ on the first entry
and $\eta=1/s!$. The operator $p^m\sigma^m$ gives the factor $p^{n_1}$ with
$n_1=m$. Further
$\AdW(\exp(-\sigma^nE))X=\sum_j\frac1{j!}[\cdots[X,\sigma^nE],\dots,\sigma^nE]$
appends a block of $j$ entries of level $n$ with the factor $1/j!$, and the
levels $n=m-1,m-2,\dots,-N$ are applied in this order.
\end{proof}

\begin{lemma}[gauge]\label{fil:lem:4.3}
Let $e'=\sigma(x)\circ e\circ x^{-1}$ with $x\in G(\mathfrak l\otimes O_M)$.
Then
\begin{equation}\label{fil:eq:4.2}
 \mathfrak F_N(e)=\AdW\bigl(\sigma^{-N}x^{-1}\bigr)\,\mathfrak F_N(e')+\AdW\bigl(f_N(e)^{-1}\bigr)\,\delta(x).
\end{equation}
\end{lemma}

\begin{proof}
We have $E_m(e')=\sigma^{m+1}x\circ E_m(e)\circ x^{-1}$ and
$f_N(e')=x\circ f_N(e)\circ\sigma^{-N}x^{-1}$. For $m=M-1$,
$\delta(\sigma^Mx)=p^M\sigma^M\delta(x)=0$, so
$\delta(E_m(e'))=\AdW(x)\delta(E_m(e))+\delta(x^{-1})=\AdW(x)\bigl(\delta(E_m(e))-\delta(x)\bigr)$.
Apply $\AdW(f_N(e')^{-1})=\AdW(\sigma^{-N}x)\AdW(f_N(e)^{-1})\AdW(x^{-1})$.
\end{proof}

If $f'$ solves $\sigma f'=e'\circ f'$, then $f=x^{-1}\circ f'$ solves
$\sigma f=e\circ f$, and $\pi_f(e)=\pi_{f'}(e')$ on the Galois group of any
field over which $x$ is defined. This applies on $\Gamma_K$ to every $x$ with
coefficients in the perfect closure of $K$.

\subsubsection*{The datum}
\emph{Case (Z).} The tower solution $g_*=[X]+\Phi(\sigma g_*)$ lies in
$W(\Fq)[[[X]]]$, by iteration, since $\sigma[X]=[X]^p$. So do the
coefficients $\gamma_k=g_*^{k-1}D^{(k)}\Phit(g_*)/\Phit'(g_*)$ of $\psi$
(equation~\cite[(3.2)]{W1}). The unit $[\lambda]A$ solves
$[\lambda]A=c_1\sigma([\lambda]A)$ with $c_1\in W(\Fq)[[[X]]]$
(\cite[Section~3.3]{W1}), and the unit solutions of this equation in
$W(\bar K)$ form one $\Zp^\times$-orbit. One solution is
$a_0t^{-ph_0}\prod_{j\ge0}\sigma^j(\text{unit})$ in the Cohen ring
$O(K)=\WFp((t))$, where $t=[u_X]$, $u_X^d=X$ and $a_0\in\WFp^\times$. Hence
$L=[\lambda]A/g_*\in O(K)$, $L=l\,t^{-D}(1+O(t))$, and all $f_j$ and
$\gamma_k$ lie in $\WFp[[t]]$. Let $e'\in G(\cL\otimes O(K))$ be the jet of
$G^{-1}$ in the chart $x=1/R$, where $G$ is $\psi_L:x\mapsto\psi(Lx)/L$. Then
$f=\Lambda'^{-1}$ satisfies $\sigma f=e'\circ f$, because
$\sigma\Lambda'=\Lambda'\circ G$. Also $\delta(e')=-(\partial G)\circ G^{-1}=-\sum_W\omega_W\ell_W$
with $\omega_W=\xi_W(\psi)L^{W-1}\partial L+\cdots$ by Lemma~\ref{fil:lem:1.1}.
For every $\kappa$ we have $\Schw(\psi_L)\equiv0\bmod p^\kappa$
(equation~\cite[(4.5)]{W2}), that is, $\psi_L\in H(O(K))$. So
$e'\in G(\mathfrak p_\kappa\otimes O(K))$ by Lemma~\ref{fil:lem:0.1}, since
$O(K)$ is $p$-torsion free. The solution $f$ may be taken in
$G(\mathfrak p_\kappa\otimes\cdot)$, by Theorem~\ref{fil:thm:4.1} for
$\mathfrak l=\mathfrak p_\kappa/p^M$. Its image is the image of the local
group in a normalized chart (\cite[Theorem~1.1]{W2}), up to conjugation by
a constant jet of $\exp\mathfrak p_\kappa$, and it is $\exp\mathfrak p_\kappa$
if and only if (I$'$) holds (Lemma~\ref{fil:lem:Iprime}).

\emph{Case (C), $M=1$.} Here $e'$ is the jet of the inverse of
$x'\mapsto\tilde\psi(xx')/x$ over $K$ (equation~\eqref{fil:eq:2.1}).

In both cases put $P_c=\{\sum c_\gamma t^{-\gamma}:\ \gamma\le c\}$ and
\[
 \mathcal N_s=\Bigl\{\sum_Wc_W\ell_W:\ c_W\in P_{sW}\Bigr\}\qquad(s\ge0).
\]
Then $e'\in\mathcal N_D$, because the coefficient of $\ell_W$ is $L^W$ (resp.\
$x^W$) times a polynomial in the $f_j\in P_0$. The set $\mathcal N_s$ is a Lie
subring, stable under $\partial$, Campbell--Hausdorff products,
$\AdW(G(\mathcal N_s))$ and $\delta$. Also $\sigma^{\pm1}\mathcal N_s=\mathcal N_{p^{\pm1}s}$,
and $\mathcal N_s\subseteq\mathcal N_{s'}$ for $s\le s'$.

\begin{lemma}[special form]\label{fil:lem:4.4}
The reduction of $e'$ modulo $p^M$ is defined over $K_0=k_0((u_X))$ for a
finite field $k_0$. There are a special
$e_0\in G(\mathfrak p\otimes O_M(K_0))\cap\mathcal N_D$ and
$x\in G(\mathfrak p\otimes O_M(K_0))\cap\mathcal N_{D/p}$ with
$e'=\sigma(x)\circ e_0\circ x^{-1}$. The homomorphism
$\Gamma_{K_0}\to\mathcal J(\Z/p^M)$ of $e_0$ is that of the tower. The image of
$\Gamma_K$ is $G(\mathfrak g)$ with $\mathfrak g\subseteq\mathfrak p_M$, the
image of $\Gamma_K^v$ is $\exp I(v)$, and $I(v)\otimes W_M(\Fpbar)$ is the
smallest $\sigma$-stable ideal of $\mathfrak g\otimes W_M(\Fpbar)$ containing
the coefficients $\mathfrak F_N(e_0)_\gamma$, $\gamma\ge v$, for
$N\ge N^*(v)$.
\end{lemma}

\begin{proof}
Induction on the weight $W$. Suppose the coefficient $c\in P_{DW}$ of
$\ell_W$, resp.\ of the generator of $\mathfrak p$ in weight $W$, is not
special. Write $c=c^{\rm sp}+\sigma(b)-b$ with $b\in P_{DW/p}$. A term
$\beta t^{-ap^i}$ with $i\ge1$ and $p\nmid a$ equals
$\sigma^{-i}(\beta)t^{-a}+\sigma(b)-b$ with
$b=\sum_{1\le j\le i}\sigma^{-j}(\beta t^{-ap^i})$. A term of positive
exponent is $\sigma(b)-b$ with $b=-\sum_{j\ge0}\sigma^j(\cdot)$. A constant is
reduced to the form $\alpha_0k_0$ by a constant $b$. Replace $e'$ by
$\sigma(\exp(b\ell_W))^{-1}\circ e'\circ\exp(b\ell_W)$. It lies in
$\mathcal N_D$, and only the weights at least $W$ change. By
Lemma~\ref{fil:lem:4.3} the homomorphism of $e_0$ is that of the tower. For
$v>0$, $\Gamma^v_{K_0}$ lies in the inertia group $\Gamma_K$, and the upper
numbering is unchanged by the unramified extension $K_0\Fpbar/K_0$ and by
completion. Theorem~\ref{fil:thm:4.1} and Lemma~\ref{fil:lem:4.2} give the
rest.
\end{proof}

\subsubsection*{Profiles}
In case (Z) let $b_i$ be the numbers of Section~\ref{fil:sec:newtondata}, not
capped, and $\beta_i=b_i/D\ge0$. Put $\nu_1(\xi)=0$ for $\xi\le1$ and $\infty$
for $\xi>1$, and for $2\le W\le p-1$
\[
 \nu_W(\xi)=\#\{i\ge0:\ W-\beta_i<\xi\}\quad(\xi\le W),\qquad\nu_W(\xi)=\infty\quad(\xi>W),
\]
except that, when $\kappa=0$ and $p\ge5$, $\nu_{p-1}(\xi)=0$ for $\xi\le p-1$
and $\infty$ for $\xi>p-1$. Put $\nu^+_W(\xi)=\nu_W(\max(\xi,0))$. These
functions are nondecreasing, $\nu_W(0)=n_W$, $\nu_W(\xi)=0$ for $\xi\le0$ if
$b_0\le2D$, and $\nu_W=0$ on $\xi\le W$ if $\kappa=\varepsilon$. For $s>0$ let $\mathcal N^\nu_s$ be the set of
$\sum_Wc_Wg_W$, $c_W=\sum_\gamma c_{W,\gamma}t^{-\gamma}$ with exponents in
$\Z[1/p]$ and coefficients in $W_M(\Fpbar)$, such that
$v_p(c_{W,\gamma})\ge\nu_W(\gamma/s)$ for all $W,\gamma$. Let
$\mathcal N^{\nu+}_s\subseteq\mathcal N^\nu_s$ be defined in the same way with
$\nu^+$. So $\mathcal N^\nu_s\subseteq\mathcal N_s\cap(\mathfrak p\otimes\cdot)$,
with equality for $\kappa=0$. In words, modulo $p^{i+1}$ the coefficient of
$g_W$, $W\ge2$, has only exponents at most $s(W-\beta_i)$. An element of
$\mathcal N^\nu_s$ all of whose exponents are nonnegative lies in
$\mathcal N^{\nu+}_s$, and its coefficient of $g_W$ is divisible by
$p^{n_W}$.

\begin{lemma}\label{fil:lem:P}
\leavevmode
\begin{enumerate}
\item[(P1)] $\mathcal N^\nu_s$ and $\mathcal N^{\nu+}_s$ are Lie subrings,
stable under $\partial$, with $\sigma^{\pm1}\mathcal N_s=\mathcal N_{p^{\pm1}s}$
for both, and $\mathcal N^{\nu+}_s$ increases with $s$. Hence both are stable
under Campbell--Hausdorff products, $\exp$ of each is a group,
$\delta(\exp\mathcal N)\subseteq\mathcal N$ for both, and
$\AdW(\exp\mathcal N^{\nu+}_{s'})$ preserves $\mathcal N^{\nu+}_s$ for
$s'\le s$.
\item[(P2)] $\log e'\in\mathcal N^\nu_D$.
\item[(P3)] In Lemma~\ref{fil:lem:4.4} one can take
$x\in\exp(\mathcal N^\nu_D\cap\mathcal N^\nu_{D/p})$ with integral exponents,
and then $\log e_0\in\mathcal N^{\nu+}_D$. So modulo $p^{i+1}$, $e_0$ has no
component of weight $W\ge2$ when $b_i>WD$.
\end{enumerate}
\end{lemma}

\begin{proof}
(P1) The structure constants of $\mathfrak p$ in the basis $g_W$ are
integers, and $[g_1,g_1]=0$. Consider a product
$c_{W_1,\gamma_1}c'_{W_2,\gamma_2}$ contributing to the weight $W=W_1+W_2$ and
the exponent $\gamma_1+\gamma_2$, with $W_1\ge2$. Put
$\delta_j=W_j-\gamma_j/s\ge0$. Then
$\nu_W\bigl((\gamma_1+\gamma_2)/s\bigr)=\#\{i:\beta_i>\delta_1+\delta_2\}\le\#\{i:\beta_i>\delta_1\}=\nu_{W_1}(\gamma_1/s)$.
For $\nu^+$ use $\gamma_j^+=\max(\gamma_j,0)$ in place of $\gamma_j$, since
$(\gamma_1+\gamma_2)^+\le\gamma_1^++\gamma_2^+$ and $\nu_W$ is nondecreasing.
For the monotonicity in $s$: $\nu^+_W(\gamma/s)$ is nonincreasing in $s$ for
$\gamma>0$ and constant for $\gamma\le0$.

(P2) For $\kappa=\varepsilon$ this is $e'\in\mathcal N_D$. Let
$\kappa<\varepsilon$. If $\kappa=0$, then $p\ge5$, the weight $p-1$ carries
only the exponent bound of $\mathcal N_D$, and the argument below is used for
the weights $2\le W\le p-2$. First,
$\Schw(G)/p^\kappa=\sum_k\varsigma_kx^k$ with
$\varsigma_k=L^{k+2}\sum_m(F_{2,m}/p^\kappa)\binom{m-2}kg_*^m$
(equation~\cite[(4.5)]{W2}). Here $v_p(F_{2,m}/p^\kappa)\ge i+1$ for
$m<k_{\kappa+i}$, $g_*\in t^d\WFp[[t]]$ and $L^{k+2}\in P_{(k+2)D}$. So
$\varsigma_k$ satisfies the bound of weight $k+2$:
$v_p(\varsigma_{k,\gamma})\ge\nu_{k+2}(\gamma/D)$. Second, the jet $h=G^{-1}$
has its coefficient of $x^{j+1}$ in $P_{jD}$, and
$\Schw(h)=-(\Schw(G)\circ h)\,h'^2$. So the coefficient of $x^k$ in
$\Schw(h)/p^\kappa$ satisfies the same bound, by the argument of (P1). Third,
let $E=\log h=\sum_WE_Wg_W$ with $E_W\in P_{WD}$, and $h_\tau=\exp(\tau E)$.
From $h_{\tau+\epsilon}=(\mathrm{id}+\epsilon E)\circ h_\tau+O(\epsilon^2)$ and
the cocycle rule, $\frac d{d\tau}\Schw(h_\tau)=\bigl(\tfrac16E'''\circ h_\tau\bigr)h_\tau'^2$.
So
\begin{gather*}
 \frac{\Schw(h)}{p^\kappa}=\int_0^1\Bigl(\frac{E'''}{6p^\kappa}\circ h_\tau\Bigr)h_\tau'^2\,d\tau,\\
 \frac{E'''}{6p^\kappa}=\sum_{W\ge2}\upsilon_WE_W\,x^{W-2},\\
 \upsilon_W=\tbinom{W+1}3p^{e_W-\kappa} .
\end{gather*}
Here $\upsilon_W$ is a unit for $2\le W\le p-1$ if $\kappa\ge1$, and for
$2\le W\le p-2$ if $\kappa=0$. This is why the weight $p-1$ is taken out of the
profile when $\kappa=0$.

The coefficient of $x^{j+1}$ of $h_\tau$ is a polynomial in $\tau$ of degree
at most $j$, isobaric of weight $j$ in the $p^{e_W}E_W$. So the coefficient of
$x^{W-2}$ of the integrand has degree at most $W-2\le p-3$ in $\tau$, the
integration introduces only denominators prime to $p$, and
\[
 [x^{W-2}]\frac{\Schw(h)}{p^\kappa}=\upsilon_WE_W+\sum_{2\le W'<W}E_{W'}\cdot\bigl(\text{an element of }P_{(W-W')D}\bigr).
\]
By induction on $W$ and the argument of (P1), $E_W$ satisfies the bound of
weight $W$.

(P3) In the step of weight $W$ of Lemma~\ref{fil:lem:4.4} take for $c$ the
coefficient of $g_W$ in the logarithm of the current element. It lies in
$\mathcal N^\nu_D$ by induction. A term $\beta t^{-\gamma}$ of $c$ with
$\gamma=ap^i>0$ contributes to $b$ the terms $\sigma^{-j}(\beta)t^{-\gamma/p^j}$,
$1\le j\le i$, and
$v_p(\beta)\ge\nu_W(\gamma/D)\ge\nu_W\bigl(\gamma/(p^{j-1}D)\bigr)\ge\nu_W\bigl(\gamma/(p^jD)\bigr)$.
These terms satisfy the bounds of $\mathcal N^\nu_{D/p}$ and of
$\mathcal N^\nu_D$. A term $\beta t^{-\gamma}$ with $\gamma<0$ contributes
$-\sigma^j(\beta)t^{-p^j\gamma}$, $j\ge0$, and
$p^{j+1}\gamma<p^j\gamma\le\gamma$, so both bounds hold again. A constant
$\beta$ is reduced by a constant $b$ with $v_p(b)\ge v_p(\beta)$. So
$b\,g_W\in\mathcal N^\nu_D\cap\mathcal N^\nu_{D/p}$,
$\sigma(b)g_W\in\mathcal N^\nu_{pD}\cap\mathcal N^\nu_D$, and the new element is
again in $\exp\mathcal N^\nu_D$ by (P1). At the end $\log e_0\in\mathcal N^\nu_D$
has only nonnegative exponents, since $e_0$ is special. So it lies in
$\mathcal N^{\nu+}_D$.
\end{proof}

\subsection{The column formula}\label{fil:sec:column}

Let $2\le w\le p$. Let $e_0$ be the special form of the datum
with constant term zero, at full Witt precision
(Section~\ref{fil:sec:datum}), and write
\[
 \log e_0=\sum_{1\le a\le H,\ p\nmid a}D_{a0}\,t^{-a},\qquad
 D_{an}=\sigma^nD_{a0}\in\mathfrak p^{(w)}\otimes\WFp .
\]
For $\gamma\in\Z[1/p]$, $\gamma>0$, put
\begin{equation}\label{fil:eq:Fgamma}
 F_\gamma=\sum p^{n_1}a_1\,\eta(n_1,\dots,n_k)\,
 \bigl[\cdots\bigl[D_{a_1n_1},D_{a_2n_2}\bigr],\dots,D_{a_kn_k}\bigr],
\end{equation}
the sum over $1\le k\le w$, integers $a_i\in[1,H]$ prime to $p$, and integers
$n_1\ge0$, $n_1\ge n_2\ge\cdots\ge n_k$ with $\sum_ia_ip^{n_i}=\gamma$. Here
$\eta(n_1,\dots,n_k)=1/\prod(\text{sizes of the maximal blocks of equal }n_i)!$.
The sum is finite (Lemma~\ref{fil:lem:levels}). Let
$\beta_w=\min\{i:\ p^i>wH\}$, $c_w=(w+1)\beta_w$ and
$L_*=w(c_w+\beta_w+w^2+1)$. For $v>0$ put
$m_\gamma(v)=\min\{j\ge0:\ p^j\gamma\ge v\}$ and
\[
 \mathcal E_w(v)=\{\gamma\in[1,H]\cap p^{-L_*}\Z:\ \gamma\ge v\ \text{or}\ \gamma>H/p\}.
\]
Put $\mathcal E_w(0^+)=[1,H]\cap p^{-L_*}\Z$ and $m_\gamma(0^+)=0$. Write
$R=\WFp$.

At a tied exponent the sum defining the single residue $F_\gamma$ is
taken before forming columns, so cancellations inside a residue and
dependences between columns are both retained. The restriction
$\gamma>H/p$ on the scaled columns cannot be dropped. The identity
$F_{p\gamma}=p\sigma F_\gamma$ holds for $p\gamma>H$
(Section~\ref{fil:sec:column}) but not in general for $p\gamma\le H$. Example~\ref{fil:ex:4.4A} shows that
scaling every column can change the lattice.

The orders and the jumps follow from~\eqref{fil:eq:0.11} by linear algebra.
Put the columns of~\eqref{fil:eq:0.11} in a matrix in the $g_W$ coordinates.
For the scaled period $p^M$ append $p^M$ times the identity matrix. For the
ordinary period $p^M$ first multiply row $W$ by $p^{e_W}$, then append the
same identity block. Let $\Delta(v)$ be the minimum valuation of a
$w$-rowed minor of the augmented matrix, and define $\Delta(v^+)$ in the same
way after replacing $\gamma\ge v$ in $\mathcal E_w(v)$ and $p^j\gamma\ge v$ in
$m_\gamma(v)$ by the strict inequalities. Write $\Gamma^v_{\le w,M}$ for the
image of $\Gamma_K^v$ modulo $p^M$ in the chosen coordinates.

\begin{corollary}\label{fil:cor:0.12}
In the situation of Theorem~\ref{fil:thm:column},
\begin{equation}\label{fil:eq:0.12}
 \log_p\bigl|\Gamma^v_{\le w,M}\bigr|=wM-\Delta(v),\qquad
 \log_p\bigl[\Gamma^v_{\le w,M}:\Gamma^{v+}_{\le w,M}\bigr]=\Delta(v^+)-\Delta(v).
\end{equation}
The graded exponents of the image of $\Gamma_K$ in ordinary coordinates
through weight $w$ are the successive differences of the minimum valuations
of the minors on the first $j$ rows at $0^+$, computed without the identity
block. A Hermite basis of the column lattice in the $g_W$ coordinates descends
to $\Zp$, and its exponentials generate $G_w(v)$.
\end{corollary}

The Newton data of $F_2/p^\kappa$ alone do not determine these groups. This
holds even with $\varpi$, $\alpha$ and the whole reduced derivative fixed,
by \cite[Proposition~5.5]{W2}(4) and its variant with the term $T^{115}$ added, in the last paragraph of the proof of that item.

This subsection proves Theorem~\ref{fil:thm:column} and
Corollary~\ref{fil:cor:0.12}. The ideal generators of
Theorem~\ref{fil:thm:4.1} are infinitely many. We show that only finitely many
residues matter, that the ideal they generate is already spanned by their
Frobenius translates, and that beyond the index $H$ the residues scale.

The column formula is stated through weight $p$. Below weight $p$ the lattice
$\mathfrak p_\kappa$ has class $p-2$, and its exponential has only unit
denominators. At weight $p$ the class rises to $p-1$, which is still below $p$,
but the time-one flow has the denominator $p!$. By
Lemma~\ref{fil:lem:explog}(a) this denominator does no harm, so that
Abrashkin's theory applies through weight $p$.

For the weight $p$ itself, $\exp(cg_p)(z)\equiv z+cp^{e_p}z^{p+1}\bmod z^{p+2}$,
since $(cg_p)^2(z)$ has degree at least $2p+1$. So the pure flow at weight $p$
is the elementary term to this precision. Hence the argument of
Lemma~\ref{fil:lem:0.1} and the pole bound $\mathcal N_D$ apply through weight
$p$, to the lattice $\mathfrak p^{(w)}$ and its finite quotients.

\emph{Zero constants and one chart.} Perform the reductions of
Lemma~\ref{fil:lem:4.4} over $R=\WFp$, solving the constant equation by
successive Witt digits so that the remaining constant is zero. The pole
bounds persist. Each finite precision descends to finite constants after
enlargement, since the number of weight reductions is bounded, positive series
use no new constants, and each digit has finitely many constant equations. So
Theorem~\ref{fil:thm:4.1} applies at each period with $D_{00}=0$, to the Lie
algebra generated after scalar extension by the Frobenius translates of the
$D_{a0}$ at that period, descended to $\Zp$. The special torsor can be solved
inside its group, and its image fills that group by the additive
Artin--Schreier test on the quotient by brackets and $p$, since a nonzero
functional there sees a prime-to-$p$ pole. This gives surjectivity on inertia.
Compatible solutions exist for all periods by compactness of the finite
solution sets. They give a chart for the original datum by the gauge
identity. Changes among these solutions are inner in the image and preserve
its ideals, so the same residues serve at every period. Descent of a
Frobenius-stable submodule of $R^w$ follows by triangular elimination over
the discrete valuation ring $R$: normalize a first pivot to a power of $p$,
reduce the entries below it against later pivots using Teichm\"uller digits,
and repeat. Uniqueness forces all entries into $R^{\sigma}=\Zp$. For finite
precision apply this to the inverse image containing $p^MR^w$.

\emph{Residues and transport operators.} For every $\gamma>0$ let $F_\gamma$
be the sum~\eqref{fil:eq:Fgamma}, now with all integer levels $n_i$ allowed
below $n_1\ge0$, that is, \eqref{fil:eq:4.1} with no lower cutoff. For
$\beta>0$ define the operator $T_\beta$ by the same sum with all levels
allowed, without the multiplier $a_1p^{n_1}$, and with the bracket replaced by
$X\mapsto[\cdots[X,D_{a_1n_1}],\dots,D_{a_jn_j}]$. The equal-level factorials
remain. At most $w$ entries occur, since longer brackets vanish.

\Needspace{10\baselineskip}
\begin{lemma}\label{fil:lem:levels}
Recall $p^{\beta_w}>wH$ and $c_w=(w+1)\beta_w$. Let $k\in\Z$, let $\delta>0$ be
a multiple of $p^k$, and let $0\le\beta<p^{k-c_w}$. Every descending
presentation $\sum a_ip^{n_i}$ of $\delta+\beta$, with $1\le a_i\le H$ prime to
$p$, splits uniquely into a presentation of $\delta$ followed by one of
$\beta$, and the levels of the part presenting $\delta$ are at least
$k-c_w$. Every presentation of $\beta>0$ has levels below $k-c_w$. Hence each
sum $F_\gamma$ and each $T_\beta$ is finite, and for $k\le0$
\[
 F_{\delta+\beta}=T_\beta F_\delta\quad(0<\beta<p^{k-c_w}),\qquad T_{p\beta}=\sigma T_\beta .
\]
The same factorization holds with a lower cutoff below $k-c_w$, truncating
only $T_\beta$.
\end{lemma}

\begin{proof}
A presentation has at most $w$ entries. Among the $w+1$ consecutive blocks of
$\beta_w$ levels immediately below $k$, some block $[l-\beta_w,l)$ contains no
level. The terms below it sum to less than $wHp^{l-\beta_w}<p^l$, while all
others are multiples of $p^l$. Since $\delta$ is a multiple of $p^k$ and
$\beta<p^{k-c_w}\le p^l$, the lower sum equals $\beta$. For $\beta=0$ this
shows that all levels of a presentation of $\delta$ are at least
$k-c_w$. Conversely every presentation of $\beta>0$ has all levels below
$k-c_w$, since one term $a_ip^{n_i}\ge p^{n_i}$. So concatenation works, and no
block of equal levels crosses the split. Hence the factorials factor, and the
multiplier $a_1p^{n_1}$ belongs to the head. For $T_{p\beta}=\sigma T_\beta$
shift all levels by one. Finiteness of $F_\gamma$ follows by writing
$\gamma=\delta+\beta$ with $\delta$ the multiple of $p^k$ below $\gamma$ for
$k$ very negative, since presentations of $\delta$ have bounded levels.
\end{proof}

\emph{Orbits.} Let $x$ be an element of a free $R$-module of rank $d_0$ with
coordinatewise Frobenius. Then any $d_0$ consecutive translates
$\sigma^ix,\dots,\sigma^{i+d_0-1}x$ span the whole two-sided orbit span. Indeed
the orbit span is free of rank at most $d_0$, and Frobenius is bijective on
it. Modulo $p$ in this span, a dependence of the next translate on the
preceding consecutive ones makes their span stable, by semilinearity and
bijectivity. Now apply Nakayama's lemma. The same holds for operators, with
$d_0=w^2$.

\begin{proof}[Proof of Theorem~\ref{fil:thm:column} and Corollary~\ref{fil:cor:0.12}]
Fix $v>0$. Let $J$ be the $R$-span of all Frobenius translates of the
$F_\delta$, $\delta\ge v$.

\emph{$J$ is an ideal of the image algebra.} For $a$ prime to $p$, the split
of Lemma~\ref{fil:lem:levels} with $\beta=ap^{-r}$ puts
$(\sigma^{-r}T_a)F_\delta$ in $J$ for every sufficiently large $r$. By the
orbit observation, $J$ is stable under every translate of $T_a$, applied to
every translate of $F_\delta$. Write $A_{an}X=[X,D_{an}]$. Then $\sigma^nT_a$
is $A_{an}$ plus sums of products of two or more such operators, since the
only one-letter presentation of $a$ has level zero. Replace each remaining
$A$ by its $T$ minus its longer words, first modulo products of length two,
then three, up to length $w$, where products vanish. This expresses $A_{an}$
in the algebra generated by the translates of $T_a$. So $J$ is stable under
all $\mathrm{ad}(D_{an})$.

\emph{$J$ is the upper ideal.} Modulo any period each fixed $F_\gamma$ is
eventually the coefficient~\eqref{fil:eq:4.1}, so $J$ maps into the upper
ideal of Lemma~\ref{fil:lem:4.4}. Conversely, consider a truncated
coefficient $\mathcal F^0_{\gamma,-N}$, $\gamma\ge v$, and one of its
presentations. The possible head sums strictly below $v$ stay a positive
distance from $v$. Otherwise a sequence of them approaching $v$ from below
has, after extraction, fixed letters and each level either constant or
tending to $-\infty$, since positive terms bound the levels from above, and
then the constant terms would already sum to $v$, which is impossible.
Choose a negative upper endpoint so far down that all tails below it are
smaller than this distance. Among $w+1$ blocks of length $c_w+\beta_w$ below
that endpoint one is empty. At its upper end $k$ the head $\delta$ is a
multiple of $p^k$ and the tail is less than $p^{k-c_w}$, so $\delta\ge v$.
Choose $N$ so large that $-N\le k-c_w$ even at the last block. Then the whole
coefficient is $F_\delta$ acted on by a truncated transport, or equals
$F_\delta$. For a fixed split level all presentations of $\gamma$ split at the
same place, since $\gamma$ modulo $p^k$ is less than $p^{k-c_w}$. So the
coefficient belongs to $J$ by ideal stability. Theorem~\ref{fil:thm:4.1}
gives equality at each period.

\emph{Scaling above $H$.} If $\gamma>H$, the differentiated level of every
presentation of $\gamma$ is positive, since a highest level zero contributes
at most $D$ times the sum of the weights, that is, at most $H$. Shifting all
levels of a presentation of $\gamma$ with $n_1\ge1$ down by one gives a
presentation of $\gamma/p$ with the same block sizes and the factor
$p^{n_1}=p\cdot p^{n_1-1}$. So $F_\gamma=p\sigma F_{\gamma/p}$ for $\gamma>H$.
Write each $\delta>H$ uniquely as $\delta=p^j\gamma$ with $\gamma\in(H/p,H]$
and $j\ge1$. Then $F_\delta=p^j\sigma^jF_\gamma$, and $\delta\ge v$ if and only
if $j\ge m_\gamma(v)$. So $J$ is the $R$-span of all translates of the
$F_\gamma$, $v\le\gamma\le H$, and of the $p^m\sigma^iF_\gamma$,
$H/p<\gamma<v$, $m=m_\gamma(v)\ge1$. Conversely
$p^m\sigma^mF_\gamma=F_{p^m\gamma}$ with $p^m\gamma\ge v$.

\emph{Shortening the list on $[1,H]$.} Consider a nonzero residue $F_\gamma$
with $\gamma\le H$ and one of its presentations. If its lowest level is below
$-L_*$, then the nonpositive levels, together with $0$, have a successive gap
larger than $c_w+\beta_w+w^2$. Let $k\le0$ be its upper end and $\beta$ the
lower sum. Then $0<p^{w^2}\beta<p^{k-c_w}$, so by Lemma~\ref{fil:lem:levels},
for $1\le j\le w^2$,
\[
 F_{\delta+p^j\beta}=(\sigma^jT_\beta)F_\delta .
\]
These indices are larger than $\gamma$ and at most $H$, since $H$ and
$\delta$ lie on the $p^k$ grid. Their columns span $F_{\delta+\beta}$ by the
orbit observation for operators. Each new index has strictly smaller
denominator, since $\delta$ lies on the grid and the tail stays strictly
between $0$ and $p^k$. An index with denominator larger than $p^{L_*}$ has
such a low level in every presentation. The replacement respects the index
set. If $\gamma\ge v$, the new indices exceed $\gamma$. If $H/p<\gamma<v$,
they lie in $(\gamma,H]$, and $m_{\gamma'}(v)\le m_\gamma(v)$ for
$\gamma'>\gamma$, so $p^{m_\gamma(v)}F_\gamma$ lies in the span of the
$p^{m_{\gamma'}(v)}\sigma^iF_{\gamma'}$. Induction on the denominator, the
scaling identity and the orbit observation, by which $w$ consecutive
translates of $p^mF_\gamma$ span its orbit, give~\eqref{fil:eq:0.11}. This
holds also at $0^+$, since all positive indices are at least $1$.

The orders in~\eqref{fil:eq:0.12} follow by the elementary divisor theorem,
and the successive differences give the indices of the kernels of the leading
coordinates. The additive basis exponentiates to group generators by the
correspondence for class less than $p$. This proves
Corollary~\ref{fil:cor:0.12}.
\end{proof}

The restriction $\gamma>H/p$ on the scaled columns in~\eqref{fil:eq:0.11}
cannot be dropped, as the following example shows.

\begin{example}\label{fil:ex:4.4A}
Let $p=3$, $\Phi=[2]T^2$ and $w=3$, so $\tau=2$, $\kappa=0$, $d=2$, $D=5$,
$H=15$, $g_W=\ell_W$ for $W\le3$, and $[\ell_2,\ell_1]=\ell_3$. For $j\ge0$ and
$v\in3^j(35/3,15]$, $3^{j+1}F_5\notin I_3(v)\otimes R$. Since $m_5(v)=j+1$, the
list obtained from~\eqref{fil:eq:0.11} by scaling every $\gamma\in[1,H]$ with
the multiplier $p^{m_\gamma(v)}$ contains $3^{j+1}F_5$, so its span is strictly
larger than $I_3(v)\otimes R$.
\end{example}

\begin{proof}
\emph{Reduction to $j=0$.} For $v>H/p$, $I_3(3v)=3I_3(v)$
by~\eqref{fil:eq:0.11}. For every $\gamma\in[1,15]$,
$m_\gamma(3v)=m_\gamma(v)+1$, since $\gamma\ge v$ implies $\gamma\le15<3v\le3\gamma$.
So the fully scaled list at $3v$ is $3$ times the one at $v$. Let
$v\in(35/3,15]$.

(i) \emph{The residues.} As in the proof of Corollary~\ref{fil:thm:C.1},
$e'\in G(\mathfrak m)$, where now $\mathfrak m$ is the Lie ring of the
$\sum\nolimits_{W\le3}c_W\ell_W$ with $c_W\in t^{-5W}\WFp[[t^{10}]]$. The exponents of
weight $W$ are $\equiv-5W\bmod10$, a condition stable under brackets and
under $\sigma$, since $-15W\equiv-5W\bmod10$. The reductions of
Lemma~\ref{fil:lem:4.4} respect it: a term $\beta't^{-a3^i}$ is replaced by
$\sigma^{-i}(\beta')t^{-a}$, with the same residue of $a\bmod10$ up to the factor
$3^{-i}\equiv1\bmod2$, all exponents here being multiples of $5$, and
nonnegative exponents are removed by gauges of the same weight. So $D_{a0}$
has a component of weight $W$ only if $a\le5W$, $3\nmid a$ and
$a\equiv-5W\bmod10$: $a=5$ for $W=1,3$ and $a=10$ for $W=2$. Write
$D_{5,0}=\alpha'\ell_1+\delta'\ell_3$ and $D_{10,0}=\beta'\ell_2$, all other $D_{a0}$
being $0$. In weights at most $2$ the logarithmic derivative of $e_0=\exp E$ is
$\partial E$, since $[\ell_1,\ell_1]=0$, so $c_{1,5}=5\alpha'$ and
$c_{2,10}=10\beta'$. Lemma~\ref{fil:lem:claim2}, applied in weights at most
$p-1=2$, where the reductions in weight $3$ do not interfere, gives
$\alpha'\equiv-l\,f_1(0)=-l/2$ and
$\beta'\equiv-\tfrac12l^2\xi_2(\psi_2)=l^2/4\bmod3$, with $l\in\WFp^\times$ the
leading coefficient of $L$ and $\xi_2(\psi_2)=\frac{1-\tau^2}6=-\frac12$. So
$\alpha'\equiv u_1l$ and $\beta'\equiv u_2l^2\bmod3$ with $u_1,u_2\in\Z_3^\times$.

(ii) \emph{The columns.} Every presentation in~\eqref{fil:eq:4.1} uses letters
$5\cdot3^n$, of weights $1$ and $3$, and $10\cdot3^n$, of weight $2$. A nonzero
bracket of total weight at most $3$ has one entry, or two entries of weights
$1$ and $2$, as entries of weight $1$ commute. Hence $F_\gamma$ has a weight-one
component only for $\gamma\in\{5\cdot3^n\}$. For $\gamma\in(35/3,15]$, one entry
$5\cdot3^n$ in this interval forces $n=1$. Two entries
$5\cdot3^{n'}+10\cdot3^{n''}$ in this interval force $n'=n''=0$. Indeed, if
$n'\ge1$ or $n''\ge1$ the sum exceeds $15$, if $n''<0$ and $n'\le0$ it is at
most $5+\frac{10}3$, and if $n'<0$ and $n''\le0$ it is at most
$10+\frac53=\frac{35}3$. So $F_\gamma=0$ for $\gamma\in(35/3,15)$, and
\begin{align*}
 F_{15}&=3\cdot5\,\sigma(D_{5,0})+\tfrac{10}2[D_{10,0},D_{5,0}]+\tfrac52[D_{5,0},D_{10,0}]\\
 &=15\,\sigma(\alpha')\ell_1+\bigl(15\,\sigma(\delta')+\tfrac52\alpha'\beta'\bigr)\ell_3 ,
\end{align*}
the bracket being truncated at weight $3$, with $\eta=\frac12$ for the two equal
levels. Also $F_5=5D_{5,0}$, since a first entry has value at least $5$, so the
weight-one coordinate of $F_5$ is $5\alpha'$. By~\eqref{fil:eq:0.11},
$I_3(v)\otimes R$ is spanned by the $\sigma^iF_{15}$ and the $3\sigma^iF_\gamma$,
$5<\gamma<v$. The latter have zero weight-one coordinate and all coordinates
in $3R$.

(iii) \emph{An invariant.} On $M=\{x=\sum_Wx^{(W)}\ell_W:\ x^{(1)}\in3R\}$
define the $R$-linear map
$\lambda(x)=x^{(3)}-\tfrac{u_2}2\,x^{(1)}/3\bmod3\in\Fpbar$. Since
$\sigma(x)\equiv x^3\bmod3$, $F_{15}^{(1)}/3=5\sigma(\alpha')\equiv5u_1l^3$ and
$F_{15}^{(3)}\equiv\frac52u_1u_2l^3\bmod3$. So $\lambda(F_{15})=0$, and
$\lambda(\sigma^iF_{15})=\sigma^i\lambda(F_{15})=0$, as $u_2\in\Z_3$. Also
$\lambda(3\sigma^iF_\gamma)=0$. Hence $\lambda$ vanishes on
$I_3(v)\otimes R\subseteq M$. But $3F_5\in M$ and
$\lambda(3F_5)\equiv-\frac{u_2}2\cdot5\alpha'\equiv-\frac52u_1u_2\,l\not\equiv0\bmod3$.
\end{proof}

In this example the weight-three level-zero bracket $\alpha'\beta'$ at
$t^{-15}$ has degree $3=p$ in $l$, like $\sigma(\alpha')$, and this is what the
restriction $\gamma>H/p$ records.

\subsection{Ideals generated by transported differentials}\label{fil:sec:simpl}
Let either (Z) hold, with $\kappa\ge0$ and $M\ge1$ arbitrary, or (C) hold
with $M=1$ and the image of $\Gamma_K$ in $\mathcal J(\Fp)$ equal to
everything. In case (C) this holds for $\mu\le p-3$, and for $\mu=p-2$ when
the weight-$2$ step is nontrivial (Section~\ref{fil:sec:A4}). Put
$\mathfrak p=\mathfrak p_\kappa$ in case (Z) and $\mathfrak p=\cL$ in case
(C), $\mathfrak p_M=\mathfrak p/p^M\mathfrak p$, and
$\mathfrak p_{\ge W}=\mathfrak p_{\kappa,\ge W}$. For real $x$ let
$\mathfrak p_{\ge x}=\bigoplus_{W\ge x}\Zp g_W$, which is $0$ for $x>p-1$. Let
$e'\in G(\mathfrak p\otimes O_M)$ be the datum of
Section~\ref{fil:sec:datum}, that is, the cocycle $G^{-1}$
of~\eqref{fil:eq:0.1} in the chart $1/R$, expanded in the Cohen ring. Let
$\Theta_N=\sum_\gamma t^{-\gamma}\Theta_{N,\gamma}$ be the series
\eqref{fil:eq:0.6}. For $v>0$ let $J_N(v)$ be the smallest $\sigma$-stable
ideal of $\mathfrak p_M\otimes\WFp$ containing $\Theta_{N,\gamma}$ for all
$\gamma\ge v$.

The image of $\Gamma_K$ in $G(\mathfrak p_M)$ is $\exp\mathfrak g$ for a Lie
subalgebra $\mathfrak g\subseteq\mathfrak p_M$. In case (Z),
$\mathfrak g=\mathfrak p_M$, that is, the image is
$\mathcal J_\kappa(\Z/p^M)$, if and only if (I$'$) holds. For every $v>0$ the
image of $\Gamma_K^v$ is $\exp I(v)$ for an ideal $I(v)$ of $\mathfrak g$
(Section~\ref{fil:sec:datum}).

\begin{proposition}\label{fil:thm:A.1}
Assume that the image is everything, that is, \textup{(I$'$)} in case
\textup{(Z)}. For every $v>0$, every sufficiently small $\varepsilon'>0$ and
every $N\ge N(v,\varepsilon')$,
\[
 I(v)\otimes\WFp+\mathfrak p_{\ge pv/D}\otimes\WFp
 =J_N(v-\varepsilon')+\mathfrak p_{\ge pv/D}\otimes\WFp .
\]
In particular $I(v)\otimes\WFp=J_N(v-\varepsilon')$ for $v>(1-\frac1p)D$.
\end{proposition}

So the ramification ideals are generated, modulo the weights at least
$pv/D$, by the coefficients of the logarithmic differential of the datum,
transported through the levels $\sigma^{-1}G,\dots,\sigma^{-N}G$. No normal
form is needed.

\emph{The image.} In case (Z) under (I$'$), $\mathfrak g=\mathfrak p_M$ by
Lemma~\ref{fil:lem:Iprime} and Lemma~\ref{fil:lem:4.4}. In case (C) this is
the hypothesis. It holds in case (C) whenever $\bar\xi_1,\bar\xi_2\ne0$, for
instance for $\mu\le p-3$, and whenever the weight-$2$ step is nontrivial.
Indeed by Theorem~\ref{fil:thm:B} and~\eqref{fil:eq:2.1} the image then
contains elements with leading terms $\ell_1$ and $\ell_2$, and $\ell_1,\ell_2$
generate $\cL/p$ because $[\ell_1,\ell_j]=(1-j)\ell_{j+1}\ne0$ for
$2\le j\le p-2$.

\begin{proof}[Proof of Proposition~\ref{fil:thm:A.1}]
By~\eqref{fil:eq:4.2} with $e=e_0$, $\mathfrak F_N(e_0)=T+C$ with
$T=\AdW(y_N)\Theta_N$, $y_N=\sigma^{-N}x^{-1}\in G(\mathfrak p\otimes\cdot)\cap\mathcal N_{D/p^{N+1}}$,
and $C=\AdW(f_N(e_0)^{-1})\delta(x)\in\mathcal N_{D/p}$, since
$f_N(e_0)\in\mathcal N_{D/p}$ and $\delta(x)\in\mathcal N_{D/p}$. So the
coefficient of $\ell_W$ in $C$ has only exponents $\gamma\le DW/p$, that is,
$C_\gamma$ has components only in the weights $W\ge p\gamma/D$:
\begin{equation}\label{fil:eq:4.3}
 \begin{gathered}
 \mathfrak F_N(e_0)_\gamma\equiv T_\gamma\pmod{\mathfrak p_{\ge p\gamma/D}\otimes\WFp}\quad(\gamma>0),\\
 \mathfrak F_N(e_0)_\gamma=T_\gamma\quad\bigl(\gamma>(1-\tfrac1p)D\bigr).
 \end{gathered}
\end{equation}
Write $\AdW(y_N)=\sum_\beta t^{\beta}A_\beta$. The $A_\beta$ are sums of
products of at most $p-2$ operators $\mathrm{ad}(z)$,
$z\in\mathfrak p\otimes\WFp$, of total weight at most $p-1$. So
$\beta\ge-(p-1)D/p^{N+1}>-\varepsilon_N$ with $\varepsilon_N:=D/p^N$, and
$T_\gamma=\sum_\beta A_\beta\Theta_{N,\gamma+\beta}$ lies in the ideal generated
by the $\Theta_{N,\gamma'}$, $\gamma'>\gamma-\varepsilon_N$. The same holds with
$T$ and $\Theta_N$ exchanged, since $\Theta_N=\AdW(y_N^{-1})T$. Let $J^0_N(v)$ be
the $\sigma$-stable ideal generated by the $T_\gamma$, $\gamma\ge v$. Then for
all $w'>0$
\begin{gather*}
 J^0_N(w')\subseteq J_N(w'-\varepsilon_N),\qquad J_N(w')\subseteq J^0_N(w'-\varepsilon_N),\\
 J^0_N(w')+\mathfrak a_{w'}=I(w')\otimes\WFp+\mathfrak a_{w'}\ \ (N\ge N^*(w')),
\end{gather*}
where $\mathfrak a_{w'}=\mathfrak p_{\ge pw'/D}\otimes\WFp$. The last relation
holds by~\eqref{fil:eq:4.3} and Lemma~\ref{fil:lem:4.4}, since
$\mathfrak a_{w'}$ is an ideal and $\mathfrak p_{\ge p\gamma/D}\subseteq\mathfrak p_{\ge pw'/D}$
for $\gamma\ge w'$. Now let $v>0$. The function $I$ is left continuous with
finitely many jumps, so there is $\eta>0$ with $I(w')=I(v)$ and
$\mathfrak a_{w'}=\mathfrak a_v$ for $w'\in[v-\eta,v]$, choosing $\eta$ so that
no integer lies in $[p(v-\eta)/D,pv/D)$. Let $0<\varepsilon'<\eta/2$,
$w_1=v-\varepsilon'/2$, $w_2=v-2\varepsilon'$, and
$N\ge\max(N^*(w_1),N^*(w_2))$ with $\varepsilon_N<\varepsilon'/2$. Then modulo
$\mathfrak a_v$
\begin{multline*}
 I(v)\otimes\WFp\equiv J^0_N(w_1)\subseteq J_N(w_1-\varepsilon_N)\subseteq J_N(v-\varepsilon')\\
 \subseteq J^0_N(v-\varepsilon'-\varepsilon_N)\subseteq J^0_N(w_2)\equiv I(v)\otimes\WFp .
\end{multline*}
For $v>(1-\frac1p)D$, $\mathfrak a_v=0$.
\end{proof}

\subsection{Scaling of the jumps at every weight}\label{fil:sec:scaling}

For $W\le p$ put $\vartheta_W=WD/p$, and for $W\ge p+1$ put
$\vartheta_W=WDp^{c'_W}$, where $c'_W$ is the defect of
Theorem~\ref{fil:thm:high}(c) at weight $W$.

\begin{corollary}[scaling of jumps]\label{fil:cor:scaling}
Let $W\ge1$ and $a\ge1$.
\begin{enumerate}
\item[(a)] If $u_{W,a-1}>\vartheta_W$, then $u_{W,a}=p\,u_{W,a-1}$.
\item[(b)] If $u_{W,a-1}\le\vartheta_W$, or $g_W$ has no jump at depth $a-1$,
then $u_{W,a}\le p\vartheta_W$, where $g_W$ may have no jump at depth $a$.
\end{enumerate}
So once a jump of $g_W$ exceeds $\vartheta_W$, at a depth $a_0$, all later jumps
are $u_{W,a}=p^{a-a_0}u_{W,a_0}$.
\end{corollary}

\begin{proof}
For $W=1$ this is $u_{1,a}=Dp^a$. Let $W\ge2$. For $v>\vartheta_W$ one has
$I_W(pv)=pI_W(v)$: for $W\le p$ by Theorem~\ref{fil:thm:column} at $w=W$, and
for $W\ge p+1$ by Theorem~\ref{fil:thm:high}(c) at $w=W$. Let
$v=u_{W,a-1}>\vartheta_W$. From $p^{a-1}g_W\in I_W(v)+p^a\mathfrak l_W$ we get
$p^ag_W\in I_W(pv)+p^{a+1}\mathfrak l_W$, so $u_{W,a}\ge pv$. Conversely, let
$v'>p\vartheta_W$ with $p^ag_W\in I_W(v')+p^{a+1}\mathfrak l_W$. Then
$v'/p>\vartheta_W$ and $I_W(v')=pI_W(v'/p)$, so $p^ag_W=pX+p^{a+1}Y$ with
$X\in I_W(v'/p)$, and $p^{a-1}g_W=X+p^aY$, since the lattice is torsion free.
So $u_{W,a-1}\ge v'/p$. Applied with $v'>pv$ this gives a contradiction, so
$u_{W,a}=pv$, which is (a). Applied with $v'>p\vartheta_W$ it gives
$u_{W,a-1}>\vartheta_W$, which is the contrapositive of (b).
\end{proof}

For $1\le W\le p-1$ one has $\vartheta_W=WD/p\le(1-\frac1p)D$. So
$u_{W,a}=p^au^\circ_W$ for all $a\ge0$ whenever $u^\circ_W>(1-\frac1p)D$, and
$u_{W,a}\le(p-1)D$ whenever $u_{W,a-1}\le WD/p$.
\section{Below weight \texorpdfstring{$p$}{p}: Newton data and weight two}\label{sec:newton}

Below weight $p$ the jets carry the Lie algebra $\mathfrak p_\kappa$ of
Section~\ref{fil:sec:lie}, and the jumps $u_{W,a}$ of the generators
$g_W=p^{e_W}\ell_W$ are defined at every depth. This section gives the upper
bound for every $\Phi$ by the Newton data of the Schwarzian series, the exact
values under a nondegeneracy condition, and the weight two at every depth, for
every $\kappa$ and every odd $p$. Throughout, case (Z) holds.

\subsection{Newton data}\label{fil:sec:newtondata}
Put
\[
 b_i=d\,k_{\kappa+i}\quad(0\le i\le\varepsilon-\kappa),\qquad b_i=0\quad(i\ge\varepsilon-\kappa),
\]
so $b_0\ge b_1\ge\cdots\ge0$ and $b_0=dk_0$. For $\kappa=\varepsilon$ all
$b_i=0$. The points $(i,b_i)$ are the Newton data of $F_2/p^\kappa$ in the
variable $t$. Put $u^\dagger_{1,a}=Dp^a$ and
\[
 u^\dagger_{W,a}=\max_{0\le i\le a}p^{a-i}(WD-b_i)\qquad(2\le W\le p-1),
\]
except that $u^\dagger_{p-1,a}=(p-1)Dp^a$ when $\kappa=0$ and $p\ge5$. Put
\[
 a^\dagger_W(v)=\#\{a\ge0:\ u^\dagger_{W,a}<v\}\quad(v>0),\qquad
 n_W=\#\{i:\ b_i>WD\}\ (W\ge2),\qquad n_1=0,
\]
with $n_{p-1}=0$ when $\kappa=0$ and $p\ge5$. The $b_i$ are not capped. So
$u^\dagger_{W,a}\le0$ is possible, exactly for $a<\#\{i:\ b_i\ge WD\}$, and
such $a$ are counted in $a^\dagger_W(v)$ for every $v>0$. One has
$u^\dagger_{W,a+1}\ge pu^\dagger_{W,a}$ when $u^\dagger_{W,a}\ge0$. The number
$u^\dagger_{W,a}$ is nondecreasing in $a$ and in $W\ge2$. For
$a\ge\varepsilon-\kappa$ one has $u^\dagger_{W,a}=p^{a-i}(WD-b_i)$ for a fixed
$i=i(W)\le\varepsilon-\kappa$. For a pair $(W,a)$ with $u^\dagger_{W,a}>0$, an
index $i$ at which the maximum defining $u^\dagger_{W,a}$ is attained is a
\emph{vertex} of $(W,a)$. Then $i=0$ or $b_{i-1}>b_i$, and $WD>b_i$. For an
index $i$ put $W_*(i)=\max(2,\lfloor b_i/D\rfloor+1)$. If $b_i\notin D\Z$ this is
the least $W\ge2$ with $WD>b_i$. For $\kappa=\varepsilon$ one has
$u^\dagger_{W,a}=WDp^a$.

For $1\le W\le p-1$ and $\gamma>0$ let $c_{W,\gamma}\in\WFp$ be the
coefficient of $t^{-\gamma}g_W$ in $\delta(e_0)$, where $e_0$ is the special
form of the datum (Section~\ref{fil:sec:datum}). Put
\begin{gather*}
 V_{1,a}=p^a\sigma^a(c_{1,D}),\\
 V_{W,a}=\sum_{i\ \text{vertex of}\ (W,a)}p^{a-i}\sigma^{a-i}\bigl(c_{W,WD-b_i}\bigr)
 \quad(W\ge2),
\end{gather*}
with the single exponent $(p-1)D$ in place of the vertices when $W=p-1$,
$\kappa=0$ and $p\ge5$: $V_{p-1,a}=p^a\sigma^a(c_{p-1,(p-1)D})$. Consider the
condition
\begin{itemize}
\item[(E)] no $b_i$ is one of $2D,3D,\dots,(p-1)D$ if $\kappa\ge1$, and no
$b_i$ is one of $2D,\dots,(p-2)D$ if $\kappa=0$.
\end{itemize}
It holds automatically if $dk_0<2D$. Since $\gcd(d,D)=1$, an equality
$dk=WD$ forces $d\mid W$. By Section~\ref{fil:sec:A4} the element $V_{W,a}$
lies in $p^a\WFp$ and $c_{1,D}$ is a unit. Assume (E) and $\kappa\ge1$, or
$\kappa=0<\varepsilon$, $p\ge5$ and $W\le p-2$. Let $i$ be an index with $i=0$
or $b_{i-1}>b_i$, for instance a vertex, and put $k=k_{\kappa+i}$ and
$W_*=W_*(i)$. Then for $W\ge W_*$
\begin{equation}\label{fil:eq:0.10}
 c_{W,WD-b_i}\equiv\pm\,p^i\,\upsilon_W^{-1}\,\varpi_i\,c_*^{\,k}\,l^{\,W}d\cdot
 \begin{cases}(k-2)\binom{k+W-2}{W-2}&W>W_*,\\[2pt]
 (k-W)\binom{k+W-1}{W-2}&W=W_*,\end{cases}\pmod{p^{i+1}}.
\end{equation}
Here $\varpi_i=F_{2,k}/p^{\kappa+i}$ is a unit, $g_*=c_*t^d(1+O(t))$,
$L=l\,t^{-D}(1+O(t))$, and $\upsilon_W=\binom{W+1}{3}p^{e_W-\kappa}\in\Zp^\times$.
For $W_*=2$, that is $b_i<2D$, the two lines agree at $W=2$, and
$d(k-2)\binom{k+j}{j}$ is the number $\gamma_j(k)$ of
\cite[Lemma~5.3]{W2}. For $b_i>2D$ the weights $2\le W<W_*$ have no
pole at this index, and the weight $W_*$ has a different coefficient. For
$\kappa=0$ one has $c_{W,WD}\equiv-D\,l^W\xi_W(\psi_\tau)\bmod p$ for every
$W\le p-1$ (Lemma~\ref{fil:lem:claim2}).

A pair $(W,a)$ with $u^\dagger_{W,a}>0$ is \emph{nondegenerate} if
$v_p(V_{W,a})=a$. So $(1,a)$ is always nondegenerate. The criterion is as
follows.
\begin{itemize}
\item If $\kappa\ge1$, or $\kappa=0<\varepsilon$, $p\ge5$ and $W\le p-2$, then
under (E) a pair with a single vertex $i$ is nondegenerate if and only if, with
$c=k_{\kappa+i}\bmod p\in\{0,\dots,p-1\}$,
\begin{align*}
 W>W_*(i):&\quad c\in\{0,1\}\ \text{or}\ 3\le c\le p+1-W;\\
 W=W_*(i):&\quad c\ne W\ \text{and}\ (c\le p-W\ \text{or}\ c=p-1).
\end{align*}
This follows from~\eqref{fil:eq:0.10} and Lucas' theorem. For $W=W_*=2$ both
lines read $c\ne2$. A vertex with $k=0$, that is $i=\varepsilon-\kappa$, is
nondegenerate.
\item If $\kappa=\varepsilon=0$, then $u^\dagger_{W,a}=WDp^a$, and $(W,a)$ is
nondegenerate if and only if $\bar\xi_W(\psi_\tau)\ne0$. If $\kappa=0$ and
$p\ge5$, the pairs $(p-1,a)$ are nondegenerate if and only if
$\bar\xi_{p-1}(\psi_\tau)\ne0$.
\end{itemize}
A weight $W\le p-1$ is \emph{exceptional} if some pair $(W,a)$ with
$u^\dagger_{W,a}>0$ is degenerate. Let $M_0$ be the first exceptional weight,
with $M_0=\infty$ if no weight below $p$ is exceptional, and put
$M'=\min(M_0,p)$. For $\kappa=\varepsilon=0$ the exceptional weights are the
$W\le p-1$ with $\bar\xi_W(\psi_\tau)=0$. In case (C) a weight $W$ is called
exceptional if $\bar\xi_W(\psi_\tau)=0$, and $M_0$ is defined in the same way.
The conditions used in Theorem~\ref{fil:thm:A.4} are the following.
\begin{itemize}
\item[(N)] (E) holds, and for every $\gamma>0$ the reductions modulo $p$ of
the numbers $p^{-a}V_{W,a}$, over the pairs $(W,a)$ with $W<M'$ and
$u^\dagger_{W,a}=\gamma$, are $\Fp$-linearly independent in $\Fpbar$.
\item[(N$_1$)] $\kappa\ge1$, $k_0\equiv0$ or $1\bmod p$,
$dk_0<2D(1-\frac1p)$ and $dk_0\ne D$.
\end{itemize}
If the positive $u^\dagger_{W,a}$ with $W<M'$ are pairwise distinct, the
second condition of (N) is empty.

\begin{lemma}\label{fil:lem:N1}
Condition \textup{(N$_1$)} implies \textup{(N)} with $M'=p$ and
$u^\dagger_{W,a}=p^a(WD-dk_0)$ for $W\ge2$. Every case $\kappa=\varepsilon\ge1$
satisfies \textup{(N$_1$)}, with $k_0=0$ and $u^\dagger_{W,a}=WDp^a$. If $dk_0=D$,
then $d=1$, the pairs $(1,a)$ and $(2,a)$ are tied and there is no other tie,
and \textup{(N)} holds with $M'=p$ if and only if $\varpi\alpha\notin\Fp$,
where $\alpha$ is the leading coefficient of $L_0$.
\end{lemma}

\begin{proof}
Assume (N$_1$). Since $b_0<WD(1-\frac1p)$, for $i\ge1$ one has
$p^{a-i}(WD-b_i)\le p^{a-1}WD<p^a(WD-b_0)$. So $0$ is the only vertex. It is
nondegenerate by the criterion, since $c\in\{0,1\}$. From
$D(p-1)=d(p\tau-1)$ one gets $D\equiv d\bmod p$. So $WD-dk_0\equiv d(W-k_0)$
is prime to $p$ for $2\le W\le p-1$. Hence $p^au^\dagger_{W,0}=p^{a'}u^\dagger_{W',0}$
forces $a=a'$ and $W=W'$, or $\{W,W'\}=\{1,2\}$ and $dk_0=D$. Outside the
tie the positive $u^\dagger_{W,a}$ are pairwise distinct, so (N) holds. If
$\kappa=\varepsilon$ then $k_0=0$ and all conditions hold.

If $dk_0=D$ then $d\mid D$ forces $d=1$, and $k_0=D\equiv1\bmod p$. The
other two conditions of (N$_1$) hold. The pairs $(1,a)$ and $(2,a)$ are tied
and there is no other tie. Modulo $p$, $c_{1,D}$ and $c_{2,D}$ are $\pm D$
times the coefficients of $u^{-D}$ in $a$ and in $w_0$
(Section~\ref{fil:sec:A4}). These coefficients are $-\alpha$ and
$\varpi\alpha^2$. Their ratio is $-\varpi\alpha$, so they are
$\Fp$-independent if and only if $\varpi\alpha\notin\Fp$.
\end{proof}

\begin{example}\label{fil:ex:A4}
Let $p=5$ and $\Phi=T^{24}+T^{84}$. Then $\kappa=1$, $\varepsilon=2$,
$D=119$, $d=4$, $k_1=60$ and $k_2=0$
(\cite[Proposition~5.5]{W2}(3)). So $b_0=240\in(2D,3D)$ and $b_1=0$,
and (I$'$) fails. Here $W_*(0)=3$, $n_2=1$ and $n_3=n_4=0$. The numbers
$u^\dagger_{2,a}=238\cdot5^{a-1}$ ($a\ge1$), $u^\dagger_{3,a}=117\cdot5^a$,
$u^\dagger_{4,a}=236\cdot5^a$ and $u^\dagger_{1,a}=119\cdot5^a$ are pairwise distinct. All
vertices are nondegenerate: the vertex with $k=60$ has $c=0$, and the other
has $k=0$. So (N) holds with $M'=p$. By Theorem~\ref{fil:thm:A.4}(b) the
image of $\Gamma_K$ in $\mathcal J$ is
$\exp(\Zp\ell_1\oplus p^2\Zp\ell_2\oplus p\Zp\ell_3\oplus\Zp\ell_4)$, of
index $p$, in agreement with \cite[Proposition~5.5]{W2}(3), and
$I(v)=\Lambda^\dagger(v)$ for all $v>0$.
\end{example}

\subsection{The Newton bound and the exact values}\label{fil:sec:newtonthm}

Let $\mathfrak g\subseteq\mathfrak p_M=\mathfrak p_\kappa/p^M\mathfrak p_\kappa$
be the image algebra and $I(v)$ the ideals of Section~\ref{fil:sec:datum}. Put
$\Lambda^\dagger(v)=\bigoplus_{W=1}^{p-1}p^{a^\dagger_W(v)}\Zp g_W
=\bigoplus_Wp^{e_W+a^\dagger_W(v)}\Zp\ell_W$ modulo $p^M$, and
$\Lambda^{\dagger,0}=\bigoplus_Wp^{n_W}\Zp g_W$. Then $\Lambda^{\dagger,0}$ is a
Lie subring of $\mathfrak p_M$ containing $\mathfrak g$, $\Lambda^\dagger(v)$ is
an ideal of $\Lambda^{\dagger,0}$, and $\Lambda^{\dagger,0}=\mathfrak p_M$ if and
only if $dk_0\le2D$ (Section~\ref{fil:sec:A4}). For $\kappa=\varepsilon=0$,
$\Lambda^\dagger(v)$ is the lattice $\Lambda_{p-1}(v)$ of
Section~\ref{fil:sec:jets}.

\Needspace{14\baselineskip}
\begin{theorem}[Newton bound and exact values]\label{fil:thm:A.4}
Assume case \textup{(Z)}, and $p\ge5$ if $\kappa=0<\varepsilon$. Hypothesis
\textup{(I$'$)} is not assumed.
\begin{enumerate}
\item[(a)] For every $\Phi$ and every $v>0$, $I(v)\subseteq\Lambda^\dagger(v)$
and $\mathfrak g\subseteq\Lambda^{\dagger,0}$. That is, on $\Gamma_K^v$ the
coordinate of $\ell_W$ is divisible by $p^{e_W+a^\dagger_W(v)}$. So
$u_{W,a}\le u^\dagger_{W,a}$ whenever $g_W$ has a jump at depth $a$, and $g_W$
has no jump at the depths $a<\#\{i:\ b_i\ge WD\}$. This is the bound of
\cite[Proposition~5.5]{W2}(1) modulo weight $p$, at every depth.
\item[(b)] Assume \textup{(N)}. For every $v>0$,
$I(v)+\mathfrak p_{\ge M'}=\Lambda^\dagger(v)+\mathfrak p_{\ge M'}$, and
$\mathfrak g+\mathfrak p_{\ge M'}=\Lambda^{\dagger,0}+\mathfrak p_{\ge M'}$. So the
image of $\Gamma_K$ in $\Nott(\Zp)/\Nott_{(M')}$ is
$\exp\bigl(\bigoplus_{W<M'}p^{e_W+n_W}\Zp\ell_W\bigr)$. It is everything if
and only if $dk_0<2D$, and otherwise it has index
$p^{\sum_{W<M'}n_W}$ in the image of $\exp\mathfrak p_\kappa$. The image of
$\Gamma_K^v$ there is
\begin{equation}\label{fil:eq:0.4}
\begin{multlined}
 \exp\Bigl(\bigoplus_{W=1}^{M'-1}p^{e_W+a^\dagger_W(v)}\Zp\ell_W\Bigr)\\
 =\Bigl\{h:\ c_k(h)\in p^{e_{k+1}+a^\dagger_{k+1}(v)}\Zp,\ 0\le k\le M'-2\Bigr\}
 \bmod\Nott_{(M')},
\end{multlined}
\end{equation}
with the label coordinates $c_k$ of Lemma~\ref{fil:lem:0.2}. For $W<M'$ the
generator $g_W$ has exactly the upper jumps $u_{W,a}=u^\dagger_{W,a}$,
$a\ge n_W$, which are the positive ones, and $p^ag_W$ is not in the image for
$a<n_W$. For $\kappa=\varepsilon=0$ one has $u_{W,a}=WDp^a$ for $W<M'$,
\eqref{fil:eq:0.4} is $\{b_W\in p^{a^\dagger_W(v)}\Zp,\ W<M'\}$, and this case
needs only the hypotheses of \cite[Theorem~3.3]{W1}. For every $\Phi$,
$u_{1,a}=Dp^a$.
\item[(c)] Assume \textup{(N$_1$)}, for instance $\kappa=\varepsilon\ge1$.
Then no weight below $p$ is exceptional, the image of $\Gamma_K$ is
$\exp\mathfrak p_M$, and for all $v>0$ and $M\ge1$
\begin{gather*}
 I(v)=\bigoplus_{W=1}^{p-1}p^{e_W+a^\dagger_W(v)}\ell_W\bmod p^M,\\
 u_{1,a}=Dp^a,\quad u_{W,a}=p^a(WD-dk_0)\ \ (2\le W\le p-1).
\end{gather*}
For $\kappa=\varepsilon$ one has $k_0=0$, and the jumps are $WDp^a$. The same
holds, with these $u_{W,a}$, if $dk_0=D$ and $\varpi\alpha\notin\Fp$. When
\textup{(N)} holds with $M'=p$ but \textup{(N$_1$)} does not, for instance
when $2D(1-\frac1p)<dk_0<2D$ or $dk_0>2D$ with nondegenerate untied vertices,
$I(v)=\Lambda^\dagger(v)$, with the numbers $u^\dagger_{W,a}$, which involve the
later vertices $b_i$, $i\ge1$.
\end{enumerate}
\end{theorem}

Part (a) refines Theorem~\ref{fil:thm:high}(b) below weight $p$, since
$u^\dagger_{W,a}\le WDp^a$. At degenerate vertices of positive depth, at
$\Fp$-dependent ties and at an edge $b_i=W'D$ excluded by (E), the jumps are
given by Theorem~\ref{fil:thm:cyclic}, and the bound of (a) need not be
attained. The Newton data of $F_2/p^\kappa$ alone do not determine the groups.
This holds even with $\varpi$, $\alpha$ and the whole reduced derivative fixed,
by \cite[Proposition~5.5]{W2}(4) and its variant with the term $T^{115}$ added,
in the last paragraph of the proof of that item.

\subsection{Proof of Theorem~\ref{fil:thm:A.4}}\label{fil:sec:A4}

The proof uses Lemmas~\ref{fil:lem:4.4} and~\ref{fil:lem:P}, not
Proposition~\ref{fil:thm:A.1}, and no hypothesis on the image. Work in case (Z)
with $g_W=p^{e_W}\ell_W$ and the numbers $b_i$, $u^\dagger_{W,a}$,
$a^\dagger_W(v)$ and $M'$ of Section~\ref{fil:sec:newtondata}. The number $a^\dagger_W(\gamma)$ is the least $a$ with
$u^\dagger_{W,a}\ge\gamma$, that is,
\begin{equation}\label{fil:eq:4.4}
\begin{gathered}
 a^\dagger_W(\gamma)=\min\{m+i:\ m,i\ge0,\ p^m(WD-b_i)\ge\gamma\}\quad(W\ge2),\\
 a^\dagger_1(\gamma)=\min\{m:\ p^mD\ge\gamma\}.
\end{gathered}
\end{equation}
The module $\Lambda^{\dagger,0}$ is a Lie subring of $\mathfrak p_M$, and $\Lambda^\dagger(v)$ is
an ideal of $\Lambda^{\dagger,0}$, decreasing in $v$ and left continuous. Indeed the
brackets of the $g_W$ are integral multiples of $g_{W+W'}$,
$n_{W+W'}\le n_W$, and $a^\dagger_W(v)\ge\#\{i:b_i\ge WD\}\ge n_W$. Also
$u^\dagger_{W+W',a}\ge u^\dagger_{W',a}$ for $W'\ge2$ and $W\ge1$, so
$a^\dagger_{W+W'}(v)\le a^\dagger_{W'}(v)$. For $W\ge2$,
$u^\dagger_{W+1,a+n_W}\ge p^a\bigl((W+1)D-b_{n_W}\bigr)\ge p^aD=u^\dagger_{1,a}$, as
$b_{n_W}\le WD$, so $a^\dagger_{W+1}(v)\le n_W+a^\dagger_1(v)$ and
$[p^{n_W}g_W,p^{a^\dagger_1(v)}g_1]\in\Lambda^\dagger(v)$. If $b_0\le2D$ then
$\Lambda^{\dagger,0}=\mathfrak p_M$.

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(a)}]
By Lemma~\ref{fil:lem:P}, $\log e_0\in\mathcal N^{\nu+}_D$. In particular the
coefficients $D_{a0}$ of $e_0$ lie in $\Lambda^{\dagger,0}\otimes\WFp$, so
$\mathfrak g\subseteq\Lambda^{\dagger,0}$ by Theorem~\ref{fil:thm:4.1}. Further
$\delta(e_0)\in\mathcal N^{\nu+}_D$, and the $m$-th term of
\[
 \mathfrak F_N(e_0)=\sum_{m\ge0}\AdW\bigl((\sigma^{m-1}e_0\circ\cdots\circ\sigma^{-N}e_0)^{-1}\bigr)\,p^m\sigma^m(\delta e_0)
\]
lies in $p^m\mathcal N^{\nu+}_{p^mD}$, because the factors $\sigma^ne_0$, $n<m$,
lie in $\exp\mathcal N^{\nu+}_{p^nD}$ with $p^nD<p^mD$, and
$\mathcal N^{\nu+}_s$ increases with $s$. So for $\gamma>0$ the coefficient of
$g_W$ in $\mathfrak F_N(e_0)_\gamma$ has valuation at least
$\min_m\bigl(m+\nu_W(\gamma/p^mD)\bigr)$. For $W\ge2$,
$\nu_W(\gamma/p^mD)=\#\{i:p^m(WD-b_i)<\gamma\}$ is the least $i$ with
$p^m(WD-b_i)\ge\gamma$, since the $b_i$ are nonincreasing, and $\infty$ if
there is none. So by~\eqref{fil:eq:4.4} the minimum is $a^\dagger_W(\gamma)$, and
likewise for $W=1$ and, when $\kappa=0$ and $p\ge5$, for $W=p-1$, where
$\nu_{p-1}$ and $u^\dagger_{p-1,a}$ involve no $b_i$. Hence $\mathfrak F_N(e_0)_\gamma\in\Lambda^\dagger(\gamma)\otimes\WFp\subseteq\Lambda^\dagger(v)\otimes\WFp$
for $\gamma\ge v$. As $\Lambda^\dagger(v)$ is an ideal of $\Lambda^{\dagger,0}\supseteq\mathfrak g$,
$\Lambda^\dagger(v)\otimes\WFp\cap\mathfrak g\otimes\WFp$ is a $\sigma$-stable ideal of
$\mathfrak g\otimes\WFp$, and $I(v)\subseteq\Lambda^\dagger(v)$ by
Lemma~\ref{fil:lem:4.4}. On the whole image, $a^\dagger_W(0^+)=\#\{a:u^\dagger_{W,a}\le0\}=\#\{i:b_i\ge WD\}$.
\end{proof}

\emph{Leading coefficients.} From now on (E) holds if $\kappa\ge1$, so
$WD-b_i\ne0$ for $W\ge2$ and all $i$. Let $c_{W,\gamma}$ be the coefficient of
$t^{-\gamma}g_W$ in $\delta(e_0)$, and $c'_{W,\gamma}$ that in $\delta(e')$.

\begin{lemma}\label{fil:lem:claim1}
For a pair $(W,a)$ with $\gamma^*=u^\dagger_{W,a}>0$, the coefficient of $g_W$ in
$\mathfrak F_N(e_0)_{\gamma^*}$ is $\equiv V_{W,a}\bmod p^{a+1}$. In particular
$V_{W,a}\in p^a\WFp$.
\end{lemma}

\begin{proof}
Expand the $m'$-th term of $\mathfrak F_N(e_0)$. It is a sum of $p$-integral
multiples of products of one coefficient of $p^{m'}\sigma^{m'}(\delta e_0)$,
of weight $W_0$, exponent $\gamma_0$ and level $n_0=m'$, and $k\ge0$
coefficients of the logarithms of the $\sigma^ne_0$, $n<m'$, of weights
$W_j$, exponents $\gamma_j$ and levels $n_j\le m'-1$, with $\sum W_j=W$ and
$\sum\gamma_j=\gamma^*$. All $\gamma_j\ge0$, since $e_0$ is special. For each
factor put $i_j=\nu_{W_j}(\gamma_j/p^{n_j}D)$. Then $i_j$ is at most the
valuation of the factor, and for $j=0$ the valuation is at least $m'+i_0$.
Also $0\le\gamma_j\le p^{n_j}(W_jD-b'_j)$, where $b'_j=b_{i_j}$ if $W_j\ge2$
and $b'_j=0$ if $W_j=1$. By (E), $W_jD-b'_j>0$. Suppose the product is not
$\equiv0\bmod p^{a+1}$. Then $m'+i_\Sigma\le a$ with $i_\Sigma=\sum_ji_j$. If
$W=1$, then $k=0$, and $p^aD=\gamma^*\le p^{m'}D$ gives $m'=a$. If $W=p-1$,
$\kappa=0$ and $p\ge5$, then $\gamma^*=(p-1)Dp^a$. In a product with $k\ge1$
all factors have weight at most $p-2$ and $\gamma_j\le p^{n_j}W_jD$, so
$\gamma^*\le p^{m'}W_0D+p^{m'-1}\sum_{j\ge1}W_jD<p^{m'}(p-1)D\le\gamma^*$, a
contradiction. So $k=0$, $m'=a$, and the product is
$p^a\sigma^a(c_{p-1,(p-1)D})$. Let now $W\ge2$ outside this case.
Some factor has $W_j\ge2$, since brackets of elements of weight $1$ vanish,
and for it $b'_j=b_{i_j}\ge b_{i_\Sigma}$. If $k\ge1$,
\begin{align*}
 \gamma^*=\sum_j\gamma_j&\le p^{m'}(W_0D-b'_0)+p^{m'-1}\sum_{j\ge1}(W_jD-b'_j)
 <p^{m'}\Bigl(WD-\sum_jb'_j\Bigr)\\
 &\le p^{m'}(WD-b_{i_\Sigma})\le p^{a-i_\Sigma}(WD-b_{i_\Sigma})\le u^\dagger_{W,a},
\end{align*}
a contradiction. The inequality is strict because $W_jD-b'_j>0$. So $k=0$, the
product is $p^{m'}\sigma^{m'}(c_{W,\gamma^*/p^{m'}})$, and
$\gamma^*\le p^{m'}(WD-b_{i_0})\le p^{a-i_0}(WD-b_{i_0})\le\gamma^*$. So $i_0$
is a vertex of $(W,a)$, $m'=a-i_0$, and the exponent is $WD-b_{i_0}$. These
are the terms of $V_{W,a}$.
\end{proof}

\begin{lemma}\label{fil:lem:claim2}
For every $\kappa$, $c_{1,D}\equiv c'_{1,D}=-D\,l\,f_1(0)\bmod p$, a unit. For
$\kappa=0$, $c_{W,WD}\equiv c'_{W,WD}=-D\,l^W\xi_W(\psi_\tau)\bmod p$.
\end{lemma}

\begin{proof}
From $e_0=\sigma(x)^{-1}\circ e'\circ x$, the rules
$\delta(g\circ h)=\AdW(h^{-1})\delta(g)+\delta(h)$ and
$\delta(g^{-1})=-\AdW(g)\delta(g)$, and $\delta(\sigma x)=p\,\sigma(\delta x)$,
\[
 \delta(e_0)=\AdW(x^{-1})\,\delta(e')+\delta(x)-p\,\AdW(e_0^{-1})\,\sigma(\delta x).
\]
For $\kappa=0$, at weight $W$ and exponent $WD$, the difference
$\bigl(\AdW(x^{-1})-1\bigr)\delta(e')$ is a sum of products of one coefficient
of $\delta(e')\in\mathcal N_D$ and $k\ge1$ coefficients of
$\log x\in\mathcal N_{D/p}$, of exponents less than $WD$. The term
$\delta(x)\in\mathcal N_{D/p}$ has exponents at most $WD/p$, and the last term
is divisible by $p$. For $W=1$ and every $\kappa$ the same three remarks
apply. For the values of $c'$: $\delta(e')=-\sum_W\omega_W\ell_W$ with
$\omega_W=\xi_W(\psi)L^{W-1}\partial L+\sum_ic_{W,i}L^W\partial f_i$ by
Lemma~\ref{fil:lem:1.1}, $L=l\,t^{-D}(1+O(t))$, $\partial t^{-D}=Dt^{-D}$,
$\partial f_i\in t\WFp[[t]]$, and $\xi_W(\psi)\in\WFp[[t]]$ has constant term
$\xi_W(\psi_\tau)$.
\end{proof}

\begin{lemma}\label{fil:lem:claim3}
Assume \textup{(E)}, and $\kappa\ge1$, or $\kappa=0<\varepsilon$, $p\ge5$ and
$W\le p-2$. Then~\eqref{fil:eq:0.10} holds.
\end{lemma}

\begin{proof}
For a jet $G\in\exp(\mathfrak p\otimes O)$ put
$v=(\partial G)\circ G^{-1}=\sum_W\omega_Wx^{W+1}\partial_x$, so that
$\delta(G^{-1})=-v$ and the coefficient of $g_W$ in $\delta(G^{-1})$ is
$-\omega_W/p^{e_W}$. From $G+\epsilon\,\partial G=(\mathrm{id}+\epsilon v)\circ G$
and the cocycle rule, $\partial\Schw(G)=(\tfrac16v'''\circ G)\,G'^2$. So with
$\Schw(G)/p^\kappa=\sum_j\varsigma_jx^j$ and the $\upsilon_W$ of
Lemma~\ref{fil:lem:P},
\begin{equation}\label{fil:eq:4.5}
 \sum_{W\ge2}\upsilon_W\frac{\omega_W}{p^{e_W}}\,x^{W-2}=\frac{v'''}{6p^\kappa}
 =\sum_{j\ge0}\partial\varsigma_j\cdot\bigl(G^{-1}\bigr)^j\bigl((G^{-1})'\bigr)^2 .
\end{equation}
We apply~\eqref{fil:eq:4.5} to $G_0=e_0^{-1}=X^{-1}\circ G\circ\sigma X$, where $G$
is the jet of the datum, $e'=G^{-1}$, and $X$ is the jet $x$ of
Lemma~\ref{fil:lem:4.4}. Let $\varsigma_j$ and $\varsigma^0_j$ be the
coefficients of $\Schw(G)/p^\kappa$ and $\Schw(G_0)/p^\kappa$. Fix $i$ with
$i=0$ or $b_{i-1}>b_i$, and put $k=k_{\kappa+i}$, $b=b_i=dk$ and $W_*=W_*(i)$.
So $\#\{i':b_{i'}>b\}=i$, and $W'D-b<0$ for $2\le W'<W_*$, $W'D-b>0$ for
$W'\ge W_*$. Call the \emph{top} of a coefficient of weight $W'$ its
coefficient of $t^{-(W'D-b)}$ modulo $p^{i+1}$. A coefficient of $x^j$ of a
Schwarzian has weight $j+2$.

(1) \emph{Tops of the $\varsigma_j$.} In
$\varsigma_j=L^{j+2}\sum_m(F_{2,m}/p^\kappa)\binom{m-2}jg_*^m$ the terms $m<k$
vanish modulo $p^{i+1}$. Further $F_{2,k}/p^\kappa=p^i\varpi_i$ with
$\varpi_i$ a unit, since $v_p(F_{2,k})\le\kappa+i$, and $v_p(F_{2,k})>\kappa+i-1$
because $k<k_{\kappa+i-1}$. The terms $m>k$ have exponents less than
$(j+2)D-b$. So the top of $\varsigma_j$ is $c_0\binom{k-2}jl^{\,j}$ with
$c_0=p^i\varpi_ic_*^kl^2$.

(2) \emph{Tops of the jets.} Modulo $p$, the coefficient of $x^{n+1}$ in $G$,
in $G\circ\sigma X$ and in $G_0$ lies in $P_{nD}$, and for $n\le p-2$ all three
have the same coefficient of $t^{-nD}$, that of $G_m=x/(1+l\,t^{-D}x)$. Indeed
$G(x)=\psi(Lx)/L$ has the coefficient $\gamma_{n+1}(g_*)L^n$ at $x^{n+1}$,
whose coefficient of $t^{-nD}$ is $\gamma_{n+1}(0)l^n$, where $\gamma_k(0)$ is
the coefficient of $w^k$ in $\psi_\tau$. In both cases of the statement
$\varepsilon\ge1$, so $\tau\equiv-1\bmod p$. Write $\tau+1=pm$. Modulo $p$,
$(1+w)^{pm}\equiv(1+w^p)^m\equiv1\bmod w^p$, so $(1+w)^\tau\equiv(1+w)^{-1}$
and $\psi_\tau\equiv w/(1+w)\bmod(p,w^p)$. Hence $\gamma_{n+1}(0)\equiv(-1)^n$
for $n\le p-2$, and these are the coefficients of $G_m$. The top of a
composition is the composition of the tops. The coefficient of $g_n$ in
$\log X$ lies in $P_{nD/p}$, and in $\log\sigma X$ it lies in $P_{nD}$ without
the exponent $nD$, since $X$ has integral exponents and $p\nmid nD$. So
$\sigma X$ and $X^{-1}$ have top $x$, and $G\circ\sigma X$ and
$G_0=X^{-1}\circ G\circ\sigma X$ have top $G_m$ in the degrees $n\le p-2$.
Steps (3) and (4) use these tops only in the degrees $n\le W-2\le p-3$.

(3) \emph{The cocycle rule.}
$\Schw(G_0)=\bigl[\Schw(X^{-1})\circ(G\circ\sigma X)\bigr]\bigl((G\circ\sigma X)'\bigr)^2+\bigl[\Schw(G)\circ\sigma X\bigr](\sigma X')^2+\sigma\Schw(X)$.
By Lemma~\ref{fil:lem:P} and the argument of its part (P2), read backwards,
the coefficient of $x^{W'-2}$ in $\Schw(X^{\pm1})/p^\kappa$ satisfies the bounds
of weight $W'$ of $\mathcal N^\nu_D$ and of $\mathcal N^\nu_{D/p}$, and that of
$\Schw(G_0)/p^\kappa$ satisfies the bound of $\mathcal N^{\nu+}_D$, its exponents
being nonnegative. Consider the coefficient of $x^{W-2}$, $W\ge2$, at the
exponent $\theta=WD-b$, modulo $p^{i+1}$.

\emph{Third term.} Its coefficient at $t^{-\theta}$ is $\sigma$ of the
coefficient of $t^{-\theta/p}$ of $\Schw(X)/p^\kappa$. This is $0$ if
$p\nmid\theta$, and otherwise has valuation at least $\nu_W(\theta/D)=i$. If
$\theta<0$ it has valuation at least $\nu_W(\theta/pD)\ge i+1$, since
$\theta/p>\theta$. If $\theta>0$ its product with $\theta$ vanishes modulo
$p^{i+1}$.

\emph{Second term.} A product of a coefficient of $\varsigma_{W'-2}$, of exponent
$\gamma_1$ and valuation at least $\nu_{W'}(\gamma_1/D)$, and, if $W'<W$, of
coefficients of $\sigma X$ of total weight $W-W'$ and exponent
$\gamma_2<(W-W')D$ by (2). Then $\gamma_1=\theta-\gamma_2>W'D-b$, so
$\nu_{W'}(\gamma_1/D)\ge i+1$. Only $W'=W$ remains: the top of
$\varsigma_{W-2}$.

\emph{First term.} A product of a coefficient of $\Schw(X^{-1})/p^\kappa$ of
weight $W''\le W$ and exponent $\gamma_1$, and a coefficient of $x^{W-W''}$ of
$(G\circ\sigma X)^{W''-2}((G\circ\sigma X)')^2$, of exponent
$\gamma_2\le(W-W'')D$. So $\gamma_1\ge W''D-b$. If $\gamma_1>0$, the valuation
is at least $\nu_{W''}(p\gamma_1/D)\ge i+1$, because
$p\gamma_1>\gamma_1\ge W''D-b$. If $\gamma_1\le0$, the valuation is at least
$\nu_{W''}(\gamma_1/D)\ge i$, and at least $i+1$ unless $\gamma_1=W''D-b$. The
case $\gamma_1=0$ is excluded by (E). What remains is
$\sum_{W''<W_*,\,W''\le W}A_{W''}\binom{-W''-2}{W-W''}l^{\,W-W''}$, where
$A_{W''}$ is the top of the coefficient of weight $W''$ of
$\Schw(X^{-1})/p^\kappa$, and $\binom{-j-4}n(l\,t^{-D})^n$ is the top of the
coefficient of $x^n$ in $G_m^{\,j}G_m'^2/x^j=(1+l\,t^{-D}x)^{-j-4}$ by (2).

Hence, for the generating series in $z=lx$ of the tops, divided by $l^{W-2}$ in
weight $W$: for the weights with $WD-b<0$ the top of $\varsigma^0_{W-2}$ is the
coefficient of $z^{W-2}$ in $\mathsf s+\mathsf A^G$, and for $WD-b>0$ the top of
$\theta\,\varsigma^0_{W-2}$ is $\theta$ times that coefficient, where
\begin{gather*}
 \mathsf s(z)=c_0(1+z)^{k-2},\qquad \mathsf A^G(z)=(1+z)^{-4}\,\mathsf A\Bigl(\frac z{1+z}\Bigr),\\
 \mathsf A(z)=\sum_{2\le W''<W_*}A_{W''}l^{2-W''}z^{W''-2},
\end{gather*}
a polynomial of degree less than $j_0:=W_*-2$. Since $e_0$ is special,
$\varsigma^0_{W-2}\equiv0\bmod p^{i+1}$ for $W<W_*$, by (P3), as
$\nu_W(0)\ge i+1$. So $\mathsf s+\mathsf A^G\equiv0\bmod z^{j_0}$. The
substitution $\mathsf B\mapsto\mathsf B^G$ is the pullback of quadratic
differentials by $z\mapsto z/(1+z)$. Its inverse is
$\mathsf B\mapsto(1-z)^{-4}\mathsf B(z/(1-z))$, which sends $\mathsf s$ to
$c_0(1-z)^{-k-2}$ and preserves the order at $0$. Hence
$\mathsf A=-c_0\bigl[(1-z)^{-k-2}\bigr]_{<j_0}$ and
\[
 \mathsf s+\mathsf A^G=c_0\,\mathsf R^G,\qquad \mathsf R(z)=\sum_{j\ge j_0}r_jz^j,\qquad r_j=\binom{k+1+j}j .
\]

(4) \emph{Conclusion.} In~\eqref{fil:eq:4.5} for $G_0$, at weight $W\ge W_*$ and
exponent $WD-b$, modulo $p^{i+1}$, a product of a coefficient of
$\partial\varsigma^0_j$, of exponent $\gamma_1\ge0$ and valuation at least
$\nu_{j+2}(\gamma_1/D)$, and a coefficient of $x^{W-2-j}$ of
$(G_0^{-1})^j((G_0^{-1})')^2$, of exponent at most $(W-2-j)D$, vanishes unless
$\gamma_1=(j+2)D-b$, as in (3). So only the tops enter, with $j\ge j_0$, and
$\partial$ multiplies the top of $\varsigma^0_j$ by
$(j+2)D-dk\equiv d(j+2-k)\bmod p$, since $D\equiv d\bmod p$. With
$\mathsf D=d\,(z\partial_z+2-k)$ and the inverse pullback, the top of
$G_0^{-1}$ being $G_m^{-1}$ by (2), the generating series of the tops of the
right side of~\eqref{fil:eq:4.5} is $c_0$ times
\begin{align*}
 (1-z)^{-4}\bigl(\mathsf D\,\mathsf R^G\bigr)\Bigl(\frac z{1-z}\Bigr)&=d\,\Bigl(z(1-z)\mathsf R'-(4z+k-2)\mathsf R\Bigr)\\
 &=d\sum_{n\ge j_0}\Bigl((n-k+2)\,r_n-(n+3)\,r_{n-1}[n>j_0]\Bigr)z^n .
\end{align*}
For the first equality write $y=z/(1+z)$, so that
$z\partial_z\bigl(\mathsf R(y)(1+z)^{-4}\bigr)=(1+z)^{-4}\bigl(y(1-y)\mathsf R'(y)-4y\mathsf R(y)\bigr)$.
For $n>j_0$ the coefficient is that of the untruncated series
$\mathsf R=(1-z)^{-k-2}$, for which the bracket is $-(k-2)(1-z)^{-k-1}$, so it
equals $-d(k-2)\binom{k+n}n$. For $n=j_0$ it is
$d(j_0+2-k)\binom{k+1+j_0}{j_0}$. With $n=W-2$ and the left side
of~\eqref{fil:eq:4.5}, whose coefficient is $-\upsilon_Wc_{W,\bullet}$, this
is~\eqref{fil:eq:0.10}. If $b<2D$, then $j_0=0$, $\mathsf A=0$, the tops of
$\varsigma^0$ and $\varsigma$ agree, and $c_{W,WD-b}\equiv c'_{W,WD-b}$. By
Lucas' theorem, with $c$ the lowest digit of $k$,
$\binom{k+W-2}{W-2}\not\equiv0$ if and only if $c+W-2\le p-1$, and
$\binom{k+W-1}{W-2}\not\equiv0$ if and only if $c\le p-W$ or $c=p-1$. This gives
the nondegeneracy criterion of Section~\ref{fil:sec:newtondata}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(b)}, \textup{(c)}]
\emph{The inclusion $\Lambda^\dagger(v)\subseteq I(v)+\mathfrak p_{\ge M'}$ under (N).}
It suffices to show $p^ag_W\in I(u^\dagger_{W,a})+\mathfrak p_{\ge M'}$ for all pairs
$(W,a)$ with $W<M'$ and $u^\dagger_{W,a}>0$. Then
$p^{a^\dagger_W(v)}g_W\in I(u^\dagger_{W,a^\dagger_W(v)})+\mathfrak p_{\ge M'}\subseteq I(v)+\mathfrak p_{\ge M'}$,
as $u^\dagger_{W,a^\dagger_W(v)}\ge v>0$. For $a\ge M$ there is nothing to prove. Use
induction on the finitely many values $\gamma^*$ of the $u^\dagger_{W,a}$, $W<M'$,
$a<M$, in decreasing order. Let $\mathcal T$ be the set of pairs with
$u^\dagger_{W,a}=\gamma^*$, let $N\ge N^*(\gamma^*)$, and
$F=\mathfrak F_N(e_0)_{\gamma^*}\in I(\gamma^*)\otimes\WFp$ (Lemma~\ref{fil:lem:4.4}).
By part (a) the coefficient of $g_{W'}$ in $F$ is divisible by $p^{a'}$,
$a'=a^\dagger_{W'}(\gamma^*)$, the least $a'$ with $u^\dagger_{W',a'}\ge\gamma^*$. Let $W'<M'$.
If $u^\dagger_{W',a'}>\gamma^*$, then
$p^{a'}g_{W'}\in I(u^\dagger_{W',a'})+\mathfrak p_{\ge M'}\subseteq I(\gamma^*)+\mathfrak p_{\ge M'}$
by induction. If $u^\dagger_{W',a'}=\gamma^*$, then $(W',a')\in\mathcal T$, the
coefficient is $\equiv V_{W',a'}\bmod p^{a'+1}$ by Lemma~\ref{fil:lem:claim1},
and $p^{a'+1}g_{W'}\in I(u^\dagger_{W',a'+1})+\mathfrak p_{\ge M'}\subseteq I(\gamma^*)+\mathfrak p_{\ge M'}$
by induction. Hence
\[
 \sum_{(W,a)\in\mathcal T}V_{W,a}\,g_W\in\bigl(I(\gamma^*)+\mathfrak p_{\ge M'}\bigr)\otimes\WFp ,
\]
and the right side is stable under $1\otimes\sigma$. So it contains
$\sum_{\mathcal T}p^a\sigma^j(\lambda_{W,a})g_W$ for all $j\ge0$, where
$V_{W,a}=p^a\lambda_{W,a}$. By (N) the reductions $\bar\lambda_{W,a}$,
$(W,a)\in\mathcal T$, are $\Fp$-linearly independent. So the Moore matrix
$(\bar\lambda_{W,a}^{\,p^j})_{0\le j<|\mathcal T|}$ is invertible, and so is
$(\sigma^j\lambda_{W,a})$ over $\WFp$. Hence
$p^ag_W\in(I(\gamma^*)+\mathfrak p_{\ge M'})\otimes\WFp$ for every
$(W,a)\in\mathcal T$, and so $p^ag_W\in I(\gamma^*)+\mathfrak p_{\ge M'}$, since
$\WFp$ is faithfully flat over $\Zp$.

\emph{Conclusion.} With part (a),
$I(v)+\mathfrak p_{\ge M'}=\Lambda^\dagger(v)+\mathfrak p_{\ge M'}$ for every $v>0$. As
$v\to0^+$, $a^\dagger_W(0^+)=\#\{i:b_i\ge WD\}=n_W$ by (E), and
$\mathfrak g=\bigcup_{v>0}I(v)$, since $\Gamma_K$ is the inertia group. So
$\mathfrak g+\mathfrak p_{\ge M'}=\Lambda^{\dagger,0}+\mathfrak p_{\ge M'}$: the image of
$\Gamma_K$ modulo $\Nott_{(M')}$ is $\exp\bigoplus_{W<M'}p^{e_W+n_W}\Zp\ell_W$,
which is everything if and only if $n_2=0$, that is, $b_0<2D$.
The image of $\Gamma_K^v$ in $\exp(\mathfrak p_M)/\exp(\mathfrak p_{\ge M'})$ is
therefore $\exp$ of $\bigoplus_{W<M'}p^{e_W+a^\dagger_W(v)}\ell_W$ for every $M$. The
limit over $M$ is~\eqref{fil:eq:0.4}, and the description in label coordinates
is Lemma~\ref{fil:lem:0.2}, applied modulo the weights at least $M'$, since
$e_W+a^\dagger_W(v)$ is nonincreasing for $W\ge2$. For $\kappa=\varepsilon=0$ the exponents are
nonincreasing for $W\ge1$, $u^\dagger_{W,a}=WDp^a$ by Lemma~\ref{fil:lem:claim2}, and
the coordinates $b_W$ may be used by~\eqref{fil:eq:2.2}. This is (b). Under
(N$_1$), or $dk_0=D$ with $\varpi\alpha\notin\Fp$, (N) holds with $M'=p$ and
$u^\dagger_{W,a}=p^a(WD-dk_0)$ by Lemma~\ref{fil:lem:N1}. For the tie,
$c_{1,D}=-D\,l\,f_1(0)$ and, by~\eqref{fil:eq:4.5} at $x^0$,
$c_{2,D}\equiv-\partial\varsigma_0$ at $t^{-D}$, and $f_1L$ and $\varsigma_0$
reduce to $a$ and $w_0$. This is (c).
\end{proof}

\subsection{Weight two}\label{fil:sec:wt2}

For $C=\sum_\gamma c_\gamma t^{-\gamma}\in O_M$ and $\gamma'>0$ prime to $p$ put
$C^{\rm red}_{\gamma'}=\sum_{n\ge0}\sigma^{-n}(c_{\gamma'p^n})$, and let
$\cond_M(C)$ be $-\infty$ if no $\gamma'$ has $v_p(C^{\rm red}_{\gamma'})\le M-1$,
and otherwise
\begin{equation}\label{fil:eq:0.24}
 \cond_M(C)=\max\bigl\{\gamma'p^{\,M-1-v_p(C^{\rm red}_{\gamma'})}:\ v_p(C^{\rm red}_{\gamma'})\le M-1\bigr\}.
\end{equation}
For $M=1$ this is the reduced pole $\rp$ of \cite[Definition~2.9]{W1}, the
break of the Artin--Schreier character. The conductor of Witt vectors
\cite{Brylinski1983,Kato1989,Thomas2005} is $\cond_M$ up to normalization.
For $A\in K$ let $\rp(A)$ be the least pole order of an element of
$A+\wpAS K$, with $\rp(A)=-\infty$ if $A\in\wpAS K$.

The weight-two numbers use the elements $\cB=f_1L$ and $\cA=f_2L^2/p^\kappa$
of~\eqref{fil:eq:AB}. For $i\ge0$ put
$\bar Q^{(i)}(y)=\sum_{m<k_{\kappa+i-1}}\bigl(F_{2,m}/p^{\kappa+i}\bmod p\bigr)y^m$,
with $k_{\kappa-1}=\infty$, $b_{-1}=\infty$ and $k_j=0$ for $j\ge\varepsilon$. So
$\bar Q^{(0)}=\bar Q$, and $\ord\bar Q^{(i)}=k_{\kappa+i}$ when $b_i<b_{i-1}$. Let
$\bar L=L\bmod p$, $y=g_*\bmod p$. Put
$\rho^*_i=\rp\bigl(\bar L^2\bar Q^{(i)}(y)\bigr)$ if this is larger than
$2D-b_{i-1}$, and $\rho_i^*=-\infty$ otherwise, with $\rp$ given
by~\eqref{fil:eq:0.21}.

\begin{theorem}[weight two]\label{fil:thm:wt2}
Assume case \textup{(Z)}, with any $\kappa\ge0$ and any odd $p$. For every
$a\ge0$,
\begin{equation}\label{fil:eq:0.24b}
 \begin{gathered}
 u_{2,a}=\min_{\lambda\in\Z/p^{a+1}}\cond_{a+1}(\cA+\lambda\cB),\\
 u_{2,a}=\cond_{a+1}(\cA)\quad\text{if this is not one of }D,Dp,\dots,Dp^a ,
 \end{gathered}
\end{equation}
with no jump if the minimum is $-\infty$. Further $\rho_i^*\le2D-b_i$, with
equality if and only if $b_i<\min(b_{i-1},2D)$ and $k_{\kappa+i}\not\equiv2\bmod
p$, and
\begin{equation}\label{fil:eq:0.25}
 \cond_{a+1}(\cA)=\max_{0\le i\le a}p^{\,a-i}\rho_i^*
\end{equation}
whenever this is at least $p^{\,a-j}(2D-b_{j-1})$ for every $1\le j\le a$ with
$b_{j-1}<2D$. The condition holds for instance if $\rho^*_i\ge(2D-b_i)/p$ for
every $i<a$ with $b_i<\min(b_{i-1},2D)$, in particular if the weight-two vertices
of index less than $a$ are nondegenerate.
\end{theorem}

So at a degenerate vertex $i$ of $(2,a)$, where $k_{\kappa+i}\equiv2\bmod p$, the
term $p^{a-i}(2D-b_i)$ of $u^\dagger_{2,a}$ is replaced by $p^{a-i}\rho_i^*$.
This number is computed from the residues $F_{2,m}/p^{\kappa+i}\bmod p$,
$m<k_{\kappa+i-1}$, and from $\Phibt'$. When~\eqref{fil:eq:0.25} does
not apply, $\cond_{a+1}(\cA)$ involves the digits of $L$ and $g_*$ beyond the
first. For $\varepsilon=0$, $\cA^{\rm red}_{2D}$ is a unit, and $u_{2,a}=2Dp^a$.
The upper jumps of the Artin--Schreier--Witt characters of $f_1L$ and
$f_2L^2/p^\kappa$ are therefore $Dp^a$ and the numbers~\eqref{fil:eq:0.24b}.

\begin{proof}
The first formula is Theorem~\ref{fil:thm:cyclic}(2) at $W=2$, since
$w(a)\ge2$ for every $a$, the defect of weight two is $X_2=-\cA$, and
$\lambda\mapsto-\lambda$ is a bijection of $\Z/p^{a+1}$
(Section~\ref{fil:sec:cyclicproofs}). The sets $\{C:\ \cond_{a+1}(C)<v\}$ are
groups, and $\cond_{a+1}(\lambda\cB)=Dp^{a-v_p(\lambda)}$, since $\cB$ has
exponents at most $D$ and $\cB^{\rm red}_D=f_1(0)l$ is a unit. So if
$\cond_{a+1}(\cA)$ is not one of $Dp^{a-v}$, $0\le v\le a$, the minimum is
attained at $\lambda=0$. This is the second formula.

\emph{Layers.} The element $L^2g_*^m$ has exponents at most $2D-dm$. For
$\gamma>2D-b_{i-1}$ only the $m<k_{\kappa+i-1}$ contribute to the coefficient
$c_\gamma$ of $\cA$, and for them $v_p(F_{2,m})\ge\kappa+i$. So
$c_\gamma\equiv p^i[u_X^{-\gamma}](\bar L^2\bar Q^{(i)})\bmod p^{i+1}$, and for
$\gamma'>2D-b_{i-1}$ prime to $p$, $\cA^{\rm red}_{\gamma'}$ is $p^i$ times the
coefficient of $u_X^{-\gamma'}$ in the reduced form of $\bar L^2\bar Q^{(i)}$
modulo $p^{i+1}$. The largest such $\gamma'$ with $v_p=i$ is $\rho^*_i$, so
$\cond_{a+1}(\cA)\ge p^{a-i}\rho^*_i$. Conversely, if
$v_p(\cA^{\rm red}_{\gamma'})=j\le a$, then $\gamma'\le\rho^*_j$, or $j\ge1$,
$b_{j-1}<2D$ and $\gamma'\le2D-b_{j-1}$. This proves~\eqref{fil:eq:0.25}. Under
the stated sufficient condition, take $i\le j-1$ with $b_i=b_{j-1}<b_{i-1}$.
Then $p^{a-i}\rho^*_i\ge p^{a-i-1}(2D-b_i)\ge p^{a-j}(2D-b_{j-1})$. The bound
$\rho^*_i\le2D-b_i$ and its equality case follow from~\eqref{fil:eq:0.21},
since $\bar Q^{(i)}$ has order $k_{\kappa+i}$ when $b_i<b_{i-1}$, the term $y^k$
lies in $F_{\ne}$ if and only if $k\not\equiv2\bmod p$, and the reduced terms
have poles at most $(2D-b_i)/p$. If $\varepsilon=0$, then $\kappa=0$, $F_{2,0}$
is a unit, $\cA$ has exponents at most $2D$, and $\cA^{\rm red}_{2D}$ is a unit,
so $\cond_{a+1}(\cA+\lambda\cB)=2Dp^a$ for every $\lambda$.
\end{proof}
\section{Cyclic pairs and the reduced datum}\label{sec:cyclic}

This section proves parts 1--4 of Theorem~\ref{fil:thm:cyclic}, for every
$\kappa\ge0$, by the cyclic pairs and the reduced datum of
Section~\ref{intro:sec:ideas}, items (4) and (5). Case (Z) holds throughout.

\subsection{Reduced parts and conductors}\label{fil:sec:red}

Let $M\ge1$ and $O_M=W_M(\Fpbar)((t))$, and let $O_M^{\rm sep}=O_M(K^{\rm sep})$ be
the ring of Section~\ref{fil:sec:datum}: $\sigma-1$ is surjective on it, with
kernel $\Z/p^M$, and its $\Gamma_K$-invariants are $O_M$. The sets $P_c$ are those
of Section~\ref{fil:sec:datum}. For
$C=\sum_\gamma c_\gamma t^{-\gamma}\in O_M$ let $C^{\rm red}$ and $\cond_M(C)$ be as
in~\eqref{fil:eq:0.24}. Fix a map $\theta_0:W_M(\Fpbar)\to W_M(\Fpbar)$ with
$\sigma\theta_0(c)-\theta_0(c)=c$, and put
\[
 \sS(C)=\sum_{\gamma>0}\ \sum_{n=1}^{v_p(\gamma)}\sigma^{-n}(c_\gamma)\,t^{-\gamma/p^n}\ -\sum_{\gamma<0}\ \sum_{n\ge0}\sigma^{n}(c_\gamma)\,t^{-\gamma p^n}\ +\ \theta_0(c_0) .
\]
Both sums are finite in each degree, and
\begin{equation}\label{fil:eq:S}
 (\sigma-1)\sS(C)=C-C^{\rm red},\qquad \sS(P_c)\subseteq P_{c/p}\quad(c\ge0).
\end{equation}
Indeed, for $c_\gamma t^{-\gamma}$ with $\gamma=\gamma'p^m$, $p\nmid\gamma'$, the
first sum telescopes to $c_\gamma t^{-\gamma}-\sigma^{-m}(c_\gamma)t^{-\gamma'}$, and
for $\gamma<0$ the second sum telescopes to $c_\gamma t^{-\gamma}$. The operator
$\sS$ acts on each coefficient separately. The element $\cB=f_1L$ lies in $P_D$,
and $\cB^{\rm red}_D=f_1(0)l$ is a unit.

\begin{lemma}[characters]\label{fil:lem:char}
Let $C\in O_M$, $b\in O_M^{\rm sep}$ with $(\sigma-1)b=C$, and
$\chi_C(\gamma)=\gamma(b)-b\in\Z/p^M$.
\begin{enumerate}
\item[(a)] $C\in(\sigma-1)O_M$ if and only if $C^{\rm red}=0$, if and only if $\chi_C=0$.
\item[(b)] For $v>0$, $\chi_C$ is trivial on $\Gamma_K^v$ if and only if
$\cond_M(C)<v$.
\item[(c)] $\chi_{\cB}$ is surjective, and $C\in(\sigma-1)O_M+(\Z/p^M)\cB$ if and
only if $\lambda=C^{\rm red}_D/\cB^{\rm red}_D$ lies in $\Z/p^M$ and
$C^{\rm red}=\lambda\cB^{\rm red}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $C^{\rm red}=0$, then $C=(\sigma-1)\sS(C)$ by~\eqref{fil:eq:S}. If
$C=(\sigma-1)b$ with $b=\sum b_\gamma t^{-\gamma}\in O_M$, then
$c_\gamma=\sigma(b_{\gamma/p})-b_\gamma$, with $b_{\gamma/p}=0$ if $p\nmid\gamma$,
and $C^{\rm red}_{\gamma'}=\sum_{n\ge0}\bigl(\sigma^{1-n}(b_{\gamma'p^{n-1}})-\sigma^{-n}(b_{\gamma'p^n})\bigr)=0$,
a finite telescoping sum. And $\chi_C=0$ means $b\in O_M$. (b) By~\eqref{fil:eq:S},
$\chi_C=\chi_{C^{\rm red}}$, and $C^{\rm red}=\sum_{\gamma'}t^{-\gamma'}D_{\gamma'0}$ is
special for the abelian Lie algebra $\Z/p^M$. By Theorem~\ref{fil:thm:4.1}
with~\eqref{fil:eq:4.1}, which for abelian algebras reads
$\mathcal F^0_{\gamma'p^n,-N}=p^n\gamma'\sigma^nD_{\gamma'0}$, the image of
$\Gamma_K^v$ is the subgroup generated by the $p^n\sigma^nD_{\gamma'0}$ with
$\gamma'p^n\ge v$. It is zero if and only if $n+v_p(D_{\gamma'0})\ge M$ whenever
$\gamma'p^n\ge v$, that is, $\gamma'p^{M-1-v_p(D_{\gamma'0})}<v$ for all $\gamma'$
with $D_{\gamma'0}\ne0$. (c) For $\lambda\in\Z/p^M$, $\lambda\ne0$,
$\cond_M(\lambda\cB)=Dp^{M-1-v_p(\lambda)}>0$, so $\chi_{\lambda\cB}\ne0$ by (b),
and $\chi_\cB$ has order $p^M$. The rest follows from (a) and the linearity of
$C\mapsto C^{\rm red}$ over $\Z/p^M$, since $\cB^{\rm red}_D$ is a unit.
\end{proof}

\subsection{Cyclic pairs}\label{fil:sec:pairs}

We use the scaled coordinates of Lemma~\ref{fil:lem:0.2}: for
$2\le V\le p$, $G(\mathfrak q_{V,M}\otimes O)$ is the group of jets
$h=R+\sum_{1\le j<V}p^{e_j}x_jR^{1-j}$, $x_j\in O/p^M$, in the reciprocal
coordinate $R$. Congruences modulo $\mathcal J_{\kappa,\ge V}(O_M)$ are
equalities in $G(\mathfrak q_{V,M}\otimes O)$. The cocycle of the tower is
$G(R)=R-\sum_jf_jL^jR^{1-j}$, and $e'=G^{-1}$; by Lemma~\ref{fil:lem:0.1},
$f_jL^j\in p^{e_j}O(K)$. For $\tilde g=g_1+\sum_{j\ge2}\lambda_jg_j$ with
constant $\lambda_j$ fixed by $\sigma$ one has
$\exp(s\tilde g)\circ\exp(s'\tilde g)=\exp((s+s')\tilde g)$,
$\sigma(\exp(s\tilde g))=\exp(\sigma(s)\tilde g)$ and $\exp(sg_1)=R-s$.

\begin{definition}[cyclic pairs and defects]\label{fil:def:cyclic}
Let $a\ge0$, $M=a+1$ and $2\le W\le p$. A \emph{cyclic pair of level $(W,a)$} is a
pair
\[
 \tilde g=g_1+\sum_{2\le j<W}\lambda_jg_j,\ \lambda_j\in\Z/p^M,\qquad
 h=R+\sum_{2\le j<W}p^{e_j}c_jR^{1-j},\ c_j\in O_M,
\]
with
\begin{equation}\label{fil:eq:cyc}
 h\circ G\equiv\exp(\cB\tilde g)\circ\sigma(h)\pmod{\mathcal J_{\kappa,\ge W}(O_M)} .
\end{equation}
For $W\le p-1$ its \emph{defect} is
\[
 X_W=X_W(\tilde g,h)=p^{-e_W}\bigl[R^{1-W}\bigr]\Bigl(h\circ G-\exp(\cB\tilde g)\circ\sigma(h)\Bigr)\in O_M .
\]
\end{definition}

The defect is well defined. Both jets lie in $\exp(\mathfrak p_\kappa\otimes O)$
after lifting, they are congruent modulo
$\exp((\mathfrak p_{\kappa,\ge W}+p^M\mathfrak p_\kappa)\otimes O)$
by~\eqref{fil:eq:cyc}, and by Lemma~\ref{fil:lem:0.2}(b), applied to this ideal
and to $\mathfrak p_{\kappa,\ge W+1}+p^M\mathfrak p_\kappa$, their difference at
$R^{1-W}$ lies in $p^{e_W}O$ and is determined modulo $p^{e_W+M}$. With
$q_{k,i}$ as in~\eqref{fil:eq:0.1},
\begin{equation}\label{fil:eq:XW}
 \begin{gathered}
 X_W=-\frac{f_WL^W}{p^{e_W}}+\sum_{2\le i<W}p^{\,e_i-e_W}\,q_{W-1,i-1}\,L^{W-i}\,c_i-\frac{E_W}{p^{e_W}},\\
 E_W=\bigl[R^{1-W}\bigr]\exp(\cB\tilde g)\circ\sigma(h),
 \end{gathered}
\end{equation}
where $E_W$ is a polynomial over $\Z_{(p)}$ in $\cB$, the $p^{e_j}\lambda_j$ and
the $p^{e_j}\sigma(c_j)$, every monomial of which contains some $p^{e_j}\lambda_j$,
$2\le j<W$. Indeed $h\circ G=G+\sum_ip^{e_i}c_iG^{1-i}$, and the coefficient of
$R^{1-W}$ in $G^{1-i}=R^{1-i}(1-\sum_jf_jL^jR^{-j})^{1-i}$ is
$q_{W-1,i-1}L^{W-i}$. In $\exp(\cB\tilde g)\circ\sigma(h)$ the part
$\exp(\cB g_1)=R-\cB$ contributes $\sigma(h)-\cB$, whose coefficient of
$R^{1-W}$ is $0$, and all other terms contain a $\lambda_j$. Each term
of~\eqref{fil:eq:XW} is integral, since $e_i\ge e_W$ for $2\le i<W$. The pair
$(g_1,R)$ is the cyclic pair of level $(2,a)$, and
\begin{equation}\label{fil:eq:X23}
 X_2=-\cA,\qquad X_3=-\frac{f_3L^3}{p^{e_3}}+p^{e_2-e_3}\bigl(\cB\,c_2+\tfrac12\lambda_2\cB^2\bigr).
\end{equation}
For $X_3$: $\tilde g=-(1+\lambda_2p^{e_2}R^{-1})\partial_R$, so
$\exp(\cB\tilde g)=R-\cB-\lambda_2p^{e_2}\cB R^{-1}-\frac12\lambda_2p^{e_2}\cB^2R^{-2}+\cdots$,
composing with $\sigma(h)=R+p^{e_2}\sigma(c_2)R^{-1}$ does not change the
coefficient of $R^{-2}$, and $q_{2,1}=f_1$. For $X_2$:
$f_2L^2/p^{e_2}=\cA$ by~\eqref{fil:eq:AB}, since $e_2=\kappa$ for every odd $p$.

\begin{definition}[the recursion]\label{fil:def:recursion}
Fix $a\ge0$ and $M=a+1$. Start with the cyclic pair $(g_1,R)$ of level $(2,a)$.
Given a cyclic pair $(\tilde g,h)$ of level $(W,a)$, $W\le p-1$, with defect
$X_W$, put $\lambda=X^{\rm red}_{W,D}/\cB^{\rm red}_D\in W_M(\Fpbar)$. If
$\lambda\in\Z/p^M$ and $X_W^{\rm red}=\lambda\cB^{\rm red}$, put
\begin{equation}\label{fil:eq:rec}
 \lambda_W=-\lambda,\qquad c_W=\sS(X_W-\lambda\cB),
\end{equation}
and pass to $(\tilde g+\lambda_Wg_W,\ h+p^{e_W}c_WR^{1-W})$. Otherwise stop. Let
$w(a)\in\{2,\dots,p\}$ be the level at which the recursion stops, $w(a)=p$ if it
does not stop, and $w(-1)=p$. Write $X^{(a)}_W$, $\lambda^{(a)}_j$, $c^{(a)}_j$,
$\tilde g^{(a)}$, $h^{(a)}$ for the objects of the recursion, and put
\[
 A_W=\min\{a\ge0:\ w(a)<W\}\in\{0,1,\dots\}\cup\{\infty\}\qquad(2\le W\le p),
\]
so $A_2=\infty$ and $A_W$ is nonincreasing in $W$.
\end{definition}

So $w(a)$ and the classes of the $X^{(a)}_W$ are computed from finitely many
coefficients of $L$ and of the $f_j$ modulo $p^{a+1}$, by ring operations,
$\sigma^{\pm1}$ and $\sS$. The defect of weight $W$ contains $W-2$ nested
applications of $\sS$. By Proposition~\ref{fil:prop:pairs2} below, the next pair
is again cyclic, with $c_W\in P_{WD/p}$.

\begin{lemma}[solutions and conjugation]\label{fil:lem:sol}
Let $M=a+1$ and $2\le W\le p-1$.
\begin{enumerate}
\item[(a)] Any two solutions $\Lambda_1,\Lambda_2\in G(\mathfrak q_{W+1,M}\otimes O^{\rm sep})$
of $\sigma\Lambda=\Lambda\circ G$ satisfy $\Lambda_2=k\circ\Lambda_1$ with
$k\in G(\mathfrak q_{W+1,M})$. For a solution $\Lambda$ and $\gamma\in\Gamma_K$,
$\gamma(\Lambda)=c_\gamma\circ\Lambda$ with $c_\gamma\in G(\mathfrak q_{W+1,M})$; put
$\rho_\Lambda(\gamma)=c_\gamma$. Then $\rho_{k\circ\Lambda}=k\rho_\Lambda k^{-1}$.
\item[(b)] For every solution $\Lambda$, $u_{W,a}$ is the largest $v$ such that
$\rho_\Lambda(\Gamma_K^v)$ contains $\exp(p^ag_W)$, with no jump if there is no
such $v$, and the weight $W$ appears at depth $a$ if and only if
$\rho_\Lambda(\Gamma_K)$ contains $\exp(p^ag_W)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Lambda_2\circ\Lambda_1^{-1}$ is fixed by $\sigma$, and the $\sigma$-fixed
points of $G(\mathfrak q\otimes O^{\rm sep}_M)$ are $G(\mathfrak q)$, since in
scaled coordinates the action is coefficientwise and the kernel of $\sigma-1$ on
$O^{\rm sep}_M$ is $\Z/p^M$. And $\gamma(\Lambda)$ is a solution because $G$ is
fixed by $\Gamma_K$. (b) The Lang trivialization $\Lambda'$ of
Section~\ref{fil:sec:0} is a solution, $f=\Lambda'^{-1}$ solves $\sigma f=e'\circ f$,
and $\pi_f(\gamma)=f^{-1}\circ\gamma(f)=\rho_{\Lambda'}(\gamma)^{-1}$. By
Lemma~\ref{fil:lem:4.4} and the remark after Lemma~\ref{fil:lem:4.3} there is a
constant jet $k_0$ with $k_0\rho_{\Lambda'}(\Gamma_K)k_0^{-1}=G(\mathfrak g_M)$ and
$k_0\rho_{\Lambda'}(\Gamma_K^v)k_0^{-1}=\exp I_M(v)$, reduced modulo weight $W+1$.
By Definition~\ref{fil:def:jumps}, $u_{W,a}$ is the largest $v$ with
$\xi=p^ag_W$ in the image of $I_M(v)$ in $\mathfrak q_{W+1,M}$, that is, with
$\exp\xi\in k_0\rho_{\Lambda'}(\Gamma_K^v)k_0^{-1}$. Since $\exp\xi$ is central in
$G(\mathfrak q_{W+1,M})$, this holds if and only if
$\exp\xi\in\rho_{k\circ\Lambda'}(\Gamma_K^v)$ for any $k$, and every solution is some
$k\circ\Lambda'$. The statement on appearing is the same argument with
$\mathfrak g_M$ in place of $I_M(v)$.
\end{proof}

\begin{lemma}[changing the top weight]\label{fil:lem:top2}
Let $(\tilde g,h)$ be as in Definition~\ref{fil:def:cyclic} with additional
components $\lambda_Wg_W$ and $p^{e_W}c_WR^{1-W}$, and let $(\tilde g_0,h_0)$ be the
pair without them, satisfying~\eqref{fil:eq:cyc}. Then
\[
 p^{-e_W}\bigl[R^{1-W}\bigr]\Bigl(h\circ G-\exp(\cB\tilde g)\circ\sigma(h)\Bigr)=X_W(\tilde g_0,h_0)+\lambda_W\cB-(\sigma-1)c_W .
\]
\end{lemma}

\begin{proof}
Modulo $R^{-W}$ and in scaled coordinates: $h\circ G=h_0\circ G+p^{e_W}c_WR^{1-W}$;
$\exp(\cB\tilde g)=\exp(\cB\tilde g_0)\circ\exp(\cB\lambda_Wg_W)=\exp(\cB\tilde g_0)-\lambda_W\cB p^{e_W}R^{1-W}$,
since $g_W$ is central modulo weight $W+1$, and composing with
$\sigma(h)=\sigma(h_0)+p^{e_W}\sigma(c_W)R^{1-W}$ adds $p^{e_W}\sigma(c_W)R^{1-W}$.
The identity holds for lifts in $O$, and we divide by $p^{e_W}$.
\end{proof}

Fix $a$, $M=a+1$, and $s\in O^{\rm sep}_M$ with $(\sigma-1)s=\cB$.

\begin{proposition}\label{fil:prop:pairs1}
Let $2\le W\le p$. A cyclic pair of level $(W,a)$ exists if and only if no
weight $2\le j<W$ appears at a depth $a'\le a$. For a cyclic pair,
$\Lambda=\exp(s\tilde g)\circ h$ solves $\sigma\Lambda=\Lambda\circ G$ modulo weight
$W$, and $\rho_\Lambda(\gamma)=\exp(\chi_\cB(\gamma)\tilde g)$.
\end{proposition}

\begin{proof}
Let $(\tilde g,h)$ be a cyclic pair. By~\eqref{fil:eq:cyc},
$\sigma\Lambda=\exp(s\tilde g)\circ\exp(\cB\tilde g)\circ\sigma(h)=\exp(s\tilde g)\circ h\circ G=\Lambda\circ G$
modulo weight $W$, and
$\gamma(\Lambda)=\exp((s+\chi_\cB(\gamma))\tilde g)\circ h=\exp(\chi_\cB(\gamma)\tilde g)\circ\Lambda$.
So $\rho_\Lambda(\Gamma_K)=\exp(\Z\tilde g)$. An element $\exp(n\tilde g)$ is congruent
to $\exp(p^{a'}g_j)$ modulo $\mathfrak p_{\kappa,\ge j+1}+p^{a'+1}\mathfrak p_\kappa$,
with $2\le j<W$ and $a'\le a$, only if $n\equiv0\bmod p^{a'+1}$, looking at the
weight one, and then its component of weight $j$ is $n\lambda_j\equiv0\bmod
p^{a'+1}$. So by Lemma~\ref{fil:lem:sol}(b) no weight $j<W$ appears at a depth
$a'\le a$.

Conversely assume that no such weight appears. Let $\Lambda'$ be the Lang
trivialization modulo weight $W$ and $p^M$, and let $\mathfrak h$ be the Lie
algebra of $\rho_{\Lambda'}(\Gamma_K)$, a subalgebra of $\mathfrak q_{W,M}$. Its image
in weight one is everything, since the weight-one coordinate of
$\rho_{\Lambda'}$ is $\pm\chi_\cB$, by $\sigma H_0-H_0=-\cB$ in~\eqref{fil:eq:0.1},
and $\chi_\cB$ is surjective (Lemma~\ref{fil:lem:char}(c)). So $\mathfrak h$
contains some $\tilde g=g_1+\sum_{2\le j<W}\lambda_jg_j$. Let $z\in\mathfrak h$;
subtracting a multiple of $\tilde g$ we may assume $z=\sum_{j\ge2}z_jg_j$. If
$z\ne0$, let $n=\min_jv_p(z_j)\le a$, attained first at $j$. Then
$z\equiv z_jg_j$ modulo $\mathfrak p_{\kappa,\ge j+1}+p^{n+1}\mathfrak p_\kappa$, and
$j$ appears at depth $n\le a$, a contradiction. So $\mathfrak h=\Z\tilde g$ and
$\rho_{\Lambda'}(\gamma)=\exp(n_\gamma\tilde g)$, where $\gamma(H_0)=H_0-n_\gamma$.
Take $s=-H_0$, so that $\gamma(s)-s=n_\gamma$, and put
$h=\exp(-s\tilde g)\circ\Lambda'$. Then
$\gamma(h)=\exp(-(s+n_\gamma)\tilde g)\circ\exp(n_\gamma\tilde g)\circ\Lambda'=h$, so
$h\in G(\mathfrak q_{W,M}\otimes O_M)$. Its weight-one coordinate is $H_0+s=0$, so
$h=R+\sum p^{e_j}c_jR^{1-j}$ by Lemma~\ref{fil:lem:0.2}, and
$\sigma(h)=\exp(-(s+\cB)\tilde g)\circ\Lambda'\circ G=\exp(-\cB\tilde g)\circ h\circ G$,
which is~\eqref{fil:eq:cyc}.
\end{proof}

\begin{proposition}\label{fil:prop:pairs2}
Let $(\tilde g,h)$ be a cyclic pair of level $(W,a)$, $W\le p-1$, with defect
$X_W$, and let $\tau_X\in O_M^{\rm sep}$ with $(\sigma-1)\tau_X=X_W$.
\begin{enumerate}
\item[(a)] If $c_j\in P_{jD/p}$ for all $j<W$, then $X_W\in P_{WD}$. The jet
$\Lambda=\exp(-\tau_Xg_W)\circ\exp(s\tilde g)\circ h$ solves
$\sigma\Lambda=\Lambda\circ G$ modulo weight $W+1$, with
$\rho_\Lambda(\gamma)=\exp\bigl(\chi_\cB(\gamma)\tilde g-\chi_{X_W}(\gamma)g_W\bigr)$, in an
abelian group isomorphic to $(\Z/p^M)^2$.
\item[(b)] If $X_W=\lambda\cB+(\sigma-1)c$ with $\lambda\in\Z/p^M$ and $c\in O_M$, then
$(\tilde g-\lambda g_W,\ h+p^{e_W}cR^{1-W})$ is a cyclic pair of level $(W+1,a)$.
With $c=\sS(X_W-\lambda\cB)$ one has $c\in P_{WD/p}$. Conversely, if a cyclic pair
of level $(W+1,a)$ exists, then $X_W\in(\sigma-1)O_M+(\Z/p^M)\cB$.
\item[(c)] If $(\tilde g',h')$ is another cyclic pair of level $(W,a)$, there is a
constant $k\in G(\mathfrak q_{p,M})$ with $\tilde g'\equiv\AdW(k)\tilde g$ and
$h'\equiv k\circ h$ modulo weight $W$, and
$X_W(\tilde g',h')-X_W(\tilde g,h)\in(\sigma-1)O_M+(\Z/p^M)\cB$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The coefficient of $R^{1-j}$ lies in $P_{jD}$ for $G$, for $h$ and $\sigma(h)$,
and for $\exp(\cB\tilde g)$, which is a polynomial of degree at most $j$ in $\cB$
with constant coefficients. Coefficients of compositions are isobaric
polynomials in the coefficients, so $X_W\in P_{WD}$. Put $A=h\circ G$ and
$B'=\exp(\cB\tilde g)\circ\sigma(h)$. The definition of $X_W$ and
Lemma~\ref{fil:lem:0.2} give $A=\exp(-X_Wg_W)\circ B'$ modulo weight $W+1$, since
$[R^{1-W}]\exp(yg_W)=-yp^{e_W}$, and $\exp(cg_W)$ is central there. So
$\sigma\Lambda=\exp(-\sigma(\tau_X)g_W)\circ\exp(s\tilde g)\circ B'$ and
$\Lambda\circ G=\exp(-\tau_Xg_W)\circ\exp(s\tilde g)\circ A=\exp(-(\tau_X+X_W)g_W)\circ\exp(s\tilde g)\circ B'$
agree. The formula for $\gamma(\Lambda)$ follows as in
Proposition~\ref{fil:prop:pairs1}, since $[\tilde g,g_W]$ has weight larger than
$W$.
(b) The first statement is Lemma~\ref{fil:lem:top2} with $\lambda_W=-\lambda$ and
$c_W=c$, and~\eqref{fil:eq:S} gives the bound. For the converse, a cyclic pair of
level $(W+1,a)$ shows by Proposition~\ref{fil:prop:pairs1} that $W$ does not
appear at a depth $a'\le a$. By (a) and Lemma~\ref{fil:lem:sol}(b) the group
$\{(\chi_\cB(\gamma),\chi_{X_W}(\gamma))\}\subseteq(\Z/p^M)^2$ then contains no element
$(0,p^{a'}u)$ with $u$ a unit and $a'\le a$. As it contains an element $(1,*)$,
it is the graph of a homomorphism, $\chi_{X_W}=\lambda\chi_\cB$, and
$X_W-\lambda\cB\in(\sigma-1)O_M$ by Lemma~\ref{fil:lem:char}(a).
(c) $\Lambda_1=\exp(s\tilde g)\circ h$ and $\Lambda_2=\exp(s\tilde g')\circ h'$ are
solutions modulo weight $W$, so $\Lambda_2=k\circ\Lambda_1$ with a constant $k$
(Lemma~\ref{fil:lem:sol}(a)), which we lift to $G(\mathfrak q_{p,M})$. Applying
$\gamma$ with $\chi_\cB(\gamma)=1$ gives $\exp(\tilde g')=k\exp(\tilde g)k^{-1}$, so
$\tilde g'\equiv\AdW(k)\tilde g$, hence $\exp(s\tilde g')=k\exp(s\tilde g)k^{-1}$
and $h'\equiv k\circ h$, modulo weight $W$. Put $\tilde g^\circ=\AdW(k)\tilde g$ and
$h^\circ=k\circ h$, with their components of weight $W$. Modulo weight $W+1$,
$h^\circ\circ G=k\circ A=\exp(-X_Wg_W)\circ k\circ B'$ and
$\exp(\cB\tilde g^\circ)\circ\sigma(h^\circ)=k\circ B'$. So the defect of
$(\tilde g^\circ,h^\circ)$ is $X_W(\tilde g,h)$. The pair $(\tilde g',h')$, extended
by zero in weight $W$, differs from $(\tilde g^\circ,h^\circ)$ only in the
components of weight $W$. Lemma~\ref{fil:lem:top2}, applied to both pairs,
gives the claim.
\end{proof}

By induction on $W$, Proposition~\ref{fil:prop:pairs2}(a), (b)
and~\eqref{fil:eq:S} show that the pairs of the recursion satisfy
$c^{(a)}_j\in P_{jD/p}$ and $X^{(a)}_W\in P_{WD}$.

\subsection{Compatible pairs and the reduced datum}\label{fil:sec:compatible}

For an element of $G(\mathfrak q_{V,M}\otimes O_M)$ and $s\ge0$, membership in
$\mathcal N_s$ means that the coefficient of $g_W$ in the logarithm of a lift has
all exponents at most $sW$, for every $W$. This does not depend on the lift,
because the condition concerns only the support.

\begin{definition}[compatible pairs]\label{fil:def:compatible}
Let $2\le W\le p-1$, $a\ge0$, $M=a+1$ and $b\in\{a-1,a\}$. For $a'\le b$ put
$W_{a'}=\min(W,w(a'))$. A \emph{compatible pair of depth $b$} for $(W,a)$ is a
pair
\[
 \hat g=g_1+\sum_{2\le j<W}\hat\lambda_jg_j,\ \hat\lambda_j\in\Z/p^M,\qquad
 \hat h=R+\sum_{2\le j<W}p^{e_j}\hat c_jR^{1-j},\ \hat c_j\in O_M\cap P_{jD/p},
\]
such that for every $0\le a'\le b$ the reduction of $(\hat g,\hat h)$ modulo
$p^{a'+1}$, truncated at level $W_{a'}$, is a cyclic pair of level $(W_{a'},a')$.
For $b=-1$ there is no condition. Its \emph{datum} is
\[
 e''=\bigl(\hat h\circ G\circ\sigma(\hat h)^{-1}\bigr)^{-1}=\sigma(\hat h)\circ e'\circ\hat h^{-1}\in G(\mathfrak q_{W+1,M}\otimes O_M).
\]
Put $\nu_j=\min(b+1,A_{j+1})$ for $2\le j<W$, and
\[
 \hat{\mathfrak v}=\sum_{2\le j<W}\Z\,p^{\nu_j}g_j+\Z\,g_W,\qquad
 \hat{\mathfrak l}=\Z\hat g\oplus\hat{\mathfrak v}\subseteq\mathfrak q_{W+1,M} .
\]
\end{definition}

\begin{definition}[normal pairs, reduced data]\label{fil:def:normal}
The pair $(W,a)$, $2\le W\le p-1$, is \emph{normal} if $a\le A_W+s_W$. For a
normal pair put $\xi=p^ag_W$ and $\mathfrak q=\mathfrak q_{W+1,a+1}$. Let $\mathfrak l$
be the lattice $\Z\tilde g\oplus\mathfrak v$, $\mathfrak v=\sum_{2\le j<W}\Z p^ag_j+\Z
g_W$, if $s_W=0$, and the lattice of Theorem~\ref{fil:thm:A.4e} if $s_W=1$. A
\emph{reduced datum} for $(W,a)$ is an element
$e''\in G(\mathfrak l\otimes O_{a+1})\cap\mathcal N_D$ with
$e''=\sigma(x'')\circ e''_0\circ x''^{-1}$, where
$x''\in G(\mathfrak l\otimes O_{a+1}(K_0))\cap\mathcal N_{D/p}$, $K_0=k_0((u))$ with
$k_0$ finite, and $e''_0\in G(\mathfrak l\otimes O_{a+1}(K_0))\cap\mathcal N_D$ is
special, such that for a constant $k\in G(\mathfrak q)$ the image algebra and the
upper ideals of a solution of $\sigma f=e''_0\circ f$ are $\AdW(k)\mathfrak g$ and
$\AdW(k)I(v)$, and $\tilde g\in\AdW(k)\mathfrak g$.
\end{definition}

For $s_W=0$ the condition $a\le A_W$ says that no weight $2\le j<W$ appears at
a depth less than $a$. For $s_W=1$, that is $\kappa\ge1$, $p\ge5$ and $W=p-1$,
it says that no weight $2\le j\le p-2$ appears at a depth less than $a-1$, by
part~1 of Theorem~\ref{fil:thm:cyclic}. The special form $e_0$ of
Lemma~\ref{fil:lem:4.4}, reduced modulo
$\mathfrak p_{\kappa,\ge W+1}+p^{a+1}\mathfrak p_\kappa$, is a reduced datum with
$k=1$ once $\mathfrak g\subseteq\mathfrak l$ (Lemma~\ref{fil:lem:lattice}).

\begin{proposition}[the datum]\label{fil:prop:datum}
Let $2\le W\le p-1$, $a\ge0$, $b\in\{a-1,a\}$ and $M=a+1$.
\begin{enumerate}
\item[(a)] Compatible pairs of depth $b$ for $(W,a)$ exist. They are computed by
the recursion at the depths $a'\le b$, lifted.
\item[(b)] For a compatible pair, $e''^{-1}=\exp(\cB\hat g)\circ\exp(n)$ with
$n\in\hat{\mathfrak v}\otimes O_M$. So
$\log e''\in-\cB\hat g+\hat{\mathfrak v}\otimes O_M$,
$e''\in G(\hat{\mathfrak l}\otimes O_M)\cap\mathcal N_D$, and
$\hat h\in\mathcal N_{D/p}$.
\item[(c)] $\hat{\mathfrak l}$ is a Lie subring of $\mathfrak q_{W+1,M}$, filtered by
the ideals $\hat{\mathfrak l}_{(k)}$ spanned by the basis vectors
$p^{\nu_j}g_j$, $j\ge k$, and $g_W$, with
$[\hat{\mathfrak l},\hat{\mathfrak l}_{(k)}]\subseteq\hat{\mathfrak l}_{(k+1)}$.
There are a special $e''_0\in G(\hat{\mathfrak l}\otimes O_M(K_0))\cap\mathcal N_D$
and $x''\in G(\hat{\mathfrak l}\otimes O_M(K_0))\cap\mathcal N_{D/p}$ with
$e''=\sigma(x'')\circ e''_0\circ x''^{-1}$, for some $K_0=k_0((u))$ with $k_0$
finite.
\item[(d)] There is a constant $k\in G(\mathfrak q_{W+1,M})$ such that
$\mathfrak g''=\AdW(k)\mathfrak g$ and $I''(v)=\AdW(k)I(v)$ are the image algebra and
the upper ideals of a solution of $\sigma f=e''_0\circ f$. One has
$\mathfrak g''\subseteq\hat{\mathfrak l}$, and $\mathfrak g''$ contains an element
$\tilde g''$ with $\tilde g''-\hat g\in\hat{\mathfrak v}$. The number $u_{W,a}$ is
the largest $v$ with $\xi=p^ag_W\in I''(v)$, and a weight appears at a depth for
$\mathfrak g''$ if and only if it does for $\mathfrak g$. If $(W,a)$ is normal, then
$\hat{\mathfrak l}\subseteq\mathfrak l$ (with $\tilde g''$ in the role of $\tilde g$),
and $e''$ is a reduced datum for $(W,a)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $b\ge0$. For $b=-1$ take $\hat g=g_1$, $\hat h=R$. Run the recursion at
depth $b$ to level $W_b=\min(W,w(b))$. This gives a cyclic pair of level
$(W_b,b)$ over $O_{b+1}$ with $c_j\in P_{jD/p}$. We descend in $a'$. Given a pair
over $O_{a'+2}$ whose reduction modulo $p^{a''+1}$, truncated at $W_{a''}$, is a
cyclic pair for each $a'+1\le a''\le b$, reduce it modulo $p^{a'+1}$. Its
truncation at $W_{a'+1}$ is a cyclic pair of level $(W_{a'+1},a')$,
because~\eqref{fil:eq:cyc} at depth $a'+1$ reduces to~\eqref{fil:eq:cyc} at depth
$a'$. Since $W_{a'}\ge W_{a'+1}$ and no weight below $W_{a'}$ appears at a depth
at most $a'$ (part~1 of Theorem~\ref{fil:thm:cyclic}, proved below without using
this proposition), Proposition~\ref{fil:prop:pairs1} gives cyclic pairs of every
level up to $W_{a'}$ at depth $a'$. By the converse in
Proposition~\ref{fil:prop:pairs2}(b) the defects lie in
$(\sigma-1)O_{a'+1}+(\Z/p^{a'+1})\cB$, and the step~\eqref{fil:eq:rec}
(Proposition~\ref{fil:prop:pairs2}(b), Lemma~\ref{fil:lem:char}(c)) extends the
reduced pair from level $W_{a'+1}$ to level $W_{a'}$, with new components
$c_j\in P_{jD/p}$. Lift all components to $O_{a+1}\cap P_{jD/p}$, coefficientwise,
and keep the old ones. The conditions at the depths $a''>a'$ concern only the
components $j<W_{a''}\le W_{a'+1}$, which were not changed. After $a'=0$ the pair
is compatible of depth $b$.

(b) For $a'\le b$ let $\mathfrak n_{a'}\subseteq\mathfrak q=\mathfrak q_{W+1,M}$ be the
image of $p^{a'+1}\mathfrak p_\kappa+\mathfrak p_{\kappa,\ge W_{a'}}$, an ideal. The
condition at depth $a'$ says, by Lemma~\ref{fil:lem:0.2}(b), that
$\hat h\circ G\circ\sigma(\hat h)^{-1}\in\exp(\cB\hat g)\circ\exp(\mathfrak n_{a'}\otimes O_M)$;
dropping the components $j\ge W_{a'}$ of $\hat g$ and $\hat h$ changes both sides
only modulo $\mathfrak p_{\kappa,\ge W_{a'}}$. Hence
$\exp(-\cB\hat g)\circ e''^{-1}\in\bigcap_{a'\le b}\exp(\mathfrak n_{a'}\otimes O_M)=\exp\bigl((\bigcap_{a'}\mathfrak n_{a'})\otimes O_M\bigr)$,
since $\exp$ is a bijection. The $\mathfrak n_{a'}$ are coordinate submodules in the
basis $g_1,\dots,g_W$: the coordinate of $g_1$ is $p^{a'+1}\Z$, that of $g_j$,
$2\le j<W$, is $p^{a'+1}\Z$ if $j<W_{a'}$ and $\Z$ otherwise, and that of $g_W$ is
$\Z$. As $j<W$, the condition $j<W_{a'}$ means $j<w(a')$, that is, $a'<A_{j+1}$.
So the intersection has coordinates $p^{b+1}\Z$ at $g_1$, $p^{\nu_j}\Z$ at $g_j$,
and $\Z$ at $g_W$. Write $\exp(-\cB\hat g)\circ e''^{-1}=\exp(n)$. The weight-one
coordinate of $n$ is $0$: the weight-one coordinate is additive on
$G(\mathfrak q\otimes O_M)$, it is $0$ on $\hat h$ and $\sigma(\hat h)^{-1}$, $\cB$ on
$G$, and $\cB$ on $\exp(\cB\hat g)$. So $n\in\hat{\mathfrak v}\otimes O_M$. By (c),
$\hat{\mathfrak v}$ is an ideal of $\hat{\mathfrak l}$, so the Campbell--Hausdorff
formula gives $\log e''\in-\cB\hat g+\hat{\mathfrak v}\otimes O_M$. For the pole
bounds, the scaled coordinates $p^{e_j}\hat c_j$ of $\hat h$ lie in $P_{jD/p}$,
and label coordinates and logarithmic coordinates are related by isobaric
polynomials over $\Z_{(p)}$, so $\hat h\in\mathcal N_{D/p}$. Then
$\sigma(\hat h)\in\mathcal N_D$, $e'\in\mathcal N_D$, and $\mathcal N_D$ is a group, so
$e''\in\mathcal N_D$.

(c) $\nu_j$ is nonincreasing in $j$, because $A_{j+1}$ is. By~\eqref{fil:eq:0.0},
for $i,j\ge2$ with $i+j\le W$,
$[p^{\nu_i}g_i,p^{\nu_j}g_j]=(i-j)p^{\nu_i+\nu_j+e_i+e_j-e_{i+j}}g_{i+j}\in\Z p^{\nu_{i+j}}g_{i+j}$,
or $\in\Z g_W$ if $i+j=W$, since $\nu_{i+j}\le\nu_j$. Further
$[\hat g,p^{\nu_j}g_j]=(1-j)p^{\nu_j+e_j-e_{j+1}}g_{j+1}+\sum_{i\ge2}\hat\lambda_i(i-j)p^{\nu_j+e_i+e_j-e_{i+j}}g_{i+j}$
lies in $\sum_{i>j}\Z p^{\nu_i}g_i+\Z g_W$, since $e_j\ge e_{j+1}$ for $j\ge2$.
Brackets with $g_W$ vanish in $\mathfrak q$. This proves the assertions on
$\hat{\mathfrak l}$ and its filtration. The special form is the procedure of
Lemma~\ref{fil:lem:4.4} run in $\hat{\mathfrak l}$ along this filtration: first the
coordinate of $\hat g$ in $\log e''$, which is $-\cB\in P_D$, written as
$(-\cB)^{\rm sp}+\sigma(\beta)-\beta$ with $\beta\in P_{D/p}$, with the gauge
$\exp(\beta\hat g)$, which lies in $\mathcal N_{D/p}$ because the $\hat\lambda_i$ are
constants. Then, for $j=2,\dots,W-1$, the coordinate of $p^{\nu_j}g_j$, which
lies in $P_{jD}$, with gauges $\exp(\beta p^{\nu_j}g_j)$, $\beta\in P_{jD/p}$. Then
the coordinate of $g_W$. Replacing the current $e$ by
$\sigma(\exp(\beta x))^{-1}\circ e\circ\exp(\beta x)$, with $x$ the basis vector of
index $k$, changes modulo $\hat{\mathfrak l}_{(k+1)}$ only the coordinate of $x$,
by $\beta-\sigma(\beta)$, because $\hat{\mathfrak l}_{(k)}/\hat{\mathfrak l}_{(k+1)}$
is central in $\hat{\mathfrak l}/\hat{\mathfrak l}_{(k+1)}$. The element stays in
$\mathcal N_D\cap G(\hat{\mathfrak l}\otimes\cdot)$. All data are defined over a
finite field after adjoining the finitely many values of $\theta_0$ and of the
constants used.

(d) The element $e''_0$ is special in $G(\mathfrak q\otimes O_M(K_0))$, and
$e'=\sigma(z)\circ e''_0\circ z^{-1}$ with $z=\hat h^{-1}\circ x''\in\mathcal N_{D/p}$. By
Theorem~\ref{fil:thm:4.1} and Lemmas~\ref{fil:lem:4.2} and~\ref{fil:lem:4.3}, a
solution $f''$ of $\sigma f=e''_0\circ f$ in the group of the smallest subalgebra
$\mathfrak g''\subseteq\hat{\mathfrak l}$ containing the coefficients of $\log e''_0$
has $\pi_{f''}(\Gamma_K)=G(\mathfrak g'')$ and $\pi_{f''}(\Gamma^v_K)=\exp I''(v)$, with
$I''(v)\otimes R_M$ the smallest $\sigma$-stable ideal of $\mathfrak g''\otimes R_M$
containing the $\mathfrak F_N(e''_0)_\gamma$, $\gamma\ge v$, $N\ge N^*(v)$, where
$R_M=W_M(\Fpbar)$. Since $z\circ f''$ solves $\sigma f=e'\circ f$,
Lemma~\ref{fil:lem:sol}(a) shows that $\pi_{f''}$ is the homomorphism of the
tower conjugated by a constant $k$, so $\mathfrak g''=\AdW(k)\mathfrak g$ and
$I''(v)=\AdW(k)I(v)$. $\AdW(k)$ fixes $\xi$, which is central in $\mathfrak q$, and
preserves the property that a weight appears at a given depth, by
Lemma~\ref{fil:lem:sol}(b) applied to $k\circ\Lambda$. The weight-one image of
$\Gamma_K$ is everything (Lemma~\ref{fil:lem:char}(c)), so $\mathfrak g''$ contains
an element $\tilde g''=g_1+\cdots$. Its $\hat g$-coordinate in $\hat{\mathfrak l}$
is $1$, so $\tilde g''-\hat g\in\hat{\mathfrak v}$.

Let $(W,a)$ be normal. If $s_W=0$, then $a\le A_W\le A_{j+1}$ for $j<W$ and
$b+1\ge a$, so $\nu_j\ge a$ and $\hat{\mathfrak v}\subseteq\mathfrak v$. If $s_W=1$,
the lattice of Theorem~\ref{fil:thm:A.4e} is
$\mathfrak v=\sum_{2\le j\le p-2}\Z p^ag_j+\sum_{w_a\le j\le p-2}\Z p^{a-1}g_j+\Z g_{p-1}$,
$w_a$ the least weight at most $p-2$ appearing at depth $a-1$. For $j<w_a$ no weight
at most $j$ appears at a depth at most $a-1$, so $A_{j+1}\ge a$ and $\nu_j\ge a$.
For $w_a\le j\le p-2$, $A_{j+1}\ge A_{p-1}\ge a-1$ by normality, and
$\nu_j\ge a-1$. In both cases $\hat{\mathfrak l}\subseteq\Z\tilde g''\oplus\mathfrak v=\mathfrak l$,
so $e''$ is a reduced datum, with the special element $e''_0$ and the constant $k$.
\end{proof}

\subsection{The window above \texorpdfstring{$D$}{D}}\label{fil:sec:window}

Let $2\le W\le p-1$ with $s_W=0$, and let $(W,a)$ be normal with $a=A_W$, that
is, $w(a)<W\le w(a-1)$. Let $(\hat g,\hat h)$ be a compatible pair of depth
$a-1$, with datum $e''$, and let $\mathfrak g''$, $I''(v)$, $\tilde g''$ be as in
Proposition~\ref{fil:prop:datum}(d). Then $\nu_j=a$ for all $j<W$, so
$\hat{\mathfrak l}=\mathfrak l=\Z\hat g\oplus\mathfrak v$ with
$\mathfrak v=\sum_{2\le j<W}\Z p^ag_j+\Z g_W$. Put $\mathfrak l'=p\Z\hat g\oplus\mathfrak v$
and $N_\mu=\Z p(\hat g+\mu g_W)$ for $\mu\in\Z/p^a$. For $a=0$, $N_0=0$. Write
$\mathfrak F_N(e'')_\gamma=\sum_{i=1}^W\varphi_i(\gamma)g_i$ with
$\varphi_i(\gamma)\in R_M$, for the series of Section~\ref{fil:sec:datum} computed
modulo $\mathfrak p_{\kappa,\ge W+1}+p^M\mathfrak p_\kappa$. For $\mu\in\Z/p^a$ let
$\mathsf T^N_\mu$ be the largest $\gamma>D$ with
\[
 \varphi_j(\gamma)\ne\hat\lambda_j\varphi_1(\gamma)\ \text{ for some }2\le j<W,\qquad\text{or}\qquad\varphi_W(\gamma)\ne\mu\,\varphi_1(\gamma),
\]
$-\infty$ if there is none, and put
$\mathsf t^N=\max\bigl(D,\min_\mu\mathsf T^N_\mu\bigr)$. For $a=0$, $e''=e'$ and
$\mathsf t^N$ is $D$ or the largest $\gamma>D$ at which $\Theta_{N,\gamma}$ has a
nonzero component in some weight $2\le j\le W$.

\Needspace{16\baselineskip}
\begin{lemma}\label{fil:lem:lattice}
\leavevmode
\begin{enumerate}
\item[(a)] $\mathfrak l$ is a Lie subring of $\mathfrak q$; $\mathfrak v$ and $\mathfrak l'$ are
ideals; $N_\mu$ is central in $\mathfrak l$, and $\mathfrak g''\subseteq\mathfrak l$.
\item[(b)] The operator $\tilde A=\adW(\hat g)$ maps $\mathfrak v$ to itself, kills
$g_W$, and satisfies $\tilde A(p^ag_j)\equiv(1-j)p^ag_{j+1}$ modulo
$\sum_{i>j+1}\Z p^ag_i$ for $2\le j<W$, with $p^ag_W\in\Z g_W$. Every nonzero
$\tilde A$-stable subgroup of $\mathfrak v$ contains $\xi$, and the kernel of
$\tilde A$ on $\mathfrak v$ is $\Z g_W$.
\item[(c)] If $(a,\kappa)\ne(0,0)$, then $\mathfrak l'$ is abelian, $\mathfrak v$ acts
trivially on $\mathfrak l'$, and $\tilde A(p\hat g)=0$. If $a=\kappa=0$, then
$\mathfrak l'=\mathfrak v$, and for $x,y\in\mathfrak v$ the bracket $[x,y]$ has lowest
weight at least the sum of the lowest weights.
\item[(d)] For $\gamma>D$, $\varphi_1(\gamma)\in pR_M$, and $\mathfrak F_N(e'')_\gamma$
lies in $N_\mu\otimes R_M$ if and only if $\varphi_j(\gamma)=\hat\lambda_j\varphi_1(\gamma)$
for $2\le j<W$ and $\varphi_W(\gamma)=\mu\varphi_1(\gamma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Proposition~\ref{fil:prop:datum}(c), (d), together with
$[p\hat g,p^ag_j]\in p^{a+1}\mathfrak q=0$, $[p\hat g,g_W]=0$ and $[p^ag_j,g_W]=0$.
(b) By~\eqref{fil:eq:0.0},
$[\hat g,p^ag_j]=(1-j)p^{a+s_{j+1}}g_{j+1}+\sum_{i\ge2}\hat\lambda_i(i-j)p^{a+e_i+e_j-e_{i+j}}g_{i+j}$,
with $s_{j+1}=0$ for $j+1\le W$ because $s_W=0$ and $s_V=0$ for $V<W$. The units
$1-j$, $2\le j\le W-1\le p-2$, give the chain. A nonzero $\tilde A$-stable
subgroup contains an element $x$ whose least nonzero coefficient is at
$p^ag_j$, $j<W$, with a unit, or a nonzero element of $\Z g_W$. In the first case
$\tilde A^{W-j}x$ is a unit times $\xi$. In the second a multiple by a power of
$p$ is a unit times $\xi$. (c) For $i,j\ge2$,
$[p^ag_i,p^ag_j]\in p^{2a+e_i+e_j-e_{i+j}}\mathfrak q$, and $e_i+e_j-e_{i+j}\ge\kappa$. The exponent is at least $a+1$ if $a\ge1$ or $\kappa\ge1$. With
$[p^ag_j,g_W]=0$ and $[p\hat g,\mathfrak v]=0$ this gives the first statement. The
second is the grading. (d) In the basis $\hat g$, $p^ag_j$, $g_W$ of $\mathfrak l$ the
element $\sum_i\varphi_ig_i$ has $\hat g$-coordinate $\varphi_1$, coordinates
$p^{-a}(\varphi_j-\hat\lambda_j\varphi_1)$ and $\varphi_W$. By
Proposition~\ref{fil:prop:datum}(b), the weight-one component of $\mathfrak F_N(e'')$
is $\sum_mp^m\sigma^m(\partial Y_1)$ with $Y_1=-\cB\in P_D$, since $\AdW$ is
unipotent for the weight filtration. So $\varphi_1(\gamma)\in pR_M$ for $\gamma>D$.
\end{proof}

\begin{proposition}[the window]\label{fil:prop:window}
\leavevmode
\begin{enumerate}
\item[(a)] $\xi\in I''(D)$, so $u_{W,a}\ge D$.
\item[(b)] For $v>D$, every sufficiently small $\varepsilon'>0$ and every
$N\ge N(v,\varepsilon')$, $\xi\notin I''(v)$ if and only if
$\mathsf T^N_\mu<v-\varepsilon'$ for some $\mu\in\Z/p^a$.
\item[(c)] $u_{W,a}=\max\bigl(D,\liminf_N\min_\mu\mathsf T^N_\mu\bigr)$, and if
$u_{W,a}>D$ the lower limit is a limit.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $u_{1,0}=D$, the image of $\Gamma^D_K$ in the weight-one quotient
$\Z/p^{a+1}$ is everything (Lemma~\ref{fil:lem:char}(b): $\cond_{a+1}(\lambda\cB)=
Dp^{a-v_p(\lambda)}\ge D$ for $\lambda\ne0$). So $I''(D)$ contains
$\eta=\epsilon\tilde g''+\eta'$ with $\epsilon$ a unit and
$\eta'\in\mathfrak g''\cap\mathfrak l'$. A weight $j<W$ appears at depth $a$, since
$w(a)<W$. By Lemma~\ref{fil:lem:sol}(b) and Proposition~\ref{fil:prop:datum}(d),
$\mathfrak g''\cap\mathfrak v$ contains an element $z$ whose least nonzero coefficient
is a unit at $p^ag_j$, $j=w(a)$. If $(a,\kappa)\ne(0,0)$, then
$\adW(\eta)z=\epsilon\tilde Az$ by Lemma~\ref{fil:lem:lattice}(c), since
$\tilde g''-\hat g\in\mathfrak v$ acts trivially on $\mathfrak l'$. If $a=\kappa=0$,
$\adW(\eta)z-\epsilon\tilde Az$ has lowest weight larger than the lowest weight of
$\tilde Az$. In both cases $\adW(\eta)^{W-j}z$ is a unit times $\xi$ by
Lemma~\ref{fil:lem:lattice}(b), and it lies in the ideal $I''(D)$.

(b) For $v>D$, $I''(v)\subseteq\mathfrak g''\cap\mathfrak l'$, because the weight-one
image of $\Gamma_K^v$ is contained in $p\Z/p^{a+1}$ for $v>D$. We show that an
ideal $S$ of $\mathfrak g''$ with $S\subseteq\mathfrak l'$ and $\xi\notin S$ lies in some
$N_\mu$. Let first $(a,\kappa)\ne(0,0)$. Then $\adW(\tilde g'')$ acts on $\mathfrak l'$
as $\tilde A$, because $\tilde g''-\hat g\in\mathfrak v$ acts trivially on $\mathfrak l'$
(Lemma~\ref{fil:lem:lattice}(c)). So $S$ is $\tilde A$-stable, and
$S\cap\mathfrak v=0$ by Lemma~\ref{fil:lem:lattice}(b). For $a=0$ this gives
$S=0=N_0$. For $a\ge1$, $S$ embeds in $\mathfrak l'/\mathfrak v\cong\Z/p^a$ and is
generated by one element $s_0=p^{m+1}\hat g+s$, $s\in\mathfrak v$. Then
$\tilde As_0=\tilde As\in S\cap\mathfrak v=0$, so $s=c\,g_W$, and
$p^{a-m}s_0=p^{a-m}cg_W\in S\cap\mathfrak v=0$ gives $c=p^{m+1}\mu$. So
$S\subseteq N_\mu$ for some $\mu$. Let now $a=\kappa=0$, so $\mathfrak l'=\mathfrak v$. If
$x\in S$ is nonzero, of lowest weight $j$, then
$\adW(\tilde g'')^{W-j}x-\tilde A^{W-j}x$ has lowest weight larger than $W$ by
Lemma~\ref{fil:lem:lattice}(c), so $S$ contains a unit times $\xi$ by
Lemma~\ref{fil:lem:lattice}(b). Hence $S=0=N_0$. As $\xi\notin N_\mu$, we get:
$\xi\notin I''(v)$ if and only if $I''(v)\subseteq N_\mu$ for some $\mu$. Since
$N_\mu$ is central in $\mathfrak l$ and $\sigma$-stable after tensoring, this holds if
and only if every generator $\mathfrak F_N(e''_0)_\gamma$, $\gamma\ge v$, of
$I''(v)\otimes R_M$ lies in $N_\mu\otimes R_M$.

It remains to compare the generators for $e''_0$ and for $e''$. By
Lemma~\ref{fil:lem:4.3},
$\mathfrak F_N(e''_0)=\AdW(y_N)\mathfrak F_N(e'')+C$ with
$y_N=\sigma^{-N}x''^{-1}\in\mathcal N_{D/p^{N+1}}$ and $C\in\mathcal N_{D/p}$, so
$C_\gamma=0$ for $\gamma>(1-\frac1p)D$. Put $\varepsilon_N=D/p^N$ and write
$\AdW(y_N^{\pm1})=\sum_\beta t^\beta A^\pm_\beta$, where $A^\pm_\beta$ is $\delta_{\beta0}$
times the identity plus a sum of products of operators $\adW(z)$, $z\in\mathfrak l\otimes
R_M$, and $\beta>-\varepsilon_N$. If $(a,\kappa)\ne(0,0)$, then on $\mathfrak l'$,
$\AdW(y_N^{\pm1})=\exp(\pm c_N\tilde A)$ with $c_N$ the $\hat g$-coordinate of
$\log y_N$. The part of $\mathfrak F_N(e'')$ with exponents at most $D$ contributes
only exponents at most $D+\varepsilon_N$, and the part above $D$ lies in
$\mathfrak l'\otimes R_M$. So for $\gamma>D+\varepsilon_N$, $\mathfrak F_N(e''_0)_\gamma$
is an $R_M[\tilde A]$-combination of the $\mathfrak F_N(e'')_{\gamma'}$ with
$\gamma'>\gamma-\varepsilon_N$, and conversely, by
$\mathfrak F_N(e'')=\AdW(y_N^{-1})(\mathfrak F_N(e''_0)-C)$. As $N_\mu\otimes R_M$ is
killed by $\tilde A$, a set of generators lies in $N_\mu\otimes R_M$ if and only if
the other does, up to the shift $\varepsilon_N$. If $a=\kappa=0$, then $\mu=0$,
$N_0=0$, and the operators $\adW(z)$ do not lower the lowest weight. So for
$\gamma>D+\varepsilon_N$ the least lowest weight of the
$\mathfrak F_N(e''_0)_{\gamma'}$, $\gamma'\ge\gamma$, is at least the least lowest
weight of the $\mathfrak F_N(e'')_{\gamma'}$, $\gamma'>\gamma-\varepsilon_N$, and
conversely, and an element of $\mathfrak l'=\mathfrak v$ is $0$ in $\mathfrak q$ if and only if
its lowest weight exceeds $W$.

The filtration is left continuous with finitely many jumps. Choose
$\varepsilon'>0$ with $I''(u)=I''(v)$ for $u\in[v-3\varepsilon',v]$ and
$v-3\varepsilon'>D$, put $w_1=v-\varepsilon'/2$, $w_2=v-2\varepsilon'$, and let
$N\ge\max(N^*(w_1),N^*(w_2))$ with $\varepsilon_N<\varepsilon'/2$. If all
$\mathfrak F_N(e'')_\gamma$, $\gamma\ge v-\varepsilon'$, lie in $N_\mu\otimes R_M$,
then all $\mathfrak F_N(e''_0)_\gamma$, $\gamma\ge w_1$, do, so
$I''(v)=I''(w_1)\subseteq N_\mu$. Conversely, if $I''(v)\subseteq N_\mu$, then all
$\mathfrak F_N(e''_0)_\gamma$, $\gamma\ge w_2$, lie in $N_\mu\otimes R_M$, as
$I''(w_2)=I''(v)$, and so all $\mathfrak F_N(e'')_\gamma$, $\gamma\ge v-\varepsilon'$, do.
By Lemma~\ref{fil:lem:lattice}(d) the latter condition is
$\mathsf T^N_\mu<v-\varepsilon'$.

(c) By (a), $u_{W,a}\ge D$. By (b), for $v>D$, $v\le u_{W,a}$ if and only if for
all small $\varepsilon'$ and all $N\ge N(v,\varepsilon')$,
$\min_\mu\mathsf T^N_\mu\ge v-\varepsilon'$. If $u_{W,a}>D$, this at $v=u_{W,a}$
gives $\liminf_N\min_\mu\mathsf T^N_\mu\ge u_{W,a}$, and at each $v>u_{W,a}$ it gives
$\limsup_N\min_\mu\mathsf T^N_\mu<v$. If $\liminf_N\min_\mu\mathsf T^N_\mu>D$, it gives
$u_{W,a}\ge v$ for every $v$ strictly between $D$ and the lower limit.
\end{proof}

\begin{proposition}[one more level]\label{fil:prop:onelevel}
For every $\mu$ and $N\ge1$, with $\delta_n=(W-1)D/p^n$,
\[
 \bigl|\max(D,\mathsf T^{N+1}_\mu)-\max(D,\mathsf T^N_\mu)\bigr|\le\delta_{N+1},\qquad
 |\mathsf t^{N+1}-\mathsf t^N|\le\delta_{N+1}.
\]
\end{proposition}

\begin{proof}
By the definition of $f_N$, $f_{N+1}=f_N\circ\sigma^{-(N+1)}e''$, so
$\mathfrak F_{N+1}(e'')=\AdW(y)\mathfrak F_N(e'')$ with $y=\sigma^{-(N+1)}(e'')^{-1}=\exp(Y)$,
$Y\in\mathfrak l\otimes\sigma^{-(N+1)}O_M$ and $Y\in\mathcal N_{D/p^{N+1}}$ by
Proposition~\ref{fil:prop:datum}(b). In $\mathfrak q$,
$\AdW(y)=\sum_{i=0}^{W-1}\adW(Y)^i/i!$, and a product of $i$ operators
$\adW(Y_{w_k}g_{w_k})$ that is not zero on $\mathfrak q$ has $\sum_kw_k\le W-1$, hence
exponents at most $\delta_{N+1}$. Put $\tau=\max(D,\mathsf T^N_\mu)$ and split
$\mathfrak F_N(e'')=F^>+F^\le$ into the parts with exponents larger than $\tau$ and at
most $\tau$. All coefficients of $F^>$ lie in $N_\mu\otimes R_M$, which is central
in $\mathfrak l\otimes R_M$, so $\AdW(y)F^>=F^>$, and $\AdW(y)F^\le$ has exponents at
most $\tau+\delta_{N+1}$. So $\mathfrak F_{N+1}(e'')_\gamma=\mathfrak F_N(e'')_\gamma\in
N_\mu\otimes R_M$ for $\gamma>\tau+\delta_{N+1}$, that is,
$\max(D,\mathsf T^{N+1}_\mu)\le\tau+\delta_{N+1}$. The same argument with
$\mathfrak F_N(e'')=\AdW(y^{-1})\mathfrak F_{N+1}(e'')$ gives the other inequality.
Finally $\mathsf t^N=\min_\mu\max(D,\mathsf T^N_\mu)$.
\end{proof}

\subsection{Proof of Theorem~\ref{fil:thm:cyclic}, parts 1--4}\label{fil:sec:cyclicproofs}

\emph{Part 1.} By Proposition~\ref{fil:prop:pairs2}(b) and
Lemma~\ref{fil:lem:char}(c) the recursion continues at level $W$ exactly when a
cyclic pair of level $(W+1,a)$ exists, and then~\eqref{fil:eq:rec} gives one, with
$c_W\in P_{WD/p}$. By Proposition~\ref{fil:prop:pairs1} this means that no weight
$j\le W$ appears at a depth at most $a$. So $w(a)$ is the least weight appearing
at a depth at most $a$. Hence $w$ is nonincreasing, and some weight $2\le j<W$
appears at a depth at most $a$ if and only if $w(a)<W$. So $A_W$ is the least
depth at which a weight $2\le j<W$ appears. The independence of the class of
$X^{(a)}_W$ is Proposition~\ref{fil:prop:pairs2}(c).

\emph{Part 2.} Let $W\le w(a)$, $M=a+1$, and let $(\tilde g,h)$ be the pair of the
recursion truncated to level $(W,a)$, with defect $X=X^{(a)}_W$. By
Proposition~\ref{fil:prop:pairs2}(a) there is a solution $\Lambda$ modulo weight
$W+1$ with $\rho_\Lambda(\gamma)=(\chi_\cB(\gamma),-\chi_X(\gamma))$ in the coordinates
$(\tilde g,g_W)$ of the abelian group $\mathfrak a=(\Z/p^M)^2$. By
Lemma~\ref{fil:lem:sol}(b), $u_{W,a}$ is the largest $v$ such that
$B_v=\rho_\Lambda(\Gamma_K^v)$ contains $(0,p^a)$. A subgroup of a finite abelian
group contains an element if and only if every character trivial on the
subgroup is trivial on the element. The characters of $\mathfrak a$ that are
nontrivial on $(0,p^a)$ are the unit multiples of
$(n,m)\mapsto\zeta^{\lambda n-m}$, $\lambda\in\Z/p^M$, and such a character is
trivial on $B_v$ if and only if $\chi_{\lambda\cB+X}$ is trivial on $\Gamma_K^v$,
that is, $\cond_M(X+\lambda\cB)<v$ (Lemma~\ref{fil:lem:char}(b)). So
$(0,p^a)\in B_v$ if and only if $v\le\min_\lambda\cond_M(X+\lambda\cB)$. For
$W<w(a)$ the recursion continues, $X^{\rm red}=\lambda\cB^{\rm red}$ for some
$\lambda$, and the minimum is $-\infty$. For $W=w(a)$ it does not continue, so
$(X+\lambda\cB)^{\rm red}\ne0$ for every $\lambda$ (Lemma~\ref{fil:lem:char}(c)),
and the minimum is positive. For $W=2$, $X_2=-\cA$ by~\eqref{fil:eq:X23}.

\emph{Part 3.} Let $s_W=0$ and $w(a)<W\le w(a-1)$. Then $A_W=a$, and compatible
pairs of depth $a-1$ exist by Proposition~\ref{fil:prop:datum}(a). By
Proposition~\ref{fil:prop:onelevel}, $\mathsf t^N$ converges, and
$|\lim\mathsf t^N-\mathsf t^N|\le\sum_{n>N}\delta_n=(W-1)D/(p^N(p-1))$. By
Proposition~\ref{fil:prop:window}(c) the limit is $u_{W,a}\ge D$. The number
$u_{W,a}$ is $D$ or an upper ramification break of the extension of $K$ cut out
by $\rho_\Lambda$ modulo $\mathfrak p_{\kappa,\ge W+1}+p^{a+1}\mathfrak p_\kappa$. This
extension is totally ramified of degree dividing
$|G(\mathfrak q_{W+1,a+1})|=p^{(a+1)W}$, and the upper breaks of a totally ramified
Galois extension of degree $p^n$ lie in $p^{-n}\Z$, since the Herbrand function
has integral break points and slopes in $p^{-n}\Z$. So
$u_{W,a}\in p^{-(a+1)W}\Z$, and it is the only point of this set within
$(W-1)D/(p^N(p-1))$ of $\mathsf t^N$ as soon as twice this number is less than
$p^{-(a+1)W}$.

\emph{Part 4.} Let $s_W=0$ and $W>w(a-1)$. Then $A_W<a$, and the pair $(W,A_W)$
has $w(A_W)<W\le w(A_W-1)$, so it falls under part~3 and $u_{W,A_W}\ge D$. As
$D>WD/p$, Corollary~\ref{fil:cor:scaling}(a) gives $u_{W,a}=p^{a-A_W}u_{W,A_W}$.

\emph{The cases.} If $s_W=0$, the conditions $W\le w(a)$, $w(a)<W\le w(a-1)$ and
$W>w(a-1)$ are exclusive and exhaustive, since $w(a)\le w(a-1)$. If $s_W=1$,
either $W\le w(a)$, which is part~2, or $W>w(a)$, which is
Theorem~\ref{fil:thm:A.4e} in the datum of Proposition~\ref{fil:prop:datum}. $\square$

At depth $0$ the theorem reads as follows. $W_0:=w(0)$ is the first weight $W$
for which $\bar X_W^{\rm red}\notin\Fp\bar\cB^{\rm red}$, where $\bar X_W=X^{(0)}_W\in K$;
$u^\circ_{W_0}=\min_{\lambda\in\Fp}\rp(\bar X_{W_0}+\lambda\bar\cB)$, whatever its
size, and every $W>W_0$ with $s_W=0$ has a jump $u^\circ_W\ge D$, given by
part~3 with $e''=e'$, so that $\mathsf t^N=\max(D,m_N(W))$, where $m_N(W)$ is the
largest $\gamma$ at which $\Theta_{N,\gamma}$ has a nonzero component in some
weight $2\le j\le W$. For $v>D$ and $\kappa=0$ the ideal $I(v)$ at period $p$ is
the coordinate ideal $\bar\cL_{\ge w}$, $w$ the least $W$ with $u^\circ_W\ge v$
(Lemma~\ref{fil:lem:k0depth0}).
\section{The case \texorpdfstring{$\kappa\ge1$}{kappa >= 1}}\label{sec:kpos}

For $\kappa\ge1$ the reduction of the datum modulo $p$ is a M\"obius map up to
the Schwarzian, and the group modulo $p$ has an explicit model, a semidirect
product of the additive group with a space of quadratic differentials. This
section uses the model to give closed forms at depth $0$ for every weight
below $p$, and treats the weight $p-1$, where the exponent of the Schwarzian
lattice drops by one and the shift $s_{p-1}=1$ takes the pairs $(p-1,a)$ outside
part~3 of Theorem~\ref{fil:thm:cyclic}. Throughout, case (Z) holds, $\kappa\ge1$
and $p\ge5$. The weight two is Theorem~\ref{fil:thm:wt2}.

\Needspace{14\baselineskip}
\begin{theorem}[depth zero, $\kappa\ge1$]\label{fil:thm:A.4d}
Assume case \textup{(Z)}, $\kappa\ge1$ and $p\ge5$. No hypothesis \textup{(I$'$)},
\textup{(E)} or \textup{(N)} is needed. Reduce modulo $p$: the elements $y=g_*\bmod p$,
$X=u_X^d$ and $\bar L=L\bmod p$ lie in $\Fpbar((u_X))$. Put
$\bar q_m=F_{2,m}/p^\kappa\bmod p$, so that $\bar Q=\sum_m\bar q_my^m$ and
$\ord\bar Q=k_0$. Let $\Phibt$ be the reduction of $\Phit$, and put
$\bar f_1(y)=y\Phibt''(y)/2\Phibt'(y)\in\Fq[[y]]$. Then
$\bar f_1(0)=\frac{\tau-1}2=-1$. For $2\le W\le p-2$ put
\begin{equation}\label{fil:eq:0.14}
\begin{gathered}
 S_W(y)=\sum_m\bar q_m\,y^m\,Q_{W,m}\bigl(\bar f_1(y)\bigr),\\
 Q_{W,m}(f)=-(m-2)\,[z^{W-2}]\,(1-fz)^{W+1}(1+z)^{m-3},\qquad P_W=WD-d\ord_yS_W ,
\end{gathered}
\end{equation}
with $P_W=-\infty$ if $S_W=0$, and $\hat\tau_W=WD-b_0$. Then $P_W$ is the largest
exponent $\gamma$ for which the coefficient of $t^{-\gamma}g_W$ in $\delta(e')$ is
a unit. Moreover $P_W\le\hat\tau_W$, with equality if and only if
$\bar q_{k_0}(k_0-2)\binom{k_0+W-2}{W-2}\ne0$ in $\Fp$. By Lucas' theorem this
holds if and only if $c+W-2\le p-1$ and $c\ne2$, where $c=k_0\bmod p$. Let
$u^\circ_W$ be the largest $v$ with $g_W\in I(v)+\mathfrak p_{\ge W+1}+p\mathfrak p$.
It is the jump of $g_W$ at depth $0$.

\emph{The data.} Put $\mathsf b=\bar f_1(y)\bar L\in K$, an element of pole exactly
$D$. Put $\Pi_1=0$, and for $2\le W\le p-1$
\begin{equation}\label{fil:eq:0.18}
\begin{gathered}
 \Pi_W(y)=\sum_m\bar q_m\,y^m\,[z^{W-2}]\,(1+z)^{m-2}\bigl(1-\bar f_1(y)z\bigr)^{W+1},\\
 \pi_W=WD-d\ord_y\Pi_W,\qquad \varsigma^{\mathsf b}_W=\bar L^{W}\Pi_W(y).
\end{gathered}
\end{equation}
So $\Pi_2=\bar Q$ and $\Pi_{p-1}=\sum_m\bar q_m\binom{m-2}{p-3}y^m$. The series
of~\eqref{fil:eq:0.14} is
$S_W=(W-y\frac d{dy})\Pi_W+(W+1)(\bar f_1-y\bar f_1')\Pi_{W-1}$ for
$2\le W\le p-2$. Put also $S_{p-1}=(p-1-y\frac d{dy})\Pi_{p-1}$ and
$P_{p-1}=(p-1)D-d\ord_yS_{p-1}$, and let $\Omega_W=-d\frac Xy\bar L^WS_W$, whose top
exponent is $P_W$. For $N\ge1$ put $\mathsf b_n=\sum_{j=n}^N\mathsf b^{1/p^j}$, with
$\mathsf b_{N+1}=0$, and for $2\le W\le p-1$
\begin{equation}\label{fil:eq:0.19}
 \Xi_W=\sum_{k=0}^{W-2}(-1)^k\tbinom{W+1}k\,\mathsf b_1^{\,k}\,\Omega_{W-k}
 -\partial\mathsf b\sum_{n=1}^N\sum_{k=0}^{W-3}(-1)^k(k+1)\tbinom{W+1}{k+1}\,\mathsf b_{n+1}^{\,k}\,\bigl(\varsigma^{\mathsf b}_{W-1-k}\bigr)^{1/p^n}.
\end{equation}
This is a series in $u_X^{-1/p^N}$. For $W=p-1$ all the binomial coefficients
vanish and $\Xi_{p-1}=\Omega_{p-1}$. Let $\Xi_{W,\gamma}$ be the coefficient of
$u_X^{-\gamma}$ in $\Xi_W$, let $\mathsf t^N_W$ be the largest $\gamma$ with
$\Xi_{W,\gamma}\ne0$, and for $2\le W\le p-2$ put
\begin{equation}\label{fil:eq:0.20}
 \mathsf T_W=\max\Bigl(\max_{0\le k\le W-2}\bigl(P_{W-k}+\tfrac{kD}p\bigr),\ D+\tfrac1p\max_{0\le k\le W-3}\bigl(\pi_{W-1-k}+\tfrac{kD}p\bigr)\Bigr).
\end{equation}

\emph{Reduced poles.} For $A\in K$ let $\operatorname{rp}(A)$ be the least pole
order of an element of $A+\wpAS K$, with $\operatorname{rp}(A)=-\infty$ if
$A\in\wpAS K$. It is the break of the Artin--Schreier character of $A$. For
$F\in\Fpbar[[y]]$ and $1\le W\le p-1$ write $F=F_{\ne}+y^WR(y^p)$, where
$F_{\ne}$ collects the terms $y^m$ with $m\not\equiv W\bmod p$, and put
$\mathsf C_WF=F_{\ne}+y^W\Phibt'(y)^WR^{1/p}(y)$, where $R^{1/p}$ has the
$p$-th roots of the coefficients of $R$. Then
$\bar L^WF\equiv\bar L^W\mathsf C_WF\bmod\wpAS K$, and for $n\ge\log_p(WD)$
\begin{equation}\label{fil:eq:0.21}
 \operatorname{rp}\bigl(\bar L^WF\bigr)=WD-d\ord_y\Bigl[\bigl(W-y\tfrac d{dy}\bigr)\mathsf C_W^{\,n}F\Bigr],
\end{equation}
read as $-\infty$ if the right side is at most $0$. Let
$\mathfrak g\subseteq\mathfrak p/p\mathfrak p$ be the image algebra at period $p$, and
let $W_0$ be the least $W\in[2,p-2]$ with
$g_W\in\mathfrak g+\mathfrak p_{\ge W+1}+p\mathfrak p$, or $W_0=\infty$ if there is
none.

(i) \emph{Above $D$.} Identify $\mathfrak p_{\ge2}/p\mathfrak p$ with
$V=\bigoplus_{W=2}^{p-1}\Fp R^{-W-2}$ as in Step 7 of the proof below. Under
this identification $g_W$ goes to a unit of $\Fp$ times $R^{-W-2}$ and
$\mathrm{ad}(g_1)$ goes to $\pm D_R$, where $D_R=d/dR$ is truncated after
$R^{-p-1}$, so that $D_RR^{-p}=D_RR^{-p-1}=0$. Let $v>D$, let $\varepsilon'>0$ be
sufficiently small, and let $N\ge N(v,\varepsilon')$. Then
$I(v)\otimes\Fpbar$ is spanned by the vectors $\sigma^iD_R^{\,j}\,\Xi_\gamma$ with
$\Xi_\gamma=\sum_{W=2}^{p-1}\Xi_{W,\gamma}R^{-W-2}$, $\gamma\ge v-\varepsilon'$ and
$i,j\ge0$, where $\sigma$ acts on the coefficients. For $2\le W\le p-2$,
$g_W\in I(v)+\mathfrak p_{\ge W+1}+p\mathfrak p$ if and only if $\Xi_{W',\gamma}\ne0$
for some $2\le W'\le W$ and some $\gamma\ge v-\varepsilon'$. Put
$\mathsf t^N_{\le W}=\max_{2\le W'\le W}\mathsf t^N_{W'}$. Hence, if $u^\circ_W>D$ or
$\liminf_N\mathsf t^N_{\le W}>D$, then $u^\circ_W=\lim_N\mathsf t^N_{\le W}$. Always
$\mathsf t^N_W\le\max(\mathsf T_W,D)$. If $\mathsf T_W>D$ and only one term attains the
maximum~\eqref{fil:eq:0.20}, then $\mathsf t^N_W=\mathsf T_W$ for all $N\ge2$. Two terms
can attain it only if they are $P_{W-k}+\frac{kD}p$ and $D+\frac{\pi_{W-1}}p$ for
one $k$. Write $\mathsf b=\beta u_X^{-D}+\cdots$,
$\Omega_{W-k}=\omega u_X^{-P_{W-k}}+\cdots$ and
$\varsigma^{\mathsf b}_{W-1}=\alpha u_X^{-\pi_{W-1}}+\cdots$. Then
$\mathsf t^N_W=\mathsf T_W$ unless the leading coefficients cancel, that is, unless
$(-1)^k\binom{W+1}k\beta^{k/p}\omega=(W+1)D\beta\,\alpha^{1/p}$. So, if no
cancelling tie occurs at a weight $W'\le W$ attaining the maximum, then for
$2\le W\le p-2$
\begin{equation}\label{fil:eq:0.22}
 u^\circ_W=\max_{2\le W'\le W}\mathsf T_{W'}\qquad\text{if this is larger than }D.
\end{equation}

(ii) \emph{At and below $D$, above $W_0$.} For $W_0<W\le p-2$ one has
$u^\circ_W\ge D$. So $u^\circ_W=D$ unless (i) gives $u^\circ_W>D$, and in the
absence of a cancelling tie
$u^\circ_W=\max\bigl(D,\max_{W'\le W}\mathsf T_{W'}\bigr)$. For $W<W_0$ the
generator $g_W$ is not in $\mathfrak g+\mathfrak p_{\ge W+1}+p\mathfrak p$, so it has
no jump at depth $0$.

(iii) \emph{Weight $2$, every $b_0$.} One has $W_0=2$ if and only if
$\bar L^2\bar Q\notin\Fp\mathsf b+\wpAS K$, and then, by Theorem~\ref{fil:thm:wt2}
at $a=0$,
\begin{gather*}
 u^\circ_2=\min_{\lambda\in\Fp}\operatorname{rp}\bigl(\bar L^2\bar Q(y)+\lambda\,\bar f_1(y)\bar L\bigr),\\
 u^\circ_2=\operatorname{rp}(\bar L^2\bar Q)=2D-d\ord_y\bigl[(2-y\tfrac d{dy})\mathsf C_2^{\,n}\bar Q\bigr]\quad\text{if this is not }D .
\end{gather*}
In particular $u^\circ_2=P_2$ whenever $P_2>0$, $P_2>\hat\tau_2/p$ and $P_2\ne D$.
This is the first case of Corollary~\ref{fil:cor:dominant}, and $P_2>0$ holds automatically when
$b_0<2D$ and $P_2>\hat\tau_2/p$. If $P_2\le\hat\tau_2/p$, the value is the second
formula, and the terms $m\equiv2\bmod p$ of $\bar Q$ enter through $\mathsf C_2$.
If $\operatorname{rp}(\bar L^2\bar Q)=D$, then $d=1$. In that case the value is $D$
unless the coefficients of $u_X^{-D}$ in the reduced forms of $\bar L^2\bar Q$ and
$\mathsf b$ have ratio in $\Fp$. If they do, the value is
$\operatorname{rp}(\bar L^2\bar Q+\lambda\mathsf b)<D$ for the unique $\lambda$
cancelling them. If moreover $\bar L^2\bar Q+\lambda\mathsf b\in\wpAS K$, then
$W_0>2$ and $g_2$ has no jump at depth $0$. If $b_0\ge2D$, then
$\bar L^2\bar Q\in\Fpbar[[u_X]]\subseteq\wpAS K$, and $g_2$ has no jump at depth $0$.

(iv) \emph{The first weight with a pole, $b_0\ge D$.} Let
$W=\min(\lfloor b_0/D\rfloor+1,\ p-1)$. So $2\le W\le p-1$, $(W-1)D\le b_0$, and
$b_0<WD$ if $W\le p-2$. The case $W=2$ is (iii), and $W=p-1$ means
$b_0\ge(p-2)D$. Define $r_h\in K$ for $2\le h\le\min(W,p-2)$ and
$s_h\in\Fpbar[[u_X]]$ for $2\le h<W$ recursively by
\begin{equation}\label{fil:eq:0.23}
 r_h=\varsigma^{\mathsf b}_h-\sum_{k=1}^{h-2}(-1)^k\tbinom{h+1}k\,\mathsf b^{k}\,s_{h-k}^{\,p},\qquad
 s_h=-\sum_{i\ge0}r_h^{\,p^i}\quad(h<W),
\end{equation}
except that on the edge $b_0=(W-1)D$ one takes
$s_{W-1}=c-\sum_{i\ge0}(r_{W-1}-r_{W-1}(0))^{p^i}$ with $c\in\Fpbar$ and
$c^p-c=r_{W-1}(0)$. Then $r_h\in u_X^{\,b_0-hD}\Fpbar[[u_X]]$ for $h<W$, so the
series converge and $s_h^p-s_h=r_h$. The weights $2,\dots,W-1$ have no jump, so
$W_0\ge W$. If $W=p-1$, then no weight at most $p-2$ has a jump at depth $0$,
$W_0=\infty$, and $\mathfrak r=0$ in (v). If $W\le p-2$, then $W_0=W$ if and only
if $r_W\notin\Fp\mathsf b+\wpAS K$, and then
\begin{gather*}
 u^\circ_W=\min_{\lambda\in\Fp}\operatorname{rp}(r_W+\lambda\mathsf b),\quad\text{which is }\operatorname{rp}(r_W)\text{ if }b_0>(W-1)D,\\
 u^\circ_W=\operatorname{rp}\bigl(\bar L^W\Pi_W\bigr)\quad\text{if }b_0>(W-1)D\text{ and this exceeds }D+p\,\hat\tau_{W-1},
\end{gather*}
with $\operatorname{rp}(\bar L^W\Pi_W)$ given by~\eqref{fil:eq:0.21}. In particular
$u^\circ_W=WD-d\ord_y[(W-y\frac d{dy})\Pi_W]$ if this number exceeds $\pi_W/p$ and
$D+p\hat\tau_{W-1}$. It equals $\hat\tau_W$ exactly when the coefficient
of~\eqref{fil:eq:0.10} at $W=W_*$ is a unit. The weights $W'>W$ are then given by
(i) and (ii) with $W_0=W$.

(v) \emph{Weight $p-1$.} Let $\mathfrak c=\varsigma^{\mathsf b}_{p-1}=\bar L^{p-1}\Pi_{p-1}(y)$.
Let $\mathfrak r\in K$ be the class of the character of weight $W_0$: it is
$-\bar L^2\bar Q$ if $W_0=2$, it is $-r_{W_0}$ in (iv), in general it is the class
of Lemma~\ref{fil:lem:4.5A}, and $\mathfrak r=0$ if $W_0=\infty$. Put
\[
 m_0=\min_{\lambda_1,\lambda_2\in\Fp}\rp(\mathfrak c+\lambda_1\mathsf b+\lambda_2\mathfrak r).
\]
For $0<v\le D$, $g_{p-1}\in I(v)+p\mathfrak p$ if and only if $v\le m_0$. For
$v>D$, let $w=w(v)\le p-2$ be the least weight with $\Xi_{w,\gamma}\ne0$ for
some $\gamma\ge v-\varepsilon'$. Then $g_{p-1}\notin I(v)+p\mathfrak p$ if and only
if there is $\mu\in\Fp$ with $\Xi_{p-1,\gamma}=\mu\,\Xi_{w,\gamma}$ for all
$\gamma\ge v-\varepsilon'$. If there is no such weight $w$, the condition is that
$\Xi_{p-1,\gamma}=0$ for all these $\gamma$. Consequently, if $m_0<D$, or $m_0=D$
and $P_{p-1}\le D$, then $u^\circ_{p-1}=m_0$, with no jump if $m_0=-\infty$.
Otherwise $m_0\ge D$ and $P_{p-1}>D$, since $m_0>D$ forces $P_{p-1}>D$, and the
criterion for $v>D$ decides $u^\circ_{p-1}$. Let $w=w(P_{p-1})$ be the least
weight at most $p-2$ with $\Xi_{w,\gamma}\ne0$ for some $\gamma\ge P_{p-1}$, if
there is one. Then
\[
 u^\circ_{p-1}=P_{p-1}=(p-1)D-d\min\Bigl\{m:\ \bar q_m\tbinom{m-2}{p-3}\ne0,\ m\not\equiv-1\bmod p\Bigr\},
\]
unless $w$ exists, $\Xi_{w,\gamma}=0$ for all $\gamma>P_{p-1}$, and
$\Xi_{p-1,P_{p-1}}/\Xi_{w,P_{p-1}}\in\Fp$. Only the weight $w$ enters this
condition: coefficients of weights $W'>w$ above $P_{p-1}$ do not matter. In the
exceptional case $u^\circ_{p-1}<P_{p-1}$ is the supremum of the $v>D$ not excluded
by the criterion, or $D$ if there is none.

So at depth $0$ the jumps of all the generators $g_W$, $1\le W\le p-1$, are
functions of $p$, $d$, $\Phibt'$ and $\bar Q$ alone. Indeed the datum
$(\mathsf b,-\varsigma^{\mathsf b})$ of Step 8 over $K=\Fpbar((y^{1/d}))$ involves
only $\bar f_1=y\Phibt''/2\Phibt'$, $\bar Q$ and $\bar L=\bar U/y$,
where $\bar U=(\Phibt'(y)\bar U)^p$.
\end{theorem}

The following special cases, with one dominant term, are proved directly in
Steps 1--6 of the proof below. Step~7 onwards proves Theorem~\ref{fil:thm:A.4d}.

\begin{corollary}[one dominant term]\label{fil:cor:dominant}
Assume case \textup{(Z)}, $\kappa\ge1$ and $p\ge5$.
\begin{itemize}
\item $W=2$ and $b_0<2D$. If $P_2>\hat\tau_2/p$ and $P_2\ne D$, then
$u^\circ_2=P_2$. Here $S_2=(2-y\,d/dy)\bar Q$, so $P_2=2D-dk'$, where $k'$ is the
least $m$ with $\bar q_m\ne0$ and $m\not\equiv2\bmod p$.
\item $3\le W\le p-2$ and $b_0<(W-2)D$. Put $\mathsf B_W=\hat\tau_{W-1}+D/p$, which
is not an integer. If $P_W>\mathsf B_W$, then $u^\circ_W=P_W$. If $P_W<\mathsf B_W$
and $(W-1,0)$ is nondegenerate, then $u^\circ_W=\mathsf B_W$. In both cases
$u^\circ_W$ is also the largest $v$ with
$I(v)\not\subseteq\mathfrak p_{\ge W+1}+p\mathfrak p$.
\end{itemize}
\end{corollary}

For $b_0<(W-2)D$ the pair $(W,0)$ has the single vertex $0$, and it is
degenerate if and only if $P_W<\hat\tau_W$. So Corollary~\ref{fil:cor:dominant} gives the jump at every
degenerate vertex of depth $0$ in this range with $P_W>\mathsf B_W$, and at every
nondegenerate one, where $P_W=\hat\tau_W>\mathsf B_W$. See
Example~\ref{fil:ex:A4d}.

\begin{example}\label{fil:ex:A4d}
Let $p=5$ and $\Phi=-T^{49}(1-T^4+T^8-T^{12}+T^{16})$, with Teichm\"uller
coefficients. Then $\tau=49$, $D=61$, $d=1$, $\kappa=1$, $\varepsilon=2$ and
$k_0=b_0=4$, and $S_3=y^8+O(y^{12})$. So $u^\circ_3=P_3=175$, below the value
$3D-dk_0=179=\hat\tau_3$ of $u^\dagger_{3,0}$, while $\mathsf B_3=118+\frac{61}5$.
The Artin--Schreier break of this step over the weight-one field is
$61+5(175-61)=631$. For $\Phi=-T^{49}(1-T^9+T^{18}-T^{27}+T^{36})$ the same
computation gives $k_0=9$ and $P_3=165$.
\end{example}

\begin{theorem}[$\kappa\ge1$: every depth, and the weight $p-1$]\label{fil:thm:A.4e}
Assume case \textup{(Z)}, $\kappa\ge1$ and $p\ge5$. No hypothesis \textup{(I$'$)},
\textup{(E)} or \textup{(N)} is needed.
\begin{enumerate}
\item[(a)] \emph{Closed forms at every depth.} For $W_0<W\le p-2$ and every
$a\ge0$, $u_{W,a}=p^a\,u^\circ_W$, with
$u^\circ_W=\max\bigl(D,\max_{W'\le W}\mathsf T_{W'}\bigr)$
by~\eqref{fil:eq:0.20}--\eqref{fil:eq:0.22} in the absence of a cancelling tie,
and $u^\circ_W=\max(D,\liminf_N\mathsf t^N_{\le W})$ in general. Degenerate pairs
are included, and no condition on the later vertices $b_i$, $i\ge1$, enters.
Under (I$'$), $W_0=2$, so this covers every weight $3\le W\le p-2$. The same
holds for the weight $W_0$, for the weight $2$ and for the weight $p-1$ whenever
the value $u^\circ_W$ of Theorem~\ref{fil:thm:A.4d}(iii), (iv) or (v) exceeds
$(1-\frac1p)D$.
\Needspace{10\baselineskip}
\item[(b)] \emph{The weight $p-1$: the lattice.} Let $a_1=A_{p-1}+1$, the least
depth $a\ge1$ such that a weight at most $p-2$ appears at depth $a-1$. So
$a_1=1$ if and only if $W_0\le p-2$. The pairs $(p-1,a)$ with $w(a)\le p-2$ and
$a\le a_1$ are normal, and those with $w(a)=p-1$ fall under part~2 of
Theorem~\ref{fil:thm:cyclic}. Let $(p-1,a)$ be normal, put $\xi=p^ag_{p-1}$ and
$\mathfrak q=\mathfrak q_{p,a+1}$. Let $w_a\in\{2,\dots,p-2\}\cup\{\infty\}$ be the least
weight at most $p-2$ appearing at depth $a-1$, with $w_a=\infty$ if there is none
or $a=0$. For $a=1$, $w_a=W_0$. Put
\begin{gather*}
 \mathfrak v=\sum_{2\le j\le p-2}\Z\,p^{a}g_j+\sum_{w_a\le j\le p-2}\Z\,p^{a-1}g_j+\Z\,g_{p-1},\\
 \mathfrak n_0=\sum_{w_a<j\le p-2}\Z\,p^ag_j,\qquad v_1=pD,
\end{gather*}
with $v_1=\infty$ if $w_a=\infty$. Then $\mathfrak g$ contains an element
$\tilde g=g_1+\sum_{j\ge2}\lambda_jg_j$, and for every such $\tilde g$ the image of
$\mathfrak g$ in $\mathfrak q$ lies in the Lie subalgebra
$\mathfrak l=\Z\tilde g\oplus\mathfrak v$. Put $\mathfrak l'=p\,\Z\tilde g\oplus\mathfrak v$
and $\mathsf M=\mathfrak l'/\mathfrak n_0$. Then $\mathfrak n_0$ and $\mathfrak l'$ are ideals of
$\mathfrak l$ and $[\mathfrak l',\mathfrak l']\subseteq\mathfrak n_0$. So $\mathsf M$ is a finite
abelian group on which $\mathfrak l$ acts through the single operator
$\tilde A=\adW(\tilde g)$, which does not depend on the choice of $\tilde g$, and
$\xi\in\mathsf M$ has order $p$. Explicitly, $\tilde A$ is the chain
\begin{align*}
 &p^ag_2\to\cdots\to p^ag_{w_a}\to0,\\
 &p^{a-1}g_{w_a}\to\cdots\to p^{a-1}g_{p-2}\to\xi\to0\qquad(w_a<\infty),
\end{align*}
each arrow up to a unit of $\Fp$. In $\mathsf M$,
$p\cdot p^{a-1}g_{w_a}=p^ag_{w_a}$ and $p\cdot p^{a-1}g_j=0$ for $j>w_a$. The operator
$\tilde A$ kills $p\tilde g$ and $g_{p-1}$. For $w_a=\infty$ the chain is
$p^ag_2\to\cdots\to p^ag_{p-2}\to0$, and $\xi$ is not in its image.

Let $e''$ be a reduced datum for $(p-1,a)$
(Definition~\ref{fil:def:normal}), for instance the datum of a compatible pair
of depth $a$ (Proposition~\ref{fil:prop:datum}). If $a=1$ and $w_a=2$, then
$\mathfrak l=\mathfrak p_\kappa/p^2\mathfrak p_\kappa$, and $e'$ is one. Put
$\Theta''_N=\mathfrak F_N(e'')=\sum_\gamma t^{-\gamma}\Theta''_{N,\gamma}$. For $\gamma>D$,
$\Theta''_{N,\gamma}\in\mathfrak l'\otimes\WFp$. Let
$\mathsf S^N(v)\subseteq\mathsf M\otimes\WFp$ be the $\WFp[\tilde A]$-submodule
spanned by the $\sigma^i\bigl(\Theta''_{N,\gamma}\bmod\mathfrak n_0\bigr)$ with
$\gamma\ge v$ and $i\in\Z$. The statements (c)--(e) are formulas in any reduced
datum.
\item[(c)] \emph{The window above $D$.} Let $D<v\le v_1$, let $\varepsilon'>0$ be
sufficiently small, and let $N\ge N(v,\varepsilon')$. Then
\begin{equation}\label{fil:eq:0.29}
\begin{gathered}
 I(v)\supseteq\mathfrak n_0,\qquad \bigl(I(v)/\mathfrak n_0\bigr)\otimes\WFp=\mathsf S^N(v-\varepsilon'),\\
 \text{so that}\quad p^ag_{p-1}\in I(v)+p^{a+1}\mathfrak p_\kappa\iff\xi\in\mathsf S^N(v-\varepsilon').
\end{gathered}
\end{equation}
For $a=0$ this is Theorem~\ref{fil:thm:A.4d}(v). So $u_{p-1,a}>D$ if and only if
$\xi\in\mathsf S^N(v-\varepsilon')$ for some $v>D$, and then $u_{p-1,a}$ is the
largest such $v\le v_1$. If $v_1=pD$ and $\xi\in\mathsf S^N(v_1-\varepsilon')$, then
$u_{p-1,a}\ge pD$ is given by Corollary~\ref{fil:cor:scaling}.
For $w_a=2$ write
$\Theta''_{N,\gamma}=\vartheta_1(\gamma)\,\tilde g+\sum_{2\le j\le p-2}\vartheta_j(\gamma)\,p^{a-1}g_j+\vartheta_{p-1}(\gamma)\,g_{p-1}$,
with $\vartheta_j\in W_2(\Fpbar)$, $\vartheta_1,\vartheta_{p-1}\in W_{a+1}(\Fpbar)$ and
$\vartheta_1(\gamma)\in pW_{a+1}$ for $\gamma>D$. For $\mu\in\Z/p^a$ and
$\beta\in\Fp$ let $\mathsf T^N_{\mu,\beta}$ be the largest $\gamma>D$ such that
$\vartheta_j(\gamma)\not\equiv0\bmod p$ for some $2\le j\le p-2$ or
$\vartheta_{p-1}(\gamma)\ne\mu\,\vartheta_1(\gamma)+\beta\,p^{a-1}\vartheta_2(\gamma)$, and
$-\infty$ if there is none. Then $\xi\notin\mathsf S^N(v)$ if and only if
$\mathsf T^N_{\mu,\beta}<v$ for some $(\mu,\beta)$, and, as long as
$u_{p-1,a}\le pD$,
\begin{equation}\label{fil:eq:0.30}
 \begin{gathered}
 u_{p-1,a}>D\iff\liminf_N\min_{\mu,\beta}\mathsf T^N_{\mu,\beta}>D,\\
 \text{and then}\quad u_{p-1,a}=\lim_N\min_{\mu\in\Z/p^a,\ \beta\in\Fp}\mathsf T^N_{\mu,\beta} .
 \end{gathered}
\end{equation}
For $3\le w_a\le\infty$ the module $\mathsf M$ has a larger socle,
and~\eqref{fil:eq:0.29} is used as it stands, as a finite computation in the
group $\mathsf M$ of order at most $p^{\,p+2a-1}$.
\item[(d)] \emph{At and below $D$.} Modulo $p^{a+1}\mathfrak p_\kappa$,
$[\mathfrak g,\mathfrak g]\subseteq I(D)$. So for $0<v\le D$,
$p^ag_{p-1}\in I(v)+p^{a+1}\mathfrak p_\kappa$ if and only if $v\le m^{\rm ab}$. Here
$m^{\rm ab}$ is the least break of a character $\chi$ of the image group
$\exp\mathfrak g\subseteq G(\mathfrak q)$ with $\chi(\exp\xi)\ne1$. It is $+\infty$ if
there is no such character, that is, if $\xi\in[\mathfrak g,\mathfrak g]$, and
$-\infty$ if $\xi\notin\mathfrak g$. Consequently
\begin{equation}\label{fil:eq:0.31}
 u_{p-1,a}=m^{\rm ab}\quad\text{if }m^{\rm ab}<D,\qquad\text{and}\qquad u_{p-1,a}\ge D\text{ is given by (c) if }m^{\rm ab}\ge D.
\end{equation}
The value of $m^{\rm ab}$ is as follows.
\begin{itemize}
\item If $2\le w_a\le\frac{p-1}2$, then $m^{\rm ab}=+\infty$, so $u_{p-1,a}\ge D$.
\item Let $w_a=\infty$, and let $j_0\le p-2$ be the least weight appearing at depth
$a$, with $j_0=\infty$ if there is none. So $j_0=w(a)$. Then
$\mathfrak g\subseteq\mathfrak l^\flat=\Z\tilde g\oplus\sum_{j_0\le j\le p-2}\Z p^ag_j\oplus\Z g_{p-1}$,
and $e''$ may be taken in $G(\mathfrak l^\flat\otimes O_{a+1}(K))$: the datum of a
compatible pair of depth $a$ lies there, its lattice $\hat{\mathfrak l}$ being
$\mathfrak l^\flat$ (Proposition~\ref{fil:prop:datum}). Let
$(X_1,X',X_{p-1})\in O_{a+1}(K)\times K\times O_{a+1}(K)$ be the coordinates of
its image in
$\mathfrak l^\flat/[\mathfrak l^\flat,\mathfrak l^\flat]=\Z\tilde g\oplus\Fp\,p^ag_{j_0}\oplus\Z g_{p-1}$,
with no middle term if $j_0=\infty$, and let $\tilde X'\in O(K)$ be any lift of
$X'$. For that datum $X_1=-\cB$. Then
\[
 m^{\rm ab}=\min_{\lambda\in\Z/p^{a+1},\ \beta\in\Fp}\cond_{a+1}\bigl(X_{p-1}+\lambda X_1+\beta\,p^a\tilde X'\bigr).
\]
\item If $\frac{p+1}2\le w_a\le p-2$, then $m^{\rm ab}$ is defined as above by the
characters of $\exp\mathfrak g$. It is determined by
Theorem~\ref{fil:thm:column} and Corollary~\ref{fil:cor:0.12} as a finite
computation. No closed form is known (Section~\ref{sec:open}).
\end{itemize}
\item[(e)] \emph{All depths.} For $a\le a_1$ the pair $(p-1,a)$ is normal, with
$w_a=\infty$ for $a<a_1$. If no weight at most $p-2$ ever appears, every pair
$(p-1,a)$ is normal with $w_a=\infty$, and (c), (d) give every jump. If
$w_{a_1}\le\frac{p-1}2$, then $u_{p-1,a_1}\ge D$, so
$u_{p-1,a}=p^{\,a-a_1}u_{p-1,a_1}$ for $a\ge a_1$ by
Corollary~\ref{fil:cor:scaling}, and (c), (d) give $u_{p-1,a}$ for all
$a\le a_1$. Then every jump of $g_{p-1}$ is determined.
\item[(f)] \emph{The case $W_0=2$.} This holds in particular under (I$'$). The
weights $3\le W\le p-2$ are given by (a), and the weight $2$ by
Theorem~\ref{fil:thm:wt2}. For the weight $p-1$, if
$u^\circ_{p-1}>(1-\frac1p)D$, then $u_{p-1,a}=p^au^\circ_{p-1}$. Otherwise, that
is, if $u^\circ_{p-1}\le(1-\frac1p)D$ or $g_{p-1}$ has no jump at depth $0$, let
$\Theta_{N,\gamma}=\sum_{W}\vartheta_W(\gamma)g_W$, with $\vartheta_W(\gamma)\in W_2(\Fpbar)$,
be the coefficients of the series~\eqref{fil:eq:0.6} modulo $p^2$. Let
$\mathsf T^N_{\alpha,\beta}$ be the largest $\gamma>D$ such that $\vartheta_j(\gamma)$ is
a unit for some $2\le j\le p-2$ or
$\vartheta_{p-1}(\gamma)\ne\alpha\,\vartheta_1(\gamma)+\beta\,\vartheta_2(\gamma)$ in
$W_2(\Fpbar)$. Then
\begin{equation}\label{fil:eq:0.33}
\begin{gathered}
 u_{p-1,1}=\max\Bigl(D,\ \lim_N\min_{\alpha,\beta\in\Fp}\mathsf T^N_{\alpha,\beta}\Bigr)\in[D,(p-1)D],\\
 u_{p-1,a}=p^{\,a-1}u_{p-1,1}\quad(a\ge1).
\end{gathered}
\end{equation}
The maximum with $D$ is $D$ when $\liminf_N\min\mathsf T^N_{\alpha,\beta}\le D$. Here
$\vartheta_1(\gamma)\in pW_2$ for $\gamma>D$. The elements $\vartheta_1(\gamma)$ and
$\vartheta_2(\gamma)$ are $\Zp^\times$-multiples of the coefficients of $t^{-\gamma}$ in
$\partial\cB+p\,\sigma\partial\cB$ and $\partial\cA+p\,\sigma\partial\cA$. The residues
$\vartheta_j(\gamma)\bmod p$ are the coefficients of~\eqref{fil:eq:0.19} up to a
triangular change of basis, so
$\mathsf T^N_{\alpha,\beta}\ge\max_{2\le j\le p-2}\mathsf t^N_j$ when this is larger
than $D$. In particular $u_{p-1,1}\ge\max(D,u^\circ_{p-2})$. The value $u_{p-1,1}$
depends on the second Witt digits of the coefficients of $g_{p-1}$ and $g_2$ in
$\Theta_N$, and not only on $\Phibt'$, $\bar Q$ and the Newton data.
\end{enumerate}
Over $F$, divide the positive jumps by $d$ and insert the tame jump $0$.
\end{theorem}

\begin{example}\label{fil:ex:A4dk}
Let $p=5$ and $\Phi=-T^{49}(1-T^k+T^{2k}-T^{3k}+T^{4k})$, so $D=61$, $d=1$ and
$\kappa=1$. For $k=64$, $D<b_0<2D$, $u^\circ_2=58$, and
$u^\circ_3=\mathsf T_3=D+\pi_2/p=\frac{363}5$, with $P_3=55$ and
$P_2+D/p=\frac{351}5$. This is a nonintegral jump at depth $0$. For $k=119$,
$u^\circ_2=3$ and $u^\circ_3=D+\frac35=\frac{308}5$. For $k=129$, $2D<b_0<3D$,
$u^\circ_3=\rp(\bar L^3\Pi_3)=54$ by Theorem~\ref{fil:thm:A.4d}(iv), and
$u^\circ_4=\rp(\bar L^4\Pi_4)=23$ by Theorem~\ref{fil:thm:A.4d}(v), since the pole
$115$ of $\mathfrak c$ is divisible by $p$. By Theorem~\ref{fil:thm:A.4e}(a),
$u_{3,a}=363\cdot5^{a-1}$ for $k=64$, $u_{3,a}=308\cdot5^{a-1}$ for $k=119$ and
$u_{3,a}=54\cdot5^a$ for $k=129$. These values are computed at the end of the
proof of Theorem~\ref{fil:thm:A.4d}.
\end{example}

The weights $2\le W\le p-2$ at every depth are given by
Theorem~\ref{fil:thm:cyclic}, in data of $\Phi$, and the pairs $(p-1,a)$ with
$w(a)=p-1$ by its part~2. Table~\ref{fil:tab:kpos} records, for $\kappa\ge1$ and $p\ge5$, which result gives
each jump. In it $M'=\min(M_0,p)$, with $M_0$ the first exceptional weight of
Section~\ref{fil:sec:newtondata}.

\begin{table}[ht]
\caption{The results giving the jump $u_{W,a}$ for $\kappa\ge1$ and $p\ge5$.}\label{fil:tab:kpos}
\begin{tabular}{p{5.2cm}p{1.9cm}p{5.7cm}}
weights & hypothesis & result\\\hline
$1$ & none & Theorem~\ref{fil:thm:A.4}(b): $u_{1,a}=Dp^a$\\
$2$ & none & Theorem~\ref{fil:thm:wt2}\\
$2\le W\le p-2$, depth $0$ & none & Theorem~\ref{fil:thm:A.4d}, Theorem~\ref{fil:thm:cyclic}\\
$2\le W\le p-2$, every depth & none & Theorem~\ref{fil:thm:cyclic}, (a) above\\
$W<M'$, every depth & (N) & Theorem~\ref{fil:thm:A.4}(b), (c)\\
$p-1$, $w(a)=p-1$ & none & Theorem~\ref{fil:thm:cyclic}(2)\\
$p-1$, $w(a)\le p-2$ & none & (b)--(f) above\\
\end{tabular}
\end{table}

\begin{proof}[Proof of Corollary~\ref{fil:cor:dominant}]
Work modulo $p$ in $\Fpbar((u_X))$. Then $\partial$ reduces to the derivation
$-u_X\,d/du_X$, and $\sigma$ to $x\mapsto x^p$.

\emph{Step 1: calculus in characteristic $p$.} We have $y=X+\Phibar(y^p)$, so
$\partial y=-dX$, since $\partial$ kills $p$-th powers and $\partial X=-dX$. The
element $[\lambda]A$ of Section~\ref{fil:sec:datum} reduces to $\bar U$ with
$\bar U=\bar c_1\bar U^p$, where $\bar c_1=\Phibar'(y^p)=\Phibt'(y)^p$. So
$\bar U^{p-1}=\Phibt'(y)^{-p}$ is a $p$-th power,
$(p-1)\bar U^{p-2}\partial\bar U=0$, and $\partial\bar U=0$. As $\bar L=\bar U/y$,
$\partial\bar L=(dX/y)\bar L$, and
\begin{equation}\label{fil:eq:4.6}
 \partial(\bar L^ay^m)=d\,(a-m)\,\tfrac Xy\,\bar L^ay^m .
\end{equation}
Here $X/y\in1+u_X\Fpbar[[u_X]]$ and $\bar L=\bar l\,u_X^{-D}(1+u_X\Fpbar[[u_X]])$.

\emph{Step 2: the weight-$W$ coefficient of $\delta(e')$.} Let
$\psi(w)=\sum_k\gamma_kw^k=\bigl(\Phit(g_*(1+w))-\Phit(g_*)\bigr)/\bigl(g_*\Phit'(g_*)\bigr)$
and $G(x)=\psi(Lx)/L$. The Schwarzian is invariant under affine
post-composition, and $\Schw(f\circ\lambda)=\lambda'^2\,\Schw(f)\circ\lambda$. So
$\Schw(G)(x)=L^2g_*^2\,\Schw(\Phit)(g_*(1+Lx))$, and with $F_2=T^2\Schw(\Phit)$,
$\Schw(G)/p^\kappa=\sum_j\varsigma_jx^j$ with
$\varsigma_j=L^{j+2}\sum_m(F_{2,m}/p^\kappa)\binom{m-2}jg_*^m$. Next,
$h=G^{-1}=x+h_2x^2+\cdots$ has $\Schw(h)=-(\Schw(G)\circ h)h'^2\equiv0\bmod p$, as
$\kappa\ge1$. The coefficient of $x^{n-3}$ in $\Schw(h)$ is $n(n-1)(n-2)h_n$ plus
a polynomial in $h_2,\dots,h_{n-1}$, and $n(n-1)(n-2)$ is a unit for
$3\le n\le p-1$. The M\"obius map $x/(1-h_2x)$ has Schwarzian $0$ and the same
$h_2=-f_1L$. By induction on $n\le p-1$, $G^{-1}\equiv x/(1+f_1Lx)\bmod(p,x^p)$.
Insert this into~\eqref{fil:eq:4.5}. As $W\le p-2$, only the coefficients of
$x^{\le p-3}$ of $G^{-1}$ enter, and $(G^{-1})^j((G^{-1})')^2\equiv x^j(1+f_1Lx)^{-j-4}$,
whose coefficient of $x^{W-2}$ is $\binom{-j-4}{W-2-j}(f_1L)^{W-2-j}$. With
\eqref{fil:eq:4.6} for $\partial\bar\varsigma_j$,
\begin{multline*}
 \upsilon_W\,\frac{\omega_W}{p^\kappa}\equiv d\,\tfrac Xy\,\bar L^W\sum_m\bar q_my^m\sum_{j=0}^{W-2}\binom{-j-4}{W-2-j}\binom{m-2}j(j+2-m)\,\bar f_1(y)^{W-2-j}\\
 =d\,\tfrac Xy\,\bar L^W\,S_W(y)\pmod p .
\end{multline*}
Indeed $(j+2-m)\binom{m-2}j=-(m-2)\binom{m-3}j$ and
$\binom{-j-4}n=(-1)^n\binom{W+1}n$ for $n=W-2-j$, so the inner sum is
$-(m-2)\sum_j\binom{W+1}{W-2-j}(-\bar f_1)^{W-2-j}\binom{m-3}j=Q_{W,m}(\bar f_1)$.
The coefficient of $g_W$ in $\delta(e')$ is $-\omega_W/p^\kappa$, as $e_W=\kappa$,
and $\upsilon_W=\binom{W+1}3$ is a unit. So by Step 1 its reduction has
$u_X$-order $-WD+d\ord_yS_W$, and its top exponent is $P_W$. At $\bar f_1=-1$,
$Q_{W,m}(-1)=-(m-2)\binom{m+W-2}{W-2}$ by Vandermonde's identity, and $\bar q_m=0$
for $m<k_0$. This gives $P_W\le\hat\tau_W$ and the criterion for equality.

\emph{Step 3: exponent bounds modulo $p$.} In $\mathfrak p/p\mathfrak p$,
$[g_i,g_j]\equiv0$ for $i,j\ge2$, since the factor is
$p^{e_i+e_j-e_{i+j}}$, divisible by $p^\kappa$, also for $i+j=p-1$, where
$e_{p-1}\ge\kappa-1$. Further $[g_1,g_1]=0$ and $[g_1,g_j]=(1-j)g_{j+1}$ for
$2\le j\le p-3$. So an iterated bracket that is nonzero modulo $p$ has at most
one entry of weight at least $2$, and if its first entry has weight $1$ the
second has weight at least $2$. By Lemma~\ref{fil:lem:P}, modulo $p$: the
coefficient of $g_h$, $h\ge2$, in $\delta(e')$, $\log e_0$ and $\delta(e_0)$ has
exponents at most $\hat\tau_h$, and $\log e_0$ and $\delta(e_0)$ have none if
$\hat\tau_h<0$, their exponents being nonnegative. In $\log x$ and $\delta(x)$ it
has exponents at most $\hat\tau_h/p$ if $\hat\tau_h\ge0$ and at most $\hat\tau_h$ if
$\hat\tau_h<0$. Weight-one coefficients have exponents at most $D$ in
$\delta(e')$, $\log e_0$ and $\delta(e_0)$, and at most $\lfloor D/p\rfloor<D/p$ in
$\log x$, whose exponents are integers. Also $\sigma^{-n}\log e_0$ has exponents
at most $\hat\tau_h/p^n$, resp.\ $D/p^n$. Note
$\hat\tau_h=\hat\tau_{W-1}-(W-1-h)D$, and for $W\ge3$ the hypothesis
$b_0<(W-2)D$ gives $\hat\tau_{W-1}>D$ and $\hat\tau_{W-2}>0$.

\emph{Step 4: for $W\ge3$, only $P_W$ and one bracket lie above $\mathsf B_W$.}
(i) $c_{W,\gamma}\equiv c'_{W,\gamma}\bmod p$ for $\gamma\ge\mathsf B_W$. By the
proof of Lemma~\ref{fil:lem:claim2},
$\delta(e_0)\equiv\AdW(x^{-1})\delta(e')+\delta(x)\bmod p$. The weight-$W$ terms
of $\AdW(x^{-1})\delta(e')-\delta(e')$ are brackets of one entry from $\delta(e')$
and $k\ge1$ entries from $\log x$. If the entry from $\delta(e')$ has weight
$h=W-k\ge2$, the others have weight $1$, and the exponent is at most
$\hat\tau_{W-1}-(k-1)D+k\lfloor D/p\rfloor<\mathsf B_W$. If it has weight $1$, the
next entry has weight $h=W-k\ge2$ and the remaining $k-1$ have weight $1$. The
exponent is then at most $D+\hat\tau_h/p+(k-1)D/p=D+\hat\tau_{W-1}/p<\mathsf B_W$ if
$\hat\tau_h\ge0$, and at most
$D+\hat\tau_h+(k-1)D/p=\mathsf B_W-(k-2)D(1-\frac1p)<\mathsf B_W$ if $\hat\tau_h<0$, in
which case $h\le W-3$ and $k\ge3$. The weight-$W$ terms of $\delta(x)$ have all
entries from $\log x$, with exponent at most $\hat\tau_W/p<\mathsf B_W$ if the entry
of weight at least $2$ has $\hat\tau_h\ge0$, and at most
$\hat\tau_W-(W-h)D(1-\frac1p)<\mathsf B_W$ otherwise, where $W-h\ge3$. (ii) At
period $p$,
$\mathfrak F_N(e_0)=\AdW\bigl((\sigma^{-1}e_0\circ\cdots\circ\sigma^{-N}e_0)^{-1}\bigr)\delta(e_0)$.
Its weight-$W$ terms other than $c_{W,\gamma}$ are brackets of one entry from
$\delta(e_0)$ and $k\ge1$ entries from the $\sigma^{-n}\log e_0$, $n\ge1$. With the
entry from $\delta(e_0)$ of weight $W-k\ge2$, the exponent is at most
$\hat\tau_{W-k}+kD/p$. This is less than $\mathsf B_W$ for $k\ge2$, and for $k=1$ it
equals $\mathsf B_W$ exactly when the entries are $c_{W-1,\hat\tau_{W-1}}$ and the
weight-one coefficient of $\sigma^{-1}\log e_0$ at $t^{-D/p}$, namely
$\sigma^{-1}(c_{1,D}/D)$. With the entry from $\delta(e_0)$ of weight $1$, the
exponent is at most $D+\hat\tau_{W-1}/p<\mathsf B_W$. Since
$\AdW(\exp(-Y'))Z=Z+[Z,Y']+\cdots$ and $[g_{W-1},g_1]=(W-2)g_W$ for
$W-1\le p-3$, the coefficient of $g_W$ in $\mathfrak F_N(e_0)_\gamma$ is, modulo
$p$,
\begin{gather*}
 c'_{W,\gamma}\quad(\gamma>\mathsf B_W),\\
 (W-2)\,c_{W-1,\hat\tau_{W-1}}\,\sigma^{-1}\bigl(c_{1,D}/D\bigr)\quad(\gamma=\mathsf B_W),
\end{gather*}
using $c'_{W,\mathsf B_W}=0$, as the exponents of $\delta(e')$ are integers. By
Lemma~\ref{fil:lem:claim2}, $c_{1,D}/D$ is a unit. The pair $(W-1,0)$ is
nondegenerate if and only if $c_{W-1,\hat\tau_{W-1}}$ is a unit, and
$1\le W-2\le p-4$.

\emph{Step 5: the jump for $W\ge3$.} Let $\mathfrak b=\mathfrak p_{\ge W+1}+p\mathfrak p$,
an ideal, and $v>\hat\tau_{W-1}$, so $v>D$. By part (a), $I(v)\subseteq\Lambda(v)$,
and $a_{W'}(v)\ge1$ for $W'<W$, since $u_{W',0}=\hat\tau_{W'}\le\hat\tau_{W-1}$ and
$u_{1,0}=D$. So $I(v)\subseteq\Zp g_W+\mathfrak b$. Brackets of $\mathfrak p$ with
$\Zp g_W+\mathfrak b$ lie in $\mathfrak b$, by Step 3 and
$[g_1,g_W]\in\mathfrak p_{\ge W+1}$. Hence by Lemma~\ref{fil:lem:4.4} at period
$p$, $\bigl((I(v)+\mathfrak b)/\mathfrak b\bigr)\otimes\Fpbar$ is the $\sigma$-stable
span of the reductions of the $\mathfrak F_N(e_0)_\gamma$, $\gamma\ge v$, which are
their $g_W$-coefficients times $g_W$. It is $\Fpbar g_W$ or $0$ according as
some $\gamma\ge v$ has a nonzero coefficient. By Step 4 the largest such $\gamma$
is $P_W$ if $P_W>\mathsf B_W$, since $c'_{W,P_W}\ne0$ and $c'_{W,\gamma}=0$ for
$\gamma>P_W$, and it is $\mathsf B_W$ if $P_W<\mathsf B_W$ and $(W-1,0)$ is
nondegenerate. Both values exceed $\hat\tau_{W-1}$, so $u^\circ_W$ is this
$\gamma$, and $I(v)\not\subseteq\mathfrak b$ if and only if $v\le u^\circ_W$.

\emph{Step 6: $W=2$.} No bracket of nonzero weight-one entries lands in weight
$2$ modulo $p$. So the coefficient of $g_2$ in $\mathfrak F_N(e_0)_\gamma$ is
$c_{2,\gamma}$, and $c_{2,\gamma}-c'_{2,\gamma}$ is congruent to the weight-two
coefficient of $\partial\log x$, with exponents at most $\hat\tau_2/p$. Let
$\mathfrak b_2=\mathfrak p_{\ge3}+p\mathfrak p$. The quotient $\mathfrak p/\mathfrak b_2$ is
abelian with basis $g_1,g_2$, so $((I(v)+\mathfrak b_2)/\mathfrak b_2)\otimes\Fpbar$ is
the $\sigma$-stable span of the vectors $(c_{1,\gamma},c_{2,\gamma})\bmod p$,
$\gamma\ge v$. If $P_2>D$, then for $v>D$ the $g_1$-coordinates vanish by part
(a), and as in Step 5, $u^\circ_2=P_2$. If $\hat\tau_2/p<P_2<D$, then for
$P_2<v\le D$ all $c_{2,\gamma}$, $\gamma\ge v$, vanish, so $g_2\notin I(v)+\mathfrak b_2$.
At $v=P_2$ the span contains $(c_{1,D},0)$ with $c_{1,D}$ a unit, hence
$\Fpbar g_1$, and $(c_{1,P_2},c_{2,P_2})$ with $c_{2,P_2}\ne0$, hence $g_2$. So
$u^\circ_2=P_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4d}, general statement]
We first give an explicit model of the group modulo $p$, in which $e'$,
$\Theta_N$ and the ideals $I(v)$ can be read off weight by weight.

\emph{Step 7: the group modulo $p$.} For an $\Fp$-algebra $A$ let
\[
 V_A=\bigoplus_{n=4}^{p+1}AR^{-n}=R^{-4}A[[R^{-1}]]/R^{-p-2}A[[R^{-1}]],
\]
let $\mathrm{tr}_c$ be the translation $f(R)\mapsto f(R+c)$ on $V_A$, and let
$\mathfrak G(A)=A\times V_A$ with product
$(c_1,s_1)(c_2,s_2)=(c_1+c_2,\ \mathrm{tr}_{c_2}s_1+s_2)$. The weight of $R^{-n}$ is
$n-2$, $V_{\ge W}$ is spanned by the $R^{-n}$ with $n\ge W+2$, and
$V'=\bigoplus_{n=4}^{p}AR^{-n}$. Since $\binom{-n}{p+1-n}\equiv0$ for $2\le n\le p$
and $(R+c)^{-p}\equiv R^{-p}$, the lines of $R^{-p}$ and $R^{-p-1}$ are fixed by
translations, and $\mathfrak G=(\mathbb G_a\ltimes V')\times\mathbb G_a$. On $V'$ the
operator $D_R=d/dR$ is a single nilpotent Jordan block, since
$D_RR^{-n}=-nR^{-n-1}$ with $p\nmid n$ for $4\le n\le p-1$, so the $D_R$-stable
subspaces of $V'\otimes\Fpbar$ are the $V'_{\ge w}$. Moreover
$\mathrm{tr}_c-1=cD_R\cdot(\text{unit})$.

Let $A$ be a perfect closure of $K$ or $\Fpbar$ and $\tilde A$ its Witt ring. By
Lemma~\ref{fil:lem:0.1}, $G(\mathfrak p_\kappa\otimes\tilde A)$ is the group of jets
$h=x+h_2x^2+\cdots$ modulo $x^{p+1}$ with $\Schw(h)\equiv0\bmod p^\kappa$. By the
induction of Step 2, $h\equiv x/(1+c(h)x)\bmod(p,x^p)$ with $c(h)=-h_2\bmod p$.
Write $\Schw(h)/p^\kappa\equiv\sum_js_jx^j\bmod(p,x^{p-2})$ and
$s(h)=\sum_{j=0}^{p-3}s_jR^{-j-4}$. The cocycle rule for $\Schw$, divided by
$p^\kappa$ and reduced, reads $s(g\circ h)=h^*s(g)+s(h)$, where $h^*$ is the
pull-back of quadratic differentials $x^jdx^2=R^{-j-4}dR^2$ by the M\"obius map
$R\mapsto R+c(h)$. So
\begin{equation}\label{fil:eq:4.7a}
 h\longmapsto(c(h),s(h)),\qquad G(\mathfrak p_\kappa\otimes\tilde A)\to\mathfrak G(A),
\end{equation}
is a homomorphism. It kills $\exp(p\,\mathfrak p_\kappa\otimes\tilde A)$, where
$h_n\in p^{\kappa+1}$ for $n\le p-1$ and $h_p\in p^\kappa$. On
$\exp(\sum_Wa_Wg_W)$ it gives $s_{W-2}=(W+1)W(W-1)p^{e_W-\kappa}a_W$ plus a
polynomial in $a_2,\dots,a_{W-1}$. The leading factor is a unit for
$2\le W\le p-1$, since $e_W=\kappa$ for $W\le p-2$, and $e_{p-1}=\kappa-1$ where $p$
divides $(W+1)W(W-1)$ exactly once. So~\eqref{fil:eq:4.7a} induces an isomorphism
$G(\mathfrak p/p\mathfrak p\otimes A)\cong\mathfrak G(A)$, compatible with $\sigma$,
$\partial$ and the Galois action, sending $\mathfrak p_{\ge W}/p$ to $V_{\ge W}$, $g_W$
to a unit multiple of $R^{-W-2}$ modulo $V_{\ge W+1}$, and $\mathrm{ad}(g_1)$ to
$\pm D_R$. Writing Lie algebra elements as pairs $(w,q)$, a direct computation
with the product, using $g^{-1}=(-c,-\mathrm{tr}_{-c}s)$, gives
\begin{gather*}
 \delta(c,s)=(\partial c,\ \partial s-\partial c\cdot D_Rs),\\
 \AdW(g)(w,q)=\bigl(w,\ \mathrm{tr}_{-c(g)}(w\,D_Rs(g)+q)\bigr),\\
 [(w_1,q_1),(w_2,q_2)]=(0,\ w_2D_Rq_1-w_1D_Rq_2). \label{fil:eq:4.7b}
\end{gather*}
An element has \emph{slope at most $\mu$} if its first coordinate has exponents
at most $\mu$ and its coefficient of $R^{-W-2}$ has exponents at most $W\mu$.
By~\eqref{fil:eq:4.7b} these elements form a subgroup stable under $\exp$,
$\log$, $\delta$ and $\AdW$, and $\sigma^{\pm1}$ multiplies the slope by $p^{\pm1}$.

\emph{Step 8: the datum and $\Theta_N$.} By Step 2, $c(e')=\mathsf b$ and
$s(G)=\varsigma=\sum_j\bar\varsigma_jR^{-j-4}$ with
$\bar\varsigma_j=\bar L^{j+2}\sum_m\bar q_m\binom{m-2}jy^m$. From $G\circ G^{-1}=1$,
$s(e')=-\varsigma(R+\mathsf b)$, and since $\binom{-j-4}n=(-1)^n\binom{W+1}n$ for
$n=W-2-j$, the coefficient of $R^{-W-2}$ in $\varsigma(R+\mathsf b)$ is
$\bar L^W\Pi_W=\varsigma^{\mathsf b}_W$. For $W=p-1$ only $n=0$ survives, as
$\binom{p}{n}\equiv0$, so that coefficient is $\mathfrak c=\bar L^{p-1}\Pi_{p-1}$. So
\[
 e'=(\mathsf b,\,-\varsigma^{\mathsf b}),\qquad
 \delta(e')=(\partial\mathsf b,\ \Omega),\qquad
 \Omega=-\partial\varsigma^{\mathsf b}+\partial\mathsf b\,D_R\varsigma^{\mathsf b}=-(\partial\varsigma)(R+\mathsf b).
\]
By~\eqref{fil:eq:4.6} the coefficient of $R^{-W-2}$ in $\Omega$ is
$\Omega_W=-d\frac Xy\bar L^WS_W$ with
$S_W=(W-y\frac d{dy})\Pi_W+(W+1)(\bar f_1-y\bar f_1')\Pi_{W-1}$. Step 2 evaluated the
same coefficient through~\eqref{fil:eq:0.14}, so the two expressions for $S_W$
agree. The element $e'$ has slope at most $D$. With
$f_N=\sigma^{-1}e'\circ\cdots\circ\sigma^{-N}e'$ one has $c(f_N)=\mathsf b_1$ and
$s(f_N)=-\sum_{n=1}^N\mathrm{tr}_{\mathsf b_{n+1}}\sigma^{-n}\varsigma^{\mathsf b}$,
and~\eqref{fil:eq:4.7b} with $g=f^{-1}$ gives
$\AdW(f^{-1})(w,q)=(w,\ -wD_Rs(f)+\mathrm{tr}_{c(f)}q)$. Hence
\[
 \Theta_N=(\partial\mathsf b,\ \Xi),\qquad
 \Xi=\Omega(R+\mathsf b_1)+\partial\mathsf b\sum_{n=1}^N\bigl(D_R\,\sigma^{-n}\varsigma^{\mathsf b}\bigr)(R+\mathsf b_{n+1}).
\]
Expanding the translations with $\binom{-(W-k+2)}k=(-1)^k\binom{W+1}k$ and
$(W+1-k)\binom{W+1}k=(k+1)\binom{W+1}{k+1}$ gives $\Xi_W$ of~\eqref{fil:eq:0.19}
as the coefficient of $R^{-W-2}$.

\emph{Step 9: above $D$ the ideals are spanned by the coefficients of\/ $\Xi$.}
Since $\mathsf b$ has pole $D$ prime to $p$, the image of $\Gamma_K$ in
$\mathfrak G(\Fp)/V=\Fp$ is everything, $I(v)$ maps onto it for $v\le D$, and
$I(v)\subseteq V$ for $v>D$. So $\mathfrak g$ contains some $(1,q_0)$, and
by~\eqref{fil:eq:4.7b} the ideal generated by a subset of $V$ is its
$D_R$-stable span. Let $x$ be the gauge of the proof of
Lemma~\ref{fil:lem:claim2}, $e'=\sigma(x)\circ e_0\circ x^{-1}$. By (P3), $x$ has
slope at most $D/p$ and $e_0$ slope at most $D$. By~\eqref{fil:eq:4.2},
$\mathfrak F_N(e_0)=\AdW(z_N)\Theta_N+C_N$ with $z_N=\sigma^{-N}x^{-1}$ of slope at most
$D/p^{N+1}$ and $C_N=\AdW(f_N(e_0)^{-1})\delta(x)$ of slope at most $D/p$, so $C_N$
has exponents below $D$. Put $\varepsilon_N=D/p^N$. By~\eqref{fil:eq:4.7b},
$\AdW(z_N)\Theta_N=(\partial\mathsf b,\ \mathrm{tr}_{-c(z_N)}(\partial\mathsf b\,D_Rs(z_N)+\Xi))$.
The term $\partial\mathsf b\,D_Rs(z_N)$ has exponents at most
$D+(p-1)D/p^{N+1}<D+\varepsilon_N$, and $C_N$ has exponents at most $(p-1)D/p<D$, so
neither meets $\gamma>D+\varepsilon_N$. Since
$\mathrm{tr}_{-c}=\sum_k\frac{(-c)^k}{k!}D_R^k$ and $c(z_N)^k$ has exponents below
$\varepsilon_N$, for $\gamma>D+\varepsilon_N$ the coefficient
$\mathfrak F_N(e_0)_\gamma\in V\otimes\Fpbar$ is a combination of the
$D_R^k\Xi_{\gamma'}$ with $\gamma'\ge\gamma-\varepsilon_N$. Conversely
$\Theta_N=\AdW(z_N^{-1})(\mathfrak F_N(e_0)-C_N)$ expresses each $\Xi_\gamma$,
$\gamma>D+\varepsilon_N$, through the $D_R^k\mathfrak F_N(e_0)_{\gamma'}$ with
$\gamma'\ge\gamma-\varepsilon_N$. Let $J_N(v)$ be the $\sigma$- and
$D_R$-stable span of the $\Xi_\gamma$, $\gamma\ge v$. By Theorem~\ref{fil:thm:4.1},
$I(v)\otimes\Fpbar\subseteq J_N(v-\varepsilon_N)$ and
$J_N(v)\subseteq I(v-\varepsilon_N)\otimes\Fpbar$ when $v-2\varepsilon_N>D$. Choosing
$\varepsilon'$ with $v-3\varepsilon'>D$ and $I(v-2\varepsilon')=I(v)$, and $N$ with
$\varepsilon_N\le\varepsilon'$ and $N\ge N^*(v-2\varepsilon')$, so that
Theorem~\ref{fil:thm:4.1} applies at the levels $v$ and
$v-\varepsilon'-\varepsilon_N$, gives $I(v)\otimes\Fpbar=J_N(v-\varepsilon')$. This is the
first assertion of (i).

\emph{Step 10: the jumps above $D$ for $W\le p-2$.} Let $v>D$ and
$\mathcal U=I(v)\otimes\Fpbar$. Its projection $\mathcal U'$ to $V'$ is $D_R$-stable,
so $\mathcal U'=V'_{\ge w}$ with $w=w(v)$ the least weight at most $p-2$ occurring
in some $\Xi_\gamma$, $\gamma\ge v-\varepsilon'$. For $W\ge w$, applying
$D_R^{W-w}$ to an element of $\mathcal U$ whose $V'$-component has lowest weight
$w$ gives $R^{-W-2}\in\mathcal U+V_{\ge W+1}$, and for $W<w$ this fails. Since
$I(v)$ is defined over $\Fp$, this is the criterion of (i). Thus for $v>D$,
$v\le u^\circ_W$ if and only if $\mathsf t^N_{\le W}\ge v-\varepsilon'$ for all small
$\varepsilon'$ and $N\ge N(v,\varepsilon')$. So $\lim_N\mathsf t^N_{\le W}=u^\circ_W$ if
$u^\circ_W>D$, and $u^\circ_W>D$ if $\liminf_N\mathsf t^N_{\le W}>D$.

The top exponent of $\Xi_W$. Write $\mathsf b=\beta u_X^{-D}+\cdots$ with
$\beta\ne0$ ($\bar f_1(0)=-1$). Then $\mathsf b_n$ has top term
$\beta^{1/p^n}u_X^{-D/p^n}$, $\Omega_{W'}$ has top exponent $P_{W'}$, and
$(\varsigma^{\mathsf b}_{W'})^{1/p^n}$ has top exponent $\pi_{W'}/p^n$. For $W\le p-2$ the
binomial coefficients in~\eqref{fil:eq:0.19} are units, so its terms have top
exponents $\mathrm I_k=P_{W-k}+\frac{kD}p$ ($0\le k\le W-2$) and
$\mathrm{II}_{n,k}=D+p^{-n}\bigl(\pi_{W-1-k}+\frac{kD}p\bigr)$ ($n\ge1$,
$0\le k\le W-3$), with nonzero coefficients independent of $N$. For $\mathrm{II}_{n,k}$ this needs
$n<N$ or $k=0$, because $\mathsf b_{N+1}=0$, so we take $N\ge2$. For $N=1$ the
terms $\mathrm{II}_{1,k}$ with $k\ge1$ vanish. Since
$\mathrm{II}_{n,k}<\mathrm{II}_{1,k}$ for $n\ge2$ whenever $\mathrm{II}_{n,k}>D$, we get
$\mathsf t^N_W\le\max(\mathsf T_W,D)$. The $\mathrm I_k$ lie in $\frac1p\Z$ with
distinct fractional parts $kD/p$, the $\mathrm{II}_{1,k}$ with $k\ge1$ have exact
denominator $p^2$ and are distinct modulo $\frac1p\Z$, and
$\mathrm{II}_{1,0}\in\frac1p\Z$. So only $\mathrm I_k$ and $\mathrm{II}_{1,0}$ can tie,
with combined coefficient
$(-1)^k\binom{W+1}k\beta^{k/p}\omega-(W+1)D\beta\alpha^{1/p}$. This proves (i)
and~\eqref{fil:eq:0.22}.

\emph{Step 11: at and below $D$.} Let $H'\subseteq(\mathbb G_a\ltimes V')(\Fp)$ be the
image of $\Gamma_K$. Conjugation by $(1,q_0)$ acts on $H'\cap V'$ as
$\mathrm{tr}_{\pm1}$, so $H'\cap V'$ is $D_R$-stable and equals
$V'_{\ge w_0}(\Fp)$. By Theorem~\ref{fil:thm:4.1} the image of $\Gamma_K$ is
$G(\mathfrak g)$, so for $W\le p-2$, $g_W\in\mathfrak g+\mathfrak p_{\ge W+1}+p\mathfrak p$ if
and only if $H'\cap V'$ has an element of lowest weight $W$, that is, if and only
if $W\ge w_0$. So $w_0=W_0$. For (ii): $I(D)$ contains some $(1,q)$, and for
$u\in\mathfrak g\cap V'$ of lowest weight $W_0$ the brackets
$[(1,q),u]=-D_Ru,\dots$ give $I(D)\supseteq V'_{\ge W_0+1}$. So $u^\circ_W\ge D$ for $W_0<W\le p-2$, and (i)
gives the rest.

To find $W_0$ we gauge the datum. Let $e''=(\mathsf b,s'')$ with
$s''\in V_{\ge W}$, $2\le W\le p-2$, be obtained from $e'$ by a gauge
$\sigma(x)e'x^{-1}$, possibly composed with an automorphism of $\mathfrak G$ that is
the identity on $V$ and on $\mathfrak G/V$. By~\eqref{fil:eq:4.3} this changes
neither $I(v)\cap V$ nor $W_0$. A solution $(c_f,s_f)$ of $\sigma f''=e''f''$ can be
taken with $s_f\in V_{\ge W}$, and then $\sigma c_f-c_f=\mathsf b$ and
$\sigma(s_{f,W})-s_{f,W}=s''_W$. So the image modulo $V_{\ge W+1}$ is the
subgroup of $\Fp^2$ with Artin--Schreier classes $(\mathsf b,s''_W)$. Thus
$W_0\ge W$, with equality if and only if $s''_W\notin\Fp\mathsf b+\wpAS K$. In that
case the upper groups of $\Fp^2$ are the annihilators of the characters of break
less than $v$, and the character of class $a$ has break $\operatorname{rp}(a)$. So
$(0,1)$ lies in the image of $\Gamma_K^v$ if and only if every $\chi_W+\lambda\chi_1$
has break at least $v$, that is,
\begin{equation}\label{fil:eq:4.7c}
 u^\circ_{W}=\min_{\lambda\in\Fp}\operatorname{rp}(s''_W+\lambda\mathsf b).
\end{equation}

\begin{lemma}[The first weight $W_0$ and its class $\mathfrak r$]\label{fil:lem:4.5A}
Put $e^{(2)}=e'$. Let $2\le h\le p-2$, and suppose that $e^{(h)}=(\mathsf b,s^{(h)})$
is obtained from $e'$ by gauges and automorphisms as above, with the
$V'$-component of $s^{(h)}$ in $V'_{\ge h}$. Let $\rho_h\in K$ be the coefficient of
$R^{-h-2}$ in $s^{(h)}$.
\begin{enumerate}
\item[(a)] If $\rho_h\notin\Fp\mathsf b+\wpAS K$, then $W_0=h$, $\mathfrak r=\rho_h$, and
$u^\circ_h=\min_\lambda\operatorname{rp}(\rho_h+\lambda\mathsf b)$.
\item[(b)] If $\rho_h=\lambda\mathsf b+c^p-c$ with $\lambda\in\Fp$ and $c\in K$, then
$W_0>h$. In this case $e^{(h+1)}$ is obtained from $e^{(h)}$ by the gauge
$(0,-cR^{-h-2})$, followed, if $\lambda\ne0$, by a correction. For $h\ge3$ the
correction is the constant gauge $(0,\frac{\lambda}{h+1}R^{-h-1})$. For $h=2$ it is
the automorphism $(c,s)\mapsto(c,s-\lambda\beta(c))$ with
$\beta(c)=-\frac13\bigl((R+c)^{-3}-R^{-3}\bigr)\in V'$.
\item[(c)] If the recursion passes $h=p-2$, then $W_0=\infty$ and $\mathfrak r=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is~\eqref{fil:eq:4.7c}. For (b), with $s=-cR^{-h-2}$ one has
$\mathrm{tr}_{\mathsf b}\sigma s-s=-(c^p-c)R^{-h-2}+V'_{\ge h+1}$, so the gauge replaces
$\rho_h$ by $\lambda\mathsf b$ and changes only higher weights. For $h\ge3$,
$\mathrm{tr}_{\mathsf b}R^{-h-1}-R^{-h-1}=-(h+1)\mathsf bR^{-h-2}+\cdots$, so the constant
gauge removes $\lambda\mathsf b$. For $h=2$, $\beta$ is a cocycle,
$\beta(c_1+c_2)=\mathrm{tr}_{c_2}\beta(c_1)+\beta(c_2)$, with leading term $cR^{-4}$,
so the automorphism removes $\lambda\mathsf b$ from weight $2$. Part (c) follows.
The class $\mathfrak r$ is well defined modulo $\Fp\mathsf b+\wpAS K$: it is the class
of the character of $H'/V'_{\ge W_0+1}$ given by the coefficient of
$R^{-W_0-2}$, determined up to multiples of $\chi_1$, and $u^\circ_{W_0}$ and $m_0$
depend only on this coset. In (iii) the recursion stops at $h=2$ with
$\mathfrak r=-\bar L^2\bar Q$, and in (iv) the gauges are those
of~\eqref{fil:eq:0.23} and $\mathfrak r=-r_W$.
\end{proof}

\emph{Proof of (iii).} Take $e''=e'$, so $s''_2=-\bar L^2\bar Q$, and the first
formula is~\eqref{fil:eq:4.7c}. The second holds because
$\operatorname{rp}(\mathsf b)=D$ and $\operatorname{rp}$ is ultrametric. If
$P_2>\hat\tau_2/p$, the terms of $\bar L^2\bar Q$ with exponent divisible by $p$
have exponents at most $\hat\tau_2$, so their reduction has pole below $P_2$.

\emph{The operator $\mathsf C_W$ and~\eqref{fil:eq:0.21}.} By Step 1,
$\bar L^Wy^W=\bar U^W$ and $\bar U=(\Phibt'(y)\bar U)^p$, so
$\bar L^Wy^WR(y^p)=\bigl(\Phibt'(y)^W\bar U^WR^{1/p}(y)\bigr)^p$, and
$\bar L^WF\equiv\bar L^W\mathsf C_WF\bmod\wpAS K$. Since the pole of $\bar U$ is
$D-d\equiv0\bmod p$, the part $\bar L^Wy^W(\mathsf C_W^nF-(\mathsf C_W^nF)_{\ne})$ has
pole at most $WD/p^n$, hence lies in $\Fpbar[[u_X]]\subseteq\wpAS K$ for
$p^n\ge WD$. The remaining part has top exponent $E=WD-dm_1$ with
$m_1=\ord_y[(W-y\frac d{dy})\mathsf C_W^nF]$. This exponent is prime to $p$, and all
other exponents reduce below it. So $\operatorname{rp}=E$ if $E>0$.

\emph{Proof of (iv).} Here $\hat\tau_h\le0$ for $h<W$ and $\hat\tau_h<0$ for
$h<W-1$. The gauge $x=(0,\sum_{h<W}s_hR^{-h-2})$ gives
$\sigma(x)e'x^{-1}=(\mathsf b,\ \mathrm{tr}_{\mathsf b}\sigma s-s-\varsigma^{\mathsf b})$, and
the coefficient of $R^{-h-2}$ in $\mathrm{tr}_{\mathsf b}\sigma s$ is
$s_h^p+\sum_{k\ge1}(-1)^k\binom{h+1}k\mathsf b^ks_{h-k}^p$. So
with~\eqref{fil:eq:0.23} the weights $h<W$ vanish, and the weight $W$ is $-r_W$
for $W\le p-2$. For $W=p-1$ the coefficient of $R^{-p-1}$ is unchanged, because $s$ lies in
$V'$ and $V'$ is translation stable (Step 7), so the image lies in $\mathbb G_a\times\mathbb G_a$, and $W_0=\infty$. By induction $r_h$ has order
at least $-\hat\tau_h$ for $h<W$, since $\varsigma^{\mathsf b}_h$ has pole at most
$\pi_h\le\hat\tau_h$ and $\mathsf b^ks_{h-k}^p$ has order at least
$-kD-p\hat\tau_{h-k}\ge-\hat\tau_h$. So the series~\eqref{fil:eq:0.23} converge. By
Step 11, $W_0=W$ if and only if $r_W\notin\Fp\mathsf b+\wpAS K$, and then
$u^\circ_W=\min_\lambda\operatorname{rp}(r_W+\lambda\mathsf b)$. Another choice of the
constants changes $r_W$ by a multiple of $\mathsf b$. Off the edge the pole of
$r_W$ is at most $\hat\tau_W<D$, so $\lambda=0$. The corrections
$\mathsf b^ks_{W-k}^p$ have poles at most $D+p\hat\tau_{W-1}$, which gives the
formula through $\operatorname{rp}(\bar L^W\Pi_W)$, and the last formula follows as in
(iii).

\emph{Step 12: the weight $p-1$.} The last factor of
$\mathfrak G=(\mathbb G_a\ltimes V')\times\mathbb G_a$ has character $\chi_{p-1}$ of class
$-\mathfrak c$. Let $H'$ be the image of $\Gamma_K$ in $\mathbb G_a\ltimes V'$ and
$N(v)\subseteq H'\times\Fp$ the image of $\Gamma_K^v$. Then $(0,1)\notin N(v)$ if and
only if $N(v)$ is the graph of a homomorphism $\varphi:H'^v\to\Fp$, which is trivial
on $[H',H'^v]$ since $N(v)$ is normal. For $v\le D$, $H'^v$ contains some $(1,q)$,
so $[H',H'^v]\supseteq V'_{\ge W_0+1}$, and $\varphi$ factors through an elementary
abelian group of order at most $p^2$ (as $(1,q)^p=(0,(\mathrm{tr}_1-1)^{p-1}q)=0$) with
characters $\chi_1,\chi_{W_0}$ of classes $\mathsf b,\mathfrak r$. So $(0,1)\notin N(v)$
if and only if $m_0<v$. For $v>D$, $N(v)=I(v)$ and $\mathcal U'=V'_{\ge w}$, and
$R^{-p-1}\notin\mathcal U$ if and only if $\mathcal U$ is the graph of a linear form on
$\mathcal U'$. This form vanishes on $D_R\mathcal U'=V'_{\ge w+1}$, because
$D_R\mathcal U\subseteq\mathcal U\cap V'$ and $D_RR^{-p-1}=0$, and it is defined
over $\Fp$, so it is $\mu$ times the coefficient of $R^{-w-2}$. With Step 9 this is
the criterion of (v). Let $P_{p-1}>D$. For $v>P_{p-1}$ the criterion holds with $\mu=0$, since
$\Xi_{p-1,\gamma}=0$ there, so $u^\circ_{p-1}\le P_{p-1}$. At $v=P_{p-1}$ the
coefficient $\Xi_{p-1,P_{p-1}}$ is the top coefficient of $\Omega_{p-1}$, nonzero and
independent of $N$. So the criterion needs $\mu\ne0$, $\Xi_{w,\gamma}=0$ for
$\gamma>P_{p-1}$ and $\Xi_{w,P_{p-1}}=\mu^{-1}\Xi_{p-1,P_{p-1}}$. This is the stated
exception. Finally
$\operatorname{rp}(\mathfrak c)\le\max(P_{p-1},(p-1)D/p)$ by~\eqref{fil:eq:0.21}, since
the terms added by $\mathsf C_{p-1}$ have poles at most $(p-1)(D-d)/p$. So
$m_0>D$ forces $P_{p-1}>D$.

\emph{The examples} ($p=5$, $D=61$, $d=1$, $\kappa=1$, $k_0=k$). For $k=64$,
$64\not\equiv2$ gives $u^\circ_2=P_2=\pi_2=58$ and $W_0=2$. At weight $3$, $P_3=55$
and $\mathsf T_3=\max(55,58+\frac{61}5,61+\frac{58}5)=\frac{363}5$ is attained once.
For $k=119$, $P_2=\pi_2=3$ and $P_3<0$, so $\mathsf T_3=61+\frac35$. For $k=129$,
$W=3$ in (iv), $D+p\hat\tau_2=26$, and $\operatorname{rp}(\bar L^3\Pi_3)=183-129=54$
since $\bar q_{129}\binom{131}1\ne0$. At weight $4$, $\mathfrak c$ has a single pole
term, at $244-129=115=5\cdot23$, so $\operatorname{rp}(\mathfrak c)=23$. The breaks
$23,61,54$ of $\mathfrak c,\mathsf b,r_3$ are distinct, so $m_0=u^\circ_4=23$.
\end{proof}

\begin{proof}[Proof of Example~\ref{fil:ex:A4d}]
Let $\varphi_k(z)=1-z+z^2-z^3+z^4$ with $z=T^k$, and $\Phi=-T^{49}\varphi_k$.
Then $D(p-1)=d(p\tau-1)$ with $\tau=49$ gives $D=61$ and $d=1$. For $f=T^ah$ with
$a$ an integer write $f'=T^{a-1}h_1$ and $\rho=Th_1'/h_1$. Then $T^2\Schw(f)=\frac{1-a^2}2+T\rho'-a\rho-\frac12\rho^2$.
Here $a=49$, $h_1=49-(49+k)T^k+(49+2k)T^{2k}-\cdots$ and
$\rho=r_1T^k+r_2T^{2k}+O(T^{3k})$. For $k=4$, $r_1=-\frac{212}{49}$ and
$r_2=\frac{11108}{2401}$, so
\[
 F_2=-1200+\tfrac{9540}{49}T^4-\tfrac{477900}{2401}T^8+O(T^{12}),
\]
with $5$-adic valuations $2,1,2$. Thus $\kappa=1$, $\varepsilon=2$, $k_0=4$,
$b_0=4$, $\bar q_4=\frac{1908}{49}\equiv2$ and $\bar q_8=0$, and $F_2$ is a series
in $T^4$. Also $y\Phibt''/\Phibt'=48+\rho$, so
$\bar f_1=24+\frac{r_1}2y^4+\cdots\equiv-1+y^4+O(y^8)\bmod5$. With
$Q_{3,m}(f)=(m-2)(4f+3-m)$,
\begin{align*}
 S_3&=2\bar q_4\,y^4(4\bar f_1-1)+O(y^{12})\\
 &=2\cdot2\,(-5+4y^4)\,y^4+O(y^{12})\equiv y^8+O(y^{12})\pmod5 .
\end{align*}
The two terms of $S_3$ at $y^4$, the two terms of pole $179$ of the weight-three
coefficient, cancel because $\bar q_4(k_0-2)(k_0+1)=2\cdot2\cdot5\equiv0$. The
surviving term $y^8$ comes from the term $y^4$ of $\bar f_1$. So
$P_3=3\cdot61-8=175$. Since $b_0=4<D$ and $P_3>\mathsf B_3=118+\frac{61}5$,
Corollary~\ref{fil:cor:dominant} gives $u^\circ_3=175$. Also $(2,0)$ is nondegenerate, as $c=4\ne2$, so
$u^\circ_2=\hat\tau_2=118$, and $u^\circ_1=61$. The image of $\Gamma_K$ in
$\exp(\mathfrak p/\mathfrak b)$, $\mathfrak b=\mathfrak p_{\ge4}+p\mathfrak p$, has upper
groups $\exp$ of $(I(v)+\mathfrak b)/\mathfrak b$: everything for $v\le61$,
$\Fp g_2\oplus\Fp g_3$ for $61<v\le118$, $\Fp g_3$ for $118<v\le175$, and $0$
beyond. Let $K_1$ be the fixed field of the second group, the weight-one
field, so that $\psi_{K_1/K}(v)=61+5(v-61)$ for $v\ge61$, and let $H$ be the
abelian group $\Fp g_2\oplus\Fp g_3$ over $K_1$. Then
$H^{\psi_{K_1/K}(v)}=G^v\cap H$, so $H$ has the upper jumps $346$ and $631$, and
every degree-$p$ subextension over $K_1$ on which $g_3$ acts nontrivially has
Artin--Schreier break $631$.

For $k=9$ the same formulas give
$F_2=-1200+\frac{20880}{49}T^9-\frac{1029600}{2401}T^{18}+O(T^{27})$, with
$5$-adic valuations $2,1,2$. So $\kappa=1$, $k_0=9$, $\bar q_9=\frac{4176}{49}\equiv4$
and $\bar q_{18}=0$. Further $r_1=-\frac{522}{49}$, so
$\bar f_1\equiv-1+y^9+O(y^{18})$, and $Q_{3,9}(f)=7(4f-6)\equiv3f-2$. Hence
$S_3=4y^9\bigl(3(-1+y^9)-2\bigr)+O(y^{27})\equiv2y^{18}+O(y^{27})$, and
$P_3=183-18=165$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4e}]
(a) By Theorem~\ref{fil:thm:A.4d}(ii), $u^\circ_W\ge D$ for $W_0<W\le p-2$. As
$D>WD/p$, Corollary~\ref{fil:cor:scaling}(a) gives $u_{W,a}=p^au^\circ_W$ for all
$a\ge0$. The same holds for every weight $W\le p-1$ with $u^\circ_W>(1-\frac1p)D$,
since $(1-\frac1p)D\ge WD/p$.

For (b)--(f) let $(p-1,a)$ be normal and work modulo $p^{a+1}\mathfrak p_\kappa$, so
that $\mathfrak q=\mathfrak p_\kappa/p^{a+1}\mathfrak p_\kappa$. Let $e''$ be a reduced datum,
with the special element $e''_0$ and the constant $k$ of
Definition~\ref{fil:def:normal}. The conjugation $\AdW(k)$ fixes $\xi$, which is
central, is unipotent for the weight filtration, keeps the coefficient of $g_1$,
and preserves the depths at which the weights appear (Lemma~\ref{fil:lem:sol}).
So we may and do replace $\mathfrak g$, $I(v)$ and $e_0$ by $\AdW(k)\mathfrak g$,
$\AdW(k)I(v)$ and $e''_0$. The steps below use only: $e_0$ is special and gauge
equivalent to $e''$ by an element of $\mathcal N_{D/p}$; $I(v)\otimes\WFp$ is the
smallest $\sigma$-stable ideal of $\mathfrak g\otimes\WFp$ containing the
$\mathfrak F_N(e_0)_\gamma$, $\gamma\ge v$ (Lemma~\ref{fil:lem:4.4}). The depths at
which the weights appear, and the elements of $I(D)$ and $I(pD)$ given by
$u_{1,0}=D$ and $u_{1,1}=pD$. Since $u_{1,0}=D$, there is $\eta\in I(D)$ with unit
coefficient of $g_1$, and $I(v)\subseteq p\mathfrak p_\kappa+\mathfrak p_{\kappa,\ge2}$ for
$v>D$. Since $\mathfrak g$ maps onto $\mathfrak p_\kappa/\mathfrak p_{\kappa,\ge2}$, there is
$\tilde g=g_1+\sum_{j\ge2}\lambda_jg_j\in\mathfrak g$.

\emph{Step a.} If $x=p^{a'}g_j+y\in\mathfrak g$ with $2\le j\le p-3$ and
$y\in\mathfrak p_{\kappa,\ge j+1}+p^{a'+1}\mathfrak p_\kappa$, then
$[\tilde g,x]\equiv(1-j)p^{a'}g_{j+1}$ modulo
$\mathfrak p_{\kappa,\ge j+2}+p^{a'+1}\mathfrak p_\kappa$. So $j+1$ appears at depth $a'$.

\emph{Step b: $\mathfrak g\subseteq\mathfrak l$.} Let $x=\sum_{j\ge2}c_jg_j\in\mathfrak g$, and
let $J$ be a downward closed set of weights at most $p-2$. If
$n=\min_{j\in J}v_p(c_j)\le a$ is attained first at $j$, then
$p^ng_j\in\mathfrak g+\mathfrak p_{\kappa,\ge j+1}+p^{n+1}\mathfrak p_\kappa$, so $j$ appears at
depth $n$. Normality, applied with $J=\{2,\dots,p-2\}$ and $J=\{2,\dots,w_a-1\}$,
gives $x\in\mathfrak v$. So $\mathfrak g=\Z\tilde g+(\mathfrak g\cap\mathfrak v)\subseteq\mathfrak l$.

\emph{Step c: the module $\mathsf M$.} By~\eqref{fil:eq:0.0},
$[g_1,g_j]=(1-j)g_{j+1}$ for $j\le p-3$, $[g_1,g_{p-2}]=(3-p)pg_{p-1}$, and
$[g_i,g_j]\in p^\kappa\mathfrak p_\kappa$ for $i,j\ge2$, with value in
$p^{\kappa+1}\Z g_{p-1}$ if $i+j=p-1$ and $0$ if $i+j\ge p$. With $a\ge1$ if
$w_a<\infty$, this gives
$[\tilde g,p^{a-1}g_j]\in(1-j)p^{a-1}g_{j+1}+\mathfrak n_0$ for $w_a\le j\le p-3$,
$[\tilde g,p^{a-1}g_{p-2}]=(3-p)\xi$, $[\tilde g,p^ag_j]=(1-j)p^ag_{j+1}$,
$[\tilde g,p^ag_{p-2}]=[\tilde g,g_{p-1}]=0$, and $[p\tilde g,p^{a-1}g_j]\in\mathfrak n_0$
for $j\ge w_a$. Finally $[p^{a-1}g_i,p^{a-1}g_j]\in p^{2a-2+\kappa}\mathfrak p_\kappa$ lies
in $\mathfrak n_0$ if $i+j>w_a$, and it is $p^{2a-1+\kappa}g_{p-1}=0$ if $i+j=p-1$. These
brackets give all the assertions on $\mathfrak l$, $\mathfrak l'$, $\mathfrak n_0$, $\mathsf M$
and the chains. Two choices of $\tilde g$ differ by an element of
$\mathfrak v\subseteq\mathfrak l'$, which acts trivially on $\mathsf M$.

\emph{Step d: $\mathfrak n_0\subseteq I(pD)$ when $w_a<\infty$.} Since $u_{1,1}=pD$,
$I(pD)$ contains $z=p(\epsilon g_1+h)+p^2z'$ with $\epsilon$ a unit and
$h\in\mathfrak p_{\kappa,\ge2}$. For $w_a\le j\le p-3$ the weight $j$ appears at depth
$a-1$ (Step a), so by Step b there is
$x_j=p^{a-1}g_j+p^{a-1}y+cg_{p-1}+p^ay'\in\mathfrak g$ with
$y\in\sum_{j<i\le p-2}\Z g_i$. Then $[z,x_j]$ is $\epsilon(1-j)p^ag_{j+1}$ plus
$p^a$ times weights in $(j+1,p-2]$. Descending induction on $j$ gives
$p^ag_{j+1}\in I(pD)$.

\emph{Step e: the window.} Let $D<v\le v_1$. Then
$\mathfrak n_0\subseteq I(v)\subseteq\mathfrak g\cap\mathfrak l'$. Since
$\mathfrak g=\Z\tilde g+\mathfrak g\cap\mathfrak l'$ and
$[\mathfrak l',\mathfrak l']\subseteq\mathfrak n_0$, a subgroup of $\mathfrak g\cap\mathfrak l'$
containing $\mathfrak n_0$ is an ideal of $\mathfrak g$ if and only if its image in
$\mathsf M$ is $\tilde A$-stable. So by Lemma~\ref{fil:lem:4.4},
$(I(v)/\mathfrak n_0)\otimes\WFp$ is the smallest $\sigma$-stable
$\WFp[\tilde A]$-submodule of $\mathsf M\otimes\WFp$ containing the
$\mathfrak F_N(e_0)_\gamma$ with $\gamma\ge v$. By~\eqref{fil:eq:4.2},
$\mathfrak F_N(e_0)=\AdW(y_N)\Theta''_N+C$ with
$y_N=\sigma^{-N}x''^{-1}\in\mathcal N_{D/p^{N+1}}$ and
$C=\AdW(f_N(e_0)^{-1})\delta(x'')\in\mathcal N_{D/p}$, so $C_\gamma=0$ for
$\gamma>(1-\frac1p)D$. Modulo $p$ the coefficient of $\tilde g$ in $\Theta''_N$ is
$\partial$ of the coefficient of $g_1$ in $e''$, so
$\Theta''_{N,\gamma}\in\mathfrak l'\otimes\WFp$ for $\gamma>D$. On
$\mathsf M\otimes O$, $\AdW(y_N^{\pm1})=\exp(\pm c_N\tilde A)=\sum_\beta t^\beta A^{\pm}_\beta$
with $A^\pm_\beta\in\WFp[\tilde A]$ and $\beta>-\varepsilon_N$, $\varepsilon_N=D/p^N$,
since $c_N$ has poles at most $D/p^{N+1}$. The part of $\AdW(y_N)\Theta''_N$
coming from the $\tilde g$-component of $\Theta''_N$ has exponents at most
$D+\varepsilon_N$, so it does not meet $\gamma>D+\varepsilon_N$. Hence
$\mathfrak F_N(e_0)_\gamma$ and $\Theta''_{N,\gamma}$ are $\WFp[\tilde A]$-combinations
of each other's coefficients at exponents at least $\gamma-\varepsilon_N$, modulo
$\mathfrak n_0$, for $\gamma>D+\varepsilon_N$. So
$(I(v'+\varepsilon_N)/\mathfrak n_0)\otimes\WFp\subseteq\mathsf S^N(v')\subseteq
(I(v'-\varepsilon_N)/\mathfrak n_0)\otimes\WFp$ for $D+2\varepsilon_N<v'\le v_1$ and
$N\ge N^*(v'-\varepsilon_N)$. Left continuity of the filtration
gives~\eqref{fil:eq:0.29}. A $\sigma$-stable $\WFp[\tilde A]$-submodule of
$\mathsf M\otimes\WFp$ is $S_0\otimes\WFp$ for a $\Z[\tilde A]$-submodule $S_0$ of
$\mathsf M$.

\emph{Step f: submodules avoiding $\xi$, for $w_a=2$.} Then
$\mathsf M=\Z/p^a\,e_1\oplus\mathsf M_c$ with $e_1=p\tilde g$, and $\mathsf M_c$ is
spanned by $e_3=p^{a-1}g_2$ of order $p^2$, by the $p^{a-1}g_j$, $3\le j\le p-2$,
of order $p$, and by $g_{p-1}$. Let $S\not\ni\xi$. Every $x\in S\cap\mathsf M_c$ has
the form $c_2pe_3+cg_{p-1}$ with $c\in p^a$: otherwise a power of $\tilde A$, or a
power of $p$, puts $\xi$ in $S$. For $s=ke_1+m\in S$ one has
$\tilde As=\tilde Am\in S\cap\tilde A\mathsf M_c$, and $\tilde A\mathsf M_c$ is spanned
by $\xi$ and the $p^{a-1}g_j$, $j\ge3$. A nonzero element of
$S\cap\tilde A\mathsf M_c$ would be a nonzero multiple of $\xi$ by the form just
found, which would put $\xi$ in $S$. So $\tilde Am=0$, and $S$ is a subgroup of
$Z=\Z/p^a\,e_1\oplus\Fp\,pe_3\oplus\Z/p^{a+1}g_{p-1}$ avoiding $\xi$. Hence
$S\subseteq\ker\psi'$ for a character $\psi'$ of $Z$ with $\psi'(\xi)\ne0$.
Normalizing $\psi'(g_{p-1})=p^{-a-1}$ gives
$\ker\psi'=S_{\mu,\beta}=\langle p(\tilde g+\mu g_{p-1}),\ p^ag_2+\beta\xi\rangle$ with
$\mu\in\Z/p^a$ and $\beta\in\Fp$. An element
$\vartheta_1\tilde g+\sum_j\vartheta_jp^{a-1}g_j+\vartheta_{p-1}g_{p-1}$ with
$\vartheta_1\in pW_{a+1}$ lies in $S_{\mu,\beta}\otimes\WFp$ modulo $\mathfrak n_0$ if and
only if all $\vartheta_j\in pW_2$ and
$\vartheta_{p-1}=\mu\vartheta_1+\beta p^{a-1}\vartheta_2$. With Step e this gives the
criterion of (c): for $v>D$ and $v'$ slightly below $v$, $\xi\notin I(v)$ if and
only if $\mathsf T^N_{\mu,\beta}<v'$ for some $(\mu,\beta)$. Every generator
$\gamma\ge v'$ enters, including $\gamma>pD$, which is why the parameters range
over all $\gamma>D$. Hence, for $D<v\le v_1$,
$\lim_N\min_{\mu,\beta}\mathsf T^N_{\mu,\beta}=u_{p-1,a}$ if $u_{p-1,a}>D$, and
$\limsup_N\min_{\mu,\beta}\mathsf T^N_{\mu,\beta}\le D$ otherwise.
This is~\eqref{fil:eq:0.30}, with the proviso $u_{p-1,a}\le pD=v_1$.

\emph{Step g: at and below $D$.} Write $\eta=\epsilon\tilde g+\eta'$ with
$\eta'\in\mathfrak g\cap\mathfrak l'$. Then $[\eta,y]\equiv\epsilon\tilde Ay$ modulo
$\mathfrak n_0\subseteq I(D)$ for $y\in\mathfrak g\cap\mathfrak l'$, so
$[\mathfrak g,\mathfrak g]=[\tilde g,\mathfrak g\cap\mathfrak l']+[\mathfrak g\cap\mathfrak l',\mathfrak g\cap\mathfrak l']\subseteq I(D)$.
For $v\le D$, $I(v)\supseteq I(D)\supseteq[\mathfrak g,\mathfrak g]$, so $\xi\in I(v)$ if
and only if the class of $\xi$ lies in the image of $\Gamma^v_K$ in
$\mathfrak g/[\mathfrak g,\mathfrak g]$. By duality of finite abelian groups this holds if
and only if every character $\chi$ of $\mathfrak g/[\mathfrak g,\mathfrak g]$ with
$\chi(\xi)\ne0$ has break at least $v$. This is (d) and~\eqref{fil:eq:0.31}.

The values of $m^{\rm ab}$. Let $w_a\le\frac{p-1}2$. Steps a and b give
$x_{w_a}=p^{a-1}g_{w_a}+p^{a-1}y+cg_{p-1}+p^az\in\mathfrak g\cap\mathfrak l'$ with
$y\in\sum_{w_a<i\le p-2}\Z g_i$. Modulo $\mathfrak n_0$, $\tilde A^{p-1-w_a}$ maps
$p^{a-1}g_{w_a}$ to a unit times $\xi$ and kills $p^{a-1}y$ and $g_{p-1}$. It maps
$p^ag_i$, $i\ge1$, into $\sum_{i'>w_a}\Z p^ag_{i'}\subseteq\mathfrak n_0$, since
$i+p-1-w_a>w_a$. So $\xi\in I(D)$. For $w_a\ge\frac{p+1}2$ the digits $z$ survive, and
$\tilde A^{p-1-w_a}x_{w_a}$ is $\xi$ plus a combination of the $p^ag_i$, $i\le w_a$. Let
$w_a=\infty$. As in Step b, $\mathfrak g\cap\mathfrak v$ lies in
$\sum_{j\ge j_0}\Z p^ag_j\oplus\Z g_{p-1}$ and contains elements with leading term
$p^ag_j$ for every $j_0\le j\le p-2$. Applying $\tilde A$ gives
$[\mathfrak g,\mathfrak g]=\sum_{j>j_0}\Z p^ag_j=[\mathfrak l^\flat,\mathfrak l^\flat]$, so every
character of $\mathfrak g/[\mathfrak g,\mathfrak g]$ extends to $\mathfrak l^\flat$, and up to units
the characters nontrivial on $\xi$ are $(\lambda,\beta,1)$. Their breaks are the
conductors of $X_{p-1}+\lambda X_1+\beta p^a\tilde X'$, by
Lemma~\ref{fil:lem:char}(b), since the classes of the coordinates in
$O_{a+1}(K)/(\sigma-1)$ do not change under gauges inside $\mathfrak l^\flat$. For the
datum of a compatible pair of depth $a$, $\hat{\mathfrak l}=\mathfrak l^\flat$, since
$\nu_j=a+1$ for $j<w(a)$ and $\nu_j=a$ for $w(a)\le j\le p-2$, and $X_1=-\cB$ by
Proposition~\ref{fil:prop:datum}(b).

\emph{Step h: \textup{(e)} and~\eqref{fil:eq:0.33}.} Part (e) follows from Step g
and Corollary~\ref{fil:cor:scaling}: if $w_{a_1}\le\frac{p-1}2$, then
$u_{p-1,a_1}\ge D>(p-1)D/p$. Let $W_0=2$. Then $a_1=1$, $w_a=2$,
$\mathfrak l=\mathfrak p_\kappa/p^2\mathfrak p_\kappa$, and $e''=e'$ is a reduced datum, with the
special form $e_0$ and the gauge $x$ of Lemma~\ref{fil:lem:4.4} and $k=1$. Part
(c) with $a=1$, $\mu=\alpha$ and $\tilde g=g_1$, with Step g, gives~\eqref{fil:eq:0.33}
as long as the value is at most $pD$. If $u_{p-1,1}>pD$, then
$\min\mathsf T^N\ge pD-\varepsilon'$ for small $\varepsilon'$, and the proviso is the
only condition. When $u^\circ_{p-1}\le(1-\frac1p)D$,
Corollary~\ref{fil:cor:scaling}(b) gives $u_{p-1,1}\le(p-1)D$. The image of
$\Theta_N$ in the abelian algebra $\mathfrak p_\kappa/\mathfrak p_{\kappa,\ge3}$ is
$\partial X+p\,\sigma\partial X$ for the coordinates $X=(-\cB,-\cA)$ of $e'$
(Section~\ref{fil:sec:situations}). Write
$\Theta_N=\Phi_N+p\,\sigma(\Theta^{(1)}_{N+1})$, where
$\Phi_N=\AdW(f_N(e')^{-1})\delta(e')$, computed modulo $p^2$, has only exponents at
most $WD$ in the coefficient of $g_W$, and $\Theta^{(1)}_{N+1}$ is the series of
Theorem~\ref{fil:thm:A.4d} at period $p$. This is~\eqref{fil:eq:0.6} with the term
$m=1$ written as $p\sigma$ of the term $m=0$ for $N+1$. For $\gamma>D$ the
coefficient of $g_1$ vanishes modulo $p$, and by Step~7 of the proof of
Theorem~\ref{fil:thm:A.4d} the residues of the coefficients of
$g_2,\dots,g_{p-2}$ and the $\Xi_{j,\gamma}$ differ by a unitriangular change of
basis. So $\mathsf T^N_{\alpha,\beta}\ge\max_j\mathsf t^N_j$ when this exceeds $D$,
and $u_{p-1,1}\ge u^\circ_{p-2}$ if $u^\circ_{p-2}>D$ by
Theorem~\ref{fil:thm:A.4d}(i).
\end{proof}
\section{The case \texorpdfstring{$\kappa=0$}{kappa = 0}}\label{sec:kzero}

Throughout this section case (Z) holds with $\kappa=0$. Then
$\mathfrak p_\kappa=\cL=\bigoplus_{W=1}^{p-1}\Zp\ell_W$, $g_W=\ell_W$, $e_W=0$,
$s_W=0$ for every $W\le p-1$, and $[\ell_i,\ell_j]=(i-j)\ell_{i+j}$, read as $0$
for $i+j\ge p$. Write $\bar\cL=\cL/p$, $\cL_{\ge W}=\bigoplus_{W'\ge W}\Zp\ell_{W'}$,
$\mathfrak g_1$ for the image algebra at period $p$ and $I_1(v)$ for its upper
ideals. No hypothesis on $\varepsilon$ or on the image is made. Parts 1--4 of
Theorem~\ref{fil:thm:cyclic} hold here (Section~\ref{fil:sec:cyclicproofs}). This
section describes the image modulo $p$, proves part~5, and gives the
consequences.

\subsection{The image modulo \texorpdfstring{$p$}{p}}\label{fil:sec:k0image}

\begin{lemma}\label{fil:lem:k0lie}
Let $k$ be a field of characteristic $p$, and let
$\tilde g=\ell_1+\sum_{j\ge2}\lambda_j\ell_j\in\bar\cL\otimes k$.
\begin{enumerate}
\item[(a)] For $x\in\bar\cL\otimes k$ of lowest weight $w\ge2$ and leading
coefficient $c$, and $0\le n\le p-1-w$, the element $\adW(\tilde g)^nx$ has lowest
weight $w+n$ and leading coefficient $c\prod_{i=0}^{n-1}(1-w-i)$, which is nonzero.
\item[(b)] Let $2\le w_0\le p$. Then $\mathfrak h=k\tilde g\oplus(\bar\cL_{\ge w_0}\otimes k)$
is a Lie subalgebra. The ideal of $\mathfrak h$ generated by a subset
$S\subseteq\bar\cL_{\ge w_0}\otimes k$ is $\bar\cL_{\ge w}\otimes k$, where $w$ is
the least weight occurring with a nonzero coefficient in an element of $S$, and
$w=p$ if $S\subseteq\{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $[\tilde g,\ell_j]=(1-j)\ell_{j+1}+\sum_{i\ge2}\lambda_i(i-j)\ell_{i+j}$, and
$1-j\not\equiv0$ for $2\le j\le p-2$. (b) $\bar\cL_{\ge w_0}$ is an ideal of
$\bar\cL$, so $\mathfrak h$ is a subalgebra, and $\bar\cL_{\ge w}\otimes k$ is an ideal
of $\mathfrak h$ containing $S$. Conversely, for $x\in S$ of lowest weight $w$, by (a)
the ideal contains elements of lowest weights $w,\dots,p-1$ with nonzero leading
coefficients, and these span $\bar\cL_{\ge w}\otimes k$.
\end{proof}

\begin{proposition}[the image modulo $p$]\label{fil:prop:k0image}
Let $W_0=w(0)$ be the least weight appearing at depth $0$, with $W_0=\infty$ if
there is none. Then
\[
 \mathfrak g_1=\Fp\,\tilde g\oplus\bar\cL_{\ge W_0},\qquad
 \tilde g=\ell_1+\sum_{2\le j<W_0}\lambda_j\ell_j ,
\]
with uniquely determined $\lambda_j\in\Fp$, and $\bar\cL_{\ge\infty}=0$. Every weight
$W_0\le j\le p-1$ appears at depth $0$. One has $W_0=2$ if and only if
$\bar\cA\notin\Fp\bar\cB+\wpAS K$, if and only if the image of $\Gamma_K$ is
$\exp\cL$. If $\varepsilon=0$, then $W_0=2$.
\end{proposition}

\begin{proof}
By Theorem~\ref{fil:thm:4.1} and Lemma~\ref{fil:lem:4.4}, $\mathfrak g_1$ is the
smallest subalgebra of $\bar\cL$ with $D_{a0}\in\mathfrak g_1\otimes\Fpbar$ for all $a$.
The coefficient of $t^{-D}\ell_1$ in $\log e_0$ is a unit
(Lemma~\ref{fil:lem:claim2}). So $\mathfrak g_1$ maps onto $\bar\cL/\bar\cL_{\ge2}$, and
$\mathfrak g_1=\Fp\tilde g\oplus\mathfrak h$ with $\tilde g=\ell_1+\cdots$ and
$\mathfrak h=\mathfrak g_1\cap\bar\cL_{\ge2}$. An element $y\in\mathfrak g_1$ with
$y\equiv\ell_j\bmod\bar\cL_{\ge j+1}$, $j\ge2$, lies in $\mathfrak h$. So $W_0$ is the
least lowest weight of a nonzero element of $\mathfrak h$. If $W_0<\infty$,
Lemma~\ref{fil:lem:k0lie}(a) gives elements of $\mathfrak h$ of every lowest weight
$W_0,\dots,p-1$, so $\mathfrak h=\bar\cL_{\ge W_0}$. Subtracting an element of
$\mathfrak h$ from $\tilde g$ gives the normalized $\tilde g$, which is unique.

The quotient $\bar\cL/\bar\cL_{\ge3}$ is abelian, and by~\eqref{fil:eq:AB} the
characters $\chi_1,\chi_2$ take the values $-\cB$ and $-\cA$ on $e'$. So the image of
$\Gamma_K$ in this quotient is the group of the two Artin--Schreier classes
$\bar\cB,\bar\cA$, which is $\Fp^2$ if and only if they are $\Fp$-independent in
$K/\wpAS K$. As $\bar\cB$ has pole exactly $D$, prime to $p$, this means
$\bar\cA\notin\Fp\bar\cB+\wpAS K$. The image modulo weight $3$ is everything if and
only if $W_0=2$. If $W_0=2$, then $\mathfrak g_1=\bar\cL$, and the image is $\exp\cL$ by
Nakayama's lemma. If $\varepsilon=0$, then $F_{2,0}$ is a unit, $\bar\cA$ has pole
exactly $2D$, prime to $p$ and different from $D$, and $W_0=2$.
\end{proof}

For $\kappa\ge1$ the algebra $\mathfrak p_{\kappa,\ge2}/p$ is abelian, and
Section~\ref{sec:kpos} uses the model of Step~7 there. For $\kappa=0$,
$\bar\cL_{\ge2}$ is not abelian, since $[\ell_2,\ell_3]=-\ell_5$.
Lemma~\ref{fil:lem:k0lie}(b) replaces the model: above $D$ the upper ideals are
coordinate ideals.

\subsection{Depth zero}\label{fil:sec:k0depth0}

For $N\ge1$ and $1\le W\le p-1$ let $\Xi^N_W\in\Fpbar((u_X^{1/p^N}))$ be the
coefficient of $\ell_W$ in $\Theta_N\bmod p$, let $\mathsf t^N_W$ be its largest
exponent of $u_X^{-1}$, with $\mathsf t^N_W=-\infty$ if $\Xi^N_W=0$, and put
$m_N(W)=\max_{2\le W'\le W}\mathsf t^N_{W'}$. Put $\varepsilon_N=D/p^N$, and for a
nonzero $F\in\bar\cL\otimes\Fpbar$ let $\operatorname{lw}(F)$ be its lowest weight.
Put $\bar u_W=\max(D,u^\circ_W)$, with $\bar u_W=D$ if $\ell_W$ has no jump at
depth $0$, and $\bar u_1=D$.

\begin{lemma}\label{fil:lem:k0depth0}
\leavevmode
\begin{enumerate}
\item[(a)] For $v>D$ and $N\ge N^*(v)$, $I_1(v)=\bar\cL_{\ge w}$ with
$w=\min\{\operatorname{lw}(\mathfrak F_N(e_0)_\gamma):\gamma\ge v\}\ge W_0$. For $0<v\le D$,
$I_1(v)\supseteq\bar\cL_{\ge W_0+1}$. So $\bar u_W$ is nondecreasing in $W$, and
$u^\circ_W\ge D$ for $W>W_0$.
\item[(b)] For $\gamma>(1-\frac1p)D+\varepsilon_N$, $\mathfrak F_N(e_0)_\gamma$ is a
combination of the $\Theta_{N,\gamma'}$, $\gamma'>\gamma-\varepsilon_N$, by operators
that do not lower the lowest weight and are the identity plus operators that raise
it, and conversely.
\item[(c)] For $W\ge2$, $\lim_N\max(D,m_N(W))=\bar u_W$. For $2\le W<W_0$,
$m_N(W)\le D+\varepsilon_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) is the comparison in the proof of Proposition~\ref{fil:prop:window}(b) at
$a=\kappa=0$, with $e''=e'$, $x''=x$ and $y_N=\sigma^{-N}x^{-1}$: the operators
$A^\pm_\beta$ are $\delta_{\beta0}$ plus sums of nonempty products of operators
$\adW(z)$, $\beta>-\varepsilon_N$, and the correction $C$ has exponents at most
$(1-\frac1p)D$. The weight-one component of $\mathfrak F_N(e_0)$ is that of
$\delta(e_0)$, since $\AdW$ of a jet is unipotent for the weight filtration, so it
vanishes above $D$ and is a unit at $D$. Hence for $\gamma>D$,
$\mathfrak F_N(e_0)_\gamma\in\bar\cL_{\ge W_0}\otimes\Fpbar$ by
Proposition~\ref{fil:prop:k0image}, and $\mathfrak F_N(e_0)_D=c\tilde g+h$ with $c\ne0$
and $h\in\bar\cL_{\ge W_0}\otimes\Fpbar$.

(a) By Lemma~\ref{fil:lem:4.4}, $I_1(v)\otimes\Fpbar$ is the smallest $\sigma$-stable
ideal of $\mathfrak g_1\otimes\Fpbar$ containing the $\mathfrak F_N(e_0)_\gamma$,
$\gamma\ge v$. For $v>D$ Lemma~\ref{fil:lem:k0lie}(b) gives the first statement.
For $v\le D$ the ideal contains $\eta=\mathfrak F_N(e_0)_D=c\tilde g+h$, and for
$W_0\le j\le p-2$, $[\eta,\ell_j]=c(1-j)\ell_{j+1}+(\text{weights}\ge j+2)$; descending
induction gives $\ell_{j+1}\in I_1(D)\otimes\Fpbar$. For $v>D$, $u^\circ_W\ge v$ if
and only if $w\le W$, which is monotone in $W$.

(c) Let $W\ge W_0$ and $v>D$. By (a), $v\le u^\circ_W$ if and only if some
$\mathfrak F_N(e_0)_\gamma$, $\gamma\ge v$, has lowest weight at most $W$, for
$N\ge N^*(v)$. Since $\Theta_N$ has no weight-one component above $D$, some
$\Theta_{N,\gamma'}$ with $\gamma'\ge v'>D$ has lowest weight at most $W$ if and only
if $m_N(W)\ge v'$. By (b), as in the last paragraph of the proof of
Proposition~\ref{fil:prop:window}(b): if $v\le u^\circ_W$, then
$m_N(W)\ge v-\varepsilon_N$ for $N\ge N^*(v)$. If $v>u^\circ_W$ and
$v-2\varepsilon'>\max(u^\circ_W,D)$, then $m_N(W)<v-\varepsilon'$ for $N$ large. So
$\lim_N\max(D,m_N(W))=\bar u_W$. For $W<W_0$ and $\gamma'>D+\varepsilon_N$, (b) and the
first paragraph show that $\Theta_{N,\gamma'}$ has lowest weight at least $W_0$, so
$m_N(W)\le D+\varepsilon_N$, and $\bar u_W=D$.
\end{proof}

\subsection{Compositions and the proof of part 5}\label{fil:sec:compositions}

Let $\Phibt$ be the reduction of $\Phit$, and $\bar\psi_y$ as in
Lemma~\ref{fil:thm:C.4}. For integers $K\ge-1$, $k\ge0$ with $K+k\le p-1$ put
\begin{equation}\label{fil:eq:ay}
 \bar a_y(K,k)=[w^k]\ \bar\psi_y'(w)^2\Bigl(\frac w{\bar\psi_y(w)}\Bigr)^{K+k+2}\in\Fq[[y]] .
\end{equation}
So $\bar a_y(K,0)=1$, and $\bar a_0(K,k)$ is the reduction of $a(K,k)$
of~\eqref{fil:eq:0.5} for $K\ge1$. Put
$\mathsf n(K)=\ord_y\bar a_y(-1,K+1)$ for $1\le K\le p-1$ and
$\mathsf o(K,k)=\ord_y\bar a_y(K,k)$ for $K\ge1$, with value $+\infty$ for the zero
series, and let $\omega_{K,k}\in\Fq^\times$ be the leading coefficient of
$\bar a_y(K,k)$ when it is not zero.

\begin{definition}[compositions]\label{fil:def:compositions}
A \emph{composition} is a finite sequence $\mathsf k=(\mathsf k_0,\dots,\mathsf k_n)$
of integers $\mathsf k_j\ge1$, of weight $|\mathsf k|=\sum_j\mathsf k_j$; put
$K_j=\mathsf k_0+\dots+\mathsf k_{j-1}$. For $|\mathsf k|\le p-1$ put
\begin{gather*}
 E(\mathsf k)=\mathsf k_0D-d\,\mathsf n(\mathsf k_0)+\sum_{j=1}^np^{-j}\bigl(\mathsf k_jD-d\,\mathsf o(K_j,\mathsf k_j)\bigr)\in\Z[\tfrac1p]\cup\{-\infty\},\\
 \lead(\mathsf k)=d\,\bar l^{\,\mathsf k_0}\omega_{-1,\mathsf k_0+1}\prod_{j=1}^n\bigl(\bar l^{\,\mathsf k_j}\omega_{K_j,\mathsf k_j}\bigr)^{p^{-j}}\in\Fpbar^\times\quad(E(\mathsf k)>-\infty),
\end{gather*}
where $\bar l$ is the leading coefficient of $\bar L$. For $2\le W\le p-1$ let
\[
 U_W=\max\{E(\mathsf k):\ \mathsf k\ \text{a composition},\ 2\le|\mathsf k|\le W\}.
\]
If $U_W>-\infty$, let $W^*=W^*(W)$ be the least weight of a composition attaining
$U_W$, and
$\Lambda_W=\sum\{\lead(\mathsf k):\ |\mathsf k|=W^*,\ E(\mathsf k)=U_W\}$.
\end{definition}

So $\mathsf n(K)=0$ if and only if $\bar\xi_K\ne0$ (Lemma~\ref{fil:lem:lagrange}),
and $\mathsf o(K,k)=0$ if and only if $a(K,k)\not\equiv0\bmod p$.

\begin{lemma}\label{fil:lem:lagrange}
\leavevmode
\begin{enumerate}
\item[(a)] For $K\ge-1$ and $k\ge0$ with $K+k\le p-1$,
$(\bar\psi_y)_*(X^{K+1}\partial_X)=\sum_k\bar a_y(K,k)Y^{K+k+1}\partial_Y$. In
particular $\bar a_y(-1,K+1)=\bar{\mathsf v}_K(y)$ of~\eqref{fil:eq:0.15}.
\item[(b)] Modulo $p$, for $1\le K\le p-1$,
\[
 (\sigma^{-j}G)_*\ell_K=\sum_{k\ge0}\sigma^{-j}\bigl(\bar a_y(K,k)\bar L^k\bigr)\ell_{K+k},\qquad
 \delta(e')=\sum_{K=1}^{p-1}d\,\tfrac Xy\,\bar L^K\bar a_y(-1,K+1)\,\ell_K .
\]
\item[(c)] For $N\ge1$ and $1\le W\le p-1$,
\begin{equation}\label{fil:eq:Xi}
 \Xi^N_W=\sum_{\mathsf k} d\,\tfrac Xy\,\bar L^{\mathsf k_0}\bar a_y(-1,\mathsf k_0+1)\prod_{j=1}^N\sigma^{-j}\bigl(\bar a_y(K_j,\mathsf k_j)\bar L^{\mathsf k_j}\bigr),
\end{equation}
the sum over the sequences $\mathsf k=(\mathsf k_0,\dots,\mathsf k_N)$ of integers
with $\mathsf k_0\ge1$, $\mathsf k_j\ge0$ and $|\mathsf k|=W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For power series $F$ and $\psi=w+\cdots$ over a commutative ring,
$[Y^n]F(\psi^{-1}(Y))=[w^n]F(w)\psi'(w)(w/\psi(w))^{n+1}$. This is the residue of
$F(\psi^{-1}(Y))Y^{-n-1}dY$ after the substitution $Y=\psi(w)$, and no denominators
occur. Apply it with $F=w^{K+1}\psi'(w)$ and $n=K+k+1$, and use that the pushforward
of $V(X)\partial_X$ is $\psi'(\psi^{-1}(Y))V(\psi^{-1}(Y))\partial_Y$. For $K=-1$ this
is~\eqref{fil:eq:0.15}. (b) The first formula is (a) conjugated by the scaling
$x\mapsto\bar Lx$, followed by $\sigma^{-j}$ on the coefficients. The second is
Lemma~\ref{fil:thm:C.4}. (c) Modulo $p$, $\Theta_N=\AdW(f_N^{-1})\delta(e')$, and
$\AdW((\sigma^{-j}e')^{-1})=(\sigma^{-j}G)_*$, applied for $j=1,\dots,N$. Insert (b).
\end{proof}

For a sequence $\mathsf k$ as in~\eqref{fil:eq:Xi} put
$n_0=\mathsf k_0D-d\,\mathsf n(\mathsf k_0)$, $n_j=\mathsf k_jD-d\,\mathsf o(K_j,\mathsf k_j)$
if $\mathsf k_j\ge1$, $n_j=0$ if $\mathsf k_j=0$, and $E(\mathsf k)=\sum_jp^{-j}n_j$.
Since $X/y\in1+u_X\Fpbar[[u_X]]$ and $\bar L=\bar lu_X^{-D}(1+u_X\Fpbar[[u_X]])$
(Step~1 of the proof of Corollary~\ref{fil:cor:dominant}, which does not use $\kappa\ge1$),
the term of $\mathsf k$ in~\eqref{fil:eq:Xi} is zero if $E(\mathsf k)=-\infty$, and
otherwise it has largest exponent of $u_X^{-1}$ equal to $E(\mathsf k)$, with
coefficient $\lead(\mathsf k)$, the factors with $\mathsf k_j=0$ being omitted.

\begin{lemma}\label{fil:lem:horner}
Let $\mathsf k$ be a sequence as in~\eqref{fil:eq:Xi} with $2\le|\mathsf k|\le W$, and
let $\mathsf k^c$ be the composition obtained by deleting its zero entries.
\begin{enumerate}
\item[(a)] $E(\mathsf k)\le E(\pi)$ for some composition $\pi$ that is an initial
segment of $\mathsf k^c$. Hence $E(\mathsf k)\le\max(D,U_W)$.
\item[(b)] Let $U_W>D$, $|\mathsf k|=W^*$ and $E(\mathsf k)=U_W$. Then $\mathsf k$ is
$\mathsf k^c$ followed by zeros.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $j_1<\dots<j_r$ be the positions $j\ge1$ with $\mathsf k_j\ge1$, put
$n'_i=n_{j_i}$, $g_1=j_1$ and $g_i=j_i-j_{i-1}\ge1$. The numbers $K_{j_i}$, hence the
$n'_i$, are the same for $\mathsf k$ and $\mathsf k^c$. With $R_{r+1}=0$ and
$R_i=n'_i+p^{-g_{i+1}}R_{i+1}$, $E(\mathsf k)=n_0+p^{-g_1}R_1$. For the initial segment
$\pi$ of $\mathsf k^c$ with $m+1$ entries,
$E(\pi)=n_0+p^{-1}(n'_1+p^{-1}(\cdots+p^{-1}n'_m))$. Let
$M_i=\max_{m\ge i}(n'_i+p^{-1}n'_{i+1}+\dots+p^{-(m-i)}n'_m)$. Then $R_i\le M_i$ by
descending induction: if $R_{i+1}\le0$, then $R_i\le n'_i\le M_i$, and otherwise
$R_i\le n'_i+p^{-1}M_{i+1}\le M_i$. So $E(\mathsf k)\le n_0+\max(0,p^{-1}M_1)$, which is
$E(\pi)$ for $\pi=(\mathsf k_0)$ or for an initial segment with $m\ge1$. A composition
of weight between $2$ and $W$ has $E\le U_W$, and $E((1))\le D$. This is (a).
(b) If $R_{i+1}\le0$ for some $i<r$, or $R_1\le0$ with $r\ge1$, then deleting the
entries $j_{i+1},\dots,j_r$, or all entries after $\mathsf k_0$, does not decrease $E$
and gives weight less than $W^*$, so $E(\mathsf k)<U_W$ by (a) and the minimality of
$W^*$. So all $R_i>0$. If some $g_i\ge2$, closing the gap gives a sequence of the same
weight with strictly larger $E$, contradicting (a). So all $g_i=1$.
\end{proof}

Since $d\mid p-1$ and $1$-units have unique roots of order prime to $p$, the element
$Y=u_X(y/u_X^d)^{1/d}$ is a uniformizer of $K$ with $Y^d=y$. Let $\tau\tilde a$ be the
leading coefficient of $\Phibt'$, and
\[
 \mathsf e(y)=\Bigl(\frac{\Phibt'(y)}{\tau\tilde a\,y^{\tau-1}}\Bigr)^{-p/(p-1)}\in1+y\Fq[[y]],
\]
where $-p/(p-1)=p+p^2+\cdots$ in $\Zp$. Define $\beta^0_{k,m},\beta_{K,k,m}\in\Fq$ by
\[
 \Bigl(1-\frac{\Phibar(y^p)}y\Bigr)\bar a_y(-1,k+1)\,\mathsf e(y)^k=\sum_{m\ge0}\beta^0_{k,m}y^m,\qquad
 \bar a_y(K,k)\,\mathsf e(y)^k=\sum_{m\ge0}\beta_{K,k,m}y^m\quad(K\ge1).
\]
A \emph{decorated sequence} of length $N+1$ is a pair $(\mathsf k,m)$ of sequences
$\mathsf k=(\mathsf k_0,\dots,\mathsf k_N)$, $m=(m_0,\dots,m_N)$ of integers with
$\mathsf k_0\ge1$, $\mathsf k_j\ge0$, $m_j\ge0$, and $m_j=0$ if $\mathsf k_j=0$. Put
\begin{gather*}
 E(\mathsf k,m)=\sum_{j=0}^Np^{-j}(\mathsf k_jD-d\,m_j),\qquad
 \mathsf c(\mathsf k,m)=d\,\bar l^{\,\mathsf k_0}\beta^0_{\mathsf k_0,m_0}\prod_{j\ge1,\ \mathsf k_j\ge1}\bigl(\bar l^{\,\mathsf k_j}\beta_{K_j,\mathsf k_j,m_j}\bigr)^{p^{-j}},\\
 C^N_W(\gamma)=\sum\{\mathsf c(\mathsf k,m):\ |\mathsf k|=W,\ E(\mathsf k,m)=\gamma\}\quad(\gamma\in p^{-N}\Z),
\end{gather*}
a finite sum. So $E(\mathsf k)$ is the largest $E(\mathsf k,m)$ with
$\mathsf c(\mathsf k,m)\ne0$, attained at $m_0=\mathsf n(\mathsf k_0)$,
$m_j=\mathsf o(K_j,\mathsf k_j)$.

\begin{lemma}\label{fil:lem:Yseries}
$\bar L=\bar l\,Y^{-D}\mathsf e(y)$, and $\Xi^N_W=\sum_\gamma C^N_W(\gamma)Y^{-\gamma}$.
So $\mathsf t^N_W=\max\{\gamma:\ C^N_W(\gamma)\ne0\}$.
\end{lemma}

\begin{proof}
By Step~1 of the proof of Corollary~\ref{fil:cor:dominant}, $\bar L=\bar U/y$ with
$\bar U^{p-1}=\Phibt'(y)^{-p}$. Put $\Upsilon=Y^{-(D-d)}\mathsf e(y)$. From
$D-d=p(\tau-1)/c$ and $d=(p-1)/c$ with $c=\gcd(p-1,\tau-1)$ one has
$(D-d)(p-1)=p(\tau-1)d$, so $Y^{-(D-d)(p-1)}=y^{-p(\tau-1)}$. The exponent
$-p/(p-1)$ alone gives $\mathsf e(y)^{p-1}=\bigl(\Phibt'(y)/\tau\tilde ay^{\tau-1}\bigr)^{-p}$.
So $\Upsilon^{p-1}=(\tau\tilde a)^p\,\bar U^{p-1}$, and $\bar U=\lambda\Upsilon$ with a
constant $\lambda$. Comparing leading terms, since $Y\in u_X(1+u_X\Fpbar[[u_X]])$,
gives $\bar L=\bar lY^{-D}\mathsf e(y)$. Also $X/y=1-\Phibar(y^p)/y$. Inserting this
in~\eqref{fil:eq:Xi}, the product over $j$ of one term of each factor is
$\mathsf c(\mathsf k,m)Y^{-E(\mathsf k,m)}$. For each $\gamma$ only finitely many
decorated sequences have $E(\mathsf k,m)=\gamma$, since
$\sum_jp^{-j}dm_j=\sum_jp^{-j}\mathsf k_jD-\gamma$ bounds every $m_j$. The largest
exponent of $Y^{-1}$ in a series is its largest exponent of $u_X^{-1}$.
\end{proof}

\Needspace{14\baselineskip}
\begin{lemma}[one more level]\label{fil:lem:k0level}
For $N\ge1$ and $2\le W\le p-1$,
\[
 \Xi^{N+1}_W=\Xi^N_W+\sum_{1\le K<W}\sigma^{-(N+1)}\bigl(\bar a_y(K,W-K)\bar L^{W-K}\bigr)\,\Xi^N_K ,
\]
and $\Xi^N_1$ has exponents at most $D$. Put $\bar m_N(1)=D$,
$\bar m_N(W)=\max(D,m_N(W))$, $\delta_n(W)=(W-1)D/p^n$ and
$\delta^*_N(W)=\sum_{n>N}\delta_n(W)=(W-1)D/(p^N(p-1))$. Then
\begin{enumerate}
\item[(a)] $\bar m_{N+1}(W)\le\bar m_N(W)+\delta_{N+1}(W)$;
\item[(b)] if $\mathsf t^N_W>\bar m_N(W-1)+\delta_{N+1}(W)$, then $\mathsf t^{N+1}_W=\mathsf t^N_W$;
\item[(c)] $\bar u_W\le\bar m_N(W)+\delta^*_N(W)$ for every $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
$\Theta_{N+1}=(\sigma^{-(N+1)}G)_*\Theta_N$, and Lemma~\ref{fil:lem:lagrange}(b) gives
the formula. The coefficient of the term $K$ has exponents at most
$(W-K)D/p^{N+1}$, so the sum has exponents at most
$\bar m_N(W-1)+\delta_{N+1}(W)$. This gives (b), and (a) follows for every $W'\le W$.
(c) follows from (a) and Lemma~\ref{fil:lem:k0depth0}(c).
\end{proof}

\begin{definition}[exact weights]\label{fil:def:exact}
The weight $W$ is \emph{exact at level $N$} if
$\mathsf t^N_W>\bar m_N(W-1)+\delta^*_N(W)$.
\end{definition}

\begin{proof}[Proof of Theorem~\ref{fil:thm:cyclic}, part 5]
\emph{The bound and the closed form.} By~\eqref{fil:eq:Xi} and
Lemma~\ref{fil:lem:horner}(a), $\mathsf t^N_{W'}\le\max(D,U_W)$ for $W'\le W$, so
$m_N(W)\le\max(D,U_W)$, and $u^\circ_W\le\max(D,U_W)$ for $W>W_0$ by
Lemma~\ref{fil:lem:k0depth0}(c). Let $U_W>D$, $\Lambda_W\ne0$ and $N\ge W^*-1$. By
Lemma~\ref{fil:lem:horner}(b) the sequences of weight $W^*$ in~\eqref{fil:eq:Xi} with
$E=U_W$ are the compositions of $W^*$ with $E=U_W$, completed by zeros, since a
composition of $W^*$ has at most $W^*\le N+1$ entries. All other sequences of weight
$W^*$ have $E<U_W$. So the coefficient of $u_X^{-U_W}$ in $\Xi^N_{W^*}$ is $\Lambda_W$,
and $m_N(W)=U_W$ for $N\ge W^*-1$. By Lemma~\ref{fil:lem:k0depth0}(c), $W\ge W_0$ and
$\bar u_W=U_W>D$, so $u^\circ_W=U_W$. If a single composition attains $U_W$, then
$\Lambda_W$ is its leading coefficient, which is not zero.

\emph{Exactness.} Let $W$ be exact at level $N$, put $T=\mathsf t^N_W$ and
$c=T-\bar m_N(W-1)-\delta^*_N(W)>0$. Since $\delta^*_n=\delta_{n+1}+\delta^*_{n+1}$,
induction with Lemma~\ref{fil:lem:k0level}(a), (b) gives $\mathsf t^n_W=T$ and
$T-\bar m_n(W-1)\ge c+\delta^*_n(W)$ for all $n\ge N$. Let $n\ge N$ with
$\varepsilon_n<c$. For $\gamma\ge T$ and $\beta>-\varepsilon_n$,
$\gamma+\beta>\bar m_n(W-1)\ge D$, so $\Theta_{n,\gamma+\beta}$ has no component of
weight less than $W$. By Lemma~\ref{fil:lem:k0depth0}(b), for $\gamma\ge T$,
$\mathfrak F_n(e_0)_\gamma$ is congruent modulo $\bar\cL_{\ge W+1}\otimes\Fpbar$ to the
coefficient of $u_X^{-\gamma}$ in $\Xi^n_W$ times $\ell_W$, which is nonzero for
$\gamma=T$ and zero for $\gamma>T$. With Lemma~\ref{fil:lem:k0depth0}(a) for
$n\ge N^*(T)$ and $n\ge N^*(v)$, $v>T$, this gives $W\ge W_0$ and $u^\circ_W=T$. So an
exact weight $W$ has $u^\circ_W=\mathsf t^N_W=\max\{\gamma:C^N_W(\gamma)\ne0\}$
(Lemma~\ref{fil:lem:Yseries}).

\emph{One level decides.} Let $p^N\ge Dp^p$. Each $\bar u_W$ lies in
$p^{-(p-1)}\Z$: it is $D$ or an upper break of the extension of $K$ with group
$\exp(\mathfrak g_1/\bar\cL_{\ge W+1})$, which is totally ramified of degree dividing
$p^W$, and the upper breaks of a totally ramified Galois extension of degree $p^n$ lie
in $p^{-n}\Z$. If $W$ is exact at level $N$, then $\bar u_W=\mathsf t^N_W$. Let $W$ be
not exact, and let $W''<W$ be the largest weight exact at level $N$, or $W''=1$. Then
$\bar m_N(W'')=\bar u_{W''}$, and $\bar m_N(j)\le\bar m_N(j-1)+\delta^*_N(j)$ for
$W''<j\le W$. With Lemma~\ref{fil:lem:k0level}(c) and the monotonicity of
Lemma~\ref{fil:lem:k0depth0}(a),
\[
 \bar u_{W''}\le\bar u_W\le\bar m_N(W)+\delta^*_N(W)\le\bar u_{W''}+\frac{W(W-1)D}{p^N(p-1)}<\bar u_{W''}+p^{-(p-1)},
\]
because $W(W-1)\le(p-1)(p-2)$ and $(p-2)D/p^N<p^{-(p-1)}$. So $\bar u_W=\bar u_{W''}$.
Hence $\bar u_W=\max\bigl(D,\max\{\mathsf t^N_{W'}:\ W'\le W\ \text{exact at level}\ N\}\bigr)$,
and $u^\circ_W=\bar u_W$ for $W>W_0$ by Lemma~\ref{fil:lem:k0depth0}(a). This is the
exactness test of part~5. No hypothesis on ties is used. If $\Lambda_W=0$, the value
is the next exponent at which a sum $C^N_{W'}(\gamma)$ does not vanish.
\end{proof}

\subsection{Consequences}\label{fil:sec:k0cons}

\begin{corollary}[image everything]\label{fil:cor:W02}
Assume $W_0=2$, for instance $\varepsilon=0$. Then $u_{1,a}=Dp^a$, $u_{2,a}$ is given
by Theorem~\ref{fil:thm:wt2}, with $u_{2,a}=p^au^\circ_2$ if
$u^\circ_2>(1-\frac1p)D$ and $u_{2,a}=2Dp^a$ if $\varepsilon=0$, and for
$3\le W\le p-1$ and all $a\ge0$
\[
 u_{W,a}=p^a\bar u_W,\qquad \bar u_W=\lim_N\max(D,m_N(W)),\qquad \bar u_W=U_W\ \text{if}\ U_W>D\ \text{and}\ \Lambda_W\ne0 .
\]
\end{corollary}

\begin{proof}
$w(a)=2$ for all $a$, so $A_W=0$ for $W\ge3$. Parts 3, 4 and 5 of
Theorem~\ref{fil:thm:cyclic} and Lemma~\ref{fil:lem:k0depth0}(c) give the weights
$W\ge3$, and Corollary~\ref{fil:cor:scaling}(a) the scaling in weight $2$.
\end{proof}

For $\varepsilon=0$ and $2\le W<M_0$, the composition $(W)$ has $E=WD$ and every
other composition of weight at most $W$ has $E\le(W-1)D+D/p$. So $u_{W,a}=WDp^a$,
which is Theorem~\ref{fil:thm:A.4}(b) for $\kappa=\varepsilon=0$.

\emph{Weight three.} By~\eqref{fil:eq:X23} and Theorem~\ref{fil:thm:cyclic}, part~1,
$W_0\ge3$ if and only if $\bar\cA^{\rm red}=\lambda_2\bar\cB^{\rm red}$ with
$\lambda_2\in\Fp$. Then the class of weight three is that of
\[
 \bar X_3=-\bar f_3\bar L^3+\bar\cB\,\sS(\lambda_2\bar\cB-\bar\cA)+\tfrac12\lambda_2\bar\cB^2,
\]
$W_0=3$ if and only if $\bar X_3^{\rm red}\notin\Fp\bar\cB^{\rm red}$, and then
$u^\circ_3=\min_{\lambda\in\Fp}\rp(\bar X_3+\lambda\bar\cB)$. The same formulas over
$O_{a+1}$ give $u_{3,a}$ for every $a$ with $w(a)\ge3$.

\begin{proposition}[the first weight with a pole]\label{fil:prop:firstpole}
Let $\varepsilon\ge1$ and $p\ge5$, put $b_0=dk_0$ and
$W_1=\min(\lfloor b_0/D\rfloor+1,\ p-1)$, and assume $D\nmid b_0$ or
$b_0>(p-2)D$. Then at depth $0$, for $2\le h<W_1$,
\[
 \bar X_h=-\bar f_h\bar L^h+\sum_{2\le i<h}\bar q_{h-1,i-1}\bar L^{h-i}\bar c_i\in u_X^{\,b_0-hD}\Fpbar[[u_X]],\qquad
 \bar c_h=-\sum_{n\ge0}\bar X_h^{\,p^n},
\]
all $\lambda_h=0$, and $W_0\ge W_1$. If $W_1\le p-2$, the same formula defines
$\bar X_{W_1}\in P_{W_1D-b_0}$, of pole less than $D$. Then $W_0=W_1$ if and only if
$\bar X_{W_1}\notin\wpAS K$, and then $u^\circ_{W_1}=\rp(\bar X_{W_1})$.
\end{proposition}

\begin{proof}
By Lemma~\ref{fil:lem:P}(P2), modulo $p$ the coefficient $E_j$ of $\ell_j$ in
$\log e'$ has exponents at most $jD-b_0$ for $2\le j\le p-2$. The coefficient
$-\bar f_h\bar L^h$ of $R^{1-h}$ in $G=\exp(-\log e')$ is an isobaric polynomial in the
$E_j$, and for $h\ge2$ each of its monomials contains a factor $E_j$ with $j\ge2$,
because $(E_1\partial_R)^n(R)=0$ for $n\ge2$. So $\bar f_h\bar L^h\in P_{hD-b_0}$ for
$2\le h\le p-2$. Induction on $h<W_1$: if
$\bar X_i\in u_X^{b_0-iD}\Fpbar[[u_X]]$ with $b_0-iD>0$ for $i<h$, then
$\bar X_i^{\rm red}=0$, $\lambda_i=0$, $\bar c_i=\sS(\bar X_i)=-\sum_n\bar X_i^{p^n}$ has
order at least $b_0-iD$, $E_h=0$ in~\eqref{fil:eq:XW}, and $\bar L^{h-i}\bar c_i$ has
pole at most $hD-b_0$. The rest is Theorem~\ref{fil:thm:cyclic}, parts 1 and 2, with
$\rp(\bar\cB)=D$ larger than the pole of $\bar X_{W_1}$.
\end{proof}

\begin{corollary}[monomials]\label{fil:thm:C.1}
Let $\Phi=[a_\tau]T^\tau$ in case \textup{(Z)} with $\kappa=0$, so $\varepsilon=0$.
For every $M\ge1$ and $v>0$, $I(v)$ is the ideal of $\cL_M$ generated by
\begin{equation}\label{fil:eq:0.7}
\begin{gathered}
 p^mc_{\mathsf k}\,\ell_{|\mathsf k|},\qquad m\ge0,\quad
 \mathsf k=(\mathsf k_0,\mathsf k_1,\mathsf k_2,\dots)\ \text{finite},\\
 \mathsf k_0\ge1,\quad |\mathsf k|\le p-1,\quad Dp^m\valW(\mathsf k)\ge v .
\end{gathered}
\end{equation}
Explicitly, $I(v)=\bigoplus_{W=1}^{p-1}p^{a_W(v)}\ell_W$ with
$a_W(v)=\#\{a\ge0:\ p^au_W<v\}$. That is, $\ell_W$ has the jumps $u_{W,a}=p^au_W$,
where $u_1=D$ and, for $W\ge2$,
\begin{equation}\label{fil:eq:0.8}
 u_W=\max(D,U_W)=D\max\bigl\{\valW(\mathsf k):\ 1\le|\mathsf k|\le W,\ c_{\mathsf k}\not\equiv0\bmod p\bigr\}.
\end{equation}
So $u_W=WD$ if $\bar\xi_W\ne0$, and at the first exceptional weight $M_0$, where
$3\le M_0\le p-1$, one has $u_{M_0}=(M_0-1+\frac1p)D\notin\Z$. In label coordinates
$\exp I(v)=\{b_W\in p^{a_W(v)}\Zp\}$.
\end{corollary}

\begin{proof}
For $\Phi=[a_\tau]T^\tau$, $\psi=\psi_\tau$ has constant coefficients in $\Zp$, and
$L=a_0t^{-D}\bigl(1+\sum_{j\ge1}l_jt^{jD(p-1)}\bigr)$, because
$c_1=[a_\tau]\tau(\sigma g_*)^{\tau-1}$ and $g_*/[X]$ are series in
$[X]^{p\tau-1}=t^{d(p\tau-1)}=t^{D(p-1)}$. Let $\mathfrak m$ be the set of
$\sum_Wc_W\ell_W$ with $c_W\in t^{-DW}\WFp[[t^{D(p-1)}]]$, and $\mathfrak n\subset\mathfrak m$
the set of those with $c_W\in t^{-DW+D(p-1)}\WFp[[t^{D(p-1)}]]$. Then $\mathfrak m$ is a
Lie ring and $\mathfrak n$ is a $\sigma$-stable ideal of $\mathfrak m$, since
$\sigma t^{-DW+jD(p-1)}=t^{-DW+(pj-W)D(p-1)}$ with $pj-W\ge1$. All exponents in
$\mathfrak n$ are nonnegative, and the exponent $0$ occurs only in weight $p-1$. We
have $e'\in G(\mathfrak m)$ and $e'\equiv e^{\rm pol}\bmod\mathfrak n$, where
$e^{\rm pol}$ is the jet of $\psi_{L^{\rm pol}}^{-1}$ with $L^{\rm pol}=a_0t^{-D}$.
The element $e^{\rm pol}=\exp\bigl(\sum_Wv_Wa_0^Wt^{-DW}\ell_W\bigr)$, where
$\psi_\tau^{-1}=\exp\sum_Wv_W\ell_W$, is special. The reduction of
Lemma~\ref{fil:lem:4.4} can be done inside $G(\mathfrak n)$:
$e'=\sigma(x)\circ e_0\circ x^{-1}$ with $x\in G(\mathfrak n)$ and
$e_0=e^{\rm pol}\circ\exp(c\,\ell_{p-1})$ for a constant $c$. The constant is central
and $\partial c=0$, so it does not enter~\eqref{fil:eq:4.1}, and
$\mathfrak F_N(e_0)=\mathfrak F_N(e^{\rm pol})$.

We compute the latter by Lemma~\ref{fil:lem:4.2}. Since
$\partial=D\,L^{\rm pol}\partial_{L^{\rm pol}}$, \eqref{fil:eq:0.2} gives
\[
 \delta(e^{\rm pol})=-D\sum_K\xi_K(\psi_\tau)(L^{\rm pol})^K\ell_K .
\]
Also $\AdW((\sigma^{-j}e^{\rm pol})^{-1})=(\psi_{L_j})_*$ with
$L_j=\sigma^{-j}L^{\rm pol}=\sigma^{-j}(a_0)t^{-D/p^j}$, and
$(\psi_{L_j})_*\ell_K=\sum_ka(K,k)L_j^k\ell_{K+k}$ by~\eqref{fil:eq:0.5}, conjugated by
the scaling by $L_j$. Hence the $m$-th term of $\mathfrak F_N$ is $p^m\sigma^m$ of
\[
 -D\sum_{\mathsf k=(\mathsf k_0,\dots,\mathsf k_{N+m})}c_{\mathsf k}\prod_j\sigma^{-j}(a_0)^{\mathsf k_j}\,t^{-D\valW(\mathsf k)}\,\ell_{|\mathsf k|} .
\]
Since $\mathsf k_0\ge1$ and all $\mathsf k_j\le p-1$, the exponent $Dp^m\valW(\mathsf k)$
determines $(m,\mathsf k)$ by base-$p$ digits. So $\mathcal F^0_{\gamma,-N}$ is $-Dp^m$
times a unit times $c_{\mathsf k}\ell_{|\mathsf k|}$ if $\gamma=Dp^m\valW(\mathsf k)$, and
$0$ otherwise. With Lemma~\ref{fil:lem:4.4} and $\mathfrak g=\cL_M$
(Proposition~\ref{fil:prop:k0image}) this gives~\eqref{fil:eq:0.7}. The ideals grow
with $N$ and are stationary for $N\ge N^*(v)$, so all finite $\mathsf k$ may be used.

The ideal of $\cL$ generated by $\ell_W$ is $\cL_{\ge W}$ for $W\ge2$, since
$[\ell_W,\ell_1]=(W-1)\ell_{W+1}$, and $\Zp\ell_1+\cL_{\ge3}$ for $W=1$. So
$p^a\ell_W\in I(v)$ if and only if there are $W'\le W$, with $W'\ne1$ if $W=2$, $m$
and $\mathsf k$ with $|\mathsf k|=W'$, $m+v_p(c_{\mathsf k})\le a$ and
$Dp^m\valW(\mathsf k)\ge v$. A non-unit $c_{\mathsf k}$ has $m\le a-1$ and
$Dp^m\valW(\mathsf k)\le Dp^{a-1}W'<Dp^a$, below the value $Dp^a$ of the unit
generator of weight $1$, and below $2Dp^a$ of $\mathsf k=(2)$ for $W=2$, where
$\bar\xi_2\ne0$. Hence $p^a\ell_W\in I(v)$ if and only if $v\le p^au_W$ with $u_W$ as
in~\eqref{fil:eq:0.8}. The function $u_W$ is nondecreasing in $W$, so $a_W(v)$ is
nonincreasing, and $\exp I(v)$ is the coordinate subgroup of label coordinates
(Lemma~\ref{fil:lem:0.2}). The second expression in~\eqref{fil:eq:0.8} is $\max(D,U_W)$:
every $\bar a_y(K,k)$ is the constant $a(K,k)\bmod p$, so $E(\mathsf k)=D\valW(\mathsf k)$
if $c_{\mathsf k}\not\equiv0$ and $E(\mathsf k)=-\infty$ otherwise. If $\bar\xi_W\ne0$,
then $\mathsf k=(W)$ gives the largest possible value $W$. At the first exceptional
weight $M_0\ge3$, every $\mathsf k\ne(M_0)$ of weight $M_0$ has
$\valW(\mathsf k)\le M_0-1+\frac1p$, with equality for $\mathsf k=(M_0-1,1)$, and
$c_{(M_0-1,1)}=\xi_{M_0-1}(\psi_\tau)\cdot\frac12(2-M_0)(\tau-1)$ is a unit.
\end{proof}

\subsection{Examples}\label{fil:sec:k0ex}

\begin{example}[the nested terms are needed]\label{fil:ex:nested}
In the following cases the weights below $W_0$ have all $\lambda_j=0$, and
$\bar X_3=-\bar f_3\bar L^3+\bar\cB\,\bar c_2$ with $\bar c_2=\sum_{n\ge0}\bar\cA^{p^n}$.
\begin{enumerate}
\item $p=5$, $\Phi=4T^4+T^{16}$, so $D=19$, $d=4$ and $b_0=48$. The element $\bar\cA$
has order $10$, $\bar f_3\bar L^3$ is regular, and $\bar\cB\bar c_2$ has reduced part
$4u_X^{-9}$. So $W_0=3$ and $u^\circ_3=9<D$. The jump comes from the nested term
alone.
\item $p=5$, $\Phi=4T^4+T^{17}$, $b_0=52$. The term $-\bar f_3\bar L^3$ has reduced
part $4u_X^{-1}$, the term $\bar\cB\bar c_2$ has reduced part $u_X^{-1}$, and the sum
is $0$. So $\bar X_3\in\wpAS K$, the weight $3$ has no jump at depth $0$, and $W_0=4$.
Without the nested term one would find $W_0=3$ with jump $1$.
\item $p=7$, $\Phi=6T^6+T^{23}$, so $D=41$, $d=6$ and $b_0=102$. Here $\bar X_3$ has
pole $21=3D-b_0$, divisible by $p$. The two terms have reduced parts $6u_X^{-3}$ and
$3u_X^{-3}$, so $\bar X_3^{\rm red}=2u_X^{-3}$, $W_0=3$ and $u^\circ_3=3$, below the
bound $u^\dagger_{3,0}=21$ of Theorem~\ref{fil:thm:A.4}(a) at a degenerate vertex.
\item $p=7$, $\Phi=6T^6+T^{29}$. Here $\bar X_2$, $\bar X_3$ and $\bar f_4\bar L^4$
are regular, and $\bar X_4^{\rm red}=6u_X^{-26}$ comes from the terms with
$\bar c_2,\bar c_3$. So $W_0=4$ and $u^\circ_4=26$.
\end{enumerate}
\end{example}

\begin{example}[several brackets on one level]\label{fil:ex:brackets}
In~\eqref{fil:eq:0.8}, and in the compositions of
Definition~\ref{fil:def:compositions}, one level may carry several generators. The
level operator $a(K,k)$ is the coefficient of $L_j^k$ in the pushforward by
$\psi_{L_j}$. It contains $\frac1{k!}\adW(\ell_1)^k$ and all other products of total
weight $k$, not only single brackets. Restricting to one bracket per level gives
wrong values. For $\Phi=T^{12}$ and $p=5$ it gives $2+\frac15+\frac1{25}=\frac{56}{25}$
at weight $4$, while $u_4/D=2+\frac25=\frac{12}5$ from $\mathsf k=(2,2)$, since
$a(2,2)\not\equiv0\bmod5$.
\end{example}

\begin{example}[cancelling ties]\label{fil:ex:ties}
The hypothesis $\Lambda_W\ne0$ of part~5 of Theorem~\ref{fil:thm:cyclic} can fail.
In both cases below $\tau a_\tau\equiv1\bmod p$, so $\bar l^{\,p-1}=1$, $\bar l\in\Fp^\times$,
and all $\omega_{K,k}$ lie in $\Fp$. So $p$-th roots act trivially on the leading
coefficients.
\begin{enumerate}
\item $p=5$, $\Phi=4T^{14}+3T^{41}+3T^{47}$, so $\tau=14$, $D=69$ and $d=4$. One has
$\mathsf n(1)=0$, $\mathsf n(3)=33$, $\omega_{-1,2}=1$, $\omega_{-1,4}=2$,
$\mathsf o(1,2)=27$ and $\omega_{1,2}=3$. The compositions $(1,2)$ and $(3)$ both give
$E=75$: $69+\frac15(138-108)=75$ and $207-132=75$. Every other composition of weight at
most $3$ has smaller $E$, so $U_3=75$, $W^*=3$, and
\[
 \lead(1,2)=d\,\bar l^{\,3}\cdot1\cdot3,\qquad \lead(3)=d\,\bar l^{\,3}\cdot2,\qquad \Lambda_3=5\,d\,\bar l^{\,3}=0 .
\]
\item $p=7$, $\Phi=6T^{13}+6T^{46}+6T^{64}$, so $\tau=13$, $D=15$ and $d=1$. One has
$\mathsf n(1)=0$, $\mathsf n(3)=33$, $\omega_{-1,2}=1$, $\omega_{-1,4}=1$,
$\mathsf o(1,4)=51$, $\omega_{1,4}=4$, $\mathsf o(3,2)=0$ and $\omega_{3,2}=3$. The
compositions $(1,4)$ and $(3,2)$ both give $E=\frac{114}7$: $15+\frac17(60-51)$ and
$45-33+\frac{30}7$. So $U_5=\frac{114}7>D$, $W^*=5$, and
\[
 \lead(1,4)=d\,\bar l^{\,5}\cdot4,\qquad \lead(3,2)=d\,\bar l^{\,5}\cdot3,\qquad \Lambda_5=7\,d\,\bar l^{\,5}=0 .
\]
\end{enumerate}
In both cases $\varepsilon\ge1$ and $W_0>W$, with $W_0=4$, respectively $W_0=6$. So
$\ell_3$, respectively $\ell_5$, has no jump at depth $0$ (Theorem~\ref{fil:thm:cyclic},
part~2), and the jump is not $U_W$.
\end{example}

\begin{lemma}\label{fil:lem:homog}
In case \textup{(Z)} with $\kappa=0$, let $a\ge0$ and $2\le j\le w(a)$, and suppose
that $\lambda^{(a)}_i=0$ for all $i<j$. Then every exponent of $X^{(a)}_j$ is
congruent to $-jD$ modulo $d$, and every exponent of $\cB$ to $-D$. So if
$X_j^{(a),\rm red}=\lambda\cB^{\rm red}$ with $\lambda\ne0$, then $d\mid j-1$. The
first nonzero $\lambda^{(a)}_j$ occurs at a weight $j$ with $d\mid j-1$. If $d=p-1$,
all $\lambda^{(a)}_j$, $2\le j\le p-2$, vanish.
\end{lemma}

\begin{proof}
Since $d\mid p-1$, $p$ is a unit modulo $d$, and congruences modulo $d$ make sense
for exponents in $\Z[\frac1p]$. They are preserved by $\sigma^{\pm1}$ and by $\sS$,
which maps $t^{-\gamma}$ to multiples of $t^{-\gamma p^{\pm n}}$, $p^n\equiv1\bmod d$,
or to constants only from the exponent $0$. By \cite[Section~3.3]{W1},
$L=[C]A/\mu$ with $C=\alpha u_X^{-D}$ and $A$ a series in $y=u_X^d$, so
$L\in t^{-D}\WFp[[t^d]]$. Also $g_*\in t^d\WFp[[t^d]]$, so $f_iL^i\in t^{-iD}\WFp[[t^d]]$
and $q_{W-1,i-1}\in\WFp[[t^d]]$. In particular $\cB=f_1L$ has exponents
$\equiv-D$. By induction on $j$, with~\eqref{fil:eq:XW} and $E_j=0$ when all
$\lambda_i=0$, $X_j$ has exponents $\equiv-jD$, and so does
$c_j=\sS(X_j)$. If $X_j^{\rm red}=\lambda\cB^{\rm red}$ with $\lambda\ne0$, then
the exponent $D$ of $\cB^{\rm red}$, whose coefficient is a unit, is an exponent of
$X_j^{\rm red}$, so $-D\equiv-jD$, and $d\mid j-1$ since $\gcd(d,D)=1$.
\end{proof}

\begin{remark}\label{fil:rem:numerics}
The numerical evidence for the formulas of this section and of
Theorem~\ref{fil:thm:cyclic} concerns depth $0$ only. At depth $a\ge1$ there is none.
Among about $774{,}000$ polynomials $\Phi$ with $p=5$, $\tau\in\{4,9,14\}$, and
$p=7$, $\tau\in\{6,13\}$, none has some $\lambda_j\ne0$. For $\tau=4,14$ at $p=5$
and $\tau=6$ at $p=7$ one has $d=p-1$, and Lemma~\ref{fil:lem:homog} explains
this. For $\tau=9$ at $p=5$ and $\tau=13$ at $p=7$ one has $d=1$, the lemma gives no
restriction, and the case $\lambda_j\ne0$ has no numerical evidence. The two ties
of Example~\ref{fil:ex:ties} are among these polynomials.
\end{remark}
\section{The first exceptional weight}\label{sec:exceptional}

A weight $W\le p-1$ is exceptional for $\psi_\tau$ if $\bar\xi_W=0$
(Section~\ref{fil:sec:xi}). For $\kappa=\varepsilon\ge1$ no weight below $p$ is
exceptional (Theorem~\ref{fil:thm:A.4}(c)), and for $\varepsilon\ge1$ the first
exceptional weight is $2$. So in case (Z) this section concerns $\kappa=\varepsilon=0$,
where $M_0=\theta_0\ge3$. It also treats the critical places, case (C), where only
depth $0$ occurs. The value at the first exceptional weight is the maximum of two
candidates: a term of one level, $(M_0-1+\frac1p)D$, and the top exponent of the
coefficient of $\ell_{M_0}$ in $\delta(e')$, which Lemma~\ref{fil:thm:C.4} computes.

\begin{theorem}[the first exceptional weight]\label{fil:thm:C.2}
Assume case \textup{(Z)} with $\kappa=0$, or case \textup{(C)}, and let
$3\le M_0\le p-1$ be the first exceptional weight of $\psi_\tau$. Let
$u_{M_0}$ be the largest $v$ with
$I(v)\not\subseteq\cL_{\ge M_0+1}+p\cL$. Let $\gamma_0$ be the largest
$\gamma$ such that the coefficient of $t^{-\gamma}\ell_{M_0}$ in
$\delta(e')\bmod p$ is nonzero, with $\gamma_0=-\infty$ if there is none. Then
$\gamma_0<M_0D$ is an integer, and
\[
 u_{M_0}=\max\Bigl(\bigl(M_0-1+\tfrac1p\bigr)D,\ \gamma_0\Bigr).
\]
For monomials $\gamma_0=-\infty$.
\end{theorem}

In case (Z), Corollary~\ref{fil:cor:W02} gives $u_{M_0,a}=p^au_{M_0}$ for every
$a\ge0$, since $\varepsilon=0$. There $u_{M_0}=U_{M_0}$: the compositions of weight at
most $M_0$ are $(K)$ with $E=KD$ for $K<M_0$, $(M_0)$ with $E=\gamma_0$ by
Lemma~\ref{fil:lem:lagrange}(a), $(M_0-1,1)$ with $E=(M_0-1+\frac1p)D$, since
$a(M_0-1,1)=\frac12(2-M_0)(\tau-1)$ is a unit, and others with
$E\le(M_0-1)D$. The maximum is attained once, because $p\nmid D$.

\begin{lemma}[the top coefficient of $\delta(e')$]\label{fil:thm:C.4}
Assume case \textup{(Z)}, with any $\kappa$. Let $\Phibt$ be the
reduction of $\Phit$,
$\bar\psi_y(w)=\bigl(\Phibt(y(1+w))-\Phibt(y)\bigr)/\bigl(y\Phibt'(y)\bigr)\in\Fq[[y]][w]$,
and
\begin{equation}\label{fil:eq:0.15}
 \bar{\mathsf v}_K(y)=[X^{K+1}]\,\bigl(\bar\psi_y'\circ\bar\psi_y^{-1}\bigr)(X)\in\Fq[[y]]\qquad(1\le K\le p-1).
\end{equation}
With $y=g_*\bmod p$, $X=u_X^d$ and $\bar L=L\bmod p$, the coefficient
of $\ell_K$ in $\delta(e')$ reduces modulo $p$ to
$d\,\frac Xy\,\bar L^K\,\bar{\mathsf v}_K(y)$. Hence its top exponent is
$KD-d\ord_y\bar{\mathsf v}_K$, with $\bar{\mathsf v}_K(0)=-\bar\xi_K(\psi_\tau)$, and in
Theorem~\ref{fil:thm:C.2}
\[
 \gamma_0=M_0D-d\ord_y\bar{\mathsf v}_{M_0}.
\]
Write $\Phit=\tilde a\,T^\tau\bigl(1+\sum_{j\ge1}\mathsf a_jT^j\bigr)$, with any
lift, only the residues $\bar{\mathsf a}_j$ mattering. Let $j_1=\min\{j:\bar{\mathsf a}_j\ne0\}$,
$\theta=1-\frac1\tau$, and $\mathsf b_K(e)=\binom{\theta+e}{K+1}\in\Zp$ for
$e\in\Z[\frac1\tau]$. Then modulo $p$
\begin{equation}\label{fil:eq:0.16}
\begin{multlined}
 [y^j]\,\bar{\mathsf v}_K=\tau^{K-1}\Bigl((j+1)\tau\,\mathsf b_K(\tfrac j\tau)-(\tau+j)\,\mathsf b_K(0)\\
 -j(\tau-1)\,\mathsf b_K(-1)\Bigr)\mathsf a_j\qquad(1\le j<2j_1),
\end{multlined}
\end{equation}
and $[y^{2j_1}]\bar{\mathsf v}_K$ is~\eqref{fil:eq:0.16} with $j=2j_1$ plus
$\tau^{K+1}\mathsf a_{j_1}^2\sum_e\mathsf A_e\,\mathsf b_K(e)$, where, with $j=j_1$ and
$\mathsf c=\frac{\tau+j}\tau$,
\begin{equation}\label{fil:eq:0.17}
\begin{gathered}
 \mathsf A_{2j/\tau}=\tfrac{\theta(\theta-1)}2-\tfrac{\mathsf cj}\tau,\qquad
 \mathsf A_{j/\tau}=\mathsf c\bigl(2\theta-\theta^2+\mathsf c(\tfrac j\tau-1)\bigr),\\
 \mathsf A_{j/\tau-1}=\tfrac{\theta(\theta-1)j}\tau-\tfrac{\mathsf cj^2}{\tau^2},\qquad
 \mathsf A_{-2}=\tfrac{\theta(\theta-1)j^2}{2\tau^2},\\
 \mathsf A_{-1}=\tfrac{\mathsf c\theta j(2-\theta)}\tau,\qquad
 \mathsf A_0=\tfrac{\mathsf c^2(\theta-1)(\theta-2)}2 .
\end{gathered}
\end{equation}
If $\kappa=0$ and $M_0=m=\theta_0\le p-2$, then at $K=M_0$ one has
$\mathsf b_K(0)\equiv\mathsf b_K(-1)\equiv\mathsf b_K(-2)\equiv0$, and
$\mathsf b_K(e)\equiv\binom{r(e)}{m+1}$ with $r(e)\in\{0,\dots,p-1\}$ the residue
of $\theta+e$. So $[y^j]\bar{\mathsf v}_{M_0}=(j+1)\tau^m\binom{r_j}{m+1}\bar{\mathsf a}_j$
for $j<2j_1$, where $r_j\equiv m+j(1-m)$. It is nonzero if and only if
$\bar{\mathsf a}_j\ne0$, $j\not\equiv-1\bmod p$ and $r_j\ge m+1$. In particular
$r_1=1$, so a gap $j_1=1$ never gives $\gamma_0=M_0D-d$.
\end{lemma}

For $\kappa\ge1$ and $2\le K\le p-2$ the coefficient of $\ell_K$ lies in
$p^\kappa$, so $\bar{\mathsf v}_K=0$ there, and Lemma~\ref{fil:thm:C.4} is
informative only for $\kappa=0$ or $K\in\{1,p-1\}$.

\begin{example}\label{fil:ex:C4}
Let $p=5$ and $\tau=7$, so $m=3$, $1-m\equiv3$, $D=17$, $d=2$ and
$\frac{11}5D=37.4$.
\begin{enumerate}
\item For $\Phi=3T^7+T^8$, $\bar{\mathsf a}_1=2$ and $j_1=1$, and
$[y]\bar{\mathsf v}_3=0$. At $y^2$ only $\mathsf b_3(2/\tau)\equiv\binom44=1$ survives,
since $\mathsf b_3(1/\tau)\equiv\binom14=0$ and $\mathsf b_3(1/\tau-1)\equiv\binom04=0$,
and $\mathsf A_{2/\tau}=-\frac{3\tau+1}{2\tau^2}$. So
$[y^2]\bar{\mathsf v}_3=-\frac{\tau^2(3\tau+1)}2\bar{\mathsf a}_1^2\equiv4\ne0$, and
$\gamma_0=51-4=47>\frac{11}5D$. So $u_3=47$.
\item For $\Phi=3T^7+T^9$, $j_1=2$ and $r_2=4$, so
$[y^2]\bar{\mathsf v}_3=3\tau^3\bar{\mathsf a}_2\equiv3\ne0$ and $\gamma_0=47$.
\item For $\Phi=3T^7+2T^{10}$, $\bar{\mathsf v}_3\in\F_5[[y^3]]$ and $r_3=2$. At
$y^6$ the residues $r(6/\tau)=1$, $r(3/\tau)=2$ and $r(3/\tau-1)=1$ are less
than $4$. So $\ord\bar{\mathsf v}_3\ge9$, $\gamma_0\le51-18<37.4$, and
$u_3=\frac{11}5D=\frac{187}5$.
\end{enumerate}
\end{example}

\begin{proposition}[critical places at and below $D$]\label{fil:thm:A.2}
Assume case \textup{(C)} and that the image is everything, and let $0<v\le D$.
\begin{enumerate}
\item If $\bar\xi_2\ne0$, then $I(v)=\cL_M$.
\item If $\bar\xi_2=0$, then $I(v)\supseteq I(D)\supseteq\cL_{\ge3}$. Let $b<2D$ be
the reduced pole of $\tilde f_2x^2$. Then $I(v)=\cL_M$ for $v\le\min(b,D)$. For
$b<v\le D$, $I(v)$ is the preimage of the classical filtration of the abelian
$2$-jet quotient $\cL/\cL_{\ge3}$, with jumps $Dp^a$ on $\ell_1$ and $bp^a$ on
$\ell_2$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{fil:thm:C.2}]
By Theorem~\ref{fil:thm:A.1}, $u_{M_0}$ is the supremum of the $v$ such that
$J_N(v-\varepsilon')$ modulo $p$ is not contained in $\cL_{\ge M_0+1}+p\cL$ for
small $\varepsilon'$ and large $N$. All weights below $M_0$ are not
exceptional, with jumps at most $(M_0-1)D$, and
$u_{M_0}\ge(M_0-1)D>(1-\frac1p)D$ by propagation. Work modulo $p$:
$\Theta_N=\AdW(f_N^{-1})\delta(e')$, $\delta(e')=-\sum_W\omega_W\ell_W\in\mathcal N_D$
and $f_N\in\mathcal N_{D/p}$. The coefficient of $\ell_W$, $W<M_0$, in $\Theta_N$
has exponents at most $WD\le(M_0-1)D$. The coefficient of $\ell_{M_0}$ is
$-\omega_{M_0}$ plus terms $\omega_K$ times products of coefficients of
$\sigma^{-j}e'$, $j\ge1$, of total weight $M_0-K$, $K<M_0$, of exponent at most
$DK+D(M_0-K)/p\le(M_0-1+\frac1p)D=:\gamma^*$. Equality requires $K=M_0-1$, the
leading term $-\xi_{M_0-1}(\psi_\tau)\,D\,l^{M_0-1}t^{-(M_0-1)D}$ of
$\omega_{M_0-1}$, and the leading term of the weight-one coefficient of
$\sigma^{-1}e'$, of exponent $D/p$. The level $\sigma^{-1}$ contributes
$a(M_0-1,1)=(2-M_0)(\tau-1)/2\ne0$ times it, the linear term of
$(\psi_{L_1})_*\ell_{M_0-1}$. So $\Theta_{N,\gamma^*}\in(\text{unit})\ell_{M_0}+\cL_{\ge M_0+1}$.
For $\gamma>\gamma^*$ the component of $\Theta_{N,\gamma}$ in weight $M_0$ is that
of $\delta(e')$, nonzero for $\gamma=\gamma_0$ and zero for $\gamma>\gamma_0$,
and the components in weights below $M_0$ vanish. Hence
$J_N(v)\subseteq\cL_{\ge M_0+1}$ for $v>\max(\gamma^*,\gamma_0)$, and
$J_N(v)\not\subseteq\cL_{\ge M_0+1}$ for $v\le\max(\gamma^*,\gamma_0)$. The number
$\gamma_0$ is an integer below $M_0D$, since $\delta(e')\in\mathcal N_D$ has
integral exponents and the coefficient of $t^{-M_0D}\ell_{M_0}$ is
$-D\,l^{M_0}\xi_{M_0}(\psi_\tau)\equiv0$. For monomials $\delta(e')$ has no
term of weight $M_0$ below the exponent $M_0D$ by the proof of
Corollary~\ref{fil:thm:C.1}, so $\gamma_0=-\infty$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{fil:thm:C.4}]
Write $s=g_*$ and $\psi=\psi_s$ with
$\psi_s(w)=\bigl(\Phit(s(1+w))-\Phit(s)\bigr)/\bigl(s\Phit'(s)\bigr)$. Its
coefficients are $p$-integral power series in $s$, as $\Phit'(s)/s^{\tau-1}$ is
a unit and $p\nmid\tau$. The jet $G(x)=\psi_s(Lx)/L$ depends on $t$ through $L$
and $s$, so
\begin{gather*}
 (\partial G)\circ G^{-1}=\sum_K\bigl(\xi_K(\psi_s)L^{K-1}\partial L+h_K(s)L^K\partial s\bigr)x^{K+1}\partial_x,\\
 \sum_Kh_K(s)X^{K+1}=(\partial_s\psi_s)\circ\psi_s^{-1}(X).
\end{gather*}
Indeed the $L$-derivative of $\psi(Lx)/L$ is $(w\psi'(w)-\psi(w))/L^2$ at
$w=Lx$, which is $\sum_K\xi_KL^{K-1}(G(x))^{K+1}$ by~\eqref{fil:eq:0.2}, and the
$s$-derivative is $L^{-1}(\partial_s\psi)(Lx)$. Modulo $p$, Step 1 of the proof
of Corollary~\ref{fil:cor:dominant}, which does not use $\kappa\ge1$, gives $\partial\bar L/\bar L=dX/y$ and
$\partial y=-dX$, so
$\bar\omega_K=d\,\frac Xy\,\bar L^K\bigl(\bar\xi_K-y\bar h_K\bigr)$. Now
$\sum_K(\xi_K-sh_K)X^{K+1}=\bigl((w\partial_w-s\partial_s)\psi-\psi\bigr)\circ\psi^{-1}$.
With $Q'(s,w)=\Phit(s(1+w))$ we have
$(w\partial_w-s\partial_s)Q'=-s\Phit'(s(1+w))$,
$(w\partial_w-s\partial_s)\Phit(s)=-s\Phit'(s)$ and
$-s\partial_s\bigl(1/(s\Phit'(s))\bigr)=\bigl(1+s\Phit''/\Phit'\bigr)/(s\Phit')$.
Hence
\[
 (w\partial_w-s\partial_s)\psi-\psi=1-\psi'(w)+\frac{s\Phit''(s)}{\Phit'(s)}\,\psi(w),
\]
and for $K\ge1$ the coefficient of $X^{K+1}$ of its composite with $\psi^{-1}$ is
$-\mathsf v_K(s)$, $\mathsf v_K(s)=[X^{K+1}]\psi_s'(\psi_s^{-1}(X))$. As
$\delta(e')=-\sum_K\omega_K\ell_K$, the coefficient of $\ell_K$ reduces to
$d\frac Xy\bar L^K\bar{\mathsf v}_K(y)$. By Step 1,
$\frac Xy\bar L^K=\bar l^Ku_X^{-KD}$ times a unit and $y=u_X^d$ times a unit, so
the top exponent is $KD-d\ord_y\bar{\mathsf v}_K$. For $\Phi=aT^\tau$,
$\psi'(\psi^{-1}(X))=(1+\tau X)^\theta$, so
$\mathsf v_K(0)=\tau^{K+1}\mathsf b_K(0)=-\xi_K(\psi_\tau)$ by~\eqref{fil:eq:0.3}. For
$\kappa=0$ the formula for $\gamma_0$ is the definition of $\gamma_0$ in
Theorem~\ref{fil:thm:C.2}.

\emph{The coefficients.} We have $\psi_s'(w)=\Phit'(T)/\Phit'(s)$ at $T=s(1+w)$,
and $X=\psi_s(w)$ means $\Phit(T)=\Phit(s)+s\Phit'(s)X$. Since $\psi_s$ depends on
$s$ only through the products $\mathsf a_is^i$, $[s^n]\mathsf v_K$ is a polynomial
in the $\mathsf a_i$, isobaric of weight $n$. For $n<2j_1$ it is linear in
$\mathsf a_n$, and for $n=2j_1$ it is linear in $\mathsf a_{2j_1}$ plus a multiple
of $\mathsf a_{j_1}^2$. Both are computed from $\Phit=T^\tau(1+\mathsf aT^j)$, since $\psi_s$ does not
change when $\Phit$ is multiplied by a constant, to second
order in $\epsilon=\mathsf as^j$. Put $A'=1+w$, $u'=A'^\tau$, $Y=1+\tau X$ and
$\mathsf c=\frac{\tau+j}\tau$. Dividing by $s^\tau$,
$u'+\epsilon u'^{1+j/\tau}=Y+\epsilon(\mathsf cY-\frac j\tau)$ and
$\psi_s'(w)=u'^\theta(1+\mathsf c\epsilon u'^{j/\tau})/(1+\mathsf c\epsilon)$. So
$u'=Y(1+\epsilon U_1+\epsilon^2U_2+\cdots)$ with
$U_1=\mathsf c-\frac j\tau Y^{-1}-Y^{j/\tau}$ and $U_2=-\mathsf cY^{j/\tau}U_1$, and
$\psi'_s/Y^\theta=1+\epsilon R_1+\epsilon^2R_2+\cdots$ with
\begin{gather*}
 R_1=\theta U_1+\mathsf cY^{j/\tau}-\mathsf c,\\
 R_2=\tfrac{\theta(\theta-1)}2U_1^2+\tfrac{\mathsf cj}\tau Y^{j/\tau}U_1-\mathsf c\theta U_1-\mathsf c^2Y^{j/\tau}+\mathsf c^2 .
\end{gather*}
Expanding,
$Y^\theta R_1=-\frac{\tau+j}{\tau^2}Y^\theta-\frac{j(\tau-1)}{\tau^2}Y^{\theta-1}+\frac{j+1}\tau Y^{\theta+j/\tau}$,
and $Y^\theta R_2=\sum_e\mathsf A_eY^{\theta+e}$ with the $\mathsf A_e$
of~\eqref{fil:eq:0.17}. Since $[X^{K+1}]Y^{\theta+e}=\tau^{K+1}\mathsf b_K(e)$, this
gives~\eqref{fil:eq:0.16} and~\eqref{fil:eq:0.17}. For $K=M_0=m\le p-2$,
$K+1\le p-1$, so $\mathsf b_K(e)$ reduces to $\binom{r(e)}{m+1}$ by Lucas' theorem
in $\Zp$, with $\theta\equiv m$ and $\frac1\tau\equiv1-m$, and
$r(e-1)\equiv r(e)-1$. Each product $(\theta+e)\cdots(\theta+e-m)$ with
$e\in\{0,-1,-2\}$ contains the factor $\theta-m$, so
$\mathsf b_K(0)\equiv\mathsf b_K(-1)\equiv\mathsf b_K(-2)\equiv0$.

\emph{The examples.} They are the stated substitutions. For $3T^7+2T^{10}$,
$\psi_s$ depends on $s^3$ only, $[y^3]\bar{\mathsf v}_3$ vanishes because
$r_3=2<4$, and $[y^6]\bar{\mathsf v}_3$, with no $\mathsf a_6$, is a combination of
$\mathsf b_3(6/7),\mathsf b_3(3/7),\mathsf b_3(3/7-1)$ and
$\mathsf b_3(0),\mathsf b_3(-1),\mathsf b_3(-2)$, all $\equiv0$. Theorem~\ref{fil:thm:C.2}
then gives $u_3$ in each case.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fil:thm:A.2}]
The weight-one component of $\Theta_N$ is that of $\sum_mp^m\sigma^m(\delta e')$,
since $\AdW$ is unipotent for the weight filtration, namely
$-\sum_mp^m\sigma^m\partial(\xi_1x)$. The element $\xi_1x$ has pole exactly $D$,
prime to $p$, with unit leading coefficient, since $\bar\xi_1=\frac{\tau-1}2\ne0$,
and the terms $m\ge1$ have exponents divisible by $p$. So
$\Theta_{N,D}\in\Zp^\times\WFp^\times\ell_1+\cL_{\ge2}\otimes\WFp$, and by
Proposition~\ref{fil:thm:A.1} an element $\ell_1+h$ with
$h\in\cL_{\ge2}\otimes\WFp$ lies in $I(D)\otimes\WFp$. The brackets
$[\ell_1+h,\ell_j]=(1-j)\ell_{j+1}+(\text{weights}\ge j+2)$ for
$j=p-2,p-3,\dots,2$ give successively $\ell_{p-1},\dots,\ell_3\in I(D)\otimes\WFp$.
So $I(D)\supseteq\cL_{\ge3}$. If $\bar\xi_2\ne0$, the same computation in weight
$2$, with leading term of exponent $2D$, prime to $p$, and with no component of
weight $1$ at this exponent, gives $\Theta_{N,2D}\in u\ell_2+\cL_{\ge3}$ with $u$ a
unit. So $I(D)=\cL_M$. This is (1). If $\bar\xi_2=0$, then $I(v)\supseteq\cL_{\ge3}$
for $v\le D$, and $I(v)/\cL_{\ge3}$ is the image of $\Gamma_K^v$ in the abelian
$2$-jet quotient. Its filtration is that of the two Artin--Schreier--Witt
characters of the weight-one and weight-two coefficients
(\cite[Section~4.1]{W2}), with jumps $Dp^a$ on $\ell_1$ and $bp^a$ on $\ell_2$. This
is (2).
\end{proof}
\section{Composites of branches and normal closures}\label{sec:composites}

Work in case (Z), with $\kappa\ge0$. Fix a departure $\ell\ge1$ and $r\ge1$.
The branches of departure $\ell$ and length $2\ell+r$ are labelled by
$z\in p^\ell\Zp^\times\bmod p^{2\ell+r}$ (\cite[Theorem~1.1]{W2}). Put
$\omega=p^{-\ell}z\in\Zp^\times\bmod p^{\ell+r}$. Let $X$ be a nonempty set
of such branches and $K(X)$ the composite of the corresponding fields over
$K$. For $X$ a ball $\omega_0+p^\ell\Zp$ this is the normal closure of $M_r$.
Let $x_0,x_1,\dots$ be a $p$-ordering of $X$ in the coordinate $\omega$, and
$\nu_n(X)=v_p\prod_{i<n}(x_n-x_i)$, with $\nu_n=\infty$ for $n\ge|X|$. Put
$X^*=\bigcup_{\omega\in X}(\omega+p^\ell\Zp)$ at the same precision. For
$v>0$ let $J_X(v)$ be the size of the orbit of the tuple of the branches in
$X$ under $\Gamma_K^v$, and put $J_X(0^+)=[K(X):K]$.

\Needspace{14\baselineskip}
\begin{theorem}\label{fil:thm:E}
\leavevmode
\begin{enumerate}
\item The normal closure of $K(X)$ over $K$ is $K(X^*)$. Its upper group at
$v>0$ has order $J_{X^*}(v)$, and its largest upper jump is $Dp^{r-1}$. Over
$F$ use the union of the tame rotations of $X^*$, divide the positive jumps
by $d$, and include the tame part of order $d$.
\item In the valuation of $K$,
\[
 v_K(\mathfrak D_{K(X)/K})=1-J_X(0^+)^{-1}+\int_0^\infty\bigl(1-J_X(v)^{-1}\bigr)\,dv .
\]
\item Let $r\le p\ell$. Let $C(v)$ be the matrix of the columns
of~\eqref{fil:eq:0.11} for $w=p$, in the $g_W$ basis and without a period
block, and put
\[
 A_X(v)=\bigl(p^{(W-1)\ell+e_W}x^{W-1}\bigr)_{x\in X,\,1\le W\le p}\ C(v).
\]
With $\delta_i$ the minimum valuation of an $i$-rowed square minor, where
$\delta_0=0$ and $\delta_i=\infty$ if there is no nonzero such minor,
\begin{equation}\label{fil:eq:0.13}
 \log_pJ_X(v)=\max_{0\le i\le p}\bigl(ir-\delta_i(A_X(v))\bigr),
\end{equation}
including $v=0^+$. For a ball it suffices to take for $X$ the first $p$
consecutive values of its integral parameter. The jumps of $K(X^*)$ are the
drops of~\eqref{fil:eq:0.13} on $X^*$, with multiplicity.
\item Let $1\le r\le(p-1)\ell$. Assume one of the following: \textup{(N$_1$)},
for instance $\kappa=\varepsilon\ge1$; or $dk_0=D$ with $\varpi\alpha\notin\Fp$;
or $\Phi$ is a monomial; or $\kappa=\varepsilon=0$ and $r\le(M'-1)\ell$. Put
$a_W(v)=\#\{a\ge0:\ u_{W,a}<v\}$, with $u_{W,a}=p^au_W$ of
Corollary~\ref{fil:thm:C.1} for monomials with $\varepsilon=0$, and otherwise
$u_{1,a}=Dp^a$ and $u_{W,a}=p^a(WD-dk_0)$ for $W\ge2$
(Theorem~\ref{fil:thm:A.4}(c)), where $k_0=0$ if $\kappa=\varepsilon$. Put $n_W(v)=e_W+a_W(v)$. Then for every $v>0$ the orbit
displacements on $X$ are the restrictions modulo $p^r$ of the functions in
the lattice $\Lambda_v=\bigoplus_{k=0}^{p-2}p^{k\ell+n_{k+1}(v)}\Zp\,\omega^k$,
and
\begin{equation}\label{fil:eq:0.9}
 \log_pJ_X(v)=\sum_{n=0}^{p-2}\max\bigl(0,\ r-n\ell-\nu_n(X)-e_{n+1}-a_{n+1}(v)\bigr),
\end{equation}
with one exception. If $\kappa=1$, $p\ge5$, $\ell=1$, $r=p-1$ and
$u_{p-2,0}<v\le u_{p-1,0}$, the summand $n=p-2$ of~\eqref{fil:eq:0.9} is
replaced by $1$ if $X$ meets at least $m^*$ residue classes modulo $p$, and by
$0$ otherwise. Here $m^*=p-2$, except that $m^*=2$ if $p=5$ and
$v>5u_{2,0}$, a subcase that occurs only for $\frac32D<dk_0<\frac85D$.
Formula~\eqref{fil:eq:0.9} itself gives $1$ there if and only if $X$ meets
all $p-1$ classes.
\end{enumerate}
\end{theorem}

In part (4), for the normal closure of $M_r$ one has $\nu_n=n\ell$, the
exception does not occur, and the exponent is
$\sum_n\max(0,r-2n\ell-e_{n+1}-a_{n+1}(v))$. At $v\to0^+$ this is the order
of \cite[Theorem~1.1]{W2}. For the composite of all branches of departure
$\ell$ one has $\nu_n=0$ for $n\le p-2$. Outside the exception and for
$X=X^*$, the upper jumps of $K(X)/K$ are the $u_{n+1,a}$ with
$0\le a<r-n\ell-\nu_n(X)-e_{n+1}$, counted once per pair. Nonintegral jumps
occur as soon as an exceptional weight $n+1$ has $r>n\ell+\nu_n$. The largest
jump is $Dp^{r-1}$ for every $X$. Under (N) with $M'=p$ alone, with several
vertices, the orbit displacements are still the restrictions of $\Lambda_v$
to $X$ modulo $p^r$, with the $u_{W,a}=u^\dagger_{W,a}$ of Theorem~\ref{fil:thm:A.4}(b),
and~\eqref{fil:eq:0.9} holds for every $v$ for which the numbers
$\min(k\ell+n_{k+1}(v),r)$, $0\le k\le p-2$, are nondecreasing in $k$.

\begin{proof}[Proof of Theorem~\ref{fil:thm:E}]
(1) By \cite[Theorem~3.3]{W1} each orbit of the Galois group on the branches
of departure $\ell$ is the stated ball. The core of the pointwise stabilizer
of the tuple $X$ is the pointwise stabilizer of the union of the orbits of its
points, which is $X^*$. This gives the normal closure. A field is fixed by
$G^v$ if and only if all its conjugates are, so the largest upper jump of the
normal closure of $M_r$ is the largest upper orbit break of $M_r$, which is
$Dp^{r-1}$ by \cite[Theorem~3.3]{W1}. The same holds for $K(X^*)$, a
composite of conjugates of $M_r$. Over $F$ the tame rotations permute the
branches, and Herbrand's theorem for the tame extension $K/F$ of degree $d$
gives the last sentence.

(2) Take a finite Galois extension $\tilde E/K$ containing $K(X)$, with group
$G$, and let $S$ be the pointwise stabilizer of $X$. By transitivity, the
different exponent of $K(X)/K$ is the difference of the Galois different sums
of $\tilde E/K$ and of $\tilde E/K(X)$, divided by $e(\tilde E/K)$. In lower
numbering the subgroup $S$ has $S_x=S\cap G_x$. In the valuation of $K$ the
contribution at zero is $1-|S|/|G|=1-J_X(0^+)^{-1}$. Changing variables to
upper numbering in the remaining integral turns $1-|S\cap G_x|/|G_x|$ into
$1-|G^v\cap S|/|G^v|=1-J_X(v)^{-1}$.

(3) For $r\le p\ell$ the action factors through weight $p$, since a term of
weight $W>p$ has label valuation at least $p\ell$. In the reciprocal variable
$n=1/z$ a vector field is $V(n)\partial_n$ with
$V(n)=-\sum_Wx_Wp^{e_W}n^{1-W}$. Its exponential displacement at a label
vanishes modulo $p^r$ exactly when $V(n)$ does. Indeed the terms with at least
two copies of the field in the flow have a factor $V$ and at least one
derivative of $V$, and each derivative contributes a multiple of $p^\ell$
there. Through weight $p$ the term with $p$ copies is zero, since its only
possible input is a constant translation, and all smaller factorials are
units. Each such product may be evaluated untruncated, as the weights above
$p$ disappear. So the displacement is $V(n)$ times a unit modulo $p^r$. Apply
this at every point of $X$ simultaneously. By the bijectivity of the
exponential at finite period (Lemma~\ref{fil:lem:explog}(a)), the index of the stabilizer equals the order of
the additive image of this evaluation matrix, which is $A_X(v)$ applied to
the column lattice of~\eqref{fil:eq:0.11}. Scalar extension preserves
elementary divisors. Summing the positive parts of $r$ minus the elementary
divisor valuations gives~\eqref{fil:eq:0.13}. On a ball the rows are
polynomials of degree at most $p-1$ in its integral parameter, so $p$
consecutive values suffice by finite differences. The jumps of $K(X^*)$ are
the drops of $J_{X^*}$.

(4) An element $h(z)=z+\sum_Wb_Wz^{W+1}$ of $\Nott(\Zp)$ acts on the labels
through $n=1/z$: $1/h(z)-1/z=\sum_{k\ge0}c_kz^k$, with
$c_k=-b_{k+1}+(\text{a polynomial in the }b_j,\ j\le k)$, isobaric. On
$z=p^\ell\omega$, modulo $p^{2\ell+r}$, that is, for $n$ modulo $p^r$, this is
$n\mapsto n+\Delta_h(\omega)$ with
$\Delta_h(\omega)=\sum_{k\le p-2}c_kp^{k\ell}\omega^k\bmod p^r$. The terms
$k\ge p-1$ vanish because $r\le(p-1)\ell$. So the action factors through
$\mathcal J$, and the tuple displacements under the upper group at $v$ are the
restrictions of the displacements of $\exp I(v)$, taking a period $p^M$ with
$M\ge r$, since $\exp(p^M\mathfrak p)$ acts trivially modulo $p^r$. Under the
hypotheses, $\exp I(v)=\{c_k\in p^{n_{k+1}(v)}\Zp,\ k\le p-2\}$ with
$n_W(v)=e_W+a_W(v)$: by Theorem~\ref{fil:thm:A.4}(c) in the first two cases,
Corollary~\ref{fil:thm:C.1} for monomials with $\varepsilon=0$ (a monomial with
$\kappa\ge1$ has $\kappa=\varepsilon$ and falls under the first case), both with
Lemma~\ref{fil:lem:0.2}, and
in the last case by Theorem~\ref{fil:thm:A.4}(b), since only $k\le M'-2$
matter, as $p^{k\ell}\equiv0\bmod p^r$ for $k\ge M'-1$. Two elements have the
same restriction if and only if their functions $\Delta_h$ agree on $X$. The
set of functions is the lattice $\Lambda_v=\bigoplus_kp^{E_k}\Zp\omega^k$ with
$E_k=k\ell+n_{k+1}(v)$.

Now $E_{k+1}-E_k=\ell+(e_{k+2}-e_{k+1})+(a_{k+2}(v)-a_{k+1}(v))$. We have
$a_{k+2}(v)\ge a_{k+1}(v)-1$ because $u_{k+2,a}\le u_{k+1,a+1}$. For monomials
and for $\kappa=0$, $u_{k+2,a}\le(k+2)Dp^a\le Dp^{a+1}\le u_{k+1,a+1}$. In the
first case, with $b=dk_0<2D(1-\frac1p)$: for $k=0$,
$u_{2,a}\le2Dp^a\le Dp^{a+1}=u_{1,a+1}$, and for $k\ge1$,
$(k+2)D-b\le p((k+1)D-b)$, because
$(p-1)b<2D(p-1)^2/p\le(2p-3)D\le(p(k+1)-k-2)D$. Further $e_{k+2}-e_{k+1}$ is
$\kappa$ for $k=0$, $-1$ for $k=p-3$ when $\kappa\ge1$ and $p\ge5$, and $0$
otherwise. So the $E_k$ are nondecreasing in $k$, except possibly
$E_{p-2}=E_{p-3}-1$ when $\kappa\ge1$, $p\ge5$, $\ell=1$ and
$a_{p-1}(v)=a_{p-2}(v)-1$. Only the $E_k<r$ matter. If $\ell=1$, so that
$r\le p-1$, then $E_{p-2}<r$ forces $\kappa=1$, $a_{p-1}(v)=0$ and $r=p-1$,
and then $E_{p-3}=p-2+a_{p-2}(v)$. So monotonicity fails among the relevant
exponents exactly when $a_{p-2}(v)=1$ and $a_{p-1}(v)=0$, that is,
$u_{p-2,0}<v\le u_{p-1,0}$, using $u_{p-1,0}\le u_{p-2,1}$. This is the
exception of the statement, treated below.

Outside it, after replacing the $E_k\ge r$ by $r$, the exponents are
nondecreasing. In the basis $P_n(\omega)=\prod_{i<n}(\omega-x_i)$, which is
unitriangular over $\Zp$ to the $\omega^n$,
$\Lambda_v+p^r\Zp[\omega]_{\le p-2}=\bigoplus_np^{\min(E_n,r)}\Zp P_n$. By the
defining property of a $p$-ordering,
$\min_{x\in X}v_p(P_n(x))=v_p(P_n(x_n))=\nu_n$, and $\sum_nd_nP_n$ vanishes
modulo $p^r$ on $X$ if and only if $v_p(d_n)+\nu_n\ge r$ for all $n$, by
evaluating at $x_0,x_1,\dots$ successively, as $P_n(x_i)=0$ for $i<n$. The
valuations $v_p(x-x_i)<\ell+r$ are well defined on labels. Hence the number of
distinct restrictions is $p$ to the power~\eqref{fil:eq:0.9}.

\emph{The exception}: $\kappa=1$, $p\ge5$, $\ell=1$, $r=p-1$ and
$u_{p-2,0}<v\le u_{p-1,0}$. Here $a_{p-1}(v)=0$, $a_{p-2}(v)=1$ and
$a_1(v)=1$, since $D<u_{p-2,0}$ and $u_{p-1,0}<pD$. Also $a_W(v)=1$ for
$3\le W\le p-3$, since $u_{p-1,0}\le(p-1)D-b\le p(3D-b)$, and
$a_2(v)\in\{1,2\}$, with $a_2(v)=2$ if and only if $v>p\,u_{2,0}$, which is
possible only under (N$_1$) with $b=dk_0>\frac{p+1}{p-1}D$. So $E_0=1$,
$E_1=2+a_2(v)\in\{3,4\}$, $E_k=k+2$ for $2\le k\le p-3$, and $E_{p-2}=p-2$.
Modulo $p^{p-1}$ the term $k=p-3$ vanishes.

Sub-case $p=5$ and $a_2(v)=2$, that is, $5u_{2,0}<v\le u_{4,0}$. Then
$(E_0,\dots,E_3)=(1,4,4,3)$ and $r=4$, so modulo $p^4$ the lattice is spanned
by $p$ and $p^3\omega^3$. A combination $d_0p+d\,p^3\omega^3$ vanishes on $X$
modulo $p^4$ if and only if $d_0=p^2d_0'$ and $d_0'+d\,\omega^3\equiv0\bmod p$ on
$X$. Since $\omega\mapsto\omega^3$ is a bijection of $\F_5^\times$, there is a
solution $(d_0',d)\not\equiv0$ if and only if $X$ lies in one residue class. So
the exponent of the count is $3$ if $X$ lies in one class and $4$ otherwise.
This is~\eqref{fil:eq:0.9}, whose summands $n=0,1,2$ are $3,0,0$, with the
summand $n=3$ replaced by $1$ if and only if $X$ meets at least $2$ classes.
This sub-case requires $v>5u_{2,0}$, hence $\frac32D<dk_0<\frac85D$.

In all other cases, $p\ge7$, or $p=5$ and $a_2(v)=1$, the exponents
$E_0,\dots,E_{p-4}$ are nondecreasing and at most $p-2$. So modulo $p^r$ the
lattice is spanned by the $p^{E_k}P_k$, $k\le p-4$, and $p^{p-2}Q$, where
$Q=P_{p-2}+(x_0+\dots+x_{p-3})P_{p-3}=(\omega+x_0+\dots+x_{p-4})\prod_{i\le p-4}(\omega-x_i)$,
since $\omega^{p-2}\equiv Q$ modulo the span of the $P_k$, $k\le p-4$. A
combination $\sum_{k\le p-4}d_kp^{E_k}P_k+d\,p^{p-2}Q$ vanishes on $X$ modulo
$p^{p-1}$ if and only if $v_p(d_k)+E_k+\nu_k\ge r$ for all $k\le p-4$, by
evaluating at $x_0,\dots,x_{p-4}$, where $Q$ vanishes, and $d\,Q\equiv0\bmod p$
on $X$. So the count is~\eqref{fil:eq:0.9} with the summand $n=p-3$, which is
$0$, and with the summand $n=p-2$ replaced by $1$ if $Q\not\equiv0\bmod p$ on
$X$, and by $0$ otherwise. Let $m$ be the number of residue classes modulo $p$
met by $X$. A $p$-ordering starts with representatives of distinct classes. If
$m\le p-3$, every point of $X$ is congruent to some $x_i$ with $i\le p-4$, and
$Q\equiv0$. If $m\ge p-2$, then $x_0,\dots,x_{p-4}$ represent $p-3$ classes.
Let $s$ be another class met by $X$ and $s'$ the remaining unit class. The sum
of all unit classes is $0$, so $x_0+\dots+x_{p-4}\equiv-(s+s')$ and
$Q(s)\equiv-s'\prod_i(s-x_i)\not\equiv0$. So $m^*=p-2$ here. The summand
$n=p-2$ of~\eqref{fil:eq:0.9} itself is $1$ if and only if $\nu_{p-2}(X)=0$,
that is, $m=p-1$.
\end{proof}
\section{Open questions}\label{sec:open}

Below weight $p$ every jump is determined in data of $\Phi$ for $\kappa=0$
(Theorem~\ref{fil:thm:cyclic}), and for $\kappa\ge1$ at every weight $W\le p-2$ and at
the pairs $(p-1,a)$ covered by Theorem~\ref{fil:thm:A.4e}. Above weight $p$ the
filtration is determined by finitely many groups (Theorem~\ref{fil:thm:findet}), and
above $wDp^{c'}$ it is the column span of one residue series
(Theorem~\ref{fil:thm:high}). Two ranges remain where no closed form is known.

\begin{problem}[the weight $p-1$ for $\kappa\ge1$]\label{fil:prob:pminus1}
Let $\kappa\ge1$, $p\ge5$, and let $(p-1,a)$ be a normal pair whose least weight
$w_a$ appearing at depth $a-1$ (Theorem~\ref{fil:thm:A.4e}(b)) satisfies $\frac{p+1}2\le w_a\le p-2$. Give
$m^{\rm ab}$ of Theorem~\ref{fil:thm:A.4e}(d), hence $u_{p-1,a}$ when $m^{\rm ab}<D$,
in the explicit datum of a compatible pair (Proposition~\ref{fil:prop:datum}), as for
$\kappa=0$ in Theorem~\ref{fil:thm:cyclic}. The difficulty is that for
$w_a\ge\frac{p+1}2$ the digits of depth $a$ of the lifts of the elements of weight $w_a$
survive in $\tilde A^{p-1-w_a}$, and the argument that puts $\xi$ into the
commutator subalgebra for $w_a\le\frac{p-1}2$ (Step~g of the proof of
Theorem~\ref{fil:thm:A.4e}) does not apply.
\end{problem}

\begin{problem}[the middle range above weight $p$]\label{fil:prob:middle}
Let $w\ge p+1$, $H=wD$ and $D<v\le Hp^{c'}$. Describe $G_w(v)$. In particular,
is $\log G_w(v)=\Ssig(v)$ for every $v>H/p$? By Proposition~\ref{fil:prop:pthpower}
this holds if and only if $G_w(pv)=\{g^p:\ g\in G_w(v)\}$ for every
$v\in(H/p,Hp^{c'}]$. For $\varepsilon=0$ the logarithm is not closed under
addition below $D$ (Theorem~\ref{fil:thm:high}(a)). Example~\ref{fil:ex:nonadditive} shows that a
closed subgroup of $\exp\Lambda_w(v)$ can have a nonadditive logarithm for
$v>H/p$, so a proof must use that $G_w(v)$ is normal in $\Gamma_w$. By
Theorem~\ref{fil:thm:findet}(iii) the answer is a finite computation for each
$\Phi$. The question asks for a description in terms of the residue series.
\end{problem}

The breaks at critical places outside the range treated here are the subject of
\cite[Problem~9.3]{W1}.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol
and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
{\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

}
\end{document}